%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\input{preamble}
\input{companion-link}

\begin{document}

\title[$p$-adic $L$-values in the two-state Lucas rule]{$p$-adic $L$-values in the two-state Lucas rule
of Ap\'ery-like sequences}

\author{Joshua Crisafi}

\date{29 December 2026}

\begin{abstract}
For each of the twelve sporadic Ap\'ery-like sequences $S(n)$ with a symmetric three-term recurrence
whose coefficients have degree $m\in\{2,3\}$ and each prime $p\ge5$ of good reduction, a companion paper gives a two-state
rule $S(pn+d)=P_d(n)S(n)+Q_d(n)S(n-1)$ with $p$-adic analytic coefficients. The rule transports the
second solution of the recurrence up to a constant $\lambda$. We prove that $\lambda$ and the
coefficient of $n^m$ in $P_0$ are values of Kubota--Leopoldt $p$-adic $L$-functions:
$\lambda=-\psi(p)\,p^m\,r\,L_p(m,\psi\omega^{1-m})$ and $[n^m]P_0=p^m\,r_0\,L_p(m,\omega^{1-m})$ (for
$m=2$ the second identity reads $0=0$), where the character $\psi$, trivial or quadratic, and the
rational numbers $r$, $r_0$ are read off from two Eisenstein series of weight $m+1$ attached to the
sequence. The proof compares the Frobenius structure behind the
rule with $p$-adic Eisenstein series on the ordinary locus of a modular curve. For the Ap\'ery
numbers the first identity follows from work of Blanco G\'omez, and for the sequence $(\zeta)$ an
evaluation of the same kind, in another framework, is due to Pineda Montoya and Men\dj{}u\v{s}i\'c;
for the other ten sequences we did not find the identities in the literature. With the size law of
the companion paper they give, by one argument for all twelve sequences, supercongruences for
$S(pn)$ modulo $p^{m+1}$ in terms of Bernoulli and Euler numbers. For ten of the sequences
congruences of this kind were known. Among them are the four cases of two conjectures of
J.-C.~Liu: they are due to Mao, to Mao and Zhang together with Pineda Montoya, and to Pineda
Montoya and Men\dj{}u\v{s}i\'c, and we give new proofs of them. For Zagier's sequence $E$ and the
sequence $(\eta)$ of Almkvist and Zudilin we found no earlier proof. The proofs were
produced and checked by an AI system; the last section describes how.
\end{abstract}

\keywords{Ap\'ery-like sequences, Ap\'ery numbers, Lucas congruences, supercongruences, $p$-adic
$L$-functions, Bernoulli numbers, Eisenstein series, Eichler integrals, Frobenius structure,
canonical subgroup}

\subjclass[2020]{Primary 11B65, 11S40; Secondary 11A07, 11B68, 11F33, 12H25}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\input{sec1-intro}
\input{sec2-setting}
\input{sec2b-origin}
\input{sec3-formal}
\input{sec4-modular}
\input{sec5-element}
\input{sec6-lift}
\input{sec7-eisenstein}
\input{sec8-weight}
\input{sec9-super}
\input{sec10-status}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{quoted}[theorem]{Quoted result}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{leftmargin=2.6em,topsep=3pt,itemsep=2pt}
\setlist[itemize]{leftmargin=2em,topsep=3pt,itemsep=2pt}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\HH}{\mathbb{H}}                 
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\ord}{\operatorname{ord}}

\newcommand{\leg}[2]{\bigl(\tfrac{#1}{#2}\bigr)}   
\newcommand{\cond}[1]{\textup{(G\ensuremath{_{#1}})}} 
\newcommand{\vp}{v_p}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\norm}[1]{\lVert #1\rVert}       
\newcommand{\red}[1]{\overline{#1}}          

\newcommand{\rA}{\mathbf{A}}
\newcommand{\rB}{\mathbf{B}}
\newcommand{\rC}{\mathbf{C}}
\newcommand{\rD}{\mathbf{D}}
\newcommand{\rE}{\mathbf{E}}
\newcommand{\rF}{\mathbf{F}}
\newcommand{\ralpha}{(\boldsymbol{\alpha})}
\newcommand{\rgamma}{(\boldsymbol{\gamma})}
\newcommand{\rdelta}{(\boldsymbol{\delta})}
\newcommand{\repsilon}{(\boldsymbol{\epsilon})}
\newcommand{\rzeta}{(\boldsymbol{\zeta})}
\newcommand{\reta}{(\boldsymbol{\eta})}

\newcommand{\Ssh}{S^{\sharp}}                
\newcommand{\ysh}{y^{\sharp}}                
\newcommand{\logt}{\log t}                   
\newcommand{\logq}{\log q}                   
\newcommand{\qm}{\mathbf{q}}                 
\newcommand{\vs}{\varsigma}                  
\newcommand{\RR}{\mathcal{R}}                
\newcommand{\ctz}{\operatorname{ct}}         
\newcommand{\Ush}{U^{\sharp}}                
\newcommand{\Ufl}{U^{\flat}}                 
\newcommand{\Theq}{\Theta}                   

\newcommand{\pj}[1]{\mathsf{p}_{#1}}         
\newcommand{\qj}[1]{\mathsf{q}_{#1}}         
\newcommand{\MM}[1]{M_{#1}}                  

\newcommand{\OT}{\mathcal{O}(T)}             
\newcommand{\OTo}{\mathcal{O}^{\circ}(T)}    
\newcommand{\OO}{\mathcal{O}(\Omega)}        
\newcommand{\OOo}{\mathcal{O}^{\circ}(\Omega)}
\newcommand{\Tay}{\operatorname{Tay}}        
\newcommand{\ev}{\mathrm{ev}}                
\newcommand{\vrho}{\varrho}                  

\newcommand{\Esh}{\mathcal{E}^{\sharp}}
\newcommand{\Efl}{\mathcal{E}^{\flat}}
\newcommand{\gam}{\mathfrak{g}}              
\newcommand{\wsh}{w^{\sharp}}
\newcommand{\wfl}{w^{\flat}}
\newcommand{\Ash}{\mathcal{A}^{\sharp}}      
\newcommand{\Afl}{\mathcal{A}^{\flat}}       
\newcommand{\Gsh}{\mathcal{G}^{\sharp}}      
\newcommand{\Gfl}{\mathcal{G}^{\flat}}       

\newcommand{\Lp}{L_p}
\newcommand{\om}{\omega}                     
\newcommand{\zetap}{\zeta_p}                 

\newcommand{\cP}{\mathcal{P}}                
\newcommand{\Wr}{\mathrm{Wr}}                
\newcommand{\cT}{\mathcal{T}}                
\newcommand{\cH}{\mathcal{H}}                
\newcommand{\cZ}{\mathcal{Z}}                
\newcommand{\cG}{\mathcal{G}}                
\newcommand{\dt}{\partial_t}                 

%% file: companion-link.tex
\newcommand{\companionid}{2612.11295}
\newcommand{\companionlink}{%
  \if\relax\detokenize\expandafter{\companionid}\relax
    \textbf{[LINK TO THE COMPANION PAPER MISSING]}%
  \else
    \href{https://hexagonmath.org/\companionid}{\nolinkurl{hexagonmath.org/\companionid}}%
  \fi}

%% file: sec1-intro.tex
\section{Introduction}\label{sec:intro}

\subsection{The two-state rule and its constants}\label{ss:intro-rule}
Let $S(n)$ be one of the twelve sporadic Ap\'ery-like sequences that satisfy a symmetric three-term
recurrence
\begin{equation}\label{eq:intro-rec}
  (n+1)^m\,S(n+1)=\beta(n)\,S(n)+c_0\,n^m\,S(n-1),\qquad S(-1)=0,\quad S(0)=1,
\end{equation}
with $m\in\{2,3\}$: the six sequences $\rA,\dots,\rF$ of Zagier~\cite{Zagier}, for which $m=2$, and the
six sequences $\ralpha,\rgamma,\rdelta,\repsilon,\rzeta,\reta$ of Almkvist and
Zudilin~\cite{AlmkvistZudilin}, for which $m=3$. They are listed in Table~\ref{tab:rows}, and we call
them \emph{rows}. Among them are the Franel numbers ($\rA$), the Ap\'ery numbers attached to $\zeta(2)$
($\rD$) and to $\zeta(3)$ ($\rgamma$), and the Domb numbers ($\ralpha$). Let $p\ge5$ be a prime with
$p\nmid c_0(\ell^2+4c_0)$, where $\ell$ is the leading coefficient of $\beta$. This condition is called
$\cond p$ below; for $p\ge5$ it excludes only $p=5$ for the rows $\rD$ and $\reta$.

The companion paper \cite{OneVariable} shows that $S$ obeys a \emph{two-state rule}: there are power
series $P_d,Q_d\in\Qp[[n]]$, for the digits $-1\le d\le p-1$, which converge on a disc of radius larger
than $1$ and satisfy
\begin{equation}\label{eq:intro-rule}
  S(pn+d)=P_d(n)\,S(n)+Q_d(n)\,S(n-1)\qquad\text{for all integers }n\ge0 .
\end{equation}
This is an exact form, valid in $\Qp$, of the Lucas congruence $S(pn+d)\equiv S(d)\,S(n)\pmod p$. The
recurrence \eqref{eq:intro-rec} has a second solution $\Ssh$, with $\Ssh(0)=0$ and $\Ssh(1)=1$, and the
same power series transport it up to two constants \cite[Corollary~3.7]{OneVariable}: for all integers
$n\ge1$ and all digits $d$,
\begin{equation}\label{eq:intro-second}
  \mu\,\Ssh(pn+d)+\lambda\,S(pn+d)=P_d(n)\,\Ssh(n)+Q_d(n)\,\Ssh(n-1),\qquad \mu=\kappa\,p^m .
\end{equation}
Here $\kappa=\pm1$ is an explicit Legendre symbol \cite[Proposition~4.6]{OneVariable}. The constant
$\lambda=\lambda_p(S)\in\Qp$ is not given by the construction of the rule. It is the subject of this
paper. It is also visible in the rule itself: writing
\[
  P_0(n)=\sum_{j\ge0}\pj j\,n^j,\qquad Q_0(n)=\sum_{j\ge0}\qj j\,n^j,
\]
one has $\pj0=1$, $\pj1=\pj2=0$, $\qj j=0$ for $j<m$, and $\qj m=c_0\lambda$
(Proposition~\ref{prop:P0}). So $c_0\lambda$ is the first coefficient of $Q_0$ that can be non-zero,
and for $m=3$ the first coefficient of $P_0-1$ that can be non-zero is $\pj3$. We determine these
numbers. (For $m=2$ the first coefficient of $P_0-1$ that can be non-zero is also $\pj3$; it is not
determined here.)

\begin{maintheorem}\label{thm:A}
Let $S$ be one of the twelve rows and $p\ge5$ a prime with $\cond p$. Let $\lambda$ and the
coefficients $\pj j$, $\qj j$ of $P_0$, $Q_0$ be as above, for the two-state rule of
\cite{OneVariable} (Quoted result~\ref{qr:rule}), and let the character $\psi$ and the rational
numbers $r$ and $r_0$ be as in Table~\ref{tab:main} (they are defined in
Definition~\ref{def:psi}). Then
\begin{enumerate}[label=\textup{(\Roman*)}]
\item\label{it:A-I} $\lambda=-\psi(p)\,p^m\,r\,\Lp(m,\psi\om^{1-m})$, and $\qj m=c_0\lambda$;
\item\label{it:A-II} $\pj m=p^m\,r_0\,\Lp(m,\om^{1-m})$.
\end{enumerate}
If $m=2$, both sides of \ref{it:A-II} are $0$. If $m=3$, then \ref{it:A-II} reads
$\pj3=r_0\,p^3\,\zetap(3)$, where $\zetap(3)=\Lp(3,\om^{-2})$.
\end{maintheorem}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{lcccccc@{\qquad}cccccc}
\toprule
row & $\rA$ & $\rB$ & $\rC$ & $\rD$ & $\rE$ & $\rF$ & $\rgamma$ & $\rdelta$ & $\ralpha$ & $\repsilon$ & $\rzeta$ & $\reta$\\
\midrule
$m$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $3$ & $3$ & $3$ & $3$ & $3$ & $3$\\
$\psi$ & $1$ & $\chi_{-3}$ & $\chi_{-3}$ & $1$ & $\chi_{-4}$ & $\chi_{-3}$ & $1$ & $1$ & $1$ & $1$ & $\chi_{-3}$ & $\chi_5$\\
$r$ & $0$ & $\tfrac12$ & $\tfrac12$ & $0$ & $\tfrac12$ & $\tfrac58$ & $\tfrac16$ & $\tfrac{13}{54}$ & $\tfrac7{24}$ & $\tfrac7{32}$ & $0$ & $\tfrac12$\\
$r_0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-\tfrac{17}6$ & $-\tfrac12$ & $-\tfrac23$ & $-\tfrac{13}8$ & $-\tfrac43$ & $0$\\
\bottomrule
\end{tabular}
\caption{The character $\psi$ and the numbers $r$, $r_0$ of Theorem~\ref{thm:A}. Here $\chi_{-3}$,
$\chi_{-4}$, $\chi_5$ are the quadratic Dirichlet characters of conductors $3$, $4$, $5$. In every row
$\kappa=\psi(p)$.}\label{tab:main}
\end{table}

Here $\Lp(s,\chi)$ is the $p$-adic $L$-function of Kubota and Leopoldt and $\om$ is the Teichm\"uller
character (Quoted result~\ref{qr:KL}). The character $\psi$ and the numbers $r$, $r_0$ are read off from
Eisenstein series. In the canonical coordinate $q$ of the differential equation satisfied by
$f=\sum_nS(n)t^n$, the series $h=f\cdot q\,dt/dq$ and $h_0=h/t$ are, as power series in $q$ or in
$-q$ according to the row, Eisenstein series of weight $m+1$ (Proposition~\ref{prop:eis} and
Table~\ref{tab:eis}); all terms of $h$ are of the form
$E_{m+1}^{\psi,\chi_2}$ with the same first character $\psi$, and $r$ and $r_0$ are the combinations
\eqref{eq:rdef} of the coefficients of $h$ and $h_0$. In the rows $\rA$, $\rD$ and $\rzeta$ the number
$r$ is $0$ and the character $\psi\om^{1-m}$ is odd, so $\lambda=0$. In the other nine rows $r\neq0$ and
$\psi\om^{1-m}$ is even. The proof of Theorem~\ref{thm:A} uses of the two-state rule only the
properties \ref{it:R1}--\ref{it:R5} listed in Quoted result~\ref{qr:rule}; all its inputs are listed
in Section~\ref{ss:intro-scope}.

\subsection{Supercongruences}\label{ss:intro-super}
The companion paper also proves a size law \cite[Theorem~7.6]{OneVariable}: the coefficient of $n^j$ in
$P_d$ and $Q_d$ is divisible by $p^{\wt(j)}$, where $\wt(j)=j$ for $j\le4$ and $\wt(j)\ge4$ for $j\ge4$.
Together with Theorem~\ref{thm:A} it gives the value of $S(pn)$ modulo $p^{m+1}$.

\begin{maintheorem}\label{thm:B}
Let $S$, $p$, $\psi$, $r$ and $r_0$ be as in Theorem~\ref{thm:A}. For all integers $n\ge0$:
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=3em]
\item\label{it:B-S1} if $m=2$, then
  $S(pn)\equiv S(n)-c_0\,\psi(p)\,r\,p^2\,\Lp(2,\psi\om^{-1})\,n^2\,S(n-1)\pmod{p^3}$;
\item\label{it:B-S2} if $m=3$, then
  \[
    S(pn)\equiv S(n)+p^3n^3\Bigl[r_0\,\Lp(3,\om^{-2})\,S(n)
       -c_0\,\psi(p)\,r\,\Lp(3,\psi\om^{-2})\,S(n-1)\Bigr]\pmod{p^4}.
  \]
\end{enumerate}
\end{maintheorem}

The $L$-values in Theorem~\ref{thm:B} are $p$-adic integers, and modulo $p$ they are Bernoulli numbers:
$\Lp(m,\psi\om^{1-m})\equiv B_{p-m,\psi}/m\pmod p$ when $\psi\om^{1-m}$ is even
(Lemma~\ref{lem:bern}). This makes the congruences explicit. Let $B_k$ be the Bernoulli numbers,
$B_k(x)$ the Bernoulli polynomials, $E_k$ the Euler numbers
($\operatorname{sech}t=\sum_kE_kt^k/k!$), and $B_{k,\chi_5}$ the generalized Bernoulli numbers of the
character $\chi_5$.

\begin{maincorollary}\label{cor:C}
Let $p\ge5$ be a prime with $\cond p$ and let $n\ge0$ be an integer. For the Zagier rows, modulo $p^3$:
\begin{equation}\label{eq:intro-C2}
\begin{aligned}
 \rA,\ \rD:&\quad S(pn)\equiv S(n),\\
 \rB:&\quad S(pn)\equiv S(n)+\tfrac32\,\leg p3\,p^2\,B_{p-2}\bigl(\tfrac13\bigr)\,n^2\,S(n-1),\\
 \rC:&\quad S(pn)\equiv S(n)+\tfrac12\,\leg p3\,p^2\,B_{p-2}\bigl(\tfrac13\bigr)\,n^2\,S(n-1),\\
 \rF:&\quad S(pn)\equiv S(n)+5\,\leg p3\,p^2\,B_{p-2}\bigl(\tfrac13\bigr)\,n^2\,S(n-1),\\
 \rE:&\quad S(pn)\equiv S(n)+8\,\leg{-1}p\,p^2\,E_{p-3}\,n^2\,S(n-1).
\end{aligned}
\end{equation}
For the rows with $m=3$, modulo $p^4$:
\begin{equation}\label{eq:intro-C3}
\begin{aligned}
 \rgamma:&\quad S(pn)\equiv S(n)-\tfrac1{18}\,p^3\,B_{p-3}\,n^3\bigl(17\,S(n)-S(n-1)\bigr),\\
 \rdelta:&\quad S(pn)\equiv S(n)+\tfrac16\,p^3\,B_{p-3}\,n^3\bigl(39\,S(n-1)-S(n)\bigr),\\
 \ralpha:&\quad S(pn)\equiv S(n)+\tfrac29\,p^3\,B_{p-3}\,n^3\bigl(28\,S(n-1)-S(n)\bigr),\\
 \repsilon:&\quad S(pn)\equiv S(n)+\tfrac1{24}\,p^3\,B_{p-3}\,n^3\bigl(28\,S(n-1)-13\,S(n)\bigr),\\
 \rzeta:&\quad S(pn)\equiv S(n)-\tfrac49\,p^3\,B_{p-3}\,n^3\,S(n),\\
 \reta:&\quad S(pn)\equiv S(n)+\tfrac{125}6\,\leg p5\,p^3\,B_{p-3,\chi_5}\,n^3\,S(n-1).
\end{aligned}
\end{equation}
\end{maincorollary}

For ten of the twelve rows a congruence of this kind was known before this paper: for six rows
with the correction term in another form, and for the rows $\rB$, $\rF$, $\rdelta$, $\rzeta$ in the
form given here. For the rows $\rE$ and $\reta$ we found no earlier proof.
Section~\ref{ss:intro-earlier} gives the references. The four rows $\rB$, $\rF$, $\rdelta$,
$\rzeta$ are the cases of two conjectures of J.-C.~Liu. We quote the
conjectures from the second
arXiv version of \cite{Liu1}, where they are Conjectures~6.1 and~6.2; the sequences $B$, $F$,
$(\delta)$, $(\zeta)$ there are our rows $\rB$, $\rF$, $\rdelta$, $\rzeta$.
\begin{quote}
\textbf{Conjecture 6.1} (Liu). \emph{Let $p\ge5$ be a prime and $\{u_n\}_{n\ge0}$ be one of the
sequences $B$ and $F$. For all positive integers $n$, we have}
\begin{equation*}
  u_{np}\equiv u_n+\frac12\,p^2\Bigl(\frac p3\Bigr)B_{p-2}\Bigl(\frac13\Bigr)U_n, \tag*{(6.1)}
\end{equation*}
\emph{where $\{U_n\}_{n\ge1}$ is an integer sequence independent of $p$.}

\textbf{Conjecture 6.2} (Liu). \emph{Let $p\ge5$ be a prime and $\{u_n\}_{n\ge0}$ be one of the
sequences $(\delta)$ and $(\zeta)$. For all positive integers $n$, we have}
\begin{equation*}
  u_{np}\equiv u_n+\frac13\,p^3B_{p-3}U_n, \tag*{(6.2)}
\end{equation*}
\emph{where $\{U_n\}_{n\ge1}$ is an integer sequence independent of $p$.}
\end{quote}
After each conjecture Liu lists the first eight values of $U_n$ for the two sequences; they are
reproduced in Section~\ref{ss:superD}. The displays (6.1) and (6.2) print no modulus. We read (6.1)
modulo $p^3$ and (6.2) modulo $p^4$. This is our reading; Remark~\ref{rem:liuforms} gives the reasons
for it, and Pineda Montoya and Men\dj{}u\v{s}i\'c read (6.2) in the same way \cite{PMM}. With this
reading, all four cases of the two conjectures were proved before this paper: the case $F$ by Mao
\cite{Mao}, the cases $(\delta)$ and $(\zeta)$ by Pineda Montoya and Men\dj{}u\v{s}i\'c \cite{PMM},
and the case $B$ follows from a theorem of Mao and Zhang \cite{MaoZhang} and a theorem of Pineda
Montoya \cite{PinedaMontoya}; the details and the dates are in Section~\ref{ss:intro-earlier}. The
following corollary restates these four results in Liu's form. It is not new. We state it because
the proof given here is independent of the earlier proofs and is the same for the four sequences.

\begin{maincorollary}\label{cor:D}
Let $S$ be one of the rows $\rB$, $\rF$, $\rdelta$, $\rzeta$, and for $n\ge1$ put
\begin{equation}\label{eq:intro-U}
\begin{aligned}
 \rB:&\quad U_n=3\,n^2\,S(n-1), &\qquad \rF:&\quad U_n=10\,n^2\,S(n-1),\\
 \rdelta:&\quad U_n=\tfrac12\,n^3\bigl(39\,S(n-1)-S(n)\bigr), &\qquad
 \rzeta:&\quad U_n=-\tfrac43\,n^3\,S(n).
\end{aligned}
\end{equation}
Then the $U_n$ are integers, and for every prime $p\ge5$ and every integer $n\ge1$
\begin{align*}
  S(pn)&\equiv S(n)+\tfrac12\,p^2\,\leg p3\,B_{p-2}\bigl(\tfrac13\bigr)\,U_n\pmod{p^3}
     &&\text{for }\rB\text{ and }\rF,\\
  S(pn)&\equiv S(n)+\tfrac13\,p^3\,B_{p-3}\,U_n\pmod{p^4} &&\text{for }\rdelta\text{ and }\rzeta .
\end{align*}
\end{maincorollary}

The closed forms \eqref{eq:intro-U} agree with all eight values of $U_n$ that Liu lists for each of
the four sequences (Section~\ref{ss:superD}). Since Liu specifies the sequences $U_n$ only by these
values, the precise relation is this: with the moduli read as $p^3$ and $p^4$,
Corollary~\ref{cor:D} proves the congruences (6.1) and (6.2) for integer sequences $U_n$ that are
independent of $p$ and begin with the values listed by Liu. The earlier proofs give the same
sequences $U_n$.

\subsection{Earlier results}\label{ss:intro-earlier}
We describe what was known before this paper, first for the supercongruences and then for the
constants of Theorem~\ref{thm:A}. The subsection ends with a list of what we believe to be new.

\smallskip\noindent\emph{The congruences with one power of $p$ less.}
The congruences $S(pn)\equiv S(n)$ modulo $p^2$ for the rows $\rB$, $\rC$, $\rE$, $\rF$ and modulo
$p^3$ for the other eight rows are known. They are the first case of the supercongruences
$S(p^kn)\equiv S(p^{k-1}n)$ modulo $p^{2k}$ and modulo $p^{3k}$, which were proved for all sporadic
sequences in a series of papers; see \cite{OsburnSahuStraub} and the account in
\cite[Section~1.1]{BGint}. Corollary~\ref{cor:C} gives one more power of $p$, except for $\rA$ and
$\rD$, where it is this known congruence.

\smallskip\noindent\emph{The conjectures of Sun.}
Congruences of the kind of Corollary~\ref{cor:C} for the indices $p$, $2p$ and $3p$ were conjectured
by Z.-H.~Sun \cite[Conjectures~5.1 and~5.3]{SunZH2}: modulo $p^4$ for the rows $\rgamma$, $\rdelta$,
$\repsilon$, $\ralpha$, $\rA$ and $\rD$, and modulo $p^3$ for the rows $\rC$, $\rB$ and $\rF$.
According to Liu \cite[Section~6]{Liu1} they include the cases $n=1,2,3$ of his two conjectures. For
$n=1,2,3$ Corollary~\ref{cor:C} gives the constants of all these conjectures, except that for $\rA$
and $\rD$ it reaches only the modulus $p^3$. In Sun's conjectures for $\rC$, $\rB$ and $\rF$ the
number $6\,U_{p-3}$ stands in place of $B_{p-2}(\frac13)$. Here the integers $U_n$ are defined by
$U_0=1$, $U_n=0$ for odd $n$ and $U_{2n}=-2\sum_{k=1}^n\binom{2n}{2k}U_{2n-2k}$, that is, by
$\sum_{n\ge0}U_n\,t^n/n!=1/(e^t+e^{-t}-1)$, and one has\footnote{Put
$V(t)=1/(e^t+e^{-t}+1)=\sum_nV_n\,t^n/n!$. Then $1/(e^t+e^{-t}-1)=V(t)+2V(2t)$, so
$U_n=(1+2^{n+1})V_n$. And
$\sum_n\bigl(B_n(\frac13)-B_n(\frac23)\bigr)t^n/n!=t\,(e^{t/3}-e^{2t/3})/(e^t-1)=-t\,V(t/3)$; since
$B_k(\frac23)=-B_k(\frac13)$ for odd $k$, this gives $2B_k(\frac13)=-k\,3^{1-k}\,V_{k-1}$ for odd
$k$. Hence $U_{k-1}=-2\,(2^k+1)\,3^{k-1}B_k(\frac13)/k$ for odd $k$, and \eqref{eq:intro-U6} is the
case $k=p-2$, because $2^{p-2}\equiv\frac12$ and $3^{p-3}\equiv\frac19$ modulo $p$.}
\begin{equation}\label{eq:intro-U6}
  B_{p-2}\bigl(\tfrac13\bigr)\equiv6\,U_{p-3}\pmod p\qquad\text{for every prime }p\ge5 .
\end{equation}

\smallskip\noindent\emph{Proofs for all $n$: the rows $\rA$, $\rC$, $\rD$, $\ralpha$, $\rgamma$,
$\repsilon$.}
Liu proved congruences of this type for all $n$: modulo $p^4$ for a family of sequences that
contains the Domb numbers $\ralpha$ \cite[Theorem~2.1]{Liu1}, modulo $p^3$ for the row $\rC$
\cite[Theorem~2.2]{Liu1}, and modulo $p^4$ for a family that contains the rows $\rA$, $\rD$,
$\rgamma$ and $\repsilon$ \cite[Theorem~1.1]{Liu2}; for $\rA$ and $\rD$ this is one power of $p$
more than Corollary~\ref{cor:C} gives. In those theorems the correction terms are explicit sums of
products of binomial coefficients; Corollary~\ref{cor:C} expresses them through $S(n)$ and
$S(n-1)$. Earlier proofs of cases with $n\le3$, by Zhang, by Mao, and by Mao and Wang
\cite{MaoWang}, are described in \cite[Section~1]{Liu1}. For the Ap\'ery numbers $\rgamma$,
Corollary~\ref{cor:C} with $n=2$ and $n=3$ reads
\[
  S(2p)\equiv S(2)-\tfrac{1648}3\,p^3B_{p-3},\qquad S(3p)\equiv S(3)-36738\,p^3B_{p-3}\pmod{p^4};
\]
these two congruences were conjectured by Sun and proved by Mao and Wang \cite{MaoWang}.

\smallskip\noindent\emph{The row $\rF$.}
Mao proved the congruence of Corollary~\ref{cor:C} for the row $\rF$ in a preprint of December 2023:
for every prime $p>3$ and every integer $n\ge0$,
\[
  Q_{np}\equiv Q_n-5\,n^2p^2\,Q_{n-1}\,\leg p3\,B_{p-2}\bigl(\tfrac13\bigr)\pmod{p^3},
  \qquad Q_n=\sum_{k=0}^n\binom nk(-8)^{n-k}f_k=(-1)^nS(n),
\]
where the $f_k$ are the Franel numbers \cite[Theorem~1.4]{Mao}. This is Liu's congruence (6.1) for
$F$, with the modulus $p^3$ and $U_n=10\,n^2S(n-1)$. Mao states it as a strengthening of the cases
conjectured by Sun; neither his preprint nor \cite{Liu1} refers to the other.

\smallskip\noindent\emph{The row $\rB$.}
For the rows $\rB$, $\rC$, $\rE$ and $\rF$, Pineda Montoya \cite[Theorem~1.5]{PinedaMontoya} proved
in a preprint of December 2026 that
\begin{equation}\label{eq:intro-PM}
  S(pn)\equiv S(n)+p^2u_p\,n^2S(n-1)\pmod{p^3},\qquad u_p=\frac{S(p)-S(1)}{p^2},
\end{equation}
without determining $u_p$; he refers to Liu and to Mao for closed forms of $u_p$ in the rows $\rC$
and $\rF$. So for these four rows the congruence of Corollary~\ref{cor:C} for all $n$ is equivalent
to its case $n=1$. For the row $\rB$ the case $n=1$ was known: in a preprint of May 2023, Mao and
Zhang \cite{MaoZhang} proved Sun's three congruences
\begin{align*}
  W_p&\equiv W_1-9\,p^2\,\leg p3\,U_{p-3}, &
  W_{2p}&\equiv W_2+108\,p^2\,\leg p3\,U_{p-3}, &
  W_{3p}&\equiv W_3-729\,p^2\,\leg p3\,U_{p-3},
\end{align*}
all modulo $p^3$, for the numbers $W_n=(-1)^nS(n)$ of the row $\rB$ and all primes $p>3$. By \eqref{eq:intro-U6}
these are the cases $n=1,2,3$ of Corollary~\ref{cor:C} for $\rB$, and the first of them says that
$u_p\equiv\frac32\leg p3B_{p-2}(\frac13)$ modulo $p$. With \eqref{eq:intro-PM} this gives the
congruence of Corollary~\ref{cor:C} for $\rB$ and all $n$, that is, Liu's Conjecture~6.1 for $B$. We
have not found this deduction written down; a catalogue of conjectures on
supercongruences\footnote{The catalogue \emph{supercongruences-atlas},
\url{https://github.com/sapinedamo/supercongruences-atlas}, in its state of 28 December 2026.}
lists Liu's conjecture for $B$ as partially proved, with a reference to \cite{MaoZhang}. But the
deduction is immediate, and we do not claim the case $\rB$ as new.

\smallskip\noindent\emph{The rows $\rdelta$ and $\rzeta$.}
Pineda Montoya and Men\dj{}u\v{s}i\'c \cite[Theorem~1.1]{PMM} proved, for all primes $p\ge5$ and all integers $n\ge1$,
\begin{align*}
  S(pn)&\equiv S(n)+\tfrac16\,p^3B_{p-3}\,n^3\bigl(39\,S(n-1)-S(n)\bigr) &&\text{for }\rdelta,\\
  S(pn)&\equiv S(n)-\tfrac49\,p^3B_{p-3}\,n^3\,S(n) &&\text{for }\rzeta,
\end{align*}
both modulo $p^4$. These are the congruences of Corollary~\ref{cor:C} for the two rows, and they
are Liu's Conjecture~6.2 in the reading modulo $p^4$. Their preprint is dated 25 December 2026 and
was posted in the repository Hexagon on 26 December 2026, three days before the date of the present
paper. We learned of it on 28 December 2026, when the proofs of this paper were complete. The two
proofs are independent and of different kinds. According to \cite{PMM}, the cases $n=1,2,3$ for
$\rdelta$ had been proved before by Liu and Mao \cite{LiuMao}.

\smallskip\noindent\emph{The rows $\rE$ and $\reta$.}
For these two rows we found no proof of the congruence of Corollary~\ref{cor:C}, and none of its
case $n=1$. For $\rE$ the case $n=1$, which is $S(p)\equiv4+8\,\leg{-1}p\,p^2E_{p-3}$ modulo $p^3$,
gives the congruence for all $n$ by \eqref{eq:intro-PM}. Our search cannot exclude that such proofs
exist.

\smallskip\noindent\emph{The constants of Theorem~\ref{thm:A}.}
For the Ap\'ery numbers $\rgamma$, identity \ref{it:A-I} of Theorem~\ref{thm:A} can be deduced from
results of Blanco G\'omez on the Ap\'ery numbers along the towers $mp^r$: his Frobenius matrix at
the origin has the entry $p^3I_2$, where $I_2=\int_{\Zp^\times}u^{-2}\,du$ is a Volkenborn integral,
and $I_2=2\,\zetap(3)$ \cite[Theorem~4.4 and Remark~2.4]{BG7}. We do not claim this case as new.
That preprint also treats the Franel and the Domb numbers, and \cite{BGint} treats seven of the
twelve rows, but we found there no evaluation by $p$-adic zeta or $L$-values for a row other than
$\rgamma$. For the row $\rzeta$, Pineda Montoya and Men\dj{}u\v{s}i\'c \cite[Theorem~15.6]{PMM} compute the first row
of $\Theta(0)-1$ for a Frobenius matrix $\Theta$ of size $6$, which is constructed in a preprint of
Blanco G\'omez \cite{BGzeta}: it is $p^3I_2\cdot(0,0,0,-1,1,-\tfrac32)$. They do not evaluate
$I_2$. With $I_2=2\,\zetap(3)$ this is an evaluation of the same kind as identity \ref{it:A-II} for
$\rzeta$, which reads $\pj3=-\tfrac43\,p^3\zetap(3)=-\tfrac23\,p^3I_2$. We have not seen
\cite{BGzeta}, and we have not worked out the relation between the matrix $\Theta$ and the two-state
rule; we do not claim the case $\rzeta$ of Theorem~\ref{thm:A} as new. In
\cite[Section~15]{PMM} it is also proved, on the basis of preprints of Blanco G\'omez, that for
$\rdelta$ and $\rzeta$ the quotients $(S(np^k)-S(np^{k-1}))/p^{3k}$ have a $p$-adic limit as
$k\to\infty$, and their residues modulo $p$ are determined; the limits are not expressed through
$p$-adic $L$-values there. For the other ten rows, and in particular for the five rows $\rB$,
$\rC$, $\rE$, $\rF$, $\reta$ in which the $L$-value of a quadratic character occurs, we did not
find Theorem~\ref{thm:A} in the literature. That a
$p$-adic $L$-value appears as the constant term of a $p$-adic Eisenstein series of negative weight is
due to Serre \cite{Serre}, and Calegari \cite{Calegari} used the overconvergence of such series
together with Ap\'ery's differential equations for $p=2,3$; the mechanism of our proof is of this
kind.

\smallskip\noindent\emph{What is new.}
To our knowledge the following is new: Theorem~\ref{thm:A} for the ten rows other than $\rgamma$
and $\rzeta$; the congruences of Corollary~\ref{cor:C} for the rows $\rE$ and $\reta$; and the
derivation of all twelve congruences of Corollary~\ref{cor:C} from the two constants of the rule
(Theorem~\ref{thm:B}), which for the other ten rows is a new proof of a known congruence. None of
the four cases of Liu's conjectures is new. These statements rest on searches of the literature,
which cannot be complete; Section~\ref{ss:status-cite} says what was searched.

\subsection{The method}\label{ss:intro-method}
Let $L$ be the differential operator that kills $f=\sum_nS(n)t^n$, let $q$ be its canonical
coordinate, and $D=q\,d/dq$. The generating function of the second solution is
$\sum_n\Ssh(n)t^n=f\cdot\Ush$, where $\Ush$ is the $m$-fold Eichler integral of the Eisenstein series
$h$, that is $D^m\Ush=h$ (Proposition~\ref{prop:formal}). In Section~\ref{sec:element} the rules
\eqref{eq:intro-rule} and \eqref{eq:intro-second} are turned into an element $\wsh$ of a module with
connection over the ring of functions on the complement of the singular residue discs. It pairs with
the solutions of the differential equation after the Frobenius lift $t\mapsto t^p$, and the pairing
with $f\Ush$ is $\mu\,f\Ush+\lambda f$ (Proposition~\ref{prop:W}). We then pass from the lift
$t\mapsto t^p$ to the lift $\varphi$ that is $q\mapsto q^p$ in the canonical coordinate. On the
modular curve $\varphi$ is the quotient by the canonical subgroup, and we construct it on a domain
$\Omega$, the unit disc without finitely many residue discs, from a theorem of Katz
(Proposition~\ref{prop:lift}). The change of lift shows that the power series
\[
  \Ash=f\cdot\bigl(\mu\,\Ush-\Ush(q^p)+\lambda\bigr)
\]
is a $p$-adic analytic function on $\Omega$ (Proposition~\ref{prop:A}). On the other hand
$\Ush-\mu^{-1}\Ush(q^p)$ is, up to an additive constant, a $p$-adic limit of classical Eisenstein
series, and its constant term is a value of a $p$-adic $L$-function; this gives that
\[
  f\cdot\Gsh,\qquad \Gsh=\Ush-\mu^{-1}\,\Ush(q^p)-r\,\Lp(m,\psi\om^{1-m}),
\]
is also a function on $\Omega$ (Proposition~\ref{prop:B}). The difference $\Ash-\mu f\Gsh$ is the
constant $\lambda+\mu\,r\,\Lp(m,\psi\om^{1-m})$ times $f$. Finally $f$ itself is not a function on
$\Omega$: by the Lucas congruence $f^{\,p-1}$ times the Hasse polynomial $\sum_{n<p}S(n)t^n$ is
congruent to $1$ modulo $p$, and the Hasse polynomial of the Zagier row attached to $S$ has simple
zeros modulo $p$ (Lemma~\ref{lem:hasse} and Proposition~\ref{prop:C}). Hence the constant is $0$, which is \ref{it:A-I}. Identity \ref{it:A-II}
is obtained in the same way from the solution $y_m$ of $Ly_m=1$, whose expansion is governed by the
Eichler integral $\Ufl$ of $h_0-1$.

All rings of functions in this paper are $p$-adic completions of rings of rational functions, and all
statements about them are algebraic; no point of a rigid analytic space is used in a proof.

\subsection{Scope, and how this paper was produced}\label{ss:intro-scope}
The paper covers the twelve symmetric rows and the primes $p\ge5$ with $\cond p$. It does not cover
the primes $2$ and $3$, the prime $5$ for $\rD$ and $\reta$, or the three sporadic sequences of Cooper,
which the companion paper treats in \cite[Section~5]{OneVariable} and whose recurrences are not of the
form \eqref{eq:intro-rec}.

The proof of Theorem~\ref{thm:A} has the following inputs. From the companion paper
\cite{OneVariable}: the two-state rule with its determinant and its value at $n=0$ \ref{it:R1}, the
value $\kappa=\psi(p)$ of its constant \ref{it:R2}, the reflection formula \ref{it:R3} and the
functional equation \ref{it:R4} (Quoted result~\ref{qr:rule}); the integrality of the numbers $S(n)$;
and the identity of Almkvist, van Straten and Zudilin between a Zagier row and its partner (Quoted
result~\ref{qr:clausen}). The relation \ref{it:R5} for the second solution is quoted as well, but
Remark~\ref{rem:R5} derives it from \ref{it:R1} and \ref{it:R4}. From the literature: the
congruences of Straub and of Lucas (Quoted results~\ref{qr:straub} and~\ref{qr:lucas}); Zagier's
modular parametrizations (Quoted result~\ref{qr:zagier}); the genus and the number of cusps of four
modular curves (Quoted result~\ref{qr:groups}); the modularity of Eisenstein series of weight at
least $3$ (Quoted result~\ref{qr:eis}), and of four Eisenstein series of weight $1$ and of eta
quotients (in the proof of Lemma~\ref{lem:modular}); the $p$-adic $L$-functions of
Kubota and Leopoldt (Quoted result~\ref{qr:KL}); the theorem of Katz and Lubin on the canonical
subgroup, with the equation of the Tate curve (Quoted result~\ref{qr:katz} and
Section~\ref{ss:lift}); the elementary theory of Weierstrass equations, and standard facts on
quotients of elliptic curves by finite flat subgroup schemes (Section~\ref{ss:lift}); and, without a
reference, the criterion of Fuchs and the method of Frobenius for linear differential equations and
the Riemann--Hurwitz formula. One table of coefficients of $q$-expansions, which enters the
proof of Proposition~\ref{prop:eis}, was computed by machine (Table~\ref{tab:eischeck});
Table~\ref{tab:xf} allows one to recompute it by hand. Theorem~\ref{thm:A} does not use the size law
\ref{it:R6}. Theorem~\ref{thm:B} and its corollaries use, in addition, the size law and, for the
integrality of the $U_n$ in Corollary~\ref{cor:D}, the Lucas congruences at the primes $2$ and $3$.

The proofs in this paper were produced by an AI system and checked by further runs of the same
system; no human has verified them line by line. Parts of the algebra have been checked in the proof
assistant Lean, under explicit hypotheses; Theorem~\ref{thm:A} itself has not (Section~\ref{ss:status-lean}).
Section~\ref{sec:status} says precisely what was done,
what is quoted, and which citations still have to be compared with the printed sources.

\subsection{Organization}\label{ss:intro-org}
Section~\ref{sec:setting} fixes the setting and states the results we quote from the companion paper.
Section~\ref{sec:origin} determines the rule to low order at $n=0$. Section~\ref{sec:formal} proves
the formal identities in the canonical coordinate. Section~\ref{sec:modular} contains the modular
parametrization, the Eisenstein series $h$ and $h_0$, and the Frobenius lift $\varphi$.
Sections~\ref{sec:element}, \ref{sec:lift}, \ref{sec:eisenstein} and~\ref{sec:weight} carry out the
four steps of the method and prove Theorem~\ref{thm:A}. Section~\ref{sec:super} proves
Theorem~\ref{thm:B} and Corollaries~\ref{cor:C} and~\ref{cor:D}.

%% file: sec2-setting.tex
\section{The setting, and the results we quote from the companion paper}\label{sec:setting}

Everything in this section except Lemmas~\ref{lem:operator} and~\ref{lem:solR} is quoted. We cite the
companion paper~\cite{OneVariable} by the numbers of its results.

\subsection{The twelve rows}\label{ss:rows}
A \emph{symmetric row} is an integer sequence $S(n)$, $n\ge-1$, with $S(-1)=0$, $S(0)=1$ and
\begin{equation}\label{eq:rec}
  (n+1)^m\,S(n+1)=\beta(n)\,S(n)+c_0\,n^m\,S(n-1)\qquad(n\ge0),
\end{equation}
where $m\in\{2,3\}$, $c_0$ is a non-zero integer and $\beta\in\Z[n]$ has degree $m$ and satisfies
$\beta(-1-n)=(-1)^m\beta(n)$. We write $\ell$ for the leading coefficient of $\beta$ and
\[
  \Delta(t)=1-\ell t-c_0t^2=(1-t/t_1)(1-t/t_2).
\]
The twelve rows of this paper are listed in Table~\ref{tab:rows}; they are the twelve sporadic
Ap\'ery-like sequences with a symmetric recurrence, in the notation of Zagier~\cite{Zagier} for $m=2$
and of Almkvist and Zudilin~\cite{AlmkvistZudilin} for $m=3$. All $S(n)$ are integers
\cite[\S2.1]{OneVariable}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{llllll}
\toprule
row & $m$ & $\beta(n)$ & $c_0$ & $\Delta(t)$ & partner\\
\midrule
$\rA$ (Franel) & $2$ & $7n^2+7n+2$ & $8$ & $(1+t)(1-8t)$ & $\rdelta$\\
$\rB$ & $2$ & $9n^2+9n+3$ & $-27$ & $1-9t+27t^2$ & $\rzeta$\\
$\rC$ & $2$ & $10n^2+10n+3$ & $-9$ & $(1-t)(1-9t)$ & $\ralpha$\\
$\rD$ (Ap\'ery, $\zeta(2)$) & $2$ & $11n^2+11n+3$ & $1$ & $1-11t-t^2$ & $\reta$\\
$\rE$ & $2$ & $12n^2+12n+4$ & $-32$ & $(1-4t)(1-8t)$ & $\repsilon$\\
$\rF$ & $2$ & $17n^2+17n+6$ & $-72$ & $(1-8t)(1-9t)$ & $\rgamma$\\
\midrule
$\rdelta$ & $3$ & $(2n+1)(7n^2+7n+3)$ & $-81$ & $1-14t+81t^2$ & \\
$\rzeta$ & $3$ & $(2n+1)(9n^2+9n+3)$ & $27$ & $1-18t-27t^2$ & \\
$\ralpha$ (Domb) & $3$ & $(2n+1)(10n^2+10n+4)$ & $-64$ & $(1-4t)(1-16t)$ & \\
$\reta$ & $3$ & $(2n+1)(11n^2+11n+5)$ & $-125$ & $1-22t+125t^2$ & \\
$\repsilon$ & $3$ & $(2n+1)(12n^2+12n+4)$ & $-16$ & $1-24t+16t^2$ & \\
$\rgamma$ (Ap\'ery, $\zeta(3)$) & $3$ & $(2n+1)(17n^2+17n+5)$ & $-1$ & $1-34t+t^2$ & \\
\bottomrule
\end{tabular}
\caption{The twelve symmetric rows.}\label{tab:rows}
\end{table}

The rows with $m=2$ are the \emph{Zagier rows}. For a Zagier row $u$ we also use Zagier's parameters
$(a,b,c)$, for which the recurrence reads $(n+1)^2u(n+1)=(an^2+an+b)\,u(n)-c\,n^2u(n-1)$; so $\ell=a$,
$c_0=-c$ and
\begin{align*}
  \Delta_u(x)&=1-ax+cx^2,\\
  (a,b,c)&=(7,2,-8),\ (9,3,27),\ (10,3,9),\ (11,3,-1),\ (12,4,32),\ (17,6,72)
\end{align*}
for $\rA,\dots,\rF$. The \emph{partner} of $u$ is the row $v$ with $m=3$ in the same line of
Table~\ref{tab:rows}; it has $\beta_v(n)=(2n+1)\bigl(an(n+1)+a-2b\bigr)$, $\ell_v=2a$ and
$c_{0,v}=4c-a^2$. For every row $S$ we call $u$ \emph{the Zagier row attached to $S$}: $u=S$ if
$m=2$, and $S=v$ is the partner of $u$ if $m=3$. We put
\begin{equation}\label{eq:pi}
  \pi(x)=x\quad(m=2),\qquad \pi(x)=\frac{-x}{\Delta_u(x)}\quad(m=3),
\end{equation}
and always write $x$ for the coordinate on the line of $u$ and $t=\pi(x)$ for that on the line of $S$.

\begin{definition}[{\cite[Definition~2.1]{OneVariable}}]\label{def:Gp}
A prime $p$ satisfies $\cond p$ for a symmetric row if $p$ is odd and $p\nmid c_0(\ell^2+4c_0)$.
\end{definition}

Under $\cond p$ the points $0,\infty,t_1,t_2$ lie in four different residue discs, and $t_1,t_2$
are units. A Zagier row and its partner satisfy $\cond p$ at the same primes, because
$c_0(\ell^2+4c_0)$ equals $-c(a^2-4c)$ for $u$ and $16c(4c-a^2)$ for $v$. The twelve values of
$c_0(\ell^2+4c_0)$ are
$8\cdot81$, $27^2$, $-9\cdot64$, $125$, $-32\cdot16$, $-72$ for $\rA,\dots,\rF$ and
$81\cdot128$, $27\cdot432$, $-64\cdot144$, $125\cdot16$, $-16\cdot512$, $-1152$ for
$\rdelta,\rzeta,\ralpha,\reta,\repsilon,\rgamma$. Hence:
\begin{equation}\label{eq:standing}
  \parbox{0.86\textwidth}{\emph{Throughout the paper $p\ge5$ is a prime with $\cond p$. This
  excludes exactly $p=5$ for the rows $\rD$ and $\reta$.}}
\end{equation}
We write $K=\Qp$, $|p|=1/p$, and $\red{\phantom{x}}$ for reduction modulo $p$.

\subsection{The differential operator and its solutions}\label{ss:operator}
Put $\theta=t\,d/dt$ and
\begin{equation}\label{eq:L}
  L=\theta^m-t\,\beta(\theta)-c_0\,t^2(\theta+1)^m .
\end{equation}
The coefficient of $t^n$ in $L\sum_nw_nt^n$ is $n^mw_n-\beta(n-1)w_{n-1}-c_0(n-1)^mw_{n-2}$, so $L$
kills $y_0(t)=\sum_{n\ge0}S(n)t^n$.

Let $\Q[t]\langle\theta\rangle$ be the ring of differential operators $\sum_ia_i(t)\,\theta^i$ with
polynomial coefficients. It is generated by $t$ and $\theta$ with the one relation
$\theta t-t\theta=t$, and in it $g(\theta)\,t=t\,g(\theta+1)$ for every polynomial $g$. The
\emph{adjoint} is the anti-automorphism $P\mapsto P^*$ of this ring with $t^*=t$ and
$\theta^*=-\theta$. It exists because the images satisfy the defining relation in the opposite order,
$t^*\theta^*-\theta^*t^*=\theta t-t\theta=t=t^*$; and it is bijective, because applying it twice fixes
$t$ and $\theta$.
The following lemma is \cite[Lemma~2.2]{OneVariable}, where the local monodromy is determined as
well. We need only what is stated here, and include the proof.

\begin{lemma}\label{lem:operator}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $L=\Delta\,\theta^m+\tfrac m2\,\theta(\Delta)\,\theta^{m-1}+(\text{terms of order}\le m-2)$.
\item $L^*=(-1)^mL$.
\item Suppose that $\ell^2+4c_0\ne0$, that is $t_1\ne t_2$; this holds for the twelve rows. Then the
  singular points of $L$ are $0$, $\infty$, $t_1$, $t_2$, and they are regular singular points. The
  exponents are $0,\dots,0$ at $t=0$ and $1,\dots,1$ at $t=\infty$. At $t=t_i$ the exponents are
  $0,0$ if $m=2$, and $0,\tfrac12,1$ if $m=3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\beta(n)=\ell n^m+\beta_{m-1}n^{m-1}+\cdots$. The coefficient of $n^{m-1}$ in
$(-1)^m\beta(-1-n)$ is $m\ell-\beta_{m-1}$; by the symmetry of $\beta$ it equals $\beta_{m-1}$, so
$\beta_{m-1}=\tfrac m2\ell$. In \eqref{eq:L} the coefficients stand on the left of the powers of
$\theta$. The coefficient of $\theta^m$ is $1-\ell t-c_0t^2=\Delta$, and that of $\theta^{m-1}$ is
$-\beta_{m-1}t-m\,c_0t^2=\tfrac m2\,(-\ell t-2c_0t^2)=\tfrac m2\,\theta(\Delta)$.

(2) By the definition of the adjoint and the rule $g(\theta)\,t=t\,g(\theta+1)$,
\[
  L^*=(-\theta)^m-\beta(-\theta)\,t-c_0\,(1-\theta)^m\,t^2
     =(-\theta)^m-t\,\beta(-\theta-1)-c_0\,t^2\,(-1-\theta)^m ,
\]
and this is $(-1)^mL$ because $\beta(-1-\theta)=(-1)^m\beta(\theta)$.

(3) Put $\dt=d/dt$. We have $\theta^k=t^k\dt^k+\binom k2t^{k-1}\dt^{k-1}+(\text{terms of order}<k-1
\text{ in }\dt)$, with polynomial coefficients. So by (1)
\begin{equation}\label{eq:L-dt}
  L=\Delta\,t^m\,\dt^m+\Bigl(\tbinom m2\,\Delta\,t^{m-1}+\tfrac m2\,t^m\Delta'\Bigr)\dt^{m-1}
     +\sum_{j\le m-2}b_j\,\dt^j
\end{equation}
with polynomials $b_j$. The leading coefficient vanishes only at $0$, $t_1$ and $t_2$; all other
finite points are ordinary points. We use the criterion of Fuchs: if $z$ is a local parameter at a
point and an operator is $\sum_{j\le m}a_j(z)\,z^j(d/dz)^j$ with $a_j$ holomorphic at $z=0$ and
$a_m(0)\ne0$, then the point is at most a regular singular point, and its exponents are the roots of
the indicial polynomial $\sum_ja_j(0)\,e(e-1)\cdots(e-j+1)$.

At $t=0$: $L$ is a polynomial in $\theta=t\,\dt$ whose coefficients are polynomials in $t$, and
$L\equiv\theta^m$ modulo $t$. The powers $\theta^k$ are combinations of the $t^j\dt^j$ with constant
coefficients, so the criterion applies; as $\theta\,t^e=e\,t^e$, the indicial polynomial is $e^m$.

At $t=\infty$: put $z=1/t$, so that $z\,d/dz=-\theta$. Then
\[
  z^2L=z^2\,\theta^m-z\,\beta(\theta)-c_0\,(\theta+1)^m
\]
is a polynomial in $z\,d/dz$ with polynomial coefficients in $z$, and modulo $z$ it is
$-c_0(\theta+1)^m$. As $c_0\ne0$ and $\theta\,z^e=-e\,z^e$, the indicial polynomial is
$-c_0(1-e)^m$: the exponent is $1$, with multiplicity $m$.

At $t=t_i$: put $z=t-t_i$, so that $d/dz=\dt$. Since $t_1\ne t_2$, we have $\Delta=z\,\Delta_1$ with
a polynomial $\Delta_1$ and $\Delta_1(t_i)=\Delta'(t_i)\ne0$; and $t_i\ne0$ because $\Delta(0)=1$.
By \eqref{eq:L-dt},
\[
  z^{m-1}L=\Delta_1t^m\cdot z^m\dt^m
   +\Bigl(\tbinom m2\,z\,\Delta_1t^{m-1}+\tfrac m2\,t^m\Delta'\Bigr)\cdot z^{m-1}\dt^{m-1}
   +\sum_{j\le m-2}b_j\,z^{m-1-j}\cdot z^j\dt^j .
\]
The criterion applies, and the indicial polynomial is
\begin{multline*}
  \Delta'(t_i)\,t_i^m\Bigl(e(e-1)\cdots(e-m+1)+\tfrac m2\,e(e-1)\cdots(e-m+2)\Bigr)\\
  =\Delta'(t_i)\,t_i^m\;e(e-1)\cdots(e-m+2)\,\bigl(e-\tfrac m2+1\bigr).
\end{multline*}
Its roots are $0,0$ for $m=2$ and $0,1,\tfrac12$ for $m=3$.

At an ordinary point the exponents are $0,1,\dots,m-1$. The exponents found at $0$, $\infty$, $t_1$
and $t_2$ are different from these, so the four points are singular points.
\end{proof}

We write
\begin{equation}\label{eq:Aops}
  L=\Delta\,\theta^m+\sum_{i<m}A_i(t)\,\theta^i,\qquad A_i\in t\,\Z[t]
\end{equation}
(the $A_i$ have no constant term because $L\equiv\theta^m$ modulo $t$).

\medskip\noindent\textbf{The family of the Frobenius method.} For a formal variable $\varepsilon$ let
$S_\varepsilon(n)\in\Q[[\varepsilon]]$, $n\ge-1$, be defined by $S_\varepsilon(-1)=0$,
$S_\varepsilon(0)=1$ and
\begin{equation}\label{eq:family}
  (n+1+\varepsilon)^m\,S_\varepsilon(n+1)=\beta(n+\varepsilon)\,S_\varepsilon(n)
     +c_0\,(n+\varepsilon)^m\,S_\varepsilon(n-1)\qquad(n\ge0),
\end{equation}
and put
\[
  Y_\varepsilon=\sum_{n\ge0}S_\varepsilon(n)\,t^{n+\varepsilon},\qquad
  t^{\varepsilon}=\exp(\varepsilon\logt)=\sum_{j\ge0}\frac{(\logt)^j}{j!}\,\varepsilon^j ,
\]
where $\logt$ is a formal symbol with $\theta(\logt)=1$. Thus $Y_\varepsilon$ is a power series in
$\varepsilon$ whose coefficients are polynomials in $\logt$ over $\Q[[t]]$, that is, elements of the
ring $\RR_{\Q}$ defined below; $\theta$ and $L$ act on such series coefficient by coefficient in
$\varepsilon$, and $\theta(t^{\varepsilon})=\varepsilon\,t^{\varepsilon}$. Since
$\theta\,t^{n+\varepsilon}=(n+\varepsilon)t^{n+\varepsilon}$, the coefficient of $t^{n+\varepsilon}$
in $LY_\varepsilon$ is $(n+\varepsilon)^mS_\varepsilon(n)-\beta(n-1+\varepsilon)S_\varepsilon(n-1)
-c_0(n-1+\varepsilon)^mS_\varepsilon(n-2)$ (with $S_\varepsilon(-2)=0$), which is $\varepsilon^m$ for
$n=0$ and $0$ for $n\ge1$.
So
\begin{equation}\label{eq:LY}
  L\,Y_\varepsilon=\varepsilon^m\,t^{\varepsilon}.
\end{equation}
Write $Y_\varepsilon=\sum_{j\ge0}y_j\,\varepsilon^j$. Then
\begin{equation}\label{eq:yj}
  y_j=\sum_{i=0}^{j}\frac{(\logt)^i}{i!}\,g_{j-i}(t),\qquad
  g_i(t)=\sum_{n\ge0}[\varepsilon^i]S_\varepsilon(n)\,t^n,\qquad g_0=y_0,\quad g_i(0)=0\ (i\ge1),
\end{equation}
and \eqref{eq:LY} gives $L\,y_j=0$ for $j<m$ and $L\,y_m=1$.

\medskip\noindent\textbf{The second solution of the recurrence.} Let $\Ssh(n)$, $n\ge0$, be the
solution of \eqref{eq:rec} on $n\ge1$ with $\Ssh(0)=0$, $\Ssh(1)=1$, and
$\ysh(t)=\sum_{n\ge0}\Ssh(n)t^n$. The coefficient of $t^n$ in $L\ysh$ is $0$ for $n=0$, is $1$ for
$n=1$, and is the recurrence at $n-1\ge1$ for $n\ge2$; so
\begin{equation}\label{eq:Lysh}
  L\,\ysh=t .
\end{equation}

\medskip\noindent\textbf{The ring $\RR$.} For a field $K'\supseteq\Q$ let
$\RR_{K'}=K'[[t]][\logt]$, a polynomial ring in the symbol $\logt$ over $K'[[t]]$, with the
derivation $\theta$ ($\theta=t\,d/dt$ on $K'[[t]]$, $\theta(\logt)=1$). Every $w\in\RR_{K'}$ is
uniquely $w=\sum_{n\ge0}t^n\,w_n(\logt)$ with $w_n\in K'[\logt]$ of bounded degree. We write
\[
  \ctz\colon\RR_{K'}\to K'[\logt],\qquad \ctz(w)=w_0 ,
\]
for the reduction modulo $t\,\RR_{K'}$; it is a ring homomorphism. By \eqref{eq:yj},
$\ctz(y_j)=(\logt)^j/j!$.

\begin{lemma}\label{lem:solR}
Let $K'\supseteq\Q$ be a field, $\RR=\RR_{K'}$ and $\partial=d/d(\logt)$ on $K'[\logt]$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\theta\bigl(t^n c(\logt)\bigr)=t^n\,(n+\partial)c$, and $n+\partial$ is bijective on
  $K'[\logt]$ for every integer $n\neq0$. The kernel of $\theta$ on $\RR$ is $K'$.
\item For $w=\sum_nt^nw_n\in\RR$ the coefficient of $t^n$ in $Lw$ is
  $(n+\partial)^mw_n-\beta(n-1+\partial)w_{n-1}-c_0(n-1+\partial)^mw_{n-2}$. If $Lw=0$ and
  $\ctz(w)=0$, then $w=0$.
\item The kernel of $L$ on $\RR$ is $\bigoplus_{j<m}K'y_j$. Moreover
  $\{w\in\RR: Lw\in K't\}=\ker L\oplus K'\ysh$ and $\{w\in\RR:Lw\in K'\}=\ker L\oplus K'y_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The formula is the Leibniz rule. On the polynomials of degree at most $d$ the map $n+\partial$
is a non-zero scalar plus a nilpotent map, hence bijective. If $\theta w=0$, then $(n+\partial)w_n=0$
for all $n$, so $w_n=0$ for $n\ge1$ and $\partial w_0=0$.

(2) The formula follows from (1) and \eqref{eq:L}. Let $Lw=0$ and $w_0=0$. If $n\ge1$ is least with
$w_n\ne0$, the coefficient of $t^n$ gives $(n+\partial)^mw_n=0$, against (1).

(3) By (2) at $n=0$, $Lw=0$ implies $\partial^mw_0=0$; so by (2) the map $\ctz$ embeds $\ker L$ in
the space of polynomials of degree less than $m$ in $\logt$. The $y_j$ with $j<m$ lie in $\ker L$ and
$\ctz(y_j)=(\logt)^j/j!$, which gives the first statement. The other two follow from
\eqref{eq:Lysh} and $L\,y_m=1$.
\end{proof}

\begin{quoted}[Almkvist, van Straten and Zudilin {\cite[Theorem~1]{AvSZ}}; {\cite[Proposition~6.3]{OneVariable}}]
\label{qr:clausen}
Let $u$ be a Zagier row and $v$ its partner. With $t=\pi(x)=-x/\Delta_u(x)$,
\[
  \sum_{n\ge0}v(n)\,t^n=\Delta_u(x)\,\Bigl(\sum_{n\ge0}u(n)\,x^n\Bigr)^{2}\qquad\text{in }\Z[[x]] .
\]
\end{quoted}

\subsection{The two-state rule}\label{ss:rule}
Put $\rho_p=(p-2)/(p-1)$ and, for $j\ge0$, $\wt(j)=\min_{M\ge j}\bigl(M-\vp(M!)\bigr)$. Let
$\Lambda_p$ be the set of functions $\sum_{M\ge0}\frac{p^M}{M!}\,c_M(n)$ with $c_M\in\Zp[n]$ of
degree at most $M$ \cite[Definition~7.1]{OneVariable}. An element of $\Lambda_p$ is a power series
$\sum_ja_jn^j$ with $\vp(a_j)\ge\wt(j)$; it converges on the disc $|n|<p^{\rho_p}$, whose radius is
larger than $1$.

For an integer or formal $J$ let
\begin{equation}\label{eq:MJ}
  \MM{J}=\begin{pmatrix}\beta(J-1)/J^m & c_0\,(J-1)^m/J^m\\[2pt] 1&0\end{pmatrix},
\end{equation}
so that the recurrence \eqref{eq:rec} at $J-1$ reads
$\bigl(w(J),w(J-1)\bigr)^{\!T}=\MM{J}\,\bigl(w(J-1),w(J-2)\bigr)^{\!T}$.

\begin{quoted}[the two-state rule, \cite{OneVariable}]\label{qr:rule}
Let $S$ be one of the twelve rows and $p$ a prime as in \eqref{eq:standing}.
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=3.2em]
\item\label{it:R1} \textup{(Theorem~3.6, with Theorem~6.1 for its hypothesis $(\mathrm F_p)$.)}
  There are power series $P_d,Q_d$ over $\Qp$, for the digits $-1\le d\le p-1$, convergent on
  $|n|<p^{\rho_p}$, such that for all integers $n\ge0$
  \begin{equation}\label{eq:rule}
    S(pn+d)=P_d(n)\,S(n)+Q_d(n)\,S(n-1).
  \end{equation}
  With $V=\begin{pmatrix}P_0&Q_0\\P_{-1}&Q_{-1}\end{pmatrix}$ one has
  $\det V(n)=\kappa\,c_0^{(p-1)n}$ and $V(0)=\diag(1,\kappa)$ for a constant $\kappa$. For
  $1\le d\le p-1$ the $P_d,Q_d$ are obtained from $V$ by the recurrence: identically in $n$,
  \begin{equation}\label{eq:digit}
    (pn+d)^m\,P_d(n)=\beta(pn+d-1)\,P_{d-1}(n)+c_0\,(pn+d-1)^m\,P_{d-2}(n),
  \end{equation}
  and the same for the $Q_d$.
\item\label{it:R2} \textup{(Proposition~4.6.)} $\kappa=\pm1$: for $m=3$, $\kappa=\leg{-c_0}{p}$;
  for $m=2$, $\kappa=1$ for $\rA,\rD$, $\kappa=\leg{-3}{p}$ for $\rB,\rC,\rF$ and
  $\kappa=\leg{-1}{p}$ for $\rE$.
\item\label{it:R3} \textup{(Theorem~4.4, the reflection formula.)} On $|n|<p^{\rho_p}$,
  \begin{equation}\label{eq:reflection}
    Q_{-1}(n)=\kappa\,c_0^{(p-1)n}\,P_0(-n),\qquad P_{-1}(n)=-\kappa\,c_0^{(p-1)n-1}\,Q_0(-n),
  \end{equation}
  \begin{equation}\label{eq:quadratic}
    P_0(n)\,P_0(-n)+c_0^{-1}\,Q_0(n)\,Q_0(-n)=1 ,
  \end{equation}
  where $c_0^{(p-1)n}=\exp\bigl(n\log(c_0^{\,p-1})\bigr)$.
\item\label{it:R4} \textup{(The functional equation: equation~(3.6) and the proof of Corollary~3.7;
  stated as~(9.1) in Corollary~9.2.)}
  \begin{equation}\label{eq:H}
    V(n)\,\MM{n}=\MM{pn}\,\MM{pn-1}\cdots\MM{pn-p+1}\,V(n-1)
  \end{equation}
  as an identity of matrices of meromorphic functions on $|n|<p^{\rho_p}$.
\item\label{it:R5} \textup{(Corollary~3.7, the second solution.)} There is $\lambda\in\Qp$ such
  that for all integers $n\ge1$ and all digits $-1\le d\le p-1$
  \begin{equation}\label{eq:second}
    \mu\,\Ssh(pn+d)+\lambda\,S(pn+d)=P_d(n)\,\Ssh(n)+Q_d(n)\,\Ssh(n-1),\qquad \mu=\kappa\,p^m .
  \end{equation}
\item\label{it:R6} \textup{(Theorem~7.6, the size law.)} All $P_d,Q_d$ lie in $\Lambda_p$.
\end{enumerate}
\end{quoted}

In \ref{it:R1} the relation \eqref{eq:digit} is how the $P_d,Q_d$ with $d\ge1$ are constructed in
the proof of \cite[Theorem~3.6]{OneVariable} (see also the paragraph after Corollary~3.7 there); the
division by $(pn+d)^m$ is harmless because $|pn|<1$ on the disc. In \ref{it:R4} our matrix $\MM J$ is
the matrix $M_J=T(J)^{-T}$ of \cite{OneVariable}; the functional equation is obtained there from
equation~(3.6) by transposing and inverting. By \cite[Corollary~9.2]{OneVariable} the $P_d,Q_d$ are
the only functions, meromorphic on a disc containing $|n|\le1$, that satisfy \eqref{eq:rule} at the
integers. We write
\begin{equation}\label{eq:pq}
  P_0(n)=\sum_{j\ge0}\pj j\,n^j,\qquad Q_0(n)=\sum_{j\ge0}\qj j\,n^j .
\end{equation}
The constant $\lambda$ of \ref{it:R5} is the subject of this paper. In
Section~\ref{sec:origin} we prove, from \ref{it:R1}, \ref{it:R3}, \ref{it:R4}, \ref{it:R5} and the
congruences of Lucas and of Straub quoted below, that $\pj0=1$, $\pj1=\pj2=0$, $\pj4=0$ if $m=3$, that
$\qj j=0$ for $j<m$, and that $\qj m=c_0\lambda$ (Proposition~\ref{prop:P0}). We also show there that
\ref{it:R5} follows from \ref{it:R1} and \ref{it:R4}, with $\lambda=\qj m/c_0$
(Remark~\ref{rem:R5}); so \ref{it:R5} is not an independent input. The size law \ref{it:R6} is used
only in Section~\ref{sec:super}, for the supercongruences; the proof of Theorem~\ref{thm:A} does not
use it.

\begin{quoted}[Straub {\cite[Theorem~1.1]{Straub}}; {\cite[Quoted result~7.9]{OneVariable}}]\label{qr:straub}
For each of the twelve rows, every prime $p\ge5$ and all integers $n,r\ge1$:
$S(p^rn)\equiv S(p^{r-1}n)\pmod{p^{2r}}$.
\end{quoted}

Straub states this for all primes $p\ge3$ and for each of the fifteen sporadic sequences; the theorem
number is that of the arXiv version of his paper. For most of the rows the congruence was known
before, see \cite{OsburnSahuStraub} and the references in \cite{Straub}.

We use this congruence once, in the proof of Proposition~\ref{prop:P0}\ref{it:P0-one}, and there any
congruence $S(p^rn)\equiv S(p^{r-1}n)$ modulo $p^{2r-C}$ with a constant $C$ would do.

\begin{quoted}[Lucas congruence; Malik and Straub {\cite[Theorem~3.1]{MalikStraub}},
{\cite[Quoted result~2.7]{OneVariable}}]\label{qr:lucas}
For each of the twelve rows, every prime $p$, all $n\ge0$ and $0\le d<p$:
$S(pn+d)\equiv S(n)\,S(d)\pmod p$.
\end{quoted}

\begin{definition}\label{def:hasse}
The \emph{Hasse polynomial} of the row $S$ at $p$ is $F(t)=\sum_{n=0}^{p-1}S(n)\,t^n\in\Z[t]$.
\end{definition}

By Quoted result~\ref{qr:lucas}, $y_0(t)\equiv F(t)\,y_0(t^p)\equiv F(t)\,y_0(t)^p$ modulo $p$, so
\begin{equation}\label{eq:hasseunit}
  y_0(t)^{p-1}\,F(t)\in1+p\,\Zp[[t]] .
\end{equation}

\subsection{The canonical coordinate}\label{ss:canonical}
\begin{definition}\label{def:canonical}
For a row $S$ put, with $g_1$ as in \eqref{eq:yj},
\[
  q=q(t)=t\,\exp\bigl(g_1(t)/y_0(t)\bigr)\in t+t^2\Q[[t]],\qquad \logq=\logt+g_1/y_0\in\RR_{\Q}.
\]
Let $t=t(q)$ be the inverse series, $D=q\,d/dq$, and
\[
  f(q)=y_0(t(q)),\qquad h=f\cdot Dt,\qquad h_0=f\cdot\frac{Dt}{t}.
\]
Let $\Ush,\Ufl\in q\,\Q[[q]]$ be the series with
\[
  D^m\,\Ush=h,\qquad D^m\,\Ufl=h_0-1 .
\]
When several rows occur we write $q_S$, $q_u$, $q_v$, and similarly for the other objects.
\end{definition}

That $h\in q+q^2\Q[[q]]$ and $h_0\in1+q\Q[[q]]$, so that $\Ush$ and $\Ufl$ exist and are unique, is
checked in Section~\ref{sec:formal}. In the modular parametrization of Section~\ref{sec:modular} the
series $h$ and $h_0$ are Eisenstein series of weight $m+1$, and $\Ush$, $\Ufl$ are their Eichler
integrals.

%% file: sec2b-origin.tex
\section{The rule near \texorpdfstring{$n=0$}{n = 0}}\label{sec:origin}

In this section we determine the matrix $V$ of the two-state rule to low order at $n=0$: the
divisibility of $Q_0$ and $P_{-1}$ by $n^m$, the coefficient $\qj m$ of $Q_0$, and the vanishing of the
first coefficients of $P_0-1$. The inputs are the rule \ref{it:R1}, the reflection formula
\ref{it:R3}, the functional equation \ref{it:R4}, the second solution \ref{it:R5} (only to identify a
constant), the congruences of Straub and of Lucas (Quoted results~\ref{qr:straub}
and~\ref{qr:lucas}), and the fact that all $S(n)$ are integers. The size law \ref{it:R6} is not used.
Remark~\ref{rem:R5} shows that \ref{it:R5} itself follows from \ref{it:R1} and \ref{it:R4}.
The statements below on $P_0$ and on $V$ modulo $n^m$ are \cite[Lemma~7.10]{OneVariable}, where the
proof quotes the size law, also for the divisibility of $Q_0$ by $n^m$; the proof given here avoids it.

As in \eqref{eq:standing}, $S$ is one of the twelve rows and $p\ge5$ is a prime with $\cond p$; in
particular $p\nmid c_0$. We write $P_0=\sum_j\pj jn^j$ and $Q_0=\sum_j\qj jn^j$ as in \eqref{eq:pq}. For a
sequence $w$ we put
\[
  x_w(J)=\bigl(w(J),\,w(J-1)\bigr)^{T}
\]
whenever $w(J)$ and $w(J-1)$ are defined. In this notation the recurrence \eqref{eq:rec} at $J-1$ reads
$x_w(J)=\MM J\,x_w(J-1)$ with the matrix $\MM J$ of \eqref{eq:MJ}. It holds for $w=S$ and all $J\ge1$, and
for $w=\Ssh$ and all $J\ge2$. We have
\begin{equation}\label{eq:origin-start}
  x_S(0)=(1,0)^T,\qquad x_{\Ssh}(1)=(1,0)^T,\qquad \det\MM J=-c_0\,\frac{(J-1)^m}{J^m}.
\end{equation}
The rule \eqref{eq:rule} at the digits $0$ and $-1$ is $x_S(pn)=V(n)\,x_S(n)$ for all integers $n\ge0$.

\begin{lemma}\label{or:unit}
$S(p-1)^2\equiv1\pmod p$. In particular $S(p-1)$ is not divisible by $p$.
\end{lemma}

\begin{proof}
For $0\le n\le p-1$ put $X(n)=(-c_0)^n\,S(p-1-n)$. We show that
\begin{equation}\label{eq:origin-X}
  (n+1)^m\,X(n+1)\equiv\beta(n)\,X(n)+c_0\,n^m\,X(n-1)\pmod p\qquad(0\le n\le p-2),
\end{equation}
where for $n=0$ the last term is read as $0$. Let $0\le n\le p-2$ and put $N=p-1-n$, so that
$1\le N\le p-1$. The recurrence \eqref{eq:rec} at $N$ is
\[
  (p-n)^m\,S(p-n)=\beta(p-1-n)\,S(p-1-n)+c_0\,(p-1-n)^m\,S(p-2-n).
\]
Modulo $p$ we have $(p-n)^m\equiv(-1)^mn^m$ and $(p-1-n)^m\equiv(-1)^m(n+1)^m$, and
$\beta(p-1-n)\equiv\beta(-1-n)=(-1)^m\beta(n)$ by the symmetry of $\beta$. After division by $(-1)^m$ the
recurrence becomes
\begin{equation}\label{eq:origin-refl}
  n^m\,S(p-n)\equiv\beta(n)\,S(p-1-n)+c_0\,(n+1)^m\,S(p-2-n)\pmod p .
\end{equation}
We multiply \eqref{eq:origin-refl} by $(-c_0)^n$. The first term on the right becomes $\beta(n)X(n)$. The
second becomes $-(n+1)^mX(n+1)$, because $X(n+1)=(-c_0)^{n+1}S(p-2-n)$. For $n\ge1$ the left side becomes
$-c_0\,n^mX(n-1)$, because $X(n-1)=(-c_0)^{n-1}S(p-n)$; for $n=0$ the left side is $0$. This is
\eqref{eq:origin-X}.

For $0\le n\le p-2$ the factor $(n+1)^m$ is invertible modulo $p$, so \eqref{eq:origin-X} determines
$X(1),\dots,X(p-1)$ modulo $p$ from $X(0)$. The sequence $X(0)\,S(n)$ satisfies the same congruences, by
\eqref{eq:rec}, and has the same value at $n=0$. Hence $X(n)\equiv X(0)\,S(n)=S(p-1)\,S(n)$ modulo $p$ for
$0\le n\le p-1$. At $n=p-1$ this says
\[
  S(p-1)^2\equiv X(p-1)=(-c_0)^{p-1}\,S(0)=(-c_0)^{p-1}\equiv1\pmod p,
\]
the last step by Fermat's theorem, since $p\nmid c_0$.
\end{proof}

\begin{proposition}\label{prop:P0}
Let $S$ be one of the twelve rows and $p$ a prime as in \eqref{eq:standing}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:P0-div} $\qj j=0$ for $j<m$, and $n^m$ divides $P_{-1}$ in $\Qp[[n]]$.
\item\label{it:P0-lam} $\qj m=c_0\lambda$. More precisely, with $\lambda$ and $\mu=\kappa p^m$ as in
  \ref{it:R5},
  \[
    V(j)\,x_{\Ssh}(j)=\lambda\,x_S(pj)+\mu\,x_{\Ssh}(pj)\qquad\text{for all integers }j\ge1 .
  \]
\item\label{it:P0-one} $\pj0=1$ and $\pj1=\pj2=0$; if $m=3$, then also $\pj4=0$.
\item\label{it:P0-V} $V(n)\equiv\diag\bigl(1,\kappa\,c_0^{(p-1)n}\bigr)$ modulo $n^m$.
\end{enumerate}
\end{proposition}

The proof occupies the rest of the section. The letters $X$, $Y$, $\Xi$, $C$, $k$, $r$ and $g$ have
the meaning given to them here only within this proof.

\begin{proof}[Proof of \ref{it:P0-div}: the divisibility of $P_{-1}$]
Put
\[
  A(n)=\MM{pn-1}\,\MM{pn-2}\cdots\MM{pn-p+1}\,V(n-1),
\]
so that the right side of \eqref{eq:H} is $\MM{pn}\,A(n)$. The entries of $\MM{pn-i}$ with
$1\le i\le p-1$ are analytic at $n=0$, since their denominators are $(pn-i)^m$. Also $V(n-1)$ is analytic at
$n=0$, because the point $-1$ lies in the disc $|n|<p^{\rho_p}$, whose radius is larger than $1$. So
$A(n)$ is analytic at $n=0$. The second row of $\MM{pn}$ is $(1,0)$; hence the second row of the right
side of \eqref{eq:H} is the first row of $A(n)$, and it is analytic at $n=0$. The second row of the left
side $V(n)\MM n$ is
\[
  \Bigl(\frac{P_{-1}(n)\,\beta(n-1)}{n^m}+Q_{-1}(n),\ \ \frac{P_{-1}(n)\,c_0\,(n-1)^m}{n^m}\Bigr).
\]
Its second entry is therefore analytic at $n=0$. As $c_0(n-1)^m$ does not vanish at $n=0$, it is a unit
of $\Qp[[n]]$, and it follows that $n^m$ divides $P_{-1}$.
\end{proof}

\begin{proof}[Proof of \ref{it:P0-div}: the divisibility of $Q_0$]
Let $\varepsilon$ be an indeterminate. We work over the field $\Qp((\varepsilon))$. Let $j$ be an integer.
It lies in the disc $|n|<p^{\rho_p}$, so the entries of $V$ have Taylor expansions at $n=j$; they define a
matrix $V(j+\varepsilon)$ with entries in $\Qp[[\varepsilon]]$, whose value at $\varepsilon=0$ is $V(j)$. For
$j=0$ this is $V(\varepsilon)$, the matrix of the power series $P_0,Q_0,P_{-1},Q_{-1}$ in the variable
$\varepsilon$. For every integer $i$ the matrices $\MM{j+\varepsilon}$ and $\MM{pj+p\varepsilon-i}$ have
entries in $\Qp((\varepsilon))$, and by the formula for the determinant in \eqref{eq:origin-start} they are
invertible over $\Qp((\varepsilon))$, because none of $j+\varepsilon$, $j-1+\varepsilon$,
$pj+p\varepsilon-i$, $pj+p\varepsilon-i-1$ is zero. Expanding both sides of \eqref{eq:H} in Laurent series
at $n=j$, we obtain
\begin{equation}\label{eq:origin-H}
  V(j+\varepsilon)\,\MM{j+\varepsilon}
   =\MM{pj+p\varepsilon}\,\MM{pj+p\varepsilon-1}\cdots\MM{pj+p\varepsilon-p+1}\,V(j-1+\varepsilon)
\end{equation}
as an identity of matrices over $\Qp((\varepsilon))$.

We call a map $X\colon\Z_{\ge0}\to\Qp((\varepsilon))^2$ a \emph{solution on $\varepsilon+\Z$} if
$X(j)=\MM{j+\varepsilon}\,X(j-1)$ for all $j\ge1$, and we call a map
$Y\colon\Z_{\ge0}\to\Qp((\varepsilon))^2$ a \emph{solution on $p\varepsilon+\Z$} if
$Y(i)=\MM{i+p\varepsilon}\,Y(i-1)$ for all $i\ge1$. A solution of either kind is determined by its value at
$0$, which can be prescribed arbitrarily, and it depends linearly on that value.

\medskip\noindent\emph{Claim.} Let $X$ be a solution on $\varepsilon+\Z$ and let $Y$ be the solution on
$p\varepsilon+\Z$ with $Y(0)=V(\varepsilon)X(0)$. Then $Y(pj)=V(j+\varepsilon)X(j)$ for all $j\ge0$.

\medskip\noindent For $j=0$ this is the definition of $Y$. Let $j\ge1$ and suppose that the claim holds at
$j-1$. The recurrence for $Y$ at the $p$ indices $pj,pj-1,\dots,pj-p+1$, all of which are at least $1$, and then
\eqref{eq:origin-H} give
\begin{align*}
  Y(pj)&=\MM{pj+p\varepsilon}\cdots\MM{pj+p\varepsilon-p+1}\,Y\bigl(p(j-1)\bigr)\\
       &=\MM{pj+p\varepsilon}\cdots\MM{pj+p\varepsilon-p+1}\,V(j-1+\varepsilon)\,X(j-1)\\
       &=V(j+\varepsilon)\,\MM{j+\varepsilon}\,X(j-1)=V(j+\varepsilon)\,X(j),
\end{align*}
which proves the claim.

\medskip
Let $X^{(2)}$ be the solution on $\varepsilon+\Z$ with $X^{(2)}(0)=(0,1)^T$, and let $Y^{(1)}$, $Y^{(2)}$ be
the solutions on $p\varepsilon+\Z$ with $Y^{(1)}(0)=(1,0)^T$ and $Y^{(2)}(0)=(0,1)^T$. We have
$V(\varepsilon)(0,1)^T=\bigl(Q_0(\varepsilon),Q_{-1}(\varepsilon)\bigr)^T$. So the solution $Y$ that the claim
attaches to $X^{(2)}$ is $Q_0(\varepsilon)Y^{(1)}+Q_{-1}(\varepsilon)Y^{(2)}$, and for all $j\ge0$
\begin{equation}\label{eq:origin-one}
  V(j+\varepsilon)\,X^{(2)}(j)=Q_0(\varepsilon)\,Y^{(1)}(pj)+Q_{-1}(\varepsilon)\,Y^{(2)}(pj).
\end{equation}

We compute the three solutions. First,
\[
  X^{(2)}(1)=\MM{1+\varepsilon}\,(0,1)^T=c_0\,\varepsilon^m(1+\varepsilon)^{-m}\,(1,0)^T .
\]
So for $j\ge1$
\begin{equation}\label{eq:origin-Xi}
  X^{(2)}(j)=c_0\,\varepsilon^m(1+\varepsilon)^{-m}\,\Xi(j),\qquad
  \Xi(j)=\MM{j+\varepsilon}\,\MM{j-1+\varepsilon}\cdots\MM{2+\varepsilon}\,(1,0)^T .
\end{equation}
For $J\ge1$ the entries of $\MM{J+\varepsilon}$ lie in $\Qp[[\varepsilon]]$, because $J+\varepsilon$ is a unit
of this ring, and their values at $\varepsilon=0$ are the entries of $\MM J$. Hence
$\Xi(j)\in\Qp[[\varepsilon]]^2$, and
\begin{equation}\label{eq:origin-Xi0}
  \Xi(j)\big|_{\varepsilon=0}=\MM j\,\MM{j-1}\cdots\MM2\,(1,0)^T=x_{\Ssh}(j),
\end{equation}
because $x_{\Ssh}(1)=(1,0)^T$. In the same way
\[
  Y^{(2)}(1)=\MM{1+p\varepsilon}\,(0,1)^T=c_0\,p^m\varepsilon^m(1+p\varepsilon)^{-m}\,(1,0)^T ,
\]
and for $J\ge1$ the entries of $\MM{J+p\varepsilon}$ lie in $\Qp[[\varepsilon]]$ with the values of $\MM J$ at
$\varepsilon=0$. So for $i\ge1$
\begin{equation}\label{eq:origin-Xiprime}
  Y^{(2)}(i)=c_0\,p^m\varepsilon^m(1+p\varepsilon)^{-m}\,\Xi'(i),\qquad
  \Xi'(i)=\MM{i+p\varepsilon}\cdots\MM{2+p\varepsilon}\,(1,0)^T\in\Qp[[\varepsilon]]^2,
\end{equation}
with $\Xi'(i)|_{\varepsilon=0}=x_{\Ssh}(i)$. Finally, for $i\ge1$,
\begin{equation}\label{eq:origin-Y1}
  Y^{(1)}(i)=\MM{i+p\varepsilon}\cdots\MM{1+p\varepsilon}\,(1,0)^T\in\Qp[[\varepsilon]]^2,\quad
  Y^{(1)}(i)\big|_{\varepsilon=0}=\MM i\cdots\MM1\,(1,0)^T=x_S(i),
\end{equation}
because $x_S(0)=(1,0)^T$.

By \eqref{eq:origin-Xi} and \eqref{eq:origin-Xiprime}, the identity \eqref{eq:origin-one} reads, for $j\ge1$,
\begin{equation}\label{eq:origin-two}
  \frac{c_0\,\varepsilon^m}{(1+\varepsilon)^{m}}\,V(j+\varepsilon)\,\Xi(j)
   =Q_0(\varepsilon)\,Y^{(1)}(pj)
    +\frac{c_0\,p^m\varepsilon^m}{(1+p\varepsilon)^{m}}\,Q_{-1}(\varepsilon)\,\Xi'(pj),
\end{equation}
and this is an identity in $\Qp[[\varepsilon]]^2$. The left side and the last term lie in
$\varepsilon^m\,\Qp[[\varepsilon]]^2$. Hence
\[
  Q_0(\varepsilon)\,Y^{(1)}(pj)\in\varepsilon^m\,\Qp[[\varepsilon]]^2 .
\]
The value of $Y^{(1)}(pj)$ at $\varepsilon=0$ is $x_S(pj)$, by \eqref{eq:origin-Y1}, and this vector is not
zero. Indeed, suppose that $x_S(i)=0$ for some $i\ge1$. We have $x_S(i)=\MM i\cdots\MM2\,x_S(1)$, and the
matrices $\MM i,\dots,\MM2$ are invertible by the formula for the determinant in \eqref{eq:origin-start};
so $x_S(1)=0$. But $x_S(1)=(S(1),1)^T\neq0$. Hence one coordinate of $Y^{(1)}(pj)$ is a unit of
$\Qp[[\varepsilon]]$, and $\varepsilon^m$ divides $Q_0(\varepsilon)$. This says that $\qj j=0$ for $j<m$, and
completes the proof of \ref{it:P0-div}.

(The divisibility of $Q_0$ also follows from that of $P_{-1}$ by the second formula in
\eqref{eq:reflection}. The argument above does not use \ref{it:R3}, and it yields the identity
\eqref{eq:origin-two}, which we need now.)
\end{proof}

\begin{proof}[Proof of \ref{it:P0-lam}]
Let $j\ge1$. By \ref{it:P0-div} we may divide \eqref{eq:origin-two} by $c_0\,\varepsilon^m$ in
$\Qp[[\varepsilon]]^2$ and then put $\varepsilon=0$. The value of $Q_0(\varepsilon)/\varepsilon^m$ at
$\varepsilon=0$ is $\qj m$, and $Q_{-1}(0)=\kappa$ by \ref{it:R1}. With the values of $\Xi(j)$, $\Xi'(pj)$ and
$Y^{(1)}(pj)$ at $\varepsilon=0$ found above, we obtain
\begin{equation}\label{eq:origin-lam}
  V(j)\,x_{\Ssh}(j)=\frac{\qj m}{c_0}\,x_S(pj)+\kappa\,p^m\,x_{\Ssh}(pj)\qquad(j\ge1).
\end{equation}

It remains to identify the constant $\qj m/c_0$ with the constant $\lambda$ of \ref{it:R5}. The first
coordinate of \eqref{eq:origin-lam} is
\[
  P_0(j)\,\Ssh(j)+Q_0(j)\,\Ssh(j-1)=\frac{\qj m}{c_0}\,S(pj)+\kappa\,p^m\,\Ssh(pj),
\]
and \eqref{eq:second} at $n=j$ and $d=0$ is
\[
  P_0(j)\,\Ssh(j)+Q_0(j)\,\Ssh(j-1)=\lambda\,S(pj)+\mu\,\Ssh(pj),\qquad \mu=\kappa\,p^m .
\]
Subtracting, we get
\[
  \Bigl(\lambda-\frac{\qj m}{c_0}\Bigr)\,S(pj)=0\qquad\text{for all }j\ge1 .
\]
Take $j=p-1$. By Quoted result~\ref{qr:lucas}, $S(p(p-1))\equiv S(p-1)\,S(0)=S(p-1)$ modulo $p$, and this is
a unit modulo $p$ by Lemma~\ref{or:unit}. So $S(p(p-1))\ne0$ and $\lambda=\qj m/c_0$. With this value,
\eqref{eq:origin-lam} is the formula of \ref{it:P0-lam}.
\end{proof}

\begin{remark}\label{rem:R5}
The relation \ref{it:R5} is a consequence of \ref{it:R1} and \ref{it:R4}, with $\lambda=\qj m/c_0$.
Indeed, the proofs of \ref{it:P0-div} and of \eqref{eq:origin-lam} use only \ref{it:R1} and
\ref{it:R4}. Put $\lambda'=\qj m/c_0$ and, for integers $n\ge1$ and digits $-1\le d\le p-1$,
\[
  T_d(n)=P_d(n)\,\Ssh(n)+Q_d(n)\,\Ssh(n-1),\qquad R(N)=\mu\,\Ssh(N)+\lambda'\,S(N)\quad(N\ge0),
\]
with $\mu=\kappa\,p^m$. The two coordinates of \eqref{eq:origin-lam} say that $T_0(n)=R(pn)$ and
$T_{-1}(n)=R(pn-1)$. Let $1\le d\le p-1$ and $N=pn+d$. By \eqref{eq:digit} at the integer $n$, for
the $P_d$ and for the $Q_d$,
\[
  N^m\,T_d(n)=\beta(N-1)\,T_{d-1}(n)+c_0\,(N-1)^m\,T_{d-2}(n).
\]
The sequences $S$ and $\Ssh$ satisfy the recurrence \eqref{eq:rec} at every index at least $1$, and
$N-1\ge1$; so $N^m\,R(N)=\beta(N-1)\,R(N-1)+c_0\,(N-1)^m\,R(N-2)$. As $N\ne0$, induction on $d$ gives
$T_d(n)=R(pn+d)$ for all digits $d$. This is \eqref{eq:second} with the constant $\lambda'$. Here
$\kappa$ is the constant of \ref{it:R1}; its value \ref{it:R2} is not used in this remark. So
Theorem~\ref{thm:A} could be based on \ref{it:R1}--\ref{it:R4} alone, with $\lambda$ defined as
$\qj m/c_0$; the supercongruences of Section~\ref{sec:super} use the size law \ref{it:R6} in addition.
We have kept \ref{it:R5} in Quoted result~\ref{qr:rule} because this is how $\lambda$
arises in \cite{OneVariable}.
\end{remark}

\begin{proof}[Proof of \ref{it:P0-one}]
\emph{Step 1: $P_0(n)P_0(-n)\equiv1$ modulo $n^{2m}$.} By \eqref{eq:quadratic},
\[
  P_0(n)\,P_0(-n)=1-c_0^{-1}\,Q_0(n)\,Q_0(-n).
\]
By \ref{it:P0-div}, $n^m$ divides both $Q_0(n)$ and $Q_0(-n)$, so $n^{2m}$ divides $Q_0(n)Q_0(-n)$.

\medskip\noindent\emph{Step 2: $\pj1=0$.} By \ref{it:R1}, $V(0)=\diag(1,\kappa)$, so $\pj0=P_0(0)=1$. The
power series $P_0$ and $Q_0$ converge on the disc $|n|<p^{\rho_p}$, whose radius is larger than $1$; so their
coefficients tend to $0$, and there is an integer $C\ge0$ with
\[
  \vp(\pj j)\ge-C\quad\text{and}\quad\vp(\qj j)\ge-C\qquad\text{for all }j\ge0 .
\]
Below, a congruence modulo $p^a$ between elements of $\Qp$, with $a\in\Z$, means that their difference has
valuation at least $a$. Let $k=p-1$, let $r\ge0$ be an integer, and put $n=kp^r$. Then, using
\ref{it:P0-div} for the second formula,
\[
  P_0(n)=1+\pj1\,k\,p^r+\sum_{j\ge2}\pj j\,k^j\,p^{rj},\qquad Q_0(n)=\sum_{j\ge m}\qj j\,k^j\,p^{rj}.
\]
Since $m\ge2$, every term of the two sums has $j\ge2$ and hence valuation at least $rj-C\ge2r-C$. The numbers
$S(n)$ and $S(n-1)$ are integers. So the rule \eqref{eq:rule} at the digit $0$,
$S(pn)=P_0(n)S(n)+Q_0(n)S(n-1)$, gives
\[
  S(kp^{r+1})\equiv\bigl(1+\pj1\,k\,p^r\bigr)\,S(kp^r)\pmod{p^{2r-C}} .
\]
On the other hand, Quoted result~\ref{qr:straub}, applied with $k$ and $r+1\ge1$ in place of $n$ and $r$, gives
\[
  S(kp^{r+1})\equiv S(kp^r)\pmod{p^{2r+2}} .
\]
As $2r+2\ge2r-C$, subtracting the two congruences yields
\[
  \pj1\,k\,p^r\,S(kp^r)\equiv0\pmod{p^{2r-C}} .
\]
Applying Quoted result~\ref{qr:lucas} $r$ times with the digit $0$, we get
$S(kp^r)\equiv S(k)\,S(0)^r=S(p-1)$ modulo $p$, which is a unit modulo $p$ by Lemma~\ref{or:unit}; and
$k=p-1$ is a unit modulo $p$. So $\vp(\pj1)+r\ge2r-C$, that is
\[
  \vp(\pj1)\ge r-C\qquad\text{for every }r\ge0 ,
\]
and therefore $\pj1=0$.

\medskip\noindent\emph{Step 3: the logarithm.} Since $\pj0=1$, the series $g=\log P_0\in n\,\Qp[[n]]$ is
defined. By Step~1,
\[
  g(n)+g(-n)=\log\bigl(P_0(n)P_0(-n)\bigr)\equiv0\pmod{n^{2m}} ,
\]
so the coefficients of $n^{2i}$ in $g$ vanish for $2i<2m$. By Step~2 the coefficient of $n$ in $g$, which is
$\pj1$, vanishes. As $2m\ge4$, the coefficients of $1,n,n^2$ in $g$ are zero, and
$g\equiv l_3n^3\pmod{n^4}$ with some $l_3\in\Qp$. If $m=3$, the coefficient of $n^4$ is zero too, and
$g\equiv l_3n^3+l_5n^5\pmod{n^6}$ with some $l_3,l_5\in\Qp$. In both cases $g^2$ is divisible by $n^6$, so
$P_0=\exp(g)\equiv1+g$ modulo $n^6$. Hence
\[
  P_0\equiv1+l_3n^3\pmod{n^4},\qquad\text{and}\qquad
  P_0\equiv1+l_3n^3+l_5n^5\pmod{n^6}\quad\text{if }m=3 .
\]
The first congruence gives $\pj1=\pj2=0$, the second gives $\pj4=0$ for $m=3$.
\end{proof}

\begin{proof}[Proof of \ref{it:P0-V}]
We have $m\le3$, so $P_0\equiv1$ modulo $n^m$ by \ref{it:P0-one}. By \ref{it:P0-div}, $Q_0\equiv0$ and
$P_{-1}\equiv0$ modulo $n^m$. By \eqref{eq:reflection},
$Q_{-1}(n)=\kappa\,c_0^{(p-1)n}P_0(-n)\equiv\kappa\,c_0^{(p-1)n}$ modulo $n^m$. These are the four entries
of $V$.
\end{proof}

\begin{remark}
The proof of \ref{it:P0-div} uses only \ref{it:R1} and \ref{it:R4}, and so does the proof of
\eqref{eq:origin-lam}; the relation \ref{it:R5}, Quoted result~\ref{qr:lucas} and Lemma~\ref{or:unit} enter
\ref{it:P0-lam} only to identify $\qj m/c_0$ with $\lambda$. The proof of \ref{it:P0-one} uses
\ref{it:P0-div}, \ref{it:R1}, \ref{it:R3}, Quoted results~\ref{qr:straub} and~\ref{qr:lucas} and
Lemma~\ref{or:unit}, and that of \ref{it:P0-V} uses \ref{it:P0-div}, \ref{it:P0-one} and \ref{it:R3}.
\end{remark}

%% file: sec3-formal.tex
\section{Formal identities}\label{sec:formal}

This section relates the solutions $y_j$ and $\ysh$ of Section~\ref{sec:setting} to the canonical
coordinate $q$ and to the series $\Ush$, $\Ufl$ of Definition~\ref{def:canonical}. Everything is an
identity of formal power series over $\Q$; no prime and no convergence is involved.

Since $q=q(t)\in t+t^2\Q[[t]]$, the substitution $a(q)\mapsto a(q(t))$ is an isomorphism
$\Q[[q]]\to\Q[[t]]$ that carries $q^n\Q[[q]]$ onto $t^n\Q[[t]]$ for every $n\ge0$. We identify the two
rings by it. In other words, a series in $q$ is read as a series in $t$ through $q=q(t)$. Under this
identification the series $t(q)$ is $t$ and $f(q)=y_0(t(q))$ is $y_0$, so that
\begin{equation}\label{fo:eq-h}
  h=y_0\cdot Dt,\qquad h_0=y_0\cdot\frac{Dt}{t},\qquad h=t\,h_0 .
\end{equation}

\begin{proposition}\label{prop:formal}
Let $S$ be one of the twelve rows. Then $h\in q+q^2\Q[[q]]$ and $h_0\in1+q\,\Q[[q]]$, and there are
unique series $\Ush,\Ufl\in q\,\Q[[q]]$ with $D^m\Ush=h$ and $D^m\Ufl=h_0-1$. In $\RR_{\Q}$ one has
\begin{gather}
  y_j=y_0\,\frac{(\logq)^j}{j!}\qquad(0\le j<m),\label{eq:F1}\\
  y_m=y_0\Bigl(\frac{(\logq)^m}{m!}+\Ufl\Bigr),\label{eq:F2}\\
  \ysh=y_0\,\Ush,\label{eq:F3}\\
  \frac{Dt}{t}=\Delta(t)\,y_0^2\quad\text{if }m=2,\qquad
  \Bigl(\frac{Dt}{t}\Bigr)^{2}=\Delta(t)\,y_0^2\quad\text{if }m=3.\label{eq:F4}
\end{gather}
If $u$ is a Zagier row, $v$ is its partner and $\pi(x)=-x/\Delta_u(x)$, then
\begin{equation}\label{eq:F5}
  q_v(\pi(x))=-q_u(x)\qquad\text{in }\Q[[x]].
\end{equation}
\end{proposition}

The statements on $h$, $h_0$, $\Ush$ and $\Ufl$ are proved in Lemma~\ref{fo:coord}, the five identities
at the end of the section. The main step is Proposition~\ref{fo:key}, which computes the operator
$L\circ y_0$ and gives \eqref{eq:F4} at the same time. It uses that $L$ is self-adjoint up to the sign
$(-1)^m$.

\subsection{The canonical coordinate and the derivation \texorpdfstring{$D$}{D}}\label{fo:ss-coord}
Fix one of the twelve rows. Recall that $\logq=\logt+g_1/y_0$ and $q=t\exp(g_1/y_0)$, where
$y_0(0)=1$ and $g_1(0)=0$ by \eqref{eq:yj}; so $g_1/y_0\in t\,\Q[[t]]$. Put
\[
  \nu=\theta(\logq)=1+\theta(g_1/y_0).
\]

\begin{lemma}\label{fo:coord}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{fo:coord-nu} $\nu\in1+t\,\Q[[t]]$, so $\nu$ is a unit of $\Q[[t]]$. Moreover
  $\theta q=\nu q$, $\ctz(\logq)=\logt$ and $y_1=y_0\logq$.
\item\label{fo:coord-D} $\RR_{\Q}=\Q[[q]][\logq]$ is a polynomial ring in $\logq$ over $\Q[[q]]$. The
  derivation $D:=\nu^{-1}\theta$ of $\RR_{\Q}$ satisfies $D(\logq)=1$, and on $\Q[[q]]$ it is
  $q\,d/dq$.
\item\label{fo:coord-h} $Dt/t=\nu^{-1}\in1+t\,\Q[[t]]$. Hence
  $h=y_0t/\nu\in q+q^2\Q[[q]]$ and $h_0=y_0/\nu\in1+q\,\Q[[q]]$.
\item\label{fo:coord-U} There are unique series $\Ush,\Ufl\in q\,\Q[[q]]$ with $D^m\Ush=h$ and
  $D^m\Ufl=h_0-1$. They satisfy $\ctz(\Ush)=\ctz(\Ufl)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{fo:coord-nu} Since $g_1/y_0\in t\,\Q[[t]]$, also $\theta(g_1/y_0)\in t\,\Q[[t]]$, and
$\ctz(\logq)=\logt$. Further $\theta q=q\,\bigl(1+\theta(g_1/y_0)\bigr)=\nu q$. By \eqref{eq:yj} for
$j=1$, $y_1=y_0\logt+g_1=y_0\logq$.

\ref{fo:coord-D} The difference $\logq-\logt$ lies in $\Q[[t]]=\Q[[q]]$, so
$\RR_{\Q}=\Q[[t]][\logt]$ is also the polynomial ring in $\logq$ over $\Q[[q]]$. As $\nu$ is a unit,
$D=\nu^{-1}\theta$ is a derivation of $\RR_{\Q}$. It satisfies $D(\logq)=\nu^{-1}\nu=1$ and
$Dq=\nu^{-1}\theta q=q$, and it maps $t^n\Q[[t]]$ into itself for every $n\ge0$. So on
$\Q[[t]]=\Q[[q]]$ both $D$ and $q\,d/dq$ are continuous derivations, and they take the same value at
$q$. Hence they agree on $\Q[q]$ and, by continuity, on $\Q[[q]]$.

\ref{fo:coord-h} By~\ref{fo:coord-D}, $Dt=\nu^{-1}\theta t=t/\nu$. The formulas for $h$ and $h_0$
follow from \eqref{fo:eq-h}. Since $y_0$ and $\nu^{-1}$ have constant term $1$, $h_0\in1+t\,\Q[[t]]$
and $h=t\,h_0\in t+t^2\Q[[t]]$. As $t\in q+q^2\Q[[q]]$, this gives $h_0\in1+q\,\Q[[q]]$ and
$h\in q+q^2\Q[[q]]$.

\ref{fo:coord-U} On $q\,\Q[[q]]$ the operator $D^m$ is $\sum_{n\ge1}a_nq^n\mapsto\sum_{n\ge1}n^ma_nq^n$,
which is a bijection of $q\,\Q[[q]]$ onto itself. By~\ref{fo:coord-h} the series $h$ and $h_0-1$ lie in
$q\,\Q[[q]]$. The map $\ctz$ vanishes on $q\,\Q[[q]]=t\,\Q[[t]]$.
\end{proof}

From now on $D$ also denotes the extension $\nu^{-1}\theta$ of $q\,d/dq$ to $\RR_{\Q}$.

\begin{lemma}\label{fo:kernel}
For $j\ge1$ the kernel of $D^j$ on $\RR_{\Q}$ is the set of polynomials in $\logq$ with coefficients
in $\Q$ and of degree less than $j$. In particular $\ker(D^j)\cap\Q[[t]]=\Q$.
\end{lemma}

\begin{proof}
By Lemma~\ref{fo:coord}\,\ref{fo:coord-D} every $w\in\RR_{\Q}$ is uniquely
$w=\sum_{n\ge0}q^nw_n(\logq)$ with $w_n\in\Q[\logq]$ of bounded degree, and
\[
  D\bigl(q^nc(\logq)\bigr)=q^n\,(n+\partial)c,\qquad\partial=d/d(\logq).
\]
For $n\neq0$ the map $n+\partial$ is injective on $\Q[\logq]$, because it multiplies the leading
coefficient by $n$. Therefore $D^jw=0$ holds if and only if $w_n=0$ for all $n\ge1$ and
$\partial^jw_0=0$. This is the first statement. An element of $\Q[[t]]=\Q[[q]]$ has degree $0$ in
$\logq$, so if it is a polynomial in $\logq$ over $\Q$, it is a constant; conversely $D$ kills
constants.
\end{proof}

\subsection{Differential operators and the adjoint}\label{fo:ss-operators}
Let $\mathcal W=\Q[[t]]\langle\theta\rangle$ be the ring of differential operators
$\sum_ia_i\theta^i$ (finite sums, $a_i\in\Q[[t]]$), with the relation $\theta a=a\theta+\theta(a)$ for
$a\in\Q[[t]]$. It is the skew polynomial ring over $\Q[[t]]$ for the derivation $\theta$: it is free as
a left $\Q[[t]]$-module on the powers of $\theta$, and a ring homomorphism from $\mathcal W$ to a ring
$\mathcal W'$ is the same as a ring homomorphism $\phi\colon\Q[[t]]\to\mathcal W'$ together with an
element $\vartheta\in\mathcal W'$ such that $\vartheta\,\phi(a)=\phi(a)\,\vartheta+\phi(\theta(a))$ for
all $a$. It acts on $\RR_{\Q}$, and it contains the ring $\Q[t]\langle\theta\rangle$ of
Section~\ref{ss:operator}. For $a\in\Q[[t]]$ and $P\in\mathcal W$ we write $P\circ a$ for
the product of $P$ and $a$ in $\mathcal W$, that is, for the operator $w\mapsto P(aw)$. The operators
$L$ and $D=\nu^{-1}\theta$ belong to $\mathcal W$.

\begin{lemma}\label{fo:operators}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{fo:op-D} Every $P\in\mathcal W$ is uniquely $P=\sum_ib_iD^i$ with $b_i\in\Q[[t]]$. If
  $P=a\,\theta^k+(\text{terms of order}<k\text{ in }\theta)$, then $b_k=a\,\nu^k$ and $b_i=0$ for
  $i>k$.
\item\label{fo:op-kill} For $P=\sum_ib_iD^i$ and $j\ge0$,
  \[
    P\Bigl(\frac{(\logq)^j}{j!}\Bigr)=\sum_{i\le j}b_i\,\frac{(\logq)^{j-i}}{(j-i)!} .
  \]
  If $P\bigl((\logq)^j\bigr)=0$, then $b_0=\dots=b_j=0$.
\item\label{fo:op-adj} There is exactly one anti-automorphism $P\mapsto P^*$ of $\mathcal W$ with
  $a^*=a$ for $a\in\Q[[t]]$ and $\theta^*=-\theta$. On $\Q[t]\langle\theta\rangle$ it is the adjoint of
  Section~\ref{ss:operator}. For $i\ge0$,
  \[
    (D^i)^*=(D^*)^i=(-1)^i\,\nu D^i\circ\nu^{-1}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{fo:op-D} By induction on $i$, $D^i=\nu^{-i}\theta^i+(\text{terms of order}<i\text{ in }\theta)$,
because $\nu^{-1}\theta\circ\nu^{-i}\theta^i=\nu^{-i-1}\theta^{i+1}+\nu^{-1}\theta(\nu^{-i})\,\theta^i$.
So for every $k$ the elements $1,D,\dots,D^k$ arise from the basis $1,\theta,\dots,\theta^k$ of the left
$\Q[[t]]$-module of operators of order at most $k$ by a triangular matrix whose diagonal entries
$\nu^{-i}$ are units. Hence they form a basis of the same module. Comparing the coefficients of
$\theta^k$ in $a\,\theta^k+\dots=\sum_{i\le k}b_iD^i$ gives $a=b_k\nu^{-k}$.

\ref{fo:op-kill} Since $D(\logq)=1$, $D^i\bigl((\logq)^j/j!\bigr)$ is $(\logq)^{j-i}/(j-i)!$ for
$i\le j$ and $0$ for $i>j$. This gives the formula. The ring $\RR_{\Q}$ is free over
$\Q[[t]]=\Q[[q]]$ on the powers of $\logq$ by Lemma~\ref{fo:coord}\,\ref{fo:coord-D}; so if the left
side vanishes, all $b_i$ with $i\le j$ vanish.

\ref{fo:op-adj} By the description of the homomorphisms from the skew polynomial ring $\mathcal W$,
applied to the opposite ring $\mathcal W'=\mathcal W^{\mathrm{op}}$, to the inclusion $\phi$ of
$\Q[[t]]$ and to $\vartheta=-\theta$: the required relation in $\mathcal W^{\mathrm{op}}$ reads
$a(-\theta)=(-\theta)a+\theta(a)$ in $\mathcal W$, and it holds because
$\theta a-a\theta=\theta(a)$. So there is exactly one ring homomorphism from
$\mathcal W$ to its opposite ring with $a\mapsto a$ and $\theta\mapsto-\theta$. Applied twice it fixes
$\Q[[t]]$ and $\theta$, so it is an anti-automorphism. The adjoint of Section~\ref{ss:operator} is
defined by the same rules $t^*=t$, $\theta^*=-\theta$. Finally $\theta=\nu D$, so
$D^*=(\nu^{-1}\theta)^*=-\theta\circ\nu^{-1}=-\nu D\circ\nu^{-1}$, and the $i$-th power of this operator
is $(-1)^i\,\nu D^i\circ\nu^{-1}$.
\end{proof}

\subsection{The operator \texorpdfstring{$L\circ y_0$}{L o y0}}\label{fo:ss-key}

\begin{proposition}\label{fo:key}
For each of the twelve rows:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{fo:key-F4} $\Delta\,\nu^{m-1}\,y_0^2=1$.
\item\label{fo:key-op} In $\mathcal W$ one has $L\circ y_0=\dfrac{\nu}{y_0}\,D^m=\dfrac{t}{h}\,D^m$. That
  is, $L(y_0w)=\dfrac th\,D^mw$ for every $w\in\RR_{\Q}$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{fo:coord}\,\ref{fo:coord-h}, $t/h=\nu/y_0$; this is a unit of $\Q[[t]]$, and the two
expressions in \ref{fo:key-op} agree. Put $M=L\circ y_0\in\mathcal W$. By \eqref{eq:Aops},
$M=\Delta y_0\,\theta^m+(\text{terms of order}<m)$. So by
Lemma~\ref{fo:operators}\,\ref{fo:op-D} we can write
\[
  M=\sum_{i\le m}b_iD^i,\qquad b_i\in\Q[[t]],\qquad b_m=\Delta\,y_0\,\nu^m .
\]
By Lemma~\ref{fo:coord}\,\ref{fo:coord-nu} we have $M(\logq)=L(y_0\logq)=L\,y_1$, which is $0$ because
$1<m$. So $b_0=b_1=0$ by Lemma~\ref{fo:operators}\,\ref{fo:op-kill}. By
Lemma~\ref{lem:operator}(2), $L^*=(-1)^mL$; hence
\begin{equation}\label{fo:eq-Mstar}
  M^*=y_0\,L^*=(-1)^m\,y_0\,L .
\end{equation}

\smallskip\noindent\emph{The case $m=2$.} Here $M=b_2D^2$. By \eqref{fo:eq-Mstar} and
Lemma~\ref{fo:operators}\,\ref{fo:op-adj},
\[
  y_0\,L=M^*=(D^*)^2\circ b_2=\nu D^2\circ\nu^{-1}b_2 .
\]
We apply both sides to $y_0$. Since $L\,y_0=0$ and $\nu$ is a unit, $D^2(\nu^{-1}b_2y_0)=0$. So
$\nu^{-1}b_2y_0=\Delta\,\nu\,y_0^2$ lies in $\ker(D^2)\cap\Q[[t]]$, which is $\Q$ by
Lemma~\ref{fo:kernel}. Its constant term is $1$, since $\Delta$, $\nu$ and $y_0$ have constant term
$1$. Hence $\Delta\,\nu\,y_0^2=1$, which is \ref{fo:key-F4}, and
$b_2=\Delta\,y_0\,\nu^2=\nu/y_0$, which is \ref{fo:key-op}.

\smallskip\noindent\emph{The case $m=3$.} Here $M=b_3D^3+b_2D^2$. Put $a_3=\nu^{-1}b_3$ and
$a_2=\nu^{-1}b_2$; so $a_3=\Delta\,y_0\,\nu^2$. By \eqref{fo:eq-Mstar} and
Lemma~\ref{fo:operators}\,\ref{fo:op-adj},
\[
  -y_0\,L=M^*=(D^*)^3\circ b_3+(D^*)^2\circ b_2=-\nu D^3\circ a_3+\nu D^2\circ a_2 ,
\]
that is,
\begin{equation}\label{fo:eq-star}
  y_0\,L=\nu D^2\circ(D\circ a_3-a_2).
\end{equation}
We use \eqref{fo:eq-star} three times.

First, apply \eqref{fo:eq-star} to $y_0$. The left side is $y_0\,L\,y_0=0$. So the series
\[
  e:=D(a_3y_0)-a_2y_0
\]
lies in $\ker(D^2)\cap\Q[[t]]$, and $e\in\Q$ by Lemma~\ref{fo:kernel}.

Secondly, apply \eqref{fo:eq-star} to $y_1=y_0\logq$. The left side is $y_0\,L\,y_1=0$. Since
$D(\logq)=1$,
\[
  D(a_3y_0\logq)-a_2y_0\logq=\bigl(D(a_3y_0)-a_2y_0\bigr)\logq+a_3y_0=e\logq+a_3y_0 .
\]
As $e$ is a constant, $D^2(e\logq)=0$. So $D^2(a_3y_0)=0$, and
$a_3y_0=\Delta\,\nu^2\,y_0^2$ lies in $\Q$ by Lemma~\ref{fo:kernel}. Its constant term is $1$. Hence
$a_3y_0=\Delta\,\nu^2\,y_0^2=1$, which is \ref{fo:key-F4}. Now $D(a_3y_0)=0$, so the definition of $e$
gives $a_2y_0=-e$.

Thirdly, multiply \eqref{fo:eq-star} on the right by $y_0$ in $\mathcal W$. The left side becomes
\[
  y_0\,L\circ y_0=y_0M=y_0\nu a_3\,D^3+y_0\nu a_2\,D^2=\nu D^3-e\,\nu D^2 .
\]
On the right side, $D\circ a_3y_0-a_2y_0=D\circ1+e=D+e$, so the right side becomes
\[
  \nu D^2\circ(D+e)=\nu D^3+e\,\nu D^2 .
\]
By the uniqueness in Lemma~\ref{fo:operators}\,\ref{fo:op-D}, $-e\,\nu=e\,\nu$, so $e=0$. Hence
$a_2y_0=0$ and $b_2=\nu a_2=0$, while $b_3=\nu a_3=\nu/y_0$. This is \ref{fo:key-op}.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:formal}}\label{fo:ss-proof}
The statements on $h$, $h_0$, $\Ush$ and $\Ufl$ are Lemma~\ref{fo:coord}\,\ref{fo:coord-h}
and~\ref{fo:coord-U}. The identity \eqref{eq:F4} is
Proposition~\ref{fo:key}\,\ref{fo:key-F4}, because $Dt/t=\nu^{-1}$ by
Lemma~\ref{fo:coord}\,\ref{fo:coord-h}.

\medskip\noindent\textbf{The identities \eqref{eq:F1}, \eqref{eq:F2} and \eqref{eq:F3}.} Each of them
has the form $w=0$ for an element $w\in\RR_{\Q}$. By Lemma~\ref{lem:solR}(2) it is enough to show that
$Lw=0$ and $\ctz(w)=0$. We compute $Lw$ with Proposition~\ref{fo:key}\,\ref{fo:key-op}. For $\ctz(w)$
we use that $\ctz$ is a ring homomorphism with $\ctz(y_0)=1$, $\ctz(\logq)=\logt$ and
$\ctz(y_j)=(\logt)^j/j!$, and that $\ctz(\Ush)=\ctz(\Ufl)=0$.

For \eqref{eq:F1} let $0\le j<m$ and $w=y_j-y_0\,(\logq)^j/j!$. Then $L\,y_j=0$, and
$D^m\bigl((\logq)^j/j!\bigr)=0$ because $j<m$. So $Lw=0$. Moreover
$\ctz(w)=(\logt)^j/j!-(\logt)^j/j!=0$.

For \eqref{eq:F2} let $w=y_m-y_0\bigl((\logq)^m/m!+\Ufl\bigr)$. We have $L\,y_m=1$ and
\[
  L\Bigl(y_0\Bigl(\frac{(\logq)^m}{m!}+\Ufl\Bigr)\Bigr)=\frac th\,\bigl(1+(h_0-1)\bigr)
  =\frac{t\,h_0}{h}=1
\]
by \eqref{fo:eq-h}. So $Lw=0$. Moreover $\ctz(w)=(\logt)^m/m!-\bigl((\logt)^m/m!+0\bigr)=0$.

For \eqref{eq:F3} let $w=\ysh-y_0\,\Ush$. By \eqref{eq:Lysh}, $Lw=t-\frac th\,h=0$. Moreover
$\ctz(w)=\Ssh(0)-0=0$.

\medskip\noindent\textbf{The identity \eqref{eq:F5}.} Let $u$ be a Zagier row with parameters
$(a,b,c)$ and $v$ its partner. We use the letter $x$ for the variable of $u$ and $t$ for that of $v$,
and write $\theta_x=x\,d/dx$ and $\theta_t=t\,d/dt$. The objects of the two rows are distinguished by
an index: $y_{0,u},\nu_u\in\Q[[x]]$ and $y_{0,v},\nu_v\in\Q[[t]]$. Since
$\pi(x)=-x/\Delta_u(x)\in-x+x^2\Q[[x]]$, the substitution $w(t)\mapsto w(\pi(x))$ is a ring isomorphism
$\Q[[t]]\to\Q[[x]]$. Put
\[
  s=\frac{1-cx^2}{\Delta_u(x)}\in1+x\,\Q[[x]].
\]

We first show that for all $w\in\Q[[t]]$
\begin{equation}\label{fo:eq-chain}
  \theta_x\bigl(w(\pi(x))\bigr)=s\cdot(\theta_tw)(\pi(x)),\qquad\text{and that}\qquad
  \Delta_v(\pi(x))=s^2 .
\end{equation}
By the chain rule, $\theta_x\bigl(w(\pi(x))\bigr)=\frac{\theta_x\pi}{\pi}\cdot(\theta_tw)(\pi(x))$, and
from $\Delta_u=1-ax+cx^2$ we get
\[
  \frac{\theta_x\pi}{\pi}=1-\frac{\theta_x\Delta_u}{\Delta_u}
  =\frac{(1-ax+cx^2)-(-ax+2cx^2)}{\Delta_u}=\frac{1-cx^2}{\Delta_u}=s .
\]
For the second formula recall that $\ell_v=2a$ and $c_{0,v}=4c-a^2$. So
$\Delta_v(t)=1-2at-(4c-a^2)t^2=(1-at)^2-4ct^2$. Since
$1-a\,\pi(x)=(\Delta_u+ax)/\Delta_u=(1+cx^2)/\Delta_u$,
\[
  \Delta_v(\pi(x))=\frac{(1+cx^2)^2-4cx^2}{\Delta_u(x)^2}=\frac{(1-cx^2)^2}{\Delta_u(x)^2}=s^2 .
\]

By Quoted result~\ref{qr:clausen}, $y_{0,v}(\pi(x))=\Delta_u(x)\,y_{0,u}(x)^2$. We insert $t=\pi(x)$ in
Proposition~\ref{fo:key}\,\ref{fo:key-F4} for $v$, where $m=3$, and use \eqref{fo:eq-chain}:
\[
  \nu_v(\pi(x))^{-2}=\Delta_v(\pi(x))\,y_{0,v}(\pi(x))^2
  =\bigl(s\,\Delta_u(x)\,y_{0,u}(x)^2\bigr)^2 .
\]
Both $\nu_v(\pi(x))^{-1}$ and $s\,\Delta_u\,y_{0,u}^2$ have constant term $1$, and $\Q[[x]]$ is a
domain of characteristic $0$; so they are equal. By Proposition~\ref{fo:key}\,\ref{fo:key-F4} for $u$,
where $m=2$, $\Delta_u\,y_{0,u}^2=\nu_u^{-1}$. Therefore $\nu_v(\pi(x))^{-1}=s\,\nu_u(x)^{-1}$, that is,
\begin{equation}\label{fo:eq-nu}
  s\cdot\nu_v(\pi(x))=\nu_u(x).
\end{equation}

By Lemma~\ref{fo:coord}\,\ref{fo:coord-nu}, $\theta_tq_v=\nu_vq_v$ and $\theta_xq_u=\nu_uq_u$. With
\eqref{fo:eq-chain} and \eqref{fo:eq-nu},
\[
  \theta_x\bigl(q_v(\pi(x))\bigr)=s\cdot\nu_v(\pi(x))\cdot q_v(\pi(x))=\nu_u(x)\cdot q_v(\pi(x)).
\]
So $q_v(\pi(x))$ and $q_u(x)$ have the same logarithmic derivative $\nu_u$ for $\theta_x$. Since
$q_v(\pi(x))\in-x+x^2\Q[[x]]$ and $q_u(x)\in x+x^2\Q[[x]]$, the quotient
$q_v(\pi(x))/q_u(x)$ lies in $-1+x\,\Q[[x]]$, and $\theta_x$ kills it. Hence it is the constant $-1$,
which is \eqref{eq:F5}. This completes the proof of Proposition~\ref{prop:formal}.
\qed

\begin{remark}\label{fo:inputs}
The proof treats the twelve rows uniformly. Besides the recurrence \eqref{eq:rec} with $m\in\{2,3\}$
(the two cases are treated separately) it uses of a row only that the leading coefficient $\Delta$ of
$L$ in \eqref{eq:Aops} has $\Delta(0)=1$, and that $\beta(-1-n)=(-1)^m\beta(n)$, the latter through
Lemma~\ref{lem:operator}(2). For \eqref{eq:F5} it also uses the relations $\ell_v=2a$ and
$c_{0,v}=4c-a^2$ between a Zagier row and its partner, and Quoted result~\ref{qr:clausen}. The zeros
$t_1,t_2$ of $\Delta$ and the factorization of $\Delta$ play no role.
\end{remark}

%% file: sec4-modular.tex
\section{The modular parametrization and the Frobenius lift}\label{sec:modular}

Throughout this section $u$ is a Zagier row with parameters $(a,b,c)$,
$\Delta_u(x)=1-ax+cx^2=(1-x/x_1)(1-x/x_2)$, and $L_u$ is its operator \eqref{eq:L}, written in the
variable $x$: $L_u=\Delta_u\theta_x^2+(2cx^2-ax)\theta_x+(cx^2-bx)$ with $\theta_x=x\,d/dx$. Its
singular points are $0,x_1,x_2,\infty$; they are distinct because $c(a^2-4c)\neq0$. We quote the modular
parametrization of $u$ from Zagier's paper, and deduce from it, with proofs, everything else that the
later sections use: the canonical coordinate, the fact that $x$ is a Hauptmodul, the divisor of the
weight-one form, the Eisenstein series $h$ and $h_0$, and a lift of Frobenius to the $x$-line.

\subsection{Notation}\label{ss:modnotation}
Let $\HH$ be the upper half-plane, $\tau\in\HH$, $\qm=e^{2\pi i\tau}$, and
$\eta_d=\eta(d\tau)=\qm^{d/24}\prod_{n\ge1}(1-\qm^{dn})$. For $\sigma=\bigl(\begin{smallmatrix}\alpha&\beta\\ \gamma&\delta\end{smallmatrix}\bigr)\in\SL_2(\Z)$
and an integer $k$ put $(g|_k\sigma)(\tau)=(\gamma\tau+\delta)^{-k}g(\sigma\tau)$. We write $\chi_{-3}$,
$\chi_{-4}$, $\chi_5$ for the quadratic Dirichlet characters of conductors $3$, $4$, $5$, and $\chi$ for
the odd character modulo $5$ with $\chi(2)=i$. For Dirichlet characters $\chi_1,\chi_2$, each trivial or
primitive, and $k\ge1$ with $\chi_1\chi_2(-1)=(-1)^k$, let
\[
  E_k^{\chi_1,\chi_2}(\qm)=[\chi_1=1]\,\frac{L(1-k,\chi_2)}{2}
   +\sum_{n\ge1}\Bigl(\sum_{de=n}\chi_1(e)\,\chi_2(d)\,d^{k-1}\Bigr)\qm^n ,
\]
where $[\chi_1=1]$ is $1$ if $\chi_1$ is trivial and $0$ otherwise. For $k=1$ we use this notation
only with $\chi_1=1\neq\chi_2$ (in general the series of weight one has a second constant term). Let
\[
  \Theq_3(\tau)=\sum_{(i,j)\in\Z^2}\qm^{i^2+ij+j^2}=6\,E_1^{1,\chi_{-3}}(\qm),\qquad
  \Theq_4(\tau)=\sum_{(i,j)\in\Z^2}\qm^{i^2+j^2}=4\,E_1^{1,\chi_{-4}}(\qm),
\]
so that $\Theq_3=1+6\sum_{n\ge1}\bigl(\sum_{d\mid n}\chi_{-3}(d)\bigr)\qm^n$ and
$\Theq_4=1+4\sum_{n\ge1}\bigl(\sum_{d\mid n}\chi_{-4}(d)\bigr)\qm^n$.

To each Zagier row we attach a level $N$, the group $\Gamma=\Gamma_0(N)$ if $N\in\{6,8,9\}$ and
$\Gamma=\Gamma_1(5)$ if $N=5$, a sign $\vs_u$, a function $X$ and a form $f_u$, by
Table~\ref{tab:modular}. In the row $\rD$, $\epsilon_5=\tfrac{3-i}2\chi+\tfrac{3+i}2\bar\chi$; it
takes the values $3,1,-1,-3,0$ at $d\equiv1,2,3,4,0\pmod 5$. We always write
\[
  x(\qm)=\vs_u\,X(\qm).
\]

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lllll}
\toprule
row & $\Gamma$ & $\vs_u$ & $X$ & $f_u$\\
\midrule
$\rA$ & $\Gamma_0(6)$ & $+$ & $\eta_1^{3}\eta_6^{9}\big/\eta_2^{3}\eta_3^{9}$ &
   $\tfrac13\Theq_3(\tau)+\tfrac23\Theq_3(2\tau)$\\
$\rB$ & $\Gamma_0(9)$ & $-$ & $\eta_9^{3}\big/\eta_1^{3}$ &
   $\tfrac32\Theq_3(3\tau)-\tfrac12\Theq_3(\tau)$\\
$\rC$ & $\Gamma_0(6)$ & $+$ & $\eta_1^{4}\eta_6^{8}\big/\eta_2^{8}\eta_3^{4}$ &
   $\tfrac12\Theq_3(\tau)+\tfrac12\Theq_3(2\tau)$\\
$\rD$ & $\Gamma_1(5)$ & $+$ & $\qm\prod_{n\ge1}(1-\qm^n)^{5\left(\frac n5\right)}$ &
   $1+\sum_{n\ge1}\bigl(\sum_{d\mid n}\epsilon_5(d)\bigr)\qm^n$\\
$\rE$ & $\Gamma_0(8)$ & $-$ & $\eta_2^{2}\eta_8^{4}\big/\eta_1^{4}\eta_4^{2}$ &
   $2\,\Theq_4(2\tau)-\Theq_4(\tau)$\\
$\rF$ & $\Gamma_0(6)$ & $-$ & $\eta_2\,\eta_6^{5}\big/\eta_1^{5}\eta_3$ &
   $2\,\Theq_3(2\tau)-\Theq_3(\tau)$\\
\bottomrule
\end{tabular}
\caption{The modular parametrization of the Zagier rows; $x(\qm)=\vs_uX(\qm)$.}\label{tab:modular}
\end{table}

\begin{quoted}[Zagier {\cite[\S5]{Zagier}}]\label{qr:zagier}
For each Zagier row $u$, with $X$, $f_u$ and $\vs_u$ as in Table~\ref{tab:modular},
\[
  \sum_{n\ge0}u(n)\,x(\qm)^n=f_u(\qm)\qquad\text{in }\Q[[\qm]] .
\]
For the row $\rD$, moreover, $f_u^2=\eta_5^5/(\eta_1X)$.
\end{quoted}

For $\rA$, $\rC$, $\rD$ this is what Zagier states: his $t$ and $f$ are our $X$ and $f_u$ (for
$\rA$ and $\rC$ his table gives $f$ both as an eta quotient and as the combination of theta series
printed here; for $\rD$ he gives the product for $t$, the Eisenstein series for $f$, and the formula
for $f^2$). For $\rB$, $\rE$, $\rF$ Zagier gives the pairs
\begin{align*}
 \rB:&\quad t_Z=\frac{\eta_1^3\eta_4^3\eta_{18}^9}{\eta_2^9\eta_9^3\eta_{36}^3},&
   f_Z&=\tfrac12\Theq_3(\tau)-\tfrac32\Theq_3(3\tau)-\Theq_3(4\tau)+3\,\Theq_3(12\tau),\\
 \rE:&\quad t_Z=\frac{\eta_1^4\eta_4^2\eta_8^4}{\eta_2^{10}},& f_Z&=\Theq_4(\tau),\\
 \rF:&\quad t_Z=\frac{\eta_1^5\eta_3\,\eta_4^5\eta_6^2\eta_{12}}{\eta_2^{14}},&
   f_Z&=\Theq_3(\tau)+2\,\Theq_3(2\tau)-2\,\Theq_3(4\tau),
\end{align*}
with $\sum_nu(n)t_Z^n=f_Z$, and our pair is obtained by the substitution $\qm\mapsto-\qm$:
$t_Z(-\qm)=-X(\qm)$ and $f_Z(-\qm)=f_u(\qm)$. This rests on two elementary identities. First, with
$P_\delta=\prod_{n\ge1}(1-\qm^{\delta n})$, for odd $\delta$
\[
  \prod_{n\ge1}\bigl(1-(-\qm)^{\delta n}\bigr)=P_{2\delta}\prod_{n\text{ odd}}(1+\qm^{\delta n})
  =\frac{P_{2\delta}^3}{P_\delta P_{4\delta}} ,
\]
because $\prod_{n}(1+y^n)=P(y^2)/P(y)$ for $P(y)=\prod_n(1-y^n)$; inserting this in
$X(-\qm)$, where $X=\qm\cdot\prod_\delta P_\delta^{r_\delta}$, gives $-t_Z(\qm)$ in the three cases.
Secondly,
\[
  \Theq_3(-\qm)=2\,\Theq_3(\qm^4)-\Theq_3(\qm),\qquad \Theq_4(-\qm)=2\,\Theq_4(\qm^2)-\Theq_4(\qm),
\]
where we write $\Theq_i(\qm)$ for the series. Indeed the divisor sums
$a(n)=\sum_{d\mid n}\chi_{-3}(d)$ and $b(n)=\sum_{d\mid n}\chi_{-4}(d)$ are multiplicative with
$a(2^k)=\tfrac12(1+(-1)^k)$ and $b(2^k)=1$, whence $(-1)^na(n)=2a(n/4)-a(n)$ and
$(-1)^nb(n)=2b(n/2)-b(n)$ for all $n\ge1$ (with $a$, $b$ zero at non-integers). The two identities
turn $f_Z(-\qm)$ into the entries of Table~\ref{tab:modular}. We use the forms at $-\qm$ because
their levels $9$, $8$, $6$ are the levels of the Eisenstein series in Table~\ref{tab:eis} below.

We also quote the following standard facts on the four groups $\Gamma$.
\begin{quoted}\label{qr:groups}
For $\Gamma=\Gamma_0(6),\Gamma_0(8),\Gamma_0(9)$ and $\Gamma_1(5)$ the compact modular curve
$X(\Gamma)$ has genus $0$ and exactly four cusps \cite[\S\S3.1, 3.8]{DiamondShurman}.
\end{quoted}

\subsection{Consequences of the parametrization}\label{ss:modlemma}

\begin{lemma}\label{lem:modular}
Let $u$ be a Zagier row, with $\Gamma$, $X$, $f_u$, $\vs_u$ as in Table~\ref{tab:modular}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:mod-a} $X$ is invariant under $\Gamma$, holomorphic and without zeros on $\HH$, and
  meromorphic at the cusps; $X\in\qm+\qm^2\Z[[\qm]]$. The series $f_u\in1+\qm\Z[[\qm]]$ is a
  holomorphic modular form of weight $1$ on $\Gamma$ with character $\chi_u$, where
  $\chi_u=\chi_{-3}$ for $\rA,\rB,\rC,\rF$, $\chi_u=\chi_{-4}$ for $\rE$, and $\chi_u$ is trivial
  for $\rD$ $($on $\Gamma_1(5))$. Moreover $y_{0,u}(x(\qm))=f_u(\qm)$.
\item\label{it:mod-b} The canonical coordinate satisfies $q_u(x(\qm))=\vs_u\,\qm$.
\item\label{it:mod-c} The function $x$ induces an isomorphism $X(\Gamma)\to\PP^1$. It maps the four
  cusps bijectively onto $\{0,x_1,x_2,\infty\}$, with $i\infty\mapsto0$. In particular every
  $\Gamma$-invariant meromorphic function on $\HH$ that is meromorphic at the cusps is a rational
  function of $x$.
\item\label{it:mod-d} $f_u$ has no zero on $\HH$. Let $\sigma\in\SL_2(\Z)$. If $x\neq\infty$ at the
  cusp $\sigma(i\infty)$, then $(f_u|_1\sigma)(\tau)$ tends to a non-zero limit as
  $\operatorname{Im}\tau\to\infty$. If $x=\infty$ at that cusp, then
  $x(\sigma\tau)\,(f_u|_1\sigma)(\tau)$ tends to a non-zero limit.
\item\label{it:mod-e} Let $k\ge0$, and let $g$ be a holomorphic function on $\HH$ such that
  $g/f_u^{\,k}$ is $\Gamma$-invariant and $g|_k\sigma$ is bounded on $\operatorname{Im}\tau\ge1$ for
  every $\sigma\in\SL_2(\Z)$. Then $g=f_u^{\,k}\,P(x)$ for a polynomial $P\in\C[x]$ of degree at most
  $k$. If the $\qm$-expansion of $g$ has rational coefficients, then $P\in\Q[x]$. If
  $g=O(\qm^{k+1})$, then $g=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:mod-a} The identity $y_{0,u}(x(\qm))=f_u(\qm)$ is Quoted result~\ref{qr:zagier}. The
expansions are integral by inspection: $X$ is $\qm$ times a product of powers of the $P_\delta$, and
the coefficients of $f_u$ are integers because $6\mid(\Theq_3-1)$ and $4\mid(\Theq_4-1)$
coefficientwise. A product with integer exponents has no zero for $|\qm|<1$, so $X$ is holomorphic
without zeros on $\HH$. The modularity statements are standard; we use them in the following
form.
Let $g=\prod_{\delta\mid N}\eta_\delta^{\,r_\delta}$ be an eta quotient such that
$k=\tfrac12\sum r_\delta$ is an integer and $\sum\delta r_\delta\equiv\sum(N/\delta)r_\delta\equiv0$
modulo $24$. Then
\[
  g(\gamma\tau)=\Bigl(\frac{(-1)^k s}{\gamma_{22}}\Bigr)\,(\gamma_{21}\tau+\gamma_{22})^k\,g(\tau)
  \qquad(\gamma\in\Gamma_0(N)),\qquad s=\prod_\delta\delta^{\,r_\delta},
\]
by the criterion of Newman \cite{Newman} in the form of Gordon and Hughes \cite{GordonHughes} (see
also \cite{Ligozat}). Here $\bigl(\frac{\cdot}{\gamma_{22}}\bigr)$ is the Kronecker symbol; the integer
$\gamma_{22}$ is prime to $N$, and it may be even or negative. Moreover every eta quotient is
meromorphic at the cusps: for
$\sigma\in\SL_2(\Z)$ and $\delta\ge1$ one can write
$\bigl(\begin{smallmatrix}\delta&0\\0&1\end{smallmatrix}\bigr)\sigma
=\sigma'\bigl(\begin{smallmatrix}a'&b'\\0&d'\end{smallmatrix}\bigr)$ with $\sigma'\in\SL_2(\Z)$ and
integers $a',d'\ge1$, $b'$, $a'd'=\delta$, and the transformation law of $\eta$ under $\SL_2(\Z)$
shows that $\eta_\delta(\sigma\tau)$ is a constant times a square root of the factor of automorphy of
$\sigma$ times $\eta\bigl((a'\tau+b')/d'\bigr)$. So $g|_k\sigma$ is a non-zero constant times a
product of powers of functions $\eta\bigl((a'\tau+b')/d'\bigr)$ with $d'\mid N$, that is, a constant
times $e^{2\pi i\nu\tau}\bigl(1+\sum_{n\ge1}c_n\,e^{2\pi in\tau/N}\bigr)$ for some $\nu\in\Q$.

For the five eta quotients $X$ of the table one has $\sum r_\delta=0$, $\sum\delta r_\delta=24$,
$\sum(N/\delta)r_\delta\in\{0,-24\}$ and $s\in\{2^6,3^6,3^4,2^{10},2^63^4\}$, a square whose prime
factors divide $N$; so $k=0$, the Kronecker symbol $\bigl(\frac{s}{\gamma_{22}}\bigr)$ equals $1$
because $\gcd(\gamma_{22},N)=1$, and they are $\Gamma_0(N)$-invariant. The series $E_1^{1,\chi_{-3}}$,
$E_1^{1,\chi_{-4}}$, $E_1^{1,\chi}$,
$E_1^{1,\bar\chi}$ are modular forms of weight $1$ on $\Gamma_0(3)$, $\Gamma_0(4)$, $\Gamma_0(5)$,
$\Gamma_0(5)$ with characters $\chi_{-3}$, $\chi_{-4}$, $\chi$, $\bar\chi$
\cite[Theorem~4.8.1]{DiamondShurman}, holomorphic at the cusps, and $g(\tau)\mapsto g(d\tau)$ maps
forms on $\Gamma_0(M)$ to forms on $\Gamma_0(dM)$ with the same character; this gives the statement
on $f_u$, since $\chi,\bar\chi$ are trivial on $\Gamma_1(5)$. In particular $f_u|_1\sigma$ is bounded
on $\operatorname{Im}\tau\ge1$ for every $\sigma\in\SL_2(\Z)$. Finally, for $\rD$, the eta quotient
$\eta_5^5/\eta_1$ has $k=2$, $\sum\delta r_\delta=24$, $\sum(N/\delta)r_\delta=0$ and $s=5^5$, so it
transforms under $\Gamma_0(5)$ with weight $2$ and the character
$\gamma\mapsto\bigl(\tfrac{5}{\gamma_{22}}\bigr)=\chi_5(\gamma_{22})$, which is trivial on
$\Gamma_1(5)$. Hence
$X=\eta_5^5/(\eta_1f_u^2)$ (Quoted result~\ref{qr:zagier}) is invariant under $\Gamma_1(5)$. It is
meromorphic at the cusps: for $\sigma\in\SL_2(\Z)$ the function $f_u|_1\sigma$ is not identically
zero and has an expansion in powers of $e^{2\pi i\tau/5}$ without negative exponents, so
$1/(f_u|_1\sigma)^2$ has such an expansion with finitely many negative exponents.

\smallskip
\emph{The operator on $\HH$.} For a meromorphic function $w$ on $\HH$ put
$\vartheta w=(x/x')\,w'$, where $'=d/d\tau$; near a point where $x'\ne0$ this is $\theta_x$ in the
local coordinate $x$. Let $\mathsf L=\Delta_u(x)\vartheta^2+(2cx^2-ax)\vartheta+(cx^2-bx)$, an
operator on meromorphic functions on $\HH$. Since $x\circ\gamma=x$ for $\gamma\in\Gamma$, the chain
rule gives $\vartheta(w\circ\gamma)=(\vartheta w)\circ\gamma$ and
$\mathsf L(w\circ\gamma)=(\mathsf Lw)\circ\gamma$. Near $i\infty$ the function $x$ is a local
coordinate in $\qm$ and $f_u=y_{0,u}(x)$, so $\mathsf Lf_u=0$ there, hence on $\HH$. For
$\gamma\in\Gamma$ with lower row $(\gamma_{21},\gamma_{22})$ we get
$0=\mathsf L(f_u\circ\gamma)=\chi_u(\gamma_{22})\,\mathsf L\bigl((\gamma_{21}\tau+\gamma_{22})f_u\bigr)$;
choosing $\gamma$ with $\gamma_{21}\ne0$,
\begin{equation}\label{eq:mod-tauf}
  \mathsf L(f_u)=0,\qquad \mathsf L(\tau f_u)=0\qquad\text{on }\HH .
\end{equation}
The functions $f_u$ and $\tau f_u$ are linearly independent. Hence on every simply connected open
subset of $\HH$ on which $x$ is injective, they form a basis of the solutions of $L_u$, read in the
coordinate $x$.

\smallskip
\ref{it:mod-b} Near $i\infty$ write $x=\vs_u\qm\,e^{\nu}$ with $\nu=\nu(x)$ a convergent power
series in $x$ without constant term. Then $2\pi i\tau=\log x-\nu-\log\vs_u$ for suitable branches, and
by \eqref{eq:mod-tauf} the function $y_0(x)\,(\log x-\nu(x))$ is a solution of $L_u$ on a slit
neighbourhood of $x=0$. Such a function $A(x)+B(x)\log x$ with $A,B$ holomorphic at $0$ vanishes
only if $A=B=0$, so the element $y_0\cdot(\logt-\nu)$ of $\RR_{\C}$ (with $t=x$) is killed by $L_u$.
By Lemma~\ref{lem:solR}(3) it equals $c_0'y_0+c_1'y_1$ with constants $c_0',c_1'$; applying $\ctz$
gives $\logt=c_0'+c_1'\logt$, so it equals $y_1=y_0\logt+g_1$. Hence $\nu=-g_1/y_0$, that is
$\vs_u\qm=x\exp(g_1(x)/y_0(x))=q_u(x)$ by Definition~\ref{def:canonical}.

\smallskip
\ref{it:mod-c} and \ref{it:mod-d}. \emph{Step 1: points of $\HH$ over ordinary points.} Let
$\tau_0\in\HH$ and $x_0=x(\tau_0)$; then $x_0\ne0,\infty$ by \ref{it:mod-a}. Suppose
$x_0\notin\{x_1,x_2\}$. Then $x_0$ is an ordinary point of $L_u$, and the solutions near $x_0$ form
a two-dimensional space $\mathcal S$ of holomorphic functions on a disc around $x_0$. Let $W$ be a
small disc around $\tau_0$ on which $x$ is unramified outside $\tau_0$ and maps into that disc. Near
each $\tau_1\in W\setminus\{\tau_0\}$, $f_u=\phi\circ x$ for a unique $\phi\in\mathcal S$, and
$\phi$ is locally constant in $\tau_1$; so $f_u=\phi_1\circ x$ and likewise
$\tau f_u=\phi_2\circ x$ on $W$, with $\phi_1,\phi_2\in\mathcal S$ linearly independent. Hence
$\tau=(\phi_2/\phi_1)(x(\tau))$ on $W$, so $x$ is injective on $W$: it is unramified at $\tau_0$.
Moreover $\phi_1(x_0)\ne0$: otherwise, $\tau$ being finite at $\tau_0$, also $\phi_2(x_0)=0$, and
all solutions would vanish at the ordinary point $x_0$. So $f_u(\tau_0)\neq0$.

\emph{Step 2: no point of $\HH$ lies over $x_1$ or $x_2$.} At $x_i$ the operator $L_u$ has a regular
singular point with exponents $0,0$ (Lemma~\ref{lem:operator}(3)). By the method of Frobenius for a
double exponent, the solutions near $x_i$ are
$A\,\phi(x)+B\,(\phi(x)\log(x-x_i)+\psi(x))$ with $\phi,\psi$ holomorphic and $\phi(x_i)\ne0$. If $x(\tau_0)=x_i$ with
ramification index $e$, then $\log(x-x_i)=e\log(\tau-\tau_0)+(\text{holomorphic})$ on a punctured
neighbourhood of $\tau_0$, so a solution that is single-valued there has $B=0$. Thus $f_u$ and
$\tau f_u$ would both be multiples of $\phi\circ x$, which is absurd.

\emph{Step 3: the cusps.} By Steps 1 and 2, $x$ is unramified on $\HH$ and
$x(\HH)\cap\{0,x_1,x_2,\infty\}=\emptyset$; in particular $\Gamma$ has no elliptic points, and the
map $x\colon X(\Gamma)\to\PP^1$, of degree $n$ say, is unramified outside the cusps. A cusp cannot
lie over an ordinary point $x_0$: on a horoball $B$ at that cusp, stable under a parabolic
$\gamma_0\in\Gamma$ fixing the cusp, the pull-backs of the solutions near $x_0$ would be
$\gamma_0$-invariant and would span the solutions on $B$; then $f_u\circ\gamma_0=f_u$ and
$(\tau f_u)\circ\gamma_0=\tau f_u$ on $B$, so $\gamma_0\tau=\tau$, which is absurd. Hence the fibres
of $x$ over $0,x_1,x_2,\infty$ are non-empty, disjoint, and their union is the set of cusps. As there
are four cusps (Quoted result~\ref{qr:groups}), each fibre is a single cusp, at which $x$ is totally
ramified. The Riemann--Hurwitz formula for the genus-zero curve $X(\Gamma)$ reads
$-2=-2n+4(n-1)$, so $n=1$. This proves \ref{it:mod-c}; the cusp $i\infty$ lies over $0$ because
$X(\qm)=\qm+\cdots$.

\emph{Step 4: the cusps and $f_u$.} Step 1 shows that $f_u$ has no zero on $\HH$. Let
$\sigma\in\SL_2(\Z)$, let $\mathfrak s=\sigma(i\infty)$ with $x(\mathfrak s)=x_{\mathfrak s}$, and
$\tau'=\sigma\tau$. If $\sigma=\bigl(\begin{smallmatrix}\alpha&\beta\\ \gamma&\delta\end{smallmatrix}\bigr)$,
then $(\gamma\tau+\delta)(-\gamma\tau'+\alpha)=1$, so
\[
  w(\tau'):=(f_u|_1\sigma)(\tau)=(-\gamma\tau'+\alpha)\,f_u(\tau')
\]
is, by \eqref{eq:mod-tauf}, a non-zero solution of $L_u$ on a horoball at $\mathfrak s$. Let $h\ge1$
be the width of the cusp: the least integer such that $\gamma_0=\pm\sigma T^h\sigma^{-1}$ lies in
$\Gamma$ for one of the two signs, where $T=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$.
Then $f_u|_1(\sigma T^h)=\pm f_u|_1(\gamma_0\sigma)=\pm\chi_u(\gamma_0)\,f_u|_1\sigma$, and $\chi_u$
has values $\pm1$; so $w$ is multiplied by a constant $\pm1$ under $\tau\mapsto\tau+h$. By
\ref{it:mod-c}, $x-x_{\mathfrak s}$ (or $1/x$, if $x_{\mathfrak s}=\infty$) is a local parameter
of $X(\Gamma)$ at the cusp, as is $e^{2\pi i\tau/h}$; so $\tau\mapsto\tau+h$ is one turn round
$x_{\mathfrak s}$, and $w$ is an eigenvector of the local monodromy of $L_u$ at $x_{\mathfrak s}$.
Moreover $w$ is bounded as $\operatorname{Im}\tau\to\infty$. The four singular points of $L_u$ are
regular singular points, and at each of them the two exponents are equal
(Lemma~\ref{lem:operator}(3); the points $x_1,x_2$ are simple zeros of $\Delta_u$). At a regular
singular point with a double exponent $\varrho$ the solutions without logarithm form a space of
dimension one: a combination of two independent solutions of the form (local
parameter)$^{\varrho}$ times a holomorphic function would have an exponent greater than $\varrho$,
which is not a root of the indicial equation. So the second solution has a logarithm, the local
monodromy is unipotent and not the
identity, and its eigenvectors are the multiples of the solution without logarithm (in particular
the constant $\pm1$ above is $+1$, the only eigenvalue of a unipotent map): this is
$\phi(x)$ with $\phi$ holomorphic and $\phi(x_{\mathfrak s})\neq0$ if
$x_{\mathfrak s}\in\{0,x_1,x_2\}$ (exponents $0,0$), and $x^{-1}\phi(1/x)$ with $\phi$ holomorphic at
$0$, $\phi(0)\ne0$, if $x_{\mathfrak s}=\infty$ (exponents $1,1$). Hence $w$ is a non-zero multiple of
that solution, which gives the two limits of \ref{it:mod-d}.

\smallskip
\ref{it:mod-e} The function $R=g/f_u^{\,k}$ is $\Gamma$-invariant and holomorphic on $\HH$. At a
cusp $\sigma(i\infty)$, $R(\sigma\tau)=(g|_k\sigma)(\tau)\,/\,(f_u|_1\sigma)(\tau)^k$, which by
\ref{it:mod-d} is bounded if $x\ne\infty$ there, and is $O(|x(\sigma\tau)|^k)$ if $x=\infty$ there.
By \ref{it:mod-c}, $R$ is a rational function of $x$ without poles at finite points and with a pole
of order at most $k$ at $\infty$: a polynomial $P$ of degree at most $k$. If $g\in\Q[[\qm]]$, then
$P(x(\qm))=g/f_u^{\,k}\in\Q[[\qm]]$, and since $x(\qm)\in\pm\qm+\qm^2\Z[[\qm]]$ has an inverse series
over $\Q$, $P\in\Q[[x]]\cap\C[x]=\Q[x]$. If $g=O(\qm^{k+1})$, then $P(x)=O(x^{k+1})$ and $P=0$.
\end{proof}

For a row $S$ with attached Zagier row $u$ (so $u=S$ if $m=2$, and $S=v$ is the partner of $u$ if
$m=3$) put
\[
  \vs_S=\vs_u\ (m=2),\qquad \vs_S=-\vs_u\ (m=3),
\]
and for a power series $a(q)$ in the canonical coordinate $q=q_S$ write
\[
  \tilde a(\qm)=a(\vs_S\,\qm).
\]
The map $a\mapsto\tilde a$ is a ring isomorphism $K'[[q]]\to K'[[\qm]]$ for every field $K'$; it
commutes with $D=q\,d/dq=\qm\,d/d\qm$, preserves constant terms and Gauss norms, and, $p$ being
odd, it commutes with the substitutions $q\mapsto q^p$ and $\qm\mapsto\qm^p$.

\begin{corollary}\label{cor:integral}
Let $S$ be one of the twelve rows and $u$ its Zagier row. Let $t(q)$, $f$, $h$, $h_0$ be as in
Definition~\ref{def:canonical}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:int-q} $q_S\bigl(\pi(x(\qm))\bigr)=\vs_S\,\qm$; equivalently $\tilde t(\qm)=\pi(x(\qm))$.
\item\label{it:int-Z} $q_u\in x+x^2\Z[[x]]$ and $q_S\in t+t^2\Z[[t]]$; the series $t(q)$, $f$, $h$,
  $h_0$ lie in $\Z[[q]]$. Each of $x$, $t=\pi(x)$, $q=q_S(t)$ and $\qm$ is the product of any other
  by a unit of the corresponding ring of integral power series. Consequently the rings
  $K[[x]]=K[[t]]=K[[q]]=K[[\qm]]$ are identified compatibly with the subrings of integral series and
  with the Gauss norms.
\item\label{it:int-f} As series in $\qm$, with $x=x(\qm)$:
  \begin{align*}
   m=2:&\qquad \tilde f=f_u,&\tilde h_0&=\Delta_u(x)\,f_u^3,&\tilde h&=x\,\Delta_u(x)\,f_u^3;\\
   m=3:&\qquad \tilde f=\Delta_u(x)\,f_u^2,&\tilde h_0&=\Delta_u(x)(1-cx^2)\,f_u^4,&
        \tilde h&=-x\,(1-cx^2)\,f_u^4 .
  \end{align*}
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:int-q} For $m=2$ this is Lemma~\ref{lem:modular}\ref{it:mod-b}. For $m=3$,
\eqref{eq:F5} gives $q_v(\pi(x))=-q_u(x)$, and $-q_u(x(\qm))=-\vs_u\qm=\vs_S\qm$.

\ref{it:int-Z} By Lemma~\ref{lem:modular}\ref{it:mod-a},\ref{it:mod-b}, $q_u(x)$ is the inverse
series of $x(\qm)\in\vs_u\qm+\qm^2\Z[[\qm]]$ composed with $\qm\mapsto\vs_u\qm$; so
$q_u\in x+x^2\Z[[x]]$. For $m=3$, $\pi(x)=-x/\Delta_u(x)\in-x+x^2\Z[[x]]$ has an inverse series over
$\Z$, and $q_v(\pi(x))=-q_u(x)$ gives $q_v\in t+t^2\Z[[t]]$. Hence $t(q)\in q+q^2\Z[[q]]$, and
$f=y_0(t(q))$, $h=f\cdot Dt$, $h_0=f\cdot Dt/t$ are integral because the $S(n)$ are integers. The
remaining assertions follow.

\ref{it:int-f} By \ref{it:int-q}, $\tilde f=y_0(\pi(x(\qm)))$, which is $f_u$ for $m=2$
(Lemma~\ref{lem:modular}\ref{it:mod-a}) and $\Delta_u(x)f_u^2$ for $m=3$ (Quoted
result~\ref{qr:clausen}). For $m=2$, \eqref{eq:F4} reads $Dx/x=\Delta_u(x)f_u^2$, which gives
$\tilde h_0$ and $\tilde h=x\,\tilde h_0$. For $m=3$, $t=-x/\Delta_u(x)$ and
$\Delta_u-x\,\Delta_u'=1-cx^2$ give
\[
  \frac{Dt}{t}=\frac{Dx}{x}\cdot\frac{\Delta_u(x)-x\,\Delta_u'(x)}{\Delta_u(x)}=(1-cx^2)\,f_u^2 ,
\]
and then $\tilde h_0=\tilde f\cdot Dt/t$ and $\tilde h=t\,\tilde h_0$.
\end{proof}

\subsection{The Eisenstein series \texorpdfstring{$h$}{h} and \texorpdfstring{$h_0$}{h0}}\label{ss:eis}

\begin{quoted}\label{qr:eis}
Let $k\ge3$, let $\chi_1,\chi_2$ be Dirichlet characters, each trivial or primitive, with
$\chi_1\chi_2(-1)=(-1)^k$, and let $d\ge1$ with $\operatorname{cond}(\chi_1)\operatorname{cond}(\chi_2)\,d\mid N$.
Then $g(\tau)=E_k^{\chi_1,\chi_2}(\qm^d)$ is holomorphic on $\HH$, satisfies
$g(\gamma\tau)=\chi_1\chi_2(\gamma_{22})\,(\gamma_{21}\tau+\gamma_{22})^k\,g(\tau)$ for
$\gamma\in\Gamma_0(N)$, and $g|_k\sigma$ is bounded on $\operatorname{Im}\tau\ge1$ for every
$\sigma\in\SL_2(\Z)$ \cite[Theorem~4.7.1]{Miyake}, \cite[Theorem~4.5.1]{DiamondShurman}.
\end{quoted}

We abbreviate $[\chi_1,\chi_2;d]=E_{m+1}^{\chi_1,\chi_2}(\qm^d)$ and
$E_{(d)}=E_4^{1,1}(\qm^d)$, where $E_4^{1,1}=\tfrac1{240}+\sum_{n\ge1}\sigma_3(n)\qm^n$.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}
\toprule
row & $(\vs_S,N)$ & $\tilde h$ & $\tilde h_0$\\
\midrule
$\rA$ & $(+,6)$ & $[1,\chi_{-3};1]-[1,\chi_{-3};2]$ & $-[1,\chi_{-3};1]-8\,[1,\chi_{-3};2]$\\
$\rB$ & $(-,9)$ & $-[\chi_{-3},1;1]$ & $-9\,[1,\chi_{-3};3]$\\
$\rC$ & $(+,6)$ & $[\chi_{-3},1;1]-8\,[\chi_{-3},1;2]$ & $-[1,\chi_{-3};1]-8\,[1,\chi_{-3};2]$\\
$\rD$ & $(+,5)$ & $(\tfrac12+i)[1,\chi;1]+(\tfrac12-i)[1,\bar\chi;1]$ &
      $(-1+\tfrac i2)[1,\chi;1]+(-1-\tfrac i2)[1,\bar\chi;1]$\\
$\rE$ & $(-,8)$ & $-[\chi_{-4},1;1]$ & $-4\,[1,\chi_{-4};2]$\\
$\rF$ & $(-,6)$ & $-[\chi_{-3},1;1]-[\chi_{-3},1;2]$ & $-[1,\chi_{-3};1]-8\,[1,\chi_{-3};2]$\\
\midrule
$\rgamma$ & $(+,6)$ & $E_{(1)}-28E_{(2)}+63E_{(3)}-36E_{(6)}$ & $-7E_{(1)}+4E_{(2)}-9E_{(3)}+252E_{(6)}$\\
$\rdelta$ & $(-,6)$ & $-E_{(1)}+4E_{(2)}+E_{(3)}-4E_{(6)}$ & $E_{(1)}-4E_{(2)}-81E_{(3)}+324E_{(6)}$\\
$\ralpha$ & $(-,6)$ & $-E_{(1)}+E_{(2)}+9E_{(3)}-9E_{(6)}$ & $2E_{(1)}-32E_{(2)}-18E_{(3)}+288E_{(6)}$\\
$\repsilon$ & $(+,8)$ & $E_{(1)}-21E_{(2)}+84E_{(4)}-64E_{(8)}$ & $-4E_{(1)}+4E_{(2)}-16E_{(4)}+256E_{(8)}$\\
$\rzeta$ & $(+,9)$ & $[\chi_{-3},\chi_{-3};1]$ & $-3E_{(1)}+243E_{(9)}$\\
$\reta$ & $(-,5)$ & $-[\chi_5,1;1]$ & $[1,\chi_5;1]$\\
\bottomrule
\end{tabular}
\caption{The series $\tilde h(\qm)=h(\vs_S\qm)$ and $\tilde h_0(\qm)=h_0(\vs_S\qm)$ as Eisenstein
series of weight $m+1$ and level $N$.}\label{tab:eis}
\end{table}

\begin{proposition}\label{prop:eis}
For each of the twelve rows:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:eis-id} the two entries of Table~\ref{tab:eis} are equal to $\tilde h$ and
  $\tilde h_0$ as power series in $\qm$;
\item\label{it:eis-psi} all terms $c\,[\chi_1,\chi_2;d]$ of $\tilde h$ have the same first
  character $\chi_1=:\psi\in\{1,\chi_{-3},\chi_{-4},\chi_5\}$, and all terms of $\tilde h_0$ have
  $\chi_1=1$; the coefficients $c$ are rational numbers whose denominators are prime to every
  $p\ge5$, except in the row $\rD$, where the two terms are complex conjugate and their sum is
  $\sum_{n\ge1}\bigl(\sum_{de=n}\mathsf e(d)\,d^{2}\bigr)\qm^n$ plus a constant, with
  $\mathsf e=(\tfrac12+i)\chi+(\tfrac12-i)\bar\chi$ for $\tilde h$ and
  $\mathsf e=(-1+\tfrac i2)\chi+(-1-\tfrac i2)\bar\chi$ for $\tilde h_0$, both integer valued;
\item\label{it:eis-char} for every term, $\operatorname{cond}(\chi_1)\operatorname{cond}(\chi_2)\,d$
  divides $N$ and $\chi_1\chi_2(-1)=(-1)^{m+1}$; for $N\in\{6,8,9\}$, moreover
  $\chi_1\chi_2=\chi_u^{\,m+1}$, that is $\chi_1\chi_2=\chi_u$ if $m=2$ and $\chi_1\chi_2=1$ if
  $m=3$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:eis-psi} and \ref{it:eis-char} are read off from the table, row by row. The products
$\operatorname{cond}(\chi_1)\operatorname{cond}(\chi_2)\,d$ are $3,6$ for $\rA,\rC,\rF$; $3,9$ for
$\rB$; $5$ for $\rD$ and $\reta$; $4,8$ for $\rE$; the divisors $d$ of $6$ for
$\rgamma,\rdelta,\ralpha$, and of $8$ for $\repsilon$; $9$ and $1,9$ for $\rzeta$. The characters
$\chi_{-3},\chi_{-4},\chi,\bar\chi$ are odd and $\chi_5$ is even, which gives the parity. The
values of $\mathsf e$ at $d\equiv1,2,3,4$ modulo $5$ are $1,-2,2,-1$ and $-2,-1,1,2$.

\ref{it:eis-id} Let $\mathcal E$ be one of the two entries of the table in a given row, and
$\tilde h_\ast$ the corresponding series $\tilde h$ or $\tilde h_0$; put $k=m+1$ and
$g=\tilde h_\ast-\mathcal E$. By Corollary~\ref{cor:integral}\ref{it:int-f},
$\tilde h_\ast=f_u^{\,k}\,P_\ast(x)$ with a polynomial $P_\ast$ of degree at most $k$. So
$\tilde h_\ast$ is holomorphic on $\HH$, $\tilde h_\ast/f_u^{\,k}$ is $\Gamma$-invariant, and
$\tilde h_\ast|_k\sigma=(f_u|_1\sigma)^k\,P_\ast(x\circ\sigma)$ is bounded on
$\operatorname{Im}\tau\ge1$ for every $\sigma$, by Lemma~\ref{lem:modular}\ref{it:mod-d}: this is
clear if $x\neq\infty$ at the cusp $\sigma(i\infty)$, and if $x=\infty$ there, each monomial is
$(x\circ\sigma)^j(f_u|_1\sigma)^k=\bigl((x\circ\sigma)\,f_u|_1\sigma\bigr)^{j}(f_u|_1\sigma)^{k-j}$
with $0\le j\le k$, a product of functions that have limits as $\operatorname{Im}\tau\to\infty$. By Quoted result~\ref{qr:eis} and \ref{it:eis-char}, $\mathcal E$ is holomorphic on
$\HH$ with $\mathcal E|_k\sigma$ bounded, and it transforms under $\Gamma_0(N)$ with the character
$\chi_u^{\,k}$ if $N\in\{6,8,9\}$, as $f_u^{\,k}$ does; for $N=5$ all characters in sight are trivial
on $\Gamma_1(5)$. So $\mathcal E/f_u^{\,k}$ is $\Gamma$-invariant. By
Lemma~\ref{lem:modular}\ref{it:mod-e}, $g=0$ as soon as $g=O(\qm^{k+1})$, that is, as soon as the
coefficients of $\qm^0,\dots,\qm^{m+1}$ of $\tilde h_\ast$ and $\mathcal E$ agree. These coefficients
are listed in Table~\ref{tab:eischeck}. They were computed on both sides in exact rational
arithmetic. On the side of the recurrence: the numbers $S_\varepsilon(n)$ modulo $\varepsilon^2$ for
$n\le4$ from \eqref{eq:family}, which give $y_0$ and $g_1$ modulo $t^5$; then
$q=t\exp(g_1/y_0)$, its inverse series $t(q)$, and $f=y_0(t(q))$, $h=f\cdot Dt$,
$h_0=f\cdot Dt/t$ modulo $q^{5}$ (Definition~\ref{def:canonical}); finally $q=\vs_S\qm$. On the
side of the Eisenstein series: the divisor sums, and the constant terms
$L(1-k,\chi_2)/2=-B_{k,\chi_2}/(2k)$ with \ref{it:KL5} below. (For instance, for $\rA$ one finds
$t(q)=q-3q^2+3q^3+5q^4+\cdots$ and $f=1+2q+4q^2+2q^3+2q^4+\cdots$, hence
$h=q-4q^2+q^3+16q^4+\cdots$ and $h_0=1-q-5q^2-q^3+\cdots$.) The same numbers are obtained from
the formulas of Corollary~\ref{cor:integral}\ref{it:int-f} and the expansions of $f_u$ and $x$ given
by Table~\ref{tab:modular}; these expansions are listed in Table~\ref{tab:xf}, so that the
comparison can be repeated by hand.
\end{proof}

\IfFileExists{tab-eis-check.tex}{\input{tab-eis-check}}{\begin{center}\textbf{[Table~\ref{tab:eischeck}: to be inserted.]}\end{center}}
\input{tab-xf}

\begin{definition}\label{def:psi}
For each row let $\psi$ be the character of Proposition~\ref{prop:eis}\ref{it:eis-psi}, and put
\begin{equation}\label{eq:rdef}
  r=-\frac12\sum_{\substack{\text{terms }c\,[\psi,1;d]\\ \text{of }\tilde h}}c\,d^{-m},\qquad
  r_0=\frac12\sum_{\substack{\text{terms }c'[1,1;d]\\ \text{of }\tilde h_0}}c'\,d^{-m},
\end{equation}
the sums being over the terms of Table~\ref{tab:eis} whose second character $\chi_2$ is trivial.
The values are
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l|cccccc|cccccc}
 & $\rA$ & $\rB$ & $\rC$ & $\rD$ & $\rE$ & $\rF$ & $\rgamma$ & $\rdelta$ & $\ralpha$ & $\repsilon$ & $\rzeta$ & $\reta$\\
\hline
$\psi$ & $1$ & $\chi_{-3}$ & $\chi_{-3}$ & $1$ & $\chi_{-4}$ & $\chi_{-3}$ & $1$ & $1$ & $1$ & $1$ & $\chi_{-3}$ & $\chi_5$\\
$r$ & $0$ & $\tfrac12$ & $\tfrac12$ & $0$ & $\tfrac12$ & $\tfrac58$ & $\tfrac16$ & $\tfrac{13}{54}$ & $\tfrac7{24}$ & $\tfrac7{32}$ & $0$ & $\tfrac12$\\
$r_0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-\tfrac{17}6$ & $-\tfrac12$ & $-\tfrac23$ & $-\tfrac{13}8$ & $-\tfrac43$ & $0$
\end{tabular}
\end{center}
\end{definition}

For instance, for $\rgamma$, $r=-\tfrac12\bigl(1-\tfrac{28}8+\tfrac{63}{27}-\tfrac{36}{216}\bigr)=\tfrac16$
and $r_0=\tfrac12\bigl(-7+\tfrac48-\tfrac9{27}+\tfrac{252}{216}\bigr)=-\tfrac{17}6$; for $\rF$,
$r=-\tfrac12\bigl(-1-\tfrac14\bigr)=\tfrac58$. In every row $\kappa=\psi(p)$, by \ref{it:R2}: for
$m=3$ because $\leg{-c_0}{p}$ equals $1$ for $\rgamma,\rdelta,\ralpha,\repsilon$ (where $-c_0$ is a
square), $\leg{-3}{p}=\chi_{-3}(p)$ for $\rzeta$ and $\leg{5}{p}=\chi_5(p)$ for $\reta$. Note that
$p\nmid N$ under \eqref{eq:standing}, so $\psi(p)=\pm1$.

\subsection{Kubota--Leopoldt \texorpdfstring{$L$}{L}-functions}\label{ss:KL}
Let $\om$ be the Teichm\"uller character of $\Zp^\times$, viewed as a Dirichlet character of
conductor $p$. Generalized Bernoulli numbers are defined, for a primitive character $\chi$ of
conductor $f$, by $\sum_{a=1}^{f}\chi(a)\,te^{at}/(e^{ft}-1)=\sum_{n\ge0}B_{n,\chi}\,t^n/n!$, and the
Bernoulli polynomials by $te^{xt}/(e^t-1)=\sum_nB_n(x)t^n/n!$.

\begin{quoted}[Kubota and Leopoldt; {\cite[Chapters~4 and~5]{Washington}}]\label{qr:KL}
Let $p$ be an odd prime and $\chi$ a primitive Dirichlet character of conductor $f$.
\begin{enumerate}[label=\textup{(KL\arabic*)},leftmargin=3.4em]
\item\label{it:KL1} \textup{(\cite[Theorem~5.11]{Washington}.)} There is a function
  $\Lp(s,\chi)$, continuous on $\Zp\setminus\{1\}$, and analytic on $\Zp$ if $\chi\ne1$, such that
  for all integers $n\ge1$
  \[
    \Lp(1-n,\chi)=-\bigl(1-\chi\om^{-n}(p)\,p^{n-1}\bigr)\,\frac{B_{n,\chi\om^{-n}}}{n},
  \]
  where $\chi\om^{-n}$ denotes the primitive character attached to the product.
\item\label{it:KL2} \textup{(\cite[Theorem~4.2]{Washington}.)} $L(1-n,\chi)=-B_{n,\chi}/n$ for
  $n\ge1$.
\item\label{it:KL3} $B_{n,\chi}=0$ if $\chi(-1)\ne(-1)^n$, except for $\chi=1$, $n=1$. Hence
  $\Lp(s,\chi)$ is identically $0$ if $\chi$ is odd.
\item\label{it:KL4} \textup{(\cite[Theorem~5.12, Corollary~5.13]{Washington}.)} If $\chi\neq1$ and
  $p^2\nmid f$, then $\Lp(s,\chi)=a_0+\sum_{i\ge1}a_i(s-1)^i$ with $|a_0|\le1$ and $p\mid a_i$ for
  $i\ge1$. In particular the values of $\Lp(\cdot,\chi)$ at integers are $p$-integral and congruent
  to each other modulo $p$.
\item\label{it:KL5} \textup{(\cite[Proposition~4.1]{Washington}.)}
  $B_{n,\chi}=f^{\,n-1}\sum_{a=1}^{f}\chi(a)\,B_n(a/f)$.
\end{enumerate}
\end{quoted}

In \ref{it:KL3} the second statement follows from the first and \ref{it:KL1}: for odd $\chi$ the
character $\chi\om^{-n}$ has parity opposite to $n$, and in the exceptional case $\chi\om^{-n}=1$,
$n=1$ the Euler factor vanishes; so $\Lp(1-n,\chi)=0$ for all $n\ge1$, and these points are dense. We
write $\zetap(3)=\Lp(3,\om^{-2})$.

\subsection{A lift of Frobenius on the \texorpdfstring{$x$}{x}-line}\label{ss:lift}
The change of lift in Section~\ref{sec:lift} needs a lift of the Frobenius $x\mapsto x^p$ that
becomes $q\mapsto q^p$ in the canonical coordinate. On the modular curve this is the quotient by the
canonical subgroup. We need it only as an element of a completed ring of rational functions, and
construct it from the $j$-line, which avoids level structures.

\begin{quoted}[Katz \cite{Katz}]\label{qr:katz}
Let $p\ge5$.
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=3em]
\item\label{it:K1} \textup{(\cite[\S\S2.0--2.1]{Katz}.)} There is a modular form $E_{p-1}$ of level
  one and weight $p-1$ over $\Zp$: a rule attaching to every elliptic curve $E$ over a
  $\Zp$-algebra $R$ with a nowhere vanishing invariant differential $\omega$ an element
  $E_{p-1}(E,\omega)\in R$, depending only on the isomorphism class of $(E,\omega)$, compatible
  with base change, and with $E_{p-1}(E,\lambda\omega)=\lambda^{1-p}E_{p-1}(E,\omega)$ for
  $\lambda\in R^\times$. Its value on the Tate curve $(\mathrm{Tate}(\qm),\omega_{\mathrm{can}})$
  over $\Zp((\qm))$ is the classical series $E_{p-1}(\qm)\in1+p\,\qm\,\Zp[[\qm]]$.
\item\label{it:K2} \textup{(\cite[Theorem~3.1]{Katz}, the case $r=1$.)} To every elliptic curve
  $E$ over a $p$-adically complete $\Zp$-algebra $R$ for which $E_{p-1}(E,\omega)$ is a unit of $R$
  there is attached a finite flat subgroup scheme $H\subset E$ of rank $p$, the canonical subgroup.
  It depends only on the isomorphism class of $E$ over $R$ $($an isomorphism $E\to E'$ carries $H$
  to $H')$, and its formation commutes with base change between $p$-adically complete
  $\Zp$-algebras. If $p=0$ in
  $R$, then $H$ is the kernel of the Frobenius $E\to E^{(p)}$. If $E$ is the Tate curve over
  $(\Z/p^M\Z)((\qm))$, then $H=\mu_p$.
\item\label{it:K3} \textup{(\cite[A2.2]{Katz}.)} $\mathrm{Tate}(\qm)/\mu_p\cong\mathrm{Tate}(\qm^p)$.
\end{enumerate}
\end{quoted}

We also use, without further reference, the elementary theory of Weierstrass equations over a ring
in which $6$ is invertible \cite[Chapter~III, \S1]{Silverman}: the quantities $c_4,c_6,\Delta$ with
$1728\Delta=c_4^3-c_6^2$ and $j=c_4^3/\Delta$; a curve with $\Delta$ invertible is an elliptic
curve with invariant differential $\omega=d\mathsf x/(2\mathsf y+a_1\mathsf x+a_3)$; and two such
curves over $R$ whose invariants satisfy $(c_4',c_6')=(\lambda^4c_4,\lambda^6c_6)$ for a unit
$\lambda$ are isomorphic over $R$ by an isomorphism carrying $\omega'$ to $\lambda^{\pm1}\omega$.
An elliptic curve $E$ over such a ring $R$ need not have a Weierstrass equation over $R$, but it has
one locally on $\operatorname{Spec}R$, and its invariant $j(E)\in R$ is well defined: it depends
only on the isomorphism class of $E$ and commutes with base change, that is, $j$ is a modular form
of weight $0$ and level one in the sense of \cite[\S1.1]{Katz}. Finally, the quotient of an elliptic
curve over $R$ by a finite flat subgroup scheme is an elliptic curve
over $R$, its formation commutes with base change, and $E/\ker(E\to E^{(p)})\cong E^{(p)}$ when
$p=0$ in $R$; these facts are used in the same way in \cite[Theorem~3.1, part~II, and \S3.4]{Katz},
and we refer to \cite{KatzMazur} for them.

\begin{proposition}\label{prop:lift}
Let $u$ be a Zagier row and $p\ge5$ a prime. There are a polynomial $g_\varphi\in\Zp[x]$ with
$g_\varphi(0)\in\Zp^\times$ and an element $\varphi$ of the $p$-adic completion $B_\varphi$ of
$\Zp[x,1/g_\varphi]$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:lift-i} $\varphi\equiv x^p$ modulo $p\,B_\varphi$;
\item\label{it:lift-ii} $\Tay(\varphi)\bigl(x(\qm)\bigr)=x(\qm^p)$ in $\Zp[[\qm]]$, where
  $\Tay\colon B_\varphi\to\Zp[[x]]$ is the expansion at $x=0$. Equivalently
  $q_u(\Tay(\varphi))=q_u(x)^p$ in $\Zp[[x]]$. In particular $\Tay(\varphi)\in x^p\,(1+x\,\Zp[[x]])$.
\end{enumerate}
\end{proposition}

The expansion map exists because $g_\varphi$ is a unit of $\Zp[[x]]$; the substitution in
\ref{it:lift-ii} makes sense because $x(\qm)\in\qm\,\Zp[[\qm]]$. The equivalence in \ref{it:lift-ii}
follows from $q_u(x(\qm))=\vs_u\qm$ (Lemma~\ref{lem:modular}\ref{it:mod-b}) and
$\vs_u\qm^p=(\vs_u\qm)^p$, and the last assertion from $x(\qm)\in\vs_u\qm\,(1+\qm\Z[[\qm]])$.

\begin{proof}
\emph{Step 0: the $j$-invariant on the $x$-line.} The modular invariant
$j(\tau)=\qm^{-1}+744+\cdots\in\qm^{-1}\Z[[\qm]]$ is $\Gamma$-invariant and meromorphic at the
cusps, so $j=J(x)$ with $J\in\C(x)$ by Lemma~\ref{lem:modular}\ref{it:mod-c}. Inverting
$x=x(\qm)\in\vs_u\qm+\qm^2\Z[[\qm]]$ gives $x\,J(x)\in\vs_u+x\,\Z[[x]]$; in particular $J\in\Q(x)$.
We claim that
\begin{equation}\label{eq:lift-J}
  J=\frac{N}{x\,D_1},\qquad N,D_1\in\Zp[x],\quad N(0),\,D_1(0)\in\Zp^\times .
\end{equation}
Write $xJ=N/D_1$ with $N,D_1\in\Qp[x]$ coprime, scaled so that $D_1\in\Zp[x]$ is primitive. Then
$N=(xJ)\,D_1\in\Zp[[x]]\cap\Qp[x]=\Zp[x]$. A B\'ezout relation in $\Qp[x]$, multiplied by a power of
$p$, gives $AN+BD_1=p^k$ with $A,B\in\Zp[x]$; so $D_1\,(A\cdot xJ+B)=p^k$ in $\Zp[[x]]$. In the
factorial ring $\Zp[[x]]$ the element $p$ is prime and $D_1$ is not divisible by $p$, so $D_1$ is a
unit of $\Zp[[x]]$: $D_1(0)\in\Zp^\times$, and then $N(0)=\vs_uD_1(0)\in\Zp^\times$.

\emph{Step 1: a curve with invariant $j$.} Over $B_0=\Zp[j,1/(j(j-1728))]$ let
\[
  E_j:\quad \mathsf y^2+\mathsf x\mathsf y=\mathsf x^3-\frac{36}{j-1728}\,\mathsf x-\frac1{j-1728}.
\]
One computes $c_4=j/(j-1728)$, $c_6=-j/(j-1728)$, $\Delta=j^2/(j-1728)^3$, so $E_j$ is an elliptic
curve over $B_0$ with $j$-invariant $j$. Let $\omega_j$ be its invariant differential and
$\mathsf h=E_{p-1}(E_j,\omega_j)\in B_0$.

\emph{Step 2: pull-back to the $x$-line.} Put
\[
  g_0=N\cdot D_1\cdot(N-1728\,x\,D_1)\cdot\bigl(N'\,x\,D_1-N\,(x\,D_1)'\bigr)\in\Zp[x],\qquad
  A_1=\Zp[x,1/(x\,g_0)],
\]
where $'=d/dx$. Then $g_0(0)=-N(0)^3D_1(0)^2\in\Zp^\times$. By \eqref{eq:lift-J} the elements
$J(x)$ and $J(x)-1728=(N-1728xD_1)/(xD_1)$ are units of $A_1$, so $j\mapsto J(x)$ defines a ring
homomorphism $\nu\colon B_0\to A_1$; let $E_x=\nu^*E_j$. Every element of $A_1$ is
$x^{e}c(x)/g_0(x)^{k}$ with $e\in\Z$, $k\ge0$ and $c\in\Zp[x]$, $c(0)\ne0$; write
$\nu(\mathsf h)=x^{e}c_1(x)/g_0(x)^k$ in this way. We claim that $e=0$ and $c_1(0)\in\Zp^\times$.
The ring $A_1$ maps to $\Zp((x))=\Zp((\qm))$ (expansion at $0$, then $x=x(\qm)$), and under this
map $E_x$ becomes the curve $E_j$ at $j=j(\qm)$. The Tate curve
$\mathrm{Tate}(\qm)$ over $\Z((\qm))$ has $c_4'=E_4(\qm)$, $c_6'=-E_6(\qm)$ and invariant $j(\qm)$
\cite[A1.2]{Katz}, where $E_4=1+240\sum\sigma_3(n)\qm^n$, $E_6=1-504\sum\sigma_5(n)\qm^n$. Since
$j/(j-1728)=E_4^3/E_6^2$, the invariants of $E_j$ at $j=j(\qm)$ are $c_4=E_4^3/E_6^2$,
$c_6=-E_4^3/E_6^2$, and $(c_4',c_6')=(\lambda^4c_4,\lambda^6c_6)$ for
\[
  \lambda=\bigl(E_6/E_4\bigr)^{1/2}\in1+\qm\,\Zp[[\qm]],
\]
the square root existing because $p$ is odd. So over $\Zp((\qm))$ the curve $E_{j(\qm)}$ is
isomorphic to $\mathrm{Tate}(\qm)$, with $\omega_{\mathrm{can}}$ corresponding to
$\lambda^{\pm1}\omega_j$, and by \ref{it:K1} the image of $\nu(\mathsf h)$ is
$\lambda^{\pm(p-1)}E_{p-1}(\qm)$, a unit of $\Zp[[\qm]]=\Zp[[x]]$. As $g_0$ is a unit of $\Zp[[x]]$,
the series $x^{e}c_1(x)$ is a unit of $\Zp[[x]]$, which proves the claim. Now put
\[
  g_\varphi=g_0\,c_1,\qquad A_0=\Zp[x,1/(x\,g_\varphi)],\qquad \hat A_0=\text{the $p$-adic completion of }A_0 .
\]
Then $g_\varphi(0)\in\Zp^\times$, and $E_{p-1}(E_x,\omega)=c_1/g_0^{\,k}$ is a unit of $A_0$.

\emph{Step 3: the canonical subgroup.} By \ref{it:K2} the curve $E_x$ over $\hat A_0$ has a
canonical subgroup $H$. Let $j'\in\hat A_0$ be the $j$-invariant of $E_x/H$. Modulo $p$, $H$ is the
kernel of Frobenius, so $E_x/H$ becomes $E_x^{(p)}$ and
\begin{equation}\label{eq:lift-modp}
  j'\equiv J(x)^p\pmod{p\,\hat A_0}.
\end{equation}
Let $\mathbf R$ be the $p$-adic completion of $\Zp((\qm))$ and $\iota\colon\hat A_0\to\mathbf R$ the
continuous homomorphism with $x\mapsto x(\qm)$ (it exists because $x(\qm)$ and $g_\varphi(x(\qm))$
are units of $\Zp((\qm))$). By Step 2, $\iota^*E_x\cong\mathrm{Tate}(\qm)$. By \ref{it:K2} (base
change and invariance under isomorphisms), $\iota^*H$ is the canonical subgroup of $\iota^*E_x$, and
for every $M\ge1$ the isomorphism of Step 2 carries its reduction modulo $p^M$ to
$\mu_p\subset\mathrm{Tate}(\qm)$ over
$(\Z/p^M\Z)((\qm))$; by \ref{it:K3} the quotient is $\mathrm{Tate}(\qm^p)$, with invariant
$j(\qm^p)$. Since the invariant $j$ commutes with base change and with isomorphisms,
$\iota(j')\equiv j(\qm^p)$ modulo $p^M$ for all $M$, that is
\begin{equation}\label{eq:lift-tate}
  \iota(j')=j(\qm^p).
\end{equation}

\emph{Step 4: Hensel's lemma.} Consider $\mathcal P(T)=N(T)-j'\,T\,D_1(T)\in\hat A_0[T]$ and
$T_0=x^p$. Since $N,D_1$ have coefficients in $\Zp$, $N(x^p)\equiv N(x)^p$ and
$D_1(x^p)\equiv D_1(x)^p$ modulo $p$; with \eqref{eq:lift-modp},
\[
  \mathcal P(T_0)\equiv\bigl(N(x)-J(x)\,x\,D_1(x)\bigr)^p=0,\qquad
  \mathcal P'(T_0)\equiv\Bigl(\frac{N'\,x\,D_1-N\,(x\,D_1)'}{x\,D_1}\Bigr)^{p}\pmod p ,
\]
and the last element is a unit, because its numerator divides $g_0$. As $\hat A_0$ is $p$-adically
complete, Hensel's lemma gives a unique $\varphi\in\hat A_0$ with $\mathcal P(\varphi)=0$ and
$\varphi\equiv x^p$ modulo $p$.

\emph{Step 5: the expansion of $\varphi$.} Apply $\iota$. By \eqref{eq:lift-tate}, $\iota(\varphi)$
is a root of $N(T)-j(\qm^p)\,T\,D_1(T)$ congruent to $x(\qm)^p$ modulo $p$. The series $x(\qm^p)$ is
also such a root: it is a root because $J(x(\qm))=j(\qm)$ holds identically in $\qm$, and
$x(\qm^p)\equiv x(\qm)^p$ modulo $p$ because $x(\qm)$ has integer coefficients. The derivative of
the polynomial at $x(\qm)^p$ is the image of the unit $\mathcal P'(T_0)$, so the root with this
residue is unique in the $p$-adically complete and separated ring $\mathbf R$:
\begin{equation}\label{eq:lift-iota}
  \iota(\varphi)=x(\qm^p).
\end{equation}

\emph{Step 6: no pole at $x=0$.} Write $g=g_\varphi$ and $B=\Zp[x,1/g]$. Since $g$ is a unit modulo
$x^k$ for every $k$, $B/x^kB=\Zp[x]/(x^k)$; so every element of $x^{-k}B$ is the sum of an element
of $B$ and of a polynomial in $x^{-1}$ without constant term, and
\[
  A_0=B\oplus x^{-1}\Zp[x^{-1}],
\]
the sum being direct because $B\subset\Zp[[x]]$. Passing to $p$-adic completions,
$\hat A_0=B_\varphi\oplus\Pi$, where $\Pi$ is the set of series $\sum_{k\ge1}c_kx^{-k}$ with
$c_k\in\Zp$, $c_k\to0$. The expansion $B_\varphi\to\Zp[[x]]$ and the inclusion of $\Pi$ combine to
the natural map from $\hat A_0$ to the completion of $\Zp((x))$, through which $\iota$ factors. By
\eqref{eq:lift-iota} the image of $\varphi$ there is the series $x(\qm^p)$, written in $x$, which
lies in $\Zp[[x]]$; so the component of $\varphi$ in $\Pi$ is $0$, that is $\varphi\in B_\varphi$,
and \ref{it:lift-ii} holds. Finally $\varphi-x^p\in p\,\hat A_0\cap B_\varphi=p\,B_\varphi$, which
is \ref{it:lift-i}.
\end{proof}

We shall not need to know which residue classes are zeros of $g_\varphi$ modulo $p$. They are of
two kinds. The zeros of $g_0$ are the classes where $j$ is $0$, $1728$ or $\infty$ or where $J$ is
ramified modulo $p$; they are removed for convenience. The zeros of $c_1$ contain the supersingular
classes, because $c_1/g_0^{\,k}=E_{p-1}(E_x,\omega)$ and $E_{p-1}$ reduces modulo $p$ to the Hasse
invariant \cite[\S2.1]{Katz}.

%% file: tab-eis-check.tex
\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
\toprule
row & $\tilde h$ & $\tilde h_0$\\
\midrule
$\rA$ & $0, 1, -4, 1, 16$ & $1, -1, -5, -1, 11$\\
$\rB$ & $0, -1, -3, -9, -13$ & $1, 0, 0, -9, 0$\\
$\rC$ & $0, 1, -5, 9, -11$ & $1, -1, -5, -1, 11$\\
$\rD$ & $0, 1, -7, 19, -23$ & $1, -2, -6, 7, 26$\\
$\rE$ & $0, -1, -4, -8, -16$ & $1, 0, -4, 0, -4$\\
$\rF$ & $0, -1, -4, -9, -16$ & $1, -1, -5, -1, 11$\\
\midrule
$\rgamma$ & $0, 1, -19, 91, -179$ & $1, -7, -59, -205, -475$\\
$\rdelta$ & $0, -1, -5, -27, -37$ & $1, 1, 5, -53, 37$\\
$\ralpha$ & $0, -1, -8, -19, -64$ & $1, 2, -14, 38, -142$\\
$\repsilon$ & $0, 1, -12, 28, -32$ & $1, -4, -32, -112, -272$\\
$\rzeta$ & $0, 1, -9, 0, 73$ & $1, -3, -27, -84, -219$\\
$\reta$ & $0, -1, -7, -26, -57$ & $1, 1, -7, -26, 57$\\
\bottomrule
\end{tabular}
\caption{The coefficients of $\qm^0,\dots,\qm^4$ of $\tilde h$ and $\tilde h_0$. They are the same whether computed from Definition~\ref{def:canonical} or from the Eisenstein series of Table~\ref{tab:eis}.}\label{tab:eischeck}
\end{table}

%% file: tab-xf.tex
\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
\toprule
row & $x(\qm)$: $\qm^1,\dots,\qm^5$ & $f_u(\qm)$: $\qm^0,\dots,\qm^5$\\
\midrule
$\rA$ & $1, -3, 3, 5, -18$ & $1, 2, 4, 2, 2, 0$\\
$\rB$ & $-1, -3, -9, -22, -51$ & $1, -3, 0, 6, -3, 0$\\
$\rC$ & $1, -4, 10, -20, 39$ & $1, 3, 3, 3, 3, 0$\\
$\rD$ & $1, -5, 15, -30, 40$ & $1, 3, 4, 2, 1, 3$\\
$\rE$ & $-1, -4, -12, -32, -78$ & $1, -4, 4, 0, 4, -8$\\
$\rF$ & $-1, -5, -19, -61, -174$ & $1, -6, 12, -6, -6, 0$\\
\bottomrule
\end{tabular}
\caption{The coefficients of $\qm^1,\dots,\qm^5$ of $x(\qm)=\vs_uX(\qm)$ and of $\qm^0,\dots,\qm^5$ of $f_u(\qm)$ for the Zagier rows, from Table~\ref{tab:modular}.}\label{tab:xf}
\end{table}

%% file: sec5-element.tex
\section{The Frobenius element}\label{sec:element}

As in \eqref{eq:standing}, $S$ is one of the twelve rows and $p\ge5$ is a prime with $\cond p$. Recall
that $K=\Qp$. In this section $\RR$ stands for $\RR_K=K[[t]][\logt]$, with the derivation $\theta$,
$\theta(\logt)=1$; the series $y_0,\dots,y_m$ and $\ysh$ of Section~\ref{sec:setting} lie in it. We
attach to the operator $L$ two modules with a derivation, $\Esh$ and $\Efl$; their solutions have the bases
$y_0,\dots,y_{m-1},\ysh$ and $y_0,\dots,y_{m-1},y_m$, respectively. The two-state rule gives an element
$\wsh$ of the pull-back of $\Esh$ under $t\mapsto t^p$ and an element $\wfl$ of the pull-back of $\Efl$.
Proposition~\ref{prop:W} computes the pairings of these elements with all solutions. The constants
$\lambda$ and $\pj m$ appear there.

The inputs are \ref{it:R1}, \ref{it:R4} and \ref{it:R5} of Quoted result~\ref{qr:rule}, the items
\ref{it:P0-div} and \ref{it:P0-one} of Proposition~\ref{prop:P0}, and Lemma~\ref{lem:solR}. The size law
\ref{it:R6} is not used.

\subsection{The ring \texorpdfstring{$\OT$}{O(T)}}\label{el:ss-ring}

\begin{definition}\label{def:T}
Let $\OTo$ be the $p$-adic completion of the ring $\Zp[t,1/\Delta(t)]$, and let $\OT=\OTo[1/p]$. For
$b\in\OT$ put
\[
  \norm b=\inf\{\,p^{-k}:\ k\in\Z,\ b\in p^k\OTo\,\}.
\]
\end{definition}

The next lemma collects the facts about $\OT$ that we need. The \emph{Gauss norm} of a series
$\sum_kb_kt^k\in K[[t]]$ with bounded coefficients is $\sup_k|b_k|$.

\begin{lemma}\label{el:ring}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{el:ring-complete} The ring $\OTo$ is $p$-torsion free, $p$-adically separated and complete,
  and $\OTo/p\,\OTo=\Fp[t,1/\red\Delta]$ is an integral domain. In particular $\OTo\subset\OT$ is the set
  of all $b$ with $\norm b\le1$, and $\norm\cdot$ is a multiplicative ultrametric norm on the $K$-algebra
  $\OT$, for which $\OT$ is complete.
\item\label{el:ring-exp} There is a unique continuous $\Zp$-algebra homomorphism $\OTo\to\Zp[[t]]$ that
  sends every element of $\Zp[t,1/\Delta]$ to its expansion at $t=0$. The induced homomorphism
  $\OT\to K[[t]]$ is injective, and $\norm b$ is the Gauss norm of the expansion of $b$. In particular,
  $|b_k|\le\norm b$ for every coefficient $b_k$ of the expansion of $b$.
\item\label{el:ring-theta} The derivation $\theta=t\,d/dt$ of $\Zp[t,1/\Delta]$ extends uniquely to a
  continuous derivation $\theta$ of the $K$-algebra $\OT$. It satisfies $\norm{\theta b}\le\norm b$ and
  commutes with the expansion at $0$.
\item\label{el:ring-sigma} There is a unique continuous $K$-algebra homomorphism
  $\sigma_0\colon\OT\to\OT$ with $\sigma_0(t)=t^p$. It maps $\OTo$ to $\OTo$, and the expansion of
  $\sigma_0(b)$ is $b(t^p)$ if $b(t)$ is the expansion of $b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $B=\Zp[t,1/\Delta]$, a subring of $K(t)$; so $B$ is $p$-torsion free. By definition
$\OTo=\varprojlim_kB/p^kB$.

\ref{el:ring-complete} Let $k\ge0$ and let $b\in\OTo$ have image $0$ in $B/p^kB$. Choose $b^{(j)}\in B$
for $j\ge k$, with $b^{(k)}=0$, representing the images of $b$ in $B/p^jB$. Then
$b^{(j+1)}-b^{(j)}=p^jb_j$ with $b_j\in B$, and $b=\sum_{j\ge k}p^jb_j=p^k\sum_{j\ge0}p^jb_{j+k}$ lies in
$p^k\OTo$. So the kernel of $\OTo\to B/p^kB$ is $p^k\OTo$, that is
\begin{equation}\label{eq:el-mod}
  \OTo/p^k\OTo=B/p^kB\qquad(k\ge0).
\end{equation}
Hence $\OTo$ is $p$-adically separated and complete, and every element of $\OTo$ is a sum
$\sum_{j\ge0}p^jb_j$ with $b_j\in B$ (the case $k=0$ above). Let $b\in\OTo$ with $pb=0$, let $k\ge0$, and
let $b'\in B$ represent the image of $b$ in $B/p^{k+1}B$. Then $pb'\in p^{k+1}B$, so $b'\in p^kB$ because
$B$ is $p$-torsion free, and $b$ has image $0$ in $B/p^kB$. As $k$ is arbitrary, $b=0$. By
\eqref{eq:el-mod} with $k=1$, $\OTo/p\OTo=B/pB=\Fp[t,1/\red\Delta]$. Since $\Delta(0)=1$, the polynomial
$\red\Delta$ is not zero, so this is a localization of $\Fp[t]$ at a non-zero element, and therefore an
integral domain.

Let $0\ne b\in\OT$. Since $\OTo$ is $p$-torsion free and separated, there is a largest integer $k$ with
$b\in p^k\OTo$; so $\norm b=p^{-k}$ and $b=p^kb'$ with $b'\in\OTo\setminus p\OTo$. In particular
$\norm b\le1$ holds if and only if $b\in\OTo$. The ultrametric inequality holds because the $p^k\OTo$ are
additive subgroups, and $\norm\cdot$ is multiplicative because the product of two elements of
$\OTo\setminus p\OTo$ is not in $p\OTo$, the quotient $\OTo/p\OTo$ being a domain. A Cauchy sequence in
$\OT$ is bounded; after multiplication by a power of $p$ it lies in $\OTo$, and it converges there
because $\OTo$ is $p$-adically complete.

For the other parts we use the following principle.
\begin{equation}\label{eq:el-ext}
  \parbox{0.86\textwidth}{\emph{Let $M$ be a $p$-adically separated and complete $\Zp$-module. Every
  $\Zp$-linear map $B\to M$ extends uniquely to a $\Zp$-linear map $\OTo\to M$. If $M$ is a ring and the
  map $B\to M$ is a ring homomorphism, then so is the extension.}}
\end{equation}
The extension is the limit of the maps $B/p^kB\to M/p^kM$. It is unique because a $\Zp$-linear map sends
$p^k\OTo$ into $p^kM$ and $\OTo=B+p^k\OTo$ for every $k$. In the same way, two $\Zp$-linear maps
$\OTo\to M$ that agree on $B$ are equal.

\ref{el:ring-exp} Since $\Delta(0)=1$, the series $1/\Delta$ lies in $\Zp[[t]]$, and the expansion at $0$
is a ring homomorphism $B\to\Zp[[t]]$. The ring $\Zp[[t]]$ is $p$-adically separated and complete, so
\eqref{eq:el-ext} applies. Modulo $p$ the extension is the expansion map
$\Fp[t,1/\red\Delta]\to\Fp[[t]]$. It is injective: if the expansion of $a/\red\Delta^{\,k}$ with $a\in\Fp[t]$
is $0$, then $a=0$ in $\Fp[[t]]$, hence $a=0$. So an element of $\OTo\setminus p\OTo$ has an expansion in
$\Zp[[t]]$ that is not divisible by $p$, that is, an expansion of Gauss norm $1$. An arbitrary non-zero
element of $\OT$ is $p^kb'$ with $b'\in\OTo\setminus p\OTo$, and its norm and the Gauss norm of its
expansion are both $p^{-k}$. In particular the expansion of a non-zero element is not zero.

\ref{el:ring-theta} We have $\theta(1/\Delta)=-\theta(\Delta)/\Delta^2$, so the derivation $\theta$ of
$K(t)$ maps $B$ to $B$. By \eqref{eq:el-ext}, with $M=\OTo$, it extends uniquely to a $\Zp$-linear map
$\OTo\to\OTo$, and then to a $K$-linear map $\OT\to\OT$. Since it maps $p^k\OTo$ to $p^k\OTo$, we have
$\norm{\theta b}\le\norm b$. The Leibniz rule holds on $B$; both of its sides are continuous in each of the
two arguments, and every element of $\OTo$ is a limit of elements of $B$; so it holds on $\OTo$ and on
$\OT$. The two maps $\OTo\to\Zp[[t]]$ obtained by composing $\theta$ and the expansion in the two possible
orders are $\Zp$-linear and agree on $B$, so they are equal.

\ref{el:ring-sigma} As $\Delta\in\Z[t]$, we have $\Delta(t^p)\equiv\Delta(t)^p$ modulo $p\,\Z[t]$. Hence
$\Delta(t^p)=\Delta(t)^p(1+pe)$ with $e\in B$, and this is a unit of $\OTo$, because $1+pe$ has the inverse
$\sum_{k\ge0}(-pe)^k$. So the ring homomorphism $\Zp[t]\to\OTo$ with $t\mapsto t^p$ extends uniquely to $B$,
and by \eqref{eq:el-ext} to $\OTo$; we extend it $K$-linearly to $\OT$. The map $b(t)\mapsto b(t^p)$ is a
$\Zp$-algebra homomorphism $\Zp[[t]]\to\Zp[[t]]$. The two $\Zp$-algebra homomorphisms $\OTo\to\Zp[[t]]$, first
$\sigma_0$ and then the expansion, and first the expansion and then $b(t)\mapsto b(t^p)$, agree at $t$,
hence on $B$, hence on $\OTo$.
\end{proof}

From now on we regard $\OT$ as a subring of $K[[t]]$, and so of $\RR$, by means of the expansion at $0$.
The derivation $\theta$ of $\RR$ restricts to that of $\OT$. We also write $\sigma_0$ for the ring
endomorphism of $\RR$ with
\[
  \sigma_0(b(t))=b(t^p)\quad(b\in K[[t]]),\qquad \sigma_0(\logt)=p\logt ;
\]
by Lemma~\ref{el:ring}\ref{el:ring-sigma} it extends $\sigma_0\colon\OT\to\OT$. For $r\in\RR$ let
$[t^n(\logt)^i]\,r\in K$ denote the coefficient of $t^n(\logt)^i$ in $r$. Then
\begin{equation}\label{eq:el-sigma}
  [t^{pn}(\logt)^i]\,\sigma_0(r)=p^i\,[t^n(\logt)^i]\,r,\qquad
  [t^{N}(\logt)^i]\,\sigma_0(r)=0\quad\text{if }p\nmid N .
\end{equation}

\begin{remark}\label{el:rigid}
Put $T=\{t\in\Cp:|t|\le1,\ |\Delta(t)|=1\}$. Under $\cond p$ this is the closed unit disc without the
residue discs of $t_1$ and $t_2$. By Definition~\ref{def:T}, $\OT$ is the quotient of the Tate algebra
$K\langle t,s\rangle$ by the ideal generated by $s\Delta(t)-1$, so $\OT$ is the ring of rigid analytic functions
over $K$ on the affinoid domain $T$ in the sense of~\cite{BGR}, and $\norm\cdot$ is the supremum norm on
$T$: an element of $\OTo\setminus p\OTo$ has a non-zero reduction in $\Fp[t,1/\red\Delta]$, this reduction is
not zero at some point of $\Fpbar$ where $\red\Delta\ne0$, and at a point of $T$ over it the function has
absolute value $1$. The map $\sigma_0$ is the pull-back under the map $t\mapsto t^p$ of $T$ into itself. We
do not use this description.
\end{remark}

\subsection{The modules and their solutions}\label{el:ss-modules}

\begin{definition}\label{def:modules}
$\Esh$ and $\Efl$ are the free $\OT$-modules with basis $\xi_0,\dots,\xi_{m-1},\gam$, equipped with the
additive operator $\theta$ that satisfies
\begin{equation}\label{eq:el-leibniz}
  \theta(b\,w)=\theta(b)\,w+b\,\theta(w)\qquad(b\in\OT)
\end{equation}
and is given on the basis by $\theta\xi_j=\xi_{j+1}$ for $0\le j<m-1$, by $\theta\gam=0$, and by
\[
  \theta\xi_{m-1}=\Delta^{-1}\Bigl(t\,\gam-\sum_{i<m}A_i\,\xi_i\Bigr)\ \text{ in }\Esh,\qquad
  \theta\xi_{m-1}=\Delta^{-1}\Bigl(\gam-\sum_{i<m}A_i\,\xi_i\Bigr)\ \text{ in }\Efl,
\]
where the $A_i\in t\,\Z[t]$ are the coefficients of $L$ in \eqref{eq:Aops}.
\end{definition}

We write $\mathcal E$ for either of the two modules, and $\mathcal B=\{\xi_0,\dots,\xi_{m-1},\gam\}$ for its
basis. For $w=\sum_{e\in\mathcal B}b_e\,e$ in $\mathcal E$ we put $\norm w=\max_e\norm{b_e}$. By
Lemma~\ref{el:ring}\ref{el:ring-complete}, $\mathcal E$ is complete for this norm.

A \emph{solution} of $\mathcal E$ is an $\OT$-linear map $\mathcal E\to\RR$ that commutes with $\theta$. We
write a solution as $\langle\cdot,y\rangle$, where $y\in\RR$ is the image of $\xi_0$. The solutions form a
$K$-vector space, since $K$ is killed by $\theta$.

\begin{lemma}\label{lem:solutions}
A solution $\langle\cdot,y\rangle$ of $\mathcal E$ is determined by $y=\langle\xi_0,y\rangle$, and
$\langle\xi_j,y\rangle=\theta^jy$ for $0\le j<m$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{el:sol-sharp} The solutions of $\Esh$ are the $\langle\cdot,y\rangle$ with $y\in\RR$ and
  $Ly\in Kt$, and $\langle\gam,y\rangle=t^{-1}Ly$. A basis of them is given by $y_0,\dots,y_{m-1},\ysh$.
\item\label{el:sol-flat} The solutions of $\Efl$ are the $\langle\cdot,y\rangle$ with $y\in\RR$ and
  $Ly\in K$, and $\langle\gam,y\rangle=Ly$. A basis of them is given by $y_0,\dots,y_{m-1},y_m$.
\end{enumerate}
In particular
\begin{equation}\label{eq:el-gam}
\begin{gathered}
  \langle\gam,y_j\rangle=0\ \text{ for }0\le j<m\text{, in }\Esh\text{ and in }\Efl,\\
  \langle\gam,\ysh\rangle=1\ \text{ in }\Esh,\qquad \langle\gam,y_m\rangle=1\ \text{ in }\Efl .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Let $\langle\cdot,y\rangle$ be a solution of $\Esh$. It commutes with $\theta$, so
$\langle\xi_j,y\rangle=\langle\theta^j\xi_0,y\rangle=\theta^jy$ for $0\le j<m$. Put
$c=\langle\gam,y\rangle$. From $\theta\gam=0$ we get $\theta c=0$, so $c\in K$ by
Lemma~\ref{lem:solR}(1). In $\Esh$ we have the relation $\Delta\,\theta\xi_{m-1}+\sum_{i<m}A_i\,\xi_i=t\,\gam$.
We apply the solution to it. Since $\langle\theta\xi_{m-1},y\rangle=\theta^my$, this gives
\[
  Ly=\Delta\,\theta^my+\sum_{i<m}A_i\,\theta^iy=t\,c .
\]
So $Ly\in Kt$ and $\langle\gam,y\rangle=c=t^{-1}Ly$. In particular $y$ determines the values of the
solution on the basis, hence the solution.

Conversely, let $y\in\RR$ with $Ly=ct$, $c\in K$. Define an $\OT$-linear map
$\langle\cdot,y\rangle\colon\Esh\to\RR$ by $\xi_j\mapsto\theta^jy$ for $0\le j<m$ and $\gam\mapsto c$. We
show that it commutes with $\theta$. For $b\in\OT$ and $w\in\Esh$, by \eqref{eq:el-leibniz} and the Leibniz
rule in $\RR$,
\[
  \langle\theta(bw),y\rangle-\theta\langle bw,y\rangle
   =b\,\bigl(\langle\theta w,y\rangle-\theta\langle w,y\rangle\bigr),
\]
so it suffices to consider the basis elements $w\in\mathcal B$. For $w=\xi_j$ with $j<m-1$ both
$\langle\theta w,y\rangle$ and $\theta\langle w,y\rangle$ are $\theta^{j+1}y$. For $w=\xi_{m-1}$,
\[
  \langle\theta\xi_{m-1},y\rangle=\Delta^{-1}\Bigl(t\,c-\sum_{i<m}A_i\,\theta^iy\Bigr)
   =\Delta^{-1}\Bigl(Ly-\sum_{i<m}A_i\,\theta^iy\Bigr)=\theta^my=\theta\langle\xi_{m-1},y\rangle .
\]
For $w=\gam$ both are $0$, since $\theta c=0$. So $\langle\cdot,y\rangle$ is a solution of $\Esh$.

For $\Efl$ the same argument applies with $\gam$ in place of $t\,\gam$. The relation
$\Delta\,\theta\xi_{m-1}+\sum_{i<m}A_i\,\xi_i=\gam$ gives $Ly=c$ for a solution, with
$c=\langle\gam,y\rangle\in K$; and if $Ly=c\in K$, then the $\OT$-linear map with $\xi_j\mapsto\theta^jy$ and
$\gam\mapsto c$ commutes with $\theta$, because
$\Delta^{-1}\bigl(c-\sum_{i<m}A_i\,\theta^iy\bigr)=\theta^my$.

By Lemma~\ref{lem:solR}(3), $\{y\in\RR:Ly\in Kt\}$ has the $K$-basis $y_0,\dots,y_{m-1},\ysh$ and
$\{y\in\RR:Ly\in K\}$ has the $K$-basis $y_0,\dots,y_m$. Finally \eqref{eq:el-gam} follows from $Ly_j=0$
for $j<m$, $L\,\ysh=t$ (see \eqref{eq:Lysh}) and $Ly_m=1$.
\end{proof}

Since $Ly_m=1\notin Kt$ and $L\,\ysh=t\notin K$, $y_m$ does not give a solution of $\Esh$ and $\ysh$ does not
give a solution of $\Efl$.

\subsection{The elements \texorpdfstring{$\wsh$ and $\wfl$}{w-sharp and w-flat}}\label{el:ss-elements}
For a power series $u=\sum_{k\ge0}u_kn^k\in K[[n]]$ and $w\in\mathcal E$ we put
\begin{equation}\label{eq:el-utheta}
  u(\theta)\,w=\sum_{k\ge0}u_k\,\theta^kw
\end{equation}
whenever this series converges in $\mathcal E$. For the elements $\xi_0$ and $t\xi_0$ and the power series
$P_d$, $Q_d$ of the two-state rule this is the case, by Proposition~\ref{prop:W}\ref{it:W-a} below.

\begin{definition}\label{def:elements}
Let $\sigma_0^*\mathcal E=\OT\otimes_{\sigma_0,\OT}\mathcal E$, so that $a\otimes bw=a\,\sigma_0(b)\otimes w$ for
$a,b\in\OT$ and $w\in\mathcal E$; it is a free $\OT$-module with basis $1\otimes\xi_0,\dots,1\otimes\xi_{m-1}$,
$1\otimes\gam$. For a solution $\langle\cdot,y\rangle$ of $\mathcal E$ let
\begin{equation}\label{eq:el-pairing}
  \langle a\otimes w,\sigma_0^*y\rangle=a\,\sigma_0\bigl(\langle w,y\rangle\bigr)\in\RR
  \qquad(a\in\OT,\ w\in\mathcal E).
\end{equation}
We define
\begin{align*}
  \wfl&=\sum_{d=0}^{p-1}t^d\otimes\bigl(P_d(\theta)\,\xi_0+Q_d(\theta)(t\,\xi_0)\bigr)
     \in\sigma_0^*\Efl,\\
  \wsh&=\sum_{d=0}^{p-1}t^d\otimes\bigl(P_d(\theta)\,\xi_0+Q_d(\theta)(t\,\xi_0)\bigr)
     +\varpi_0(t)\otimes\gam\in\sigma_0^*\Esh,
\end{align*}
where
\[
  \varpi_0(t)=\sum_{N=0}^{p-1}\bigl(\mu\,\Ssh(N)+\lambda\,S(N)\bigr)\,t^N .
\]
\end{definition}

The pairing \eqref{eq:el-pairing} is well defined on the tensor product: the right side is additive in $a$
and in $w$, and since $\sigma_0$ is a ring endomorphism of $\RR$ that extends $\sigma_0$ on $\OT$, we have
$a\,\sigma_0(\langle bw,y\rangle)=a\,\sigma_0(b)\,\sigma_0(\langle w,y\rangle)$ for $b\in\OT$.

\begin{proposition}\label{prop:W}
Let $S$ be one of the twelve rows and $p$ a prime as in \eqref{eq:standing}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:W-a} For all digits $-1\le d\le p-1$ the series $P_d(\theta)\,\xi_0$ and
  $Q_d(\theta)(t\,\xi_0)$ converge in $\Esh$ and in $\Efl$.
\item\label{it:W-b} $\langle\wsh,\sigma_0^*y_j\rangle=p^j\,y_j$ and
  $\langle\wfl,\sigma_0^*y_j\rangle=p^j\,y_j$ for $0\le j<m$.
\item\label{it:W-c} $\langle\wfl,\sigma_0^*y_m\rangle=p^m\,y_m+\pj m\,y_0$.
\item\label{it:W-d} $\langle\wsh,\sigma_0^*\ysh\rangle=\mu\,\ysh+\lambda\,y_0$.
\end{enumerate}
\end{proposition}

By Lemma~\ref{lem:solutions}, the items \ref{it:W-b}--\ref{it:W-d} give the pairings of $\wsh$ and $\wfl$
with a basis of the solutions of $\Esh$ and of $\Efl$. The proof occupies the rest of the section. We prove
\ref{it:W-a} in Section~\ref{el:ss-conv}, compute the pairings term by term in
Section~\ref{el:ss-termwise}, study the resulting family $W_\varepsilon$ in Section~\ref{el:ss-family}, and
finish the proof in Section~\ref{el:ss-end}.

\subsection{Convergence}\label{el:ss-conv}

\begin{lemma}\label{el:lattice}
$\norm{\theta w}\le\norm w$ for all $w\in\mathcal E$. In particular $\norm{\theta^k\xi_0}\le1$ and
$\norm{\theta^k(t\,\xi_0)}\le1$ for all $k\ge0$, in $\Esh$ and in $\Efl$.
\end{lemma}

\begin{proof}
The coordinates of the elements $\theta(e)$, $e\in\mathcal B$, in the basis $\mathcal B$ are $0$, $1$,
$t\,\Delta^{-1}$ or $\Delta^{-1}$, and $-\Delta^{-1}A_i$. They lie in $\Z[t,1/\Delta]\subset\OTo$, so their
norms are at most $1$. For $w=\sum_eb_e\,e$ we have $\theta w=\sum_e\theta(b_e)\,e+\sum_eb_e\,\theta(e)$, and
$\norm{\theta(b_e)}\le\norm{b_e}$ by Lemma~\ref{el:ring}\ref{el:ring-theta}. The ultrametric inequality gives
$\norm{\theta w}\le\norm w$. The last statement follows from $\norm{\xi_0}=1$ and $\norm{t\,\xi_0}\le1$.
\end{proof}

Let $K\langle n\rangle$ be the ring of power series $u=\sum_ku_kn^k$ over $K$ with $u_k\to0$, with the Gauss norm
$\sup_k|u_k|$.

\begin{lemma}\label{el:conv}
Let $u\in K\langle n\rangle$. Then $u(\theta)\,\xi_0$ and $u(\theta)(t\,\xi_0)$ converge in $\Esh$ and in $\Efl$.
\end{lemma}

\begin{proof}
By Lemma~\ref{el:lattice} the terms $u_k\,\theta^k\xi_0$ and $u_k\,\theta^k(t\xi_0)$ of the two series have
norm at most $|u_k|$, which tends to $0$; and $\mathcal E$ is complete.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:W}\ref{it:W-a}]
Let $\cP$ be the ring of power series in $n$ over $K$ that converge on $|n|<p^{\rho_p}$. By \ref{it:R1} all
$P_d$ and $Q_d$ lie in $\cP$. We have $\rho_p=(p-2)/(p-1)>0$, so the radius $p^{\rho_p}$ is larger than $1$.
Hence every $u=\sum_ku_kn^k$ in $\cP$ converges at $n=1$, which means that $u_k\to0$. So
\begin{equation}\label{eq:el-PinTate}
  P_d,\,Q_d\in\cP\subset K\langle n\rangle\qquad(-1\le d\le p-1),
\end{equation}
and \ref{it:W-a} follows from Lemma~\ref{el:conv}.
\end{proof}

\subsection{The pairings, term by term}\label{el:ss-termwise}
We say that a sequence $r_M$ in $\RR$ converges \emph{coefficientwise} to $r\in\RR$ if the degrees of the $r_M$
in $\logt$ are bounded and $[t^n(\logt)^i]\,r_M$ tends to $[t^n(\logt)^i]\,r$ in $K$ for all $n,i\ge0$. This is
the only notion of convergence in $\RR$ that we use.

\begin{lemma}\label{el:cont}
Let $\langle\cdot,y\rangle$ be a solution of $\mathcal E$. For all $n,i\ge0$ there is a constant $C_{n,i}$ such
that $\bigl|[t^n(\logt)^i]\langle w,y\rangle\bigr|\le C_{n,i}\norm w$ for all $w\in\mathcal E$. If $w_M\to w$
in $\mathcal E$, then $\langle w_M,y\rangle\to\langle w,y\rangle$ coefficientwise.
\end{lemma}

\begin{proof}
For $w=\sum_eb_e\,e$ we have
\[
  [t^n(\logt)^i]\,\langle w,y\rangle=\sum_{e\in\mathcal B}\ \sum_{k\le n}[t^k]b_e\cdot
     [t^{n-k}(\logt)^i]\,\langle e,y\rangle ,
\]
and $|[t^k]b_e|\le\norm{b_e}\le\norm w$ by Lemma~\ref{el:ring}\ref{el:ring-exp}. So the first statement holds
with $C_{n,i}=\max_{e\in\mathcal B,\,k\le n}\bigl|[t^{n-k}(\logt)^i]\,\langle e,y\rangle\bigr|$. The second
follows by applying the first to $w_M-w$, since the degree of $\langle w_M,y\rangle$ in $\logt$ is at most
the largest degree of the $\langle e,y\rangle$, $e\in\mathcal B$.
\end{proof}

\noindent\textbf{Expansion at an integer.} For $u=\sum_ku_kn^k\in K\langle n\rangle$ and $a\in\Z$ let
\begin{equation}\label{eq:el-taylor}
  u(a+\varepsilon)=\sum_{j\ge0}\Bigl(\,\sum_{k\ge j}u_k\binom kj a^{k-j}\Bigr)\varepsilon^j\in K[[\varepsilon]] .
\end{equation}
The inner series converge, since $u_k\to0$ and the numbers $\binom kja^{k-j}$ are integers; for the same
reason each coefficient of $u(a+\varepsilon)$ has absolute value at most $\sup_k|u_k|$. By the binomial formula
\eqref{eq:el-taylor} is the usual substitution if $u$ is a polynomial, and in general $u(a+\varepsilon)$ is the
limit, coefficient by coefficient, of $\sum_{k\le M}u_k(a+\varepsilon)^k$ for $M\to\infty$. We use two
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{el:tay-ring} The map $K\langle n\rangle\to K[[\varepsilon]]$, $u\mapsto u(a+\varepsilon)$, is a homomorphism
  of $K$-algebras; it sends $n$ to $a+\varepsilon$, and the constant term of $u(a+\varepsilon)$ is $u(a)$.
\item\label{el:tay-shift} The series $u^-(n)=u(n-1)=\sum_ku_k(n-1)^k$ lies in $K\langle n\rangle$, and
  $u^-(a+\varepsilon)=u(a-1+\varepsilon)$.
\end{enumerate}
Both hold for polynomials $u$. The polynomials are dense in $K\langle n\rangle$, the map $u\mapsto u^-$ and the
multiplication are continuous for the Gauss norm, each coefficient of $u(a+\varepsilon)$ depends continuously
on $u$, and each coefficient of a product in $K[[\varepsilon]]$ is a polynomial in finitely many coefficients
of the factors. So both hold for all $u$. We write $u(\varepsilon)$ for the expansion at $a=0$; this is the
series $u$ in the variable $\varepsilon$.

\medskip\noindent\textbf{Families.} In the ring $\RR[[\varepsilon]]$ the maps $\theta$, $L$ and $\sigma_0$ act on
the coefficients of the powers of $\varepsilon$. For $c\in K$ put
$t^{c\varepsilon}=\exp(c\varepsilon\logt)=\sum_i\frac{(c\logt)^i}{i!}\varepsilon^i$, a unit of $\RR[[\varepsilon]]$, and
$t^{N+c\varepsilon}=t^N\,t^{c\varepsilon}$. Then
\begin{equation}\label{eq:el-powers}
  \theta\,t^{N+c\varepsilon}=(N+c\varepsilon)\,t^{N+c\varepsilon},\qquad
  \sigma_0\bigl(t^{n+\varepsilon}\bigr)=t^{p(n+\varepsilon)} .
\end{equation}
For $z_0,z_1,\ldots\in K[[\varepsilon]]$ we have the element
$\sum_{N\ge0}z_N\,t^{N+c\varepsilon}=t^{c\varepsilon}\sum_Nz_N\,t^N$ of $\RR[[\varepsilon]]$. It is $0$ if and only
if all $z_N$ are $0$, because $t^{c\varepsilon}$ is a unit. Its coefficients are
\begin{equation}\label{eq:el-coeff}
  [t^N(\logt)^i\varepsilon^j]\,\sum_{N'\ge0}z_{N'}\,t^{N'+c\varepsilon}
    =\frac{c^i}{i!}\,[\varepsilon^{j-i}]\,z_N ,
\end{equation}
which is $0$ for $i>j$. By \eqref{eq:el-sigma} and \eqref{eq:el-coeff},
\begin{equation}\label{eq:el-sigmafam}
  \sigma_0\Bigl([\varepsilon^j]\sum_{n\ge0}z_n\,t^{n+\varepsilon}\Bigr)
    =[\varepsilon^j]\sum_{n\ge0}z_n\,t^{p(n+\varepsilon)} .
\end{equation}
By \eqref{eq:L} and \eqref{eq:el-powers}, with $z_{-1}=z_{-2}=0$,
\begin{equation}\label{eq:el-Lfam}
\begin{split}
  L\sum_{N\ge0}z_N\,t^{N+c\varepsilon}
   =\sum_{N\ge0}\bigl((N+c\varepsilon)^m&z_N-\beta(N-1+c\varepsilon)\,z_{N-1}\\
      &-c_0\,(N-1+c\varepsilon)^m\,z_{N-2}\bigr)\,t^{N+c\varepsilon} .
\end{split}
\end{equation}

\begin{lemma}\label{el:termwise}
Let $u\in K\langle n\rangle$. Let $0\le j\le m-1$ if $\mathcal E=\Esh$ and $0\le j\le m$ if $\mathcal E=\Efl$. Then
\begin{align}
  \langle u(\theta)\,\xi_0,\,y_j\rangle
    &=[\varepsilon^j]\sum_{n\ge0}u(n+\varepsilon)\,S_\varepsilon(n)\,t^{n+\varepsilon},\label{eq:el-T1}\\
  \langle u(\theta)(t\,\xi_0),\,y_j\rangle
    &=[\varepsilon^j]\sum_{n\ge1}u(n+\varepsilon)\,S_\varepsilon(n-1)\,t^{n+\varepsilon}.\label{eq:el-T2}
\end{align}
In $\Esh$ we have moreover
\begin{equation}\label{eq:el-T3}
  \langle u(\theta)\,\xi_0,\,\ysh\rangle=\sum_{n\ge0}u(n)\,\Ssh(n)\,t^n,\qquad
  \langle u(\theta)(t\,\xi_0),\,\ysh\rangle=\sum_{n\ge1}u(n)\,\Ssh(n-1)\,t^n .
\end{equation}
\end{lemma}

\begin{proof}
A solution commutes with $\theta$ and is $\OT$-linear, so $\langle\theta^k\xi_0,y\rangle=\theta^ky$ and
$\langle\theta^k(t\,\xi_0),y\rangle=\theta^k(t\,y)$ for all $k\ge0$. (For $k\ge m$ the coordinates of
$\theta^k\xi_0$ involve $\gam$; this is accounted for by the value $\langle\gam,y\rangle$ of the solution.) By
Lemma~\ref{el:cont}, applied to the partial sums of $u(\theta)\xi_0$,
\begin{equation}\label{eq:el-partial}
  [t^n(\logt)^i]\,\langle u(\theta)\,\xi_0,y_j\rangle=\sum_{k\ge0}u_k\,[t^n(\logt)^i]\,\theta^ky_j ,
\end{equation}
a convergent series in $K$. Now $y_j=[\varepsilon^j]Y_\varepsilon$, and
$\theta^kY_\varepsilon=\sum_{n\ge0}(n+\varepsilon)^k\,S_\varepsilon(n)\,t^{n+\varepsilon}$ by \eqref{eq:el-powers}. So
\eqref{eq:el-coeff} with $c=1$ gives
\[
  [t^n(\logt)^i]\,\theta^ky_j=\frac1{i!}\,[\varepsilon^{j-i}]\bigl((n+\varepsilon)^k\,S_\varepsilon(n)\bigr),
\]
which is $0$ for $i>j$. The series $\sum_ku_k(n+\varepsilon)^k$ converges to $u(n+\varepsilon)$ coefficient by
coefficient, and $[\varepsilon^{j-i}]$ of the product with the fixed series $S_\varepsilon(n)$ involves only
finitely many coefficients. Hence \eqref{eq:el-partial} becomes
\[
  [t^n(\logt)^i]\,\langle u(\theta)\,\xi_0,y_j\rangle
    =\frac1{i!}\,[\varepsilon^{j-i}]\bigl(u(n+\varepsilon)\,S_\varepsilon(n)\bigr).
\]
By \eqref{eq:el-coeff} this is the coefficient of $t^n(\logt)^i$ on the right side of \eqref{eq:el-T1}.

For \eqref{eq:el-T2} we argue in the same way with $t\,y_j=[\varepsilon^j]\,tY_\varepsilon$ and
$tY_\varepsilon=\sum_{n\ge1}S_\varepsilon(n-1)\,t^{n+\varepsilon}$. We have
$\theta^k(tY_\varepsilon)=\sum_{n\ge1}(n+\varepsilon)^k\,S_\varepsilon(n-1)\,t^{n+\varepsilon}$, so
$[t^n(\logt)^i]\langle u(\theta)(t\xi_0),y_j\rangle$ is $0$ for $n=0$ and is
$\frac1{i!}[\varepsilon^{j-i}]\bigl(u(n+\varepsilon)S_\varepsilon(n-1)\bigr)$ for $n\ge1$.

For \eqref{eq:el-T3} we have $\theta^k\ysh=\sum_{n\ge0}n^k\,\Ssh(n)\,t^n$ and
$\theta^k(t\,\ysh)=\sum_{n\ge1}n^k\,\Ssh(n-1)\,t^n$. By Lemma~\ref{el:cont}, the coefficients of $t^n$ in the two
pairings are $\sum_ku_kn^k\,\Ssh(n)=u(n)\,\Ssh(n)$ and, for $n\ge1$, $u(n)\,\Ssh(n-1)$; the coefficients of
$t^n(\logt)^i$ with $i\ge1$ vanish.
\end{proof}

\subsection{The family \texorpdfstring{$W_\varepsilon$}{W}}\label{el:ss-family}
For $n\ge0$ and $-1\le d\le p-1$ put
\begin{equation}\label{eq:el-ad}
  a_d(n)=P_d(n+\varepsilon)\,S_\varepsilon(n)+Q_d(n+\varepsilon)\,S_\varepsilon(n-1)\in K[[\varepsilon]],
\end{equation}
where $S_\varepsilon(-1)=0$, and let
\begin{equation}\label{eq:el-Wdef}
  W_\varepsilon=\sum_{d=0}^{p-1}t^d\sum_{n\ge0}a_d(n)\,t^{p(n+\varepsilon)}
    =\sum_{N\ge0}\mathsf w_N\,t^{N+p\varepsilon}\in\RR[[\varepsilon]],\qquad
  \mathsf w_{pn+d}=a_d(n)\quad(0\le d\le p-1).
\end{equation}

\begin{lemma}\label{el:pair}
$\langle\wfl,\sigma_0^*y_j\rangle=[\varepsilon^j]\,W_\varepsilon$ for $0\le j\le m$, and
$\langle\wsh,\sigma_0^*y_j\rangle=[\varepsilon^j]\,W_\varepsilon$ for $0\le j\le m-1$.
\end{lemma}

\begin{proof}
By \eqref{eq:el-PinTate}, Lemma~\ref{el:termwise} applies to $u=P_d$ and to $u=Q_d$. Since
$S_\varepsilon(-1)=0$, the sum in \eqref{eq:el-T2} may be extended to $n\ge0$. So
\[
  \langle P_d(\theta)\,\xi_0+Q_d(\theta)(t\,\xi_0),\,y_j\rangle
    =[\varepsilon^j]\sum_{n\ge0}a_d(n)\,t^{n+\varepsilon}
\]
for $0\le d\le p-1$, in $\Efl$ for $0\le j\le m$ and in $\Esh$ for $0\le j\le m-1$. By
\eqref{eq:el-pairing} and \eqref{eq:el-sigmafam},
\[
  \langle\wfl,\sigma_0^*y_j\rangle
   =\sum_{d=0}^{p-1}t^d\,\sigma_0\Bigl([\varepsilon^j]\sum_{n\ge0}a_d(n)\,t^{n+\varepsilon}\Bigr)
   =[\varepsilon^j]\,W_\varepsilon\qquad(0\le j\le m).
\]
For $\wsh$ there is the additional term $\varpi_0(t)\,\sigma_0(\langle\gam,y_j\rangle)$, which is $0$ for
$0\le j\le m-1$ by \eqref{eq:el-gam}.
\end{proof}

\begin{lemma}\label{el:LW}
In $\RR[[\varepsilon]]$,
\begin{equation}\label{eq:el-Weps}
  L\,W_\varepsilon=(p\varepsilon)^m\bigl(P_0(\varepsilon)\,t^{p\varepsilon}
     +c_0\,P_{-1}(\varepsilon)\,t^{1+p\varepsilon}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We first derive recurrences for the $a_d(n)$, and then read them as a recurrence for the $\mathsf w_N$. Put
\[
  X(n)=\bigl(S_\varepsilon(n),\,S_\varepsilon(n-1)\bigr)^{T}\quad(n\ge0),\qquad X(0)=(1,0)^T .
\]
For an integer $n\ge1$ the element $n+\varepsilon$ is a unit of $K[[\varepsilon]]$, and \eqref{eq:family} at
$n-1$ says that
\begin{equation}\label{eq:el-X}
  X(n)=\MM{n+\varepsilon}\,X(n-1)\qquad(n\ge1).
\end{equation}
Let $V(n+\varepsilon)$ be the matrix of the expansions at $n$ of the entries of $V$. By \eqref{eq:el-ad} at
$d=0$ and $d=-1$,
\begin{equation}\label{eq:el-Z}
  \bigl(a_0(n),\,a_{-1}(n)\bigr)^T=V(n+\varepsilon)\,X(n)\qquad(n\ge0).
\end{equation}

\emph{Step 1: the digits inside a block.} Let $n\ge0$ and $1\le d\le p-1$. The relation \eqref{eq:digit} for
$P_d$, and the same relation for $Q_d$, are identities in $\cP$. (This is how $P_d$ and $Q_d$ are
obtained from $V$, by \ref{it:R1}.) We expand them at $n$, that is, we apply the homomorphism of
property~\ref{el:tay-ring} above with $a=n$. No pole is involved. We multiply the relation for $P_d$ by $S_\varepsilon(n)$ and that for $Q_d$ by
$S_\varepsilon(n-1)$, and add. This gives
\begin{equation}\label{eq:el-block}
  (pn+d+p\varepsilon)^m\,a_d(n)=\beta(pn+d-1+p\varepsilon)\,a_{d-1}(n)
     +c_0\,(pn+d-1+p\varepsilon)^m\,a_{d-2}(n).
\end{equation}
Since $pn+d\ne0$, the element $pn+d+p\varepsilon$ is a unit of $K[[\varepsilon]]$, and \eqref{eq:el-block} says that
\begin{equation}\label{eq:el-blockM}
  \bigl(a_d(n),\,a_{d-1}(n)\bigr)^T=\MM{pn+d+p\varepsilon}\,\bigl(a_{d-1}(n),\,a_{d-2}(n)\bigr)^T
  \qquad(n\ge0,\ 1\le d\le p-1).
\end{equation}

\emph{Step 2: the boundary between two blocks.} The entries of $J^m\MM J$ are polynomials in $J$. We multiply
\eqref{eq:H} by $n^m\prod_{i=0}^{p-1}(pn-i)^m$ and obtain an identity between matrices with entries in $\cP$,
because an identity of meromorphic functions on the disc both of whose sides are analytic is an identity of
power series. (The only pole of the two sides of \eqref{eq:H} in the disc $|n|<p^{\rho_p}$ is at $n=0$: for
$1\le i\le p-1$ the zero $i/p$ of $pn-i$ has absolute value $p>p^{\rho_p}$.) Here the entries of
$V(n-1)$ are the series $u^-$ of property~\ref{el:tay-shift}: for $u\in\cP$ the function
$n\mapsto u(n-1)$ is analytic on the same disc, because $|1|<p^{\rho_p}$, and its power series is the
rearrangement $u^-$, which converges there; so $\cP$ is stable under $u\mapsto u^-$. Let $n\ge1$ be an
integer. We expand the identity at $n$ by property~\ref{el:tay-ring}, using property~\ref{el:tay-shift} for the
entries of $V(n-1)$. The
elements $n+\varepsilon$ and $pn-i+p\varepsilon$ with $0\le i\le p-1$ are units of $K[[\varepsilon]]$, since $n\ne0$ and
$pn-i\ge1$. So we may divide by $(n+\varepsilon)^m\prod_{i=0}^{p-1}(pn-i+p\varepsilon)^m$, and we get
\begin{equation}\label{eq:el-Heps}
  V(n+\varepsilon)\,\MM{n+\varepsilon}=\MM{pn+p\varepsilon}\,\MM{pn-1+p\varepsilon}\cdots
     \MM{pn-p+1+p\varepsilon}\,V(n-1+\varepsilon)\qquad(n\ge1)
\end{equation}
as an identity of matrices over $K[[\varepsilon]]$. We apply both sides to $X(n-1)$. By \eqref{eq:el-X} and
\eqref{eq:el-Z},
\[
  \bigl(a_0(n),\,a_{-1}(n)\bigr)^T=\MM{pn+p\varepsilon}\Bigl[\MM{pn-1+p\varepsilon}\cdots\MM{pn-p+1+p\varepsilon}\,
     \bigl(a_0(n-1),\,a_{-1}(n-1)\bigr)^T\Bigr].
\]
The indices $pn-p+1,\dots,pn-1$ are the numbers $p(n-1)+d$ with $d=1,\dots,p-1$. So, using
\eqref{eq:el-blockM} at $n-1$ for $d=1,\dots,p-1$ in turn, we see that the vector in square brackets is
$\bigl(a_{p-1}(n-1),\,a_{p-2}(n-1)\bigr)^T$. We read off the two rows of $\MM{pn+p\varepsilon}$: for $n\ge1$,
\begin{gather}
  (pn+p\varepsilon)^m\,a_0(n)=\beta(pn-1+p\varepsilon)\,a_{p-1}(n-1)
     +c_0\,(pn-1+p\varepsilon)^m\,a_{p-2}(n-1),\label{eq:el-bd0}\\
  a_{-1}(n)=a_{p-1}(n-1).\label{eq:el-bd1}
\end{gather}
The second line says that in the family the digit $-1$ at $n$ is the digit $p-1$ at $n-1$.

\emph{Step 3: the recurrence for $\mathsf w_N$.} We claim that
\begin{equation}\label{eq:el-wrec}
  (N+p\varepsilon)^m\,\mathsf w_N=\beta(N-1+p\varepsilon)\,\mathsf w_{N-1}
     +c_0\,(N-1+p\varepsilon)^m\,\mathsf w_{N-2}\qquad(N\ge2).
\end{equation}
Write $N=pn+d$ with $0\le d\le p-1$.
\begin{itemize}
\item If $2\le d\le p-1$ and $n\ge0$, then $a_{d-1}(n)=\mathsf w_{N-1}$ and $a_{d-2}(n)=\mathsf w_{N-2}$, and
  \eqref{eq:el-wrec} is \eqref{eq:el-block}.
\item If $d=1$, then $n\ge1$ because $N\ge2$. We have $a_0(n)=\mathsf w_{N-1}$, and
  $a_{-1}(n)=a_{p-1}(n-1)=\mathsf w_{pn-1}=\mathsf w_{N-2}$ by \eqref{eq:el-bd1}. So \eqref{eq:el-wrec} is
  \eqref{eq:el-block} with $d=1$.
\item If $d=0$, then $n\ge1$, $a_{p-1}(n-1)=\mathsf w_{pn-1}=\mathsf w_{N-1}$ and
  $a_{p-2}(n-1)=\mathsf w_{pn-2}=\mathsf w_{N-2}$. So \eqref{eq:el-wrec} is \eqref{eq:el-bd0}.
\end{itemize}
These cases cover all $N\ge2$. It remains to look at $N=0$ and $N=1$. As $S_\varepsilon(0)=1$ and
$S_\varepsilon(-1)=0$,
\begin{equation}\label{eq:el-w0}
  \mathsf w_0=a_0(0)=P_0(\varepsilon),\qquad a_{-1}(0)=P_{-1}(\varepsilon),
\end{equation}
and \eqref{eq:el-block} with $n=0$ and $d=1$ reads
\begin{equation}\label{eq:el-w1}
  (1+p\varepsilon)^m\,\mathsf w_1=\beta(p\varepsilon)\,\mathsf w_0+c_0\,(p\varepsilon)^m\,P_{-1}(\varepsilon).
\end{equation}
The block $n=0$, that is $0\le N\le p-1$, uses no instance of \eqref{eq:H}. The first use of \eqref{eq:H} is at $n=1$,
where the matrices $\MM{1+\varepsilon}$ and $\MM{p+p\varepsilon},\dots,\MM{1+p\varepsilon}$ have entries in
$K[[\varepsilon]]$. The matrix $\MM{1+\varepsilon}$ is not invertible over $K[[\varepsilon]]$, but we have not inverted
it.

\emph{Step 4: conclusion.} By \eqref{eq:el-Lfam} with $c=p$, the coefficient of $t^{N+p\varepsilon}$ in
$L\,W_\varepsilon$ is
\[
  (N+p\varepsilon)^m\,\mathsf w_N-\beta(N-1+p\varepsilon)\,\mathsf w_{N-1}
     -c_0\,(N-1+p\varepsilon)^m\,\mathsf w_{N-2},\qquad \mathsf w_{-1}=\mathsf w_{-2}=0 .
\]
For $N\ge2$ this is $0$ by \eqref{eq:el-wrec}. For $N=0$ it is $(p\varepsilon)^m\,P_0(\varepsilon)$ by
\eqref{eq:el-w0}. For $N=1$ it is $c_0\,(p\varepsilon)^m\,P_{-1}(\varepsilon)$ by \eqref{eq:el-w1}. This is
\eqref{eq:el-Weps}.
\end{proof}

\subsection{End of the proof of Proposition~\ref{prop:W}}\label{el:ss-end}

We compare $W_\varepsilon$ with $Y_\varepsilon$ and with a second family, which starts at $t^{1+\varepsilon}$.
Let $S^{(1)}_\varepsilon(n)\in\Q[[\varepsilon]]$, $n\ge-1$, be defined by $S^{(1)}_\varepsilon(-1)=0$,
$S^{(1)}_\varepsilon(0)=1$ and
\begin{equation}\label{eq:el-S1}
  (n+2+\varepsilon)^m\,S^{(1)}_\varepsilon(n+1)=\beta(n+1+\varepsilon)\,S^{(1)}_\varepsilon(n)
     +c_0\,(n+1+\varepsilon)^m\,S^{(1)}_\varepsilon(n-1)\qquad(n\ge0),
\end{equation}
and put $Y^{(1)}_\varepsilon=\sum_{n\ge0}S^{(1)}_\varepsilon(n)\,t^{n+1+\varepsilon}$. We apply \eqref{eq:el-Lfam}
with $c=1$, $z_0=0$ and $z_N=S^{(1)}_\varepsilon(N-1)$ for $N\ge1$. The coefficient of $t^{N+\varepsilon}$ in
$LY^{(1)}_\varepsilon$ is $0$ for $N=0$ and $(1+\varepsilon)^m$ for $N=1$. For $N\ge2$ it is $0$ by \eqref{eq:el-S1}
at $n=N-2$. So
\begin{equation}\label{eq:el-LY1}
  L\,Y^{(1)}_\varepsilon=(1+\varepsilon)^m\,t^{1+\varepsilon} .
\end{equation}
(At $\varepsilon=0$ this family is $\ysh$, because $S^{(1)}_0(n)=\Ssh(n+1)$, and \eqref{eq:el-LY1} becomes
\eqref{eq:Lysh}.)

The substitution $\varepsilon\mapsto p\varepsilon$ is a ring endomorphism of $\RR[[\varepsilon]]$ that commutes with
$\theta$ and $L$ and sends $t^{\varepsilon}$ to $t^{p\varepsilon}$. We write $Y_{p\varepsilon}$ and
$Y^{(1)}_{p\varepsilon}$ for the images of $Y_\varepsilon$ and $Y^{(1)}_\varepsilon$. So
$Y_{p\varepsilon}=\sum_{j\ge0}p^j\,y_j\,\varepsilon^j$, and by \eqref{eq:LY} and \eqref{eq:el-LY1}
\begin{equation}\label{eq:el-LYp}
  L\,Y_{p\varepsilon}=(p\varepsilon)^m\,t^{p\varepsilon},\qquad
  L\,Y^{(1)}_{p\varepsilon}=(1+p\varepsilon)^m\,t^{1+p\varepsilon} .
\end{equation}

\begin{lemma}\label{el:exact}
In $\RR[[\varepsilon]]$,
\begin{equation}\label{eq:el-exact}
  W_\varepsilon=P_0(\varepsilon)\,Y_{p\varepsilon}
    +c_0\,\frac{(p\varepsilon)^m}{(1+p\varepsilon)^m}\,P_{-1}(\varepsilon)\,Y^{(1)}_{p\varepsilon} .
\end{equation}
\end{lemma}

\begin{proof}
Let $Z$ be the left side minus the right side. It has the form
$Z=\sum_{N\ge0}z_N\,t^{N+p\varepsilon}$ with $z_N\in K[[\varepsilon]]$. The operator $L$ commutes with
multiplication by elements of $K[[\varepsilon]]$, so $LZ=0$ by \eqref{eq:el-Weps} and \eqref{eq:el-LYp}. By
\eqref{eq:el-Lfam} with $c=p$ this means that
\[
  (N+p\varepsilon)^m\,z_N=\beta(N-1+p\varepsilon)\,z_{N-1}+c_0\,(N-1+p\varepsilon)^m\,z_{N-2}\qquad(N\ge0),
\]
where $z_{-1}=z_{-2}=0$. For $N=0$ we get $(p\varepsilon)^m\,z_0=0$, and $z_0=0$ because $K[[\varepsilon]]$ is an
integral domain. For $N\ge1$ the element $N+p\varepsilon$ is a unit of $K[[\varepsilon]]$, and $z_N=0$ follows by
induction on $N$. So $Z=0$. (The first two coefficients can also be checked directly: $z_0=\mathsf
w_0-P_0(\varepsilon)=0$ by \eqref{eq:el-w0}, and $z_1=0$ is \eqref{eq:el-w1}, because
$S_{p\varepsilon}(1)=\beta(p\varepsilon)/(1+p\varepsilon)^m$.)
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:W}\ref{it:W-b} and \ref{it:W-c}]
By Proposition~\ref{prop:P0}\ref{it:P0-div} the series $P_{-1}(\varepsilon)$ is divisible by $\varepsilon^m$. (Here
$P_{-1}(0)=0$ is enough, which is part of $V(0)=\diag(1,\kappa)$ in \ref{it:R1}.) So the second term on the
right side of \eqref{eq:el-exact} is divisible by $\varepsilon^{m+1}$, and
\[
  W_\varepsilon\equiv P_0(\varepsilon)\,Y_{p\varepsilon}
   =\Bigl(\sum_{i\ge0}\pj i\,\varepsilon^i\Bigr)\Bigl(\sum_{i\ge0}p^i\,y_i\,\varepsilon^i\Bigr)
   \pmod{\varepsilon^{m+1}} .
\]
Hence
\begin{equation}\label{eq:el-Wj}
  [\varepsilon^j]\,W_\varepsilon=\sum_{i=0}^{j}\pj{j-i}\,p^i\,y_i\qquad(0\le j\le m).
\end{equation}
By Proposition~\ref{prop:P0}\ref{it:P0-one}, $\pj0=1$ and $\pj1=\pj2=0$. If $0\le j<m$, then $j\le2$ because
$m\le3$, so only the term $i=j$ in \eqref{eq:el-Wj} is left, and $[\varepsilon^j]\,W_\varepsilon=p^j\,y_j$. If
$j=m$, the terms with $1\le i\le m-1$ have the factor $\pj{m-i}$ with $1\le m-i\le2$ and vanish, so
\[
  [\varepsilon^m]\,W_\varepsilon=p^m\,y_m+\pj m\,y_0 .
\]
Together with Lemma~\ref{el:pair} this is \ref{it:W-b}, for $\wsh$ and for $\wfl$, and \ref{it:W-c}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:W}\ref{it:W-d}]
By \eqref{eq:el-gam} we have $\langle\gam,\ysh\rangle=1$ in $\Esh$, so
$\langle\varpi_0(t)\otimes\gam,\sigma_0^*\ysh\rangle=\varpi_0(t)$. By \eqref{eq:el-PinTate}, \eqref{eq:el-T3}
applies to $u=P_d$ and $u=Q_d$. With \eqref{eq:el-pairing} and \eqref{eq:el-sigma} we obtain
\[
  \langle\wsh,\sigma_0^*\ysh\rangle=\varpi_0(t)
    +\sum_{d=0}^{p-1}\Bigl(P_d(0)\,\Ssh(0)\,t^d
    +\sum_{n\ge1}\bigl(P_d(n)\,\Ssh(n)+Q_d(n)\,\Ssh(n-1)\bigr)\,t^{pn+d}\Bigr).
\]
The terms with $n=0$ vanish because $\Ssh(0)=0$. For $n\ge1$ and $0\le d\le p-1$ the coefficient of $t^{pn+d}$ is
$\mu\,\Ssh(pn+d)+\lambda\,S(pn+d)$ by \eqref{eq:second}. The numbers $pn+d$ with $n\ge1$ and $0\le d\le p-1$ are
the integers $N\ge p$, and $\varpi_0(t)$ is the sum of the terms $\bigl(\mu\,\Ssh(N)+\lambda\,S(N)\bigr)t^N$ with
$0\le N\le p-1$. Therefore
\[
  \langle\wsh,\sigma_0^*\ysh\rangle=\sum_{N\ge0}\bigl(\mu\,\Ssh(N)+\lambda\,S(N)\bigr)\,t^N
   =\mu\,\ysh+\lambda\,y_0 . \qedhere
\]
\end{proof}

This completes the proof of Proposition~\ref{prop:W}.

\begin{remark}\label{el:inputs}
The identity \eqref{eq:el-exact} holds to all orders in $\varepsilon$, and \eqref{eq:el-Wj} uses only
$P_{-1}(0)=0$. Without Proposition~\ref{prop:P0}\ref{it:P0-one} one still has
$\langle w,\sigma_0^*y_j\rangle=\sum_{i\le j}\pj{j-i}\,p^i\,y_i$ for $w=\wsh$, $j\le m-1$ and for
$w=\wfl$, $j\le m$; that item serves only to remove $\pj1$ and $\pj2$. The proof of
Proposition~\ref{prop:W}\ref{it:W-a} uses only that the coefficients of the $P_d$ and $Q_d$ tend to $0$. The
proof of parts \ref{it:W-b} and \ref{it:W-c} of that proposition uses \ref{it:R1}, \ref{it:R4} and
Proposition~\ref{prop:P0}, and the proof of its part \ref{it:W-d} uses \ref{it:R1} and \ref{it:R5}.
\end{remark}

%% file: sec6-lift.tex
\section{The domain \texorpdfstring{$\Omega$}{Omega} and the change of lift}\label{sec:lift}

The elements $\wsh$ and $\wfl$ of Section~\ref{sec:element} belong to the lift $t\mapsto t^p$ of
Frobenius. In the canonical coordinate we want the lift $q\mapsto q^p$, which on the $x$-line is given
by the element $\varphi$ of Proposition~\ref{prop:lift}. In this section we pass from the first lift to
the second one by a logarithmic Taylor formula. The result is that two explicit power series in $q$ are
expansions of $p$-adic analytic functions (Proposition~\ref{prop:A}).

Throughout the section $S$ is one of the twelve rows, $u$ is the Zagier row attached to it, with
parameters $(a,b,c)$, $\pi$ is the map \eqref{eq:pi}, $p$ is as in \eqref{eq:standing} and $K=\Qp$. We
fix a polynomial $g_\varphi$ and an element $\varphi\in B_\varphi$ as in Proposition~\ref{prop:lift}.

\subsection{Completed rings of rational functions}\label{li:ss-rings}
All rings are commutative. We call a ring $C$ \emph{$p$-adically complete} if the map
$C\to\varprojlim_kC/p^kC$ is bijective; so $\bigcap_kp^kC=0$ is part of the definition. For instance,
$\Zp[[x]]$ and every ring in which $p=0$ are $p$-adically complete. A ring homomorphism $C\to C'$ maps
$p^kC$ into $p^kC'$ and is therefore continuous for the $p$-adic topologies.

\begin{lemma}\label{li:complete}
Let $P\in\Zp[x]$ be a polynomial whose reduction $\red P\in\Fp[x]$ is not zero. Let
$B=\Zp[x,1/P]\subset\Qp(x)$ and let $\hat B=\varprojlim_kB/p^kB$ be its $p$-adic completion.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{li:c-ring} $\hat B$ is $p$-torsion free and $p$-adically complete, and
  $B/p^kB\to\hat B/p^k\hat B$ is an isomorphism for every $k\ge1$. In particular
  $\hat B/p\hat B=\Fp[x,1/\red P]$, which is a subring of the field $\Fp(x)$.
\item\label{li:c-unit} An element of $\hat B$ whose reduction modulo $p$ is a unit of
  $\Fp[x,1/\red P]$ is a unit of $\hat B$.
\item\label{li:c-hom} Let $C$ be a $p$-adically complete $\Zp$-algebra and let $z\in C$ be an element
  such that $P(z)$ is a unit of $C$. Then there is exactly one homomorphism of $\Zp$-algebras
  $\hat B\to C$ with $x\mapsto z$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{li:c-ring} The ring $B$ is a subring of $\Qp(x)$, so $p$ is not a zero divisor in $B$. Write an
element $a$ of $\hat B$ as a compatible sequence $(a_k)_{k\ge1}$ with $a_k\in B/p^kB$. We show first
that $p^k\hat B$ is the kernel of $\hat B\to B/p^kB$. Let $a_k=0$. For $j\ge1$ a representative of
$a_{k+j}$ in $B$ is of the form $p^kb_j$, and the class of $b_j$ in $B/p^jB$ depends only on $a_{k+j}$,
because $p$ is not a zero divisor in $B$. So $b=(b_j)_{j\ge1}$ is an element of $\hat B$. We have
$b_{k+j}\equiv b_j$ modulo $p^j$, hence $p^kb_{k+j}\equiv p^kb_j$ modulo $p^{k+j}$, and so $p^kb=a$. The
other inclusion is immediate, and $\hat B\to B/p^kB$ is surjective because $B\to B/p^kB$ is. This gives the isomorphisms
$B/p^kB\cong\hat B/p^k\hat B$. It follows that $\hat B=\varprojlim_k\hat B/p^k\hat B$, that is,
$\hat B$ is $p$-adically complete. If $pa=0$ and $\tilde a_{k+1}\in B$ represents $a_{k+1}$, then
$p\,\tilde a_{k+1}\in p^{k+1}B$, so $\tilde a_{k+1}\in p^kB$ and $a_k=0$; as $k$ is arbitrary, $a=0$.
Finally, $B/pB$ is the localization of $\Zp[x]/p=\Fp[x]$ at the powers of $\red P\ne0$.

\ref{li:c-unit} If the reduction of $a$ is a unit, there are $b,d\in\hat B$ with $ab=1-pd$. The series
$\sum_{k\ge0}p^kd^k$ converges in $\hat B$ and is inverse to $1-pd$. So $a$ is a unit.

\ref{li:c-hom} The homomorphism $\Zp[x]\to C$ with $x\mapsto z$ extends to $B$, because $P(z)$ is a unit.
Modulo $p^k$ it gives $\hat B/p^k\hat B=B/p^kB\to C/p^kC$, and the limit over $k$ is a homomorphism
$\hat B\to C$ with $x\mapsto z$. Two such homomorphisms agree on the image of $B$. Since every element of
$\hat B$ is congruent modulo $p^k\hat B$ to an element of that image, they agree modulo $p^kC$ for every
$k$, hence they are equal.
\end{proof}

The lemma applies to $\Zp[x,1/g_\varphi]$, with $\hat B=B_\varphi$, because $g_\varphi(0)\in\Zp^\times$. In
the variable $t$ it applies to $\Zp[t,1/\Delta(t)]$, with $\hat B=\OTo$ (Definition~\ref{def:T}), because
$\Delta(0)=1$.

\subsection{The ring of functions on \texorpdfstring{$\Omega$}{Omega}}\label{li:ss-Omega}

\begin{definition}\label{def:Omega}
Let $F$ be the Hasse polynomial of $S$ (Definition~\ref{def:hasse}). Put
\[
  H(x)=F(x)\quad(m=2),\qquad
  H(x)=\sum_{n=0}^{p-1}S(n)\,(-x)^n\,\Delta_u(x)^{p-1-n}\quad(m=3),
\]
so that $H(x)=\Delta_u(x)^{p-1}F(\pi(x))$ if $m=3$, and
\[
  G(x)=g_\varphi(x)\,\Delta_u(x)\,H(x)\quad(m=2),\qquad
  G(x)=g_\varphi(x)\,\Delta_u(x)\,H(x)\,(1-cx^2)\quad(m=3).
\]
Then $G\in\Zp[x]$ and $G(0)\in\Zp^\times$. Let $\OOo$ be the $p$-adic completion of $\Zp[x,1/G]$, let
$\OO=\OOo[1/p]$, and for $a\in\OO$ let
\[
  \norm a=\inf\{\,p^{-k}: k\in\Z,\ a\in p^k\,\OOo\,\}.
\]
We write $\cZ$ for the set of zeros of $\red G$ in $\Fpbar$. It is finite, and $0\notin\cZ$.
\end{definition}

Here $\Delta_u(0)=1$ and $H(0)=S(0)=1$ (for $m=3$ only the term $n=0$ contributes at $x=0$), so
$G(0)=g_\varphi(0)$, which is a unit by Proposition~\ref{prop:lift}. In particular $\red G\ne0$, and
Lemma~\ref{li:complete} applies to $P=G$.

Since $\OOo$ is $p$-torsion free and $\bigcap_kp^k\OOo=0$, every non-zero $a\in\OO$ is $p^ka'$ with a
unique $k\in\Z$ and a unique $a'\in\OOo\setminus p\,\OOo$, and then $\norm a=p^{-k}$. So
$\OOo=\{a\in\OO:\norm a\le1\}$, and $\norm{a+b}\le\max(\norm a,\norm b)$,
$\norm{ab}\le\norm a\,\norm b$ for $a,b\in\OO$. As $\OOo$ is $p$-adically complete, a series
$\sum_ka_k$ in $\OO$ with $\norm{a_k}\to0$ converges, and a double series $\sum_{i,j}a_{ij}$ with
$\norm{a_{ij}}\to0$ for $i+j\to\infty$ can be summed in any order. The same holds for $\OT$ and $\OTo$,
with $t$ and $\Delta(t)$ in place of $x$ and $G(x)$.

\begin{remark}\label{li:points}
The following description of $\Omega$ is not used in any proof. Let
\[
  \Omega=\{x\in\Cp:|x|\le1,\ |G(x)|=1\}.
\]
For $x\in\Cp$ with $|x|\le1$ one has $|G(x)|=1$ if and only if $\red G(\red x)\ne0$. So $\Omega$ is the
closed unit disc minus the open residue discs of the points of $\cZ$, and it contains the disc $|x|<1$.
Since $\Zp[x,1/G]=\Zp[x,y]/(yG(x)-1)$, the ring $\OO$ is $K\langle x,y\rangle/(yG(x)-1)$, the ring of
rigid analytic functions over $K$ on $\Omega$ \cite[\S7.2.3]{BGR}.
The norm of Definition~\ref{def:Omega} is the sup norm on $\Omega$: for $a\in\OOo\setminus p\,\OOo$ the
reduction $\red a\in\Fp[x,1/\red G]$ is not zero, so $\red a(\red x_0)\ne0$ for some
$\red x_0\in\Fpbar\setminus\cZ$, and $|a(x_0)|=1$ for every $x_0\in\Omega$ with reduction $\red x_0$.
\end{remark}

\begin{proposition}\label{prop:Omega}
With the notation of Definition~\ref{def:Omega}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:Om-ring} The ring $\OOo$ is $p$-torsion free, $p$-adically separated and complete, and
  $\OOo/p\,\OOo=\Fp[x,1/\red G]$, an integral domain.
\item\label{it:Om-tay} Expansion at $x=0$ is an injective ring homomorphism $\Tay\colon\OO\to K[[x]]$ with
  $\Tay(\OOo)\subset\Zp[[x]]$, and $\norm a$ is the Gauss norm of $\Tay(a)$ for every $a\in\OO$. By
  Corollary~\ref{cor:integral}\ref{it:int-Z} the same number is the Gauss norm of the expansion of $a$
  in $t$, in $q$ and in $\qm$.
\item\label{it:Om-div} Let $k\ge0$. If $a\in\OOo$ and $\Tay(a)\in x^kK[[x]]$, then $a\in x^k\,\OOo$.
\item\label{it:Om-units} $\pi(x)\in\OOo$, and $g_\varphi(x)$, $\Delta_u(x)$, $H(x)$, $\Delta(\pi(x))$,
  $F(\pi(x))$ and, if $m=3$, $1-cx^2$ are units of $\OOo$. For $m=3$,
  \begin{equation}\label{li:eq-square}
    \Delta_v(\pi(x))=s^2,\qquad s=\frac{1-cx^2}{\Delta_u(x)} .
  \end{equation}
\item\label{it:Om-phi} There is a unique homomorphism $B_\varphi\to\OOo$ of $\Zp$-algebras with
  $x\mapsto x$; it is compatible with the expansions at $0$, and we write $\varphi\in\OOo$ also for the
  image of $\varphi$. Then $\varphi-x^p\in p\,\OOo$, and $G(\varphi)$ is a unit of $\OOo$. So there is a
  unique continuous ring endomorphism $\varphi^*$ of $\OOo$ with $x\mapsto\varphi$. For all $a\in\OOo$,
  \[
    \varphi^*a\equiv a^p\pmod{p\,\OOo},\qquad \Tay(\varphi^*a)=\Tay(a)\bigl(\Tay(\varphi)\bigr).
  \]
\item\label{it:Om-ev} Let $\tau\in\OOo$ be such that $\Delta(\tau)$ is a unit of $\OOo$. Then there is a
  unique continuous homomorphism of $\Zp$-algebras $\ev_\tau\colon\OTo\to\OOo$ with $t\mapsto\tau$. If
  $\Tay(\tau)\in x\,\Zp[[x]]$, then
  \[
    \Tay(\ev_\tau b)=\Tay_T(b)\bigl(\Tay(\tau)\bigr)\qquad(b\in\OTo),
  \]
  where $\Tay_T\colon\OTo\to\Zp[[t]]$ is the expansion at $t=0$ (Section~\ref{sec:element}). All this applies to $\tau=\pi(x)$, to
  $\tau=\pi(x)^p$ and to $\tau=\pi(\varphi)$, where $\pi(\varphi)=\varphi$ if $m=2$ and
  $\pi(\varphi)=-\varphi/\Delta_u(\varphi)$ if $m=3$, $\Delta_u(\varphi)$ being a unit of $\OOo$.
\end{enumerate}
\end{proposition}

We say that a series $a\in K[[q]]$ \emph{lies in $\OO$} if $a$, read in $K[[x]]=K[[q]]$
(Corollary~\ref{cor:integral}\ref{it:int-Z}), is in the image of $\Tay$. We extend $\varphi^*$ and
$\ev_\tau$ to $K$-linear ring homomorphisms $\OO\to\OO$ and $\OT\to\OO$. Since $\ev_\tau$ maps $\OTo$ into
$\OOo$, $\norm{\ev_\tau(b)}\le\norm b$ for $b\in\OT$.

\begin{proof}
\ref{it:Om-ring} This is Lemma~\ref{li:complete}\ref{li:c-ring} for $P=G$; a subring of a field is an
integral domain.

\ref{it:Om-tay} The ring $\Zp[[x]]$ is $p$-adically complete, and $G(x)$ is a unit in it because
$G(0)\in\Zp^\times$. So Lemma~\ref{li:complete}\ref{li:c-hom} gives a unique homomorphism
$\Tay\colon\OOo\to\Zp[[x]]$ of $\Zp$-algebras with $x\mapsto x$. On $\Zp[x,1/G]$ it is the expansion of a
rational function at $0$. It extends to $\Tay\colon\OO\to\Zp[[x]][1/p]\subset K[[x]]$.

Let $a\in\OOo\setminus p\,\OOo$. Its reduction $\red a\in\Fp[x,1/\red G]\subset\Fp(x)$ is not zero. The
reduction of $\Tay(a)$ modulo $p$ is the expansion of $\red a$ in $\Fp[[x]]$: the two maps
$\OOo\to\Fp[[x]]$ so described are homomorphisms of $\Zp$-algebras with $x\mapsto x$, and they are equal
by the uniqueness in Lemma~\ref{li:complete}\ref{li:c-hom}. The expansion of a non-zero element of
$\Fp[x,1/\red G]$ is not zero, because this element is $n(x)/\red G(x)^k$ with a non-zero polynomial $n$,
and $\red G$ is a unit of $\Fp[[x]]$. So $\Tay(a)$ is in $\Zp[[x]]$ and not in $p\,\Zp[[x]]$, that is, its
Gauss norm is $1$. A general non-zero element of $\OO$ is $p^ka$ with $a$ as above; the Gauss norm of its
expansion is $p^{-k}$, which is also its norm in $\OO$. In particular its expansion is not zero, and
$\Tay$ is injective. The last statement is Corollary~\ref{cor:integral}\ref{it:int-Z}.

\ref{it:Om-div} Let $B=\Zp[x,1/G]$. An element $b=n(x)/G(x)^l$ of $B$, with $n\in\Zp[x]$, has the value
$b(0)=n(0)/G(0)^l\in\Zp$ at $0$, and the polynomial $n-b(0)\,G^l\in\Zp[x]$ vanishes at $0$. Hence
$b-b(0)\in xB$. Now let $a\in\OOo$. By Lemma~\ref{li:complete}\ref{li:c-ring} we can write
$a=\sum_{i\ge0}p^ib_i$ with (images of) elements $b_i\in B$, and $b_i=b_i(0)+x\,d_i$ with $d_i\in B$. With
$a_0=\sum_ip^ib_i(0)\in\Zp$ and $d=\sum_ip^id_i\in\OOo$ we get
\[
  a=a_0+x\,d .
\]
Applying $\Tay$ we see that $a_0$ is the constant term of $\Tay(a)$. We prove \ref{it:Om-div} by induction
on $k$. For $k=0$ there is nothing to show. If $k\ge1$ and $\Tay(a)\in x^kK[[x]]$, then $a_0=0$, so $a=xd$
and $\Tay(d)=x^{-1}\Tay(a)\in x^{k-1}K[[x]]$. By induction $d\in x^{k-1}\OOo$, so $a\in x^k\OOo$.

\ref{it:Om-units} The polynomial $G$ is a unit of $\OOo$, and $g_\varphi$, $\Delta_u$, $H$ and, if $m=3$,
$1-cx^2$ divide $G$ in $\Zp[x]$; so they are units. Hence $\pi(x)\in\OOo$. For $m=2$ we have $\pi(x)=x$,
$\Delta(\pi(x))=\Delta_u(x)$ and $F(\pi(x))=H(x)$, which are units. Let $m=3$. Then
$F(\pi(x))=\Delta_u(x)^{1-p}H(x)$ is a unit. With the parameters $(a,b,c)$ of $u$, the partner $v$ has
$\ell_v=2a$ and $c_{0,v}=4c-a^2$, so
\[
  \Delta_v(t)=1-2at-(4c-a^2)\,t^2=(1-at)^2-4c\,t^2 .
\]
For $t=\pi(x)=-x/\Delta_u(x)$ we have $1-at=(\Delta_u(x)+ax)/\Delta_u(x)=(1+cx^2)/\Delta_u(x)$, hence
\[
  \Delta_v(\pi(x))=\frac{(1+cx^2)^2-4cx^2}{\Delta_u(x)^2}=\frac{(1-cx^2)^2}{\Delta_u(x)^2}=s^2 ,
\]
and $s$ is a unit of $\OOo$. So $\Delta(\pi(x))=\Delta_v(\pi(x))$ is a unit.

\ref{it:Om-phi} Since $g_\varphi(x)$ is a unit of $\OOo$, Lemma~\ref{li:complete}\ref{li:c-hom}, applied
to $P=g_\varphi$ and $C=\OOo$, gives the homomorphism $B_\varphi\to\OOo$. Its composition with
$\Tay\colon\OOo\to\Zp[[x]]$ is the expansion map of $B_\varphi$, by the uniqueness in the same lemma. By
Proposition~\ref{prop:lift}\ref{it:lift-i}, $\varphi-x^p\in p\,\OOo$. The polynomial $G$ has coefficients
in $\Zp$, and $z^p\equiv z$ modulo $p$ for $z\in\Zp$; hence
\[
  G(\varphi)\equiv G(x^p)\equiv G(x)^p\pmod{p\,\OOo}.
\]
As $G(x)$ is a unit of $\OOo$, $G(\varphi)$ is a unit by Lemma~\ref{li:complete}\ref{li:c-unit}. So
Lemma~\ref{li:complete}\ref{li:c-hom}, with $P=G$, $C=\OOo$ and $z=\varphi$, gives $\varphi^*$. The two maps
$\OOo\to\OOo/p\,\OOo$ that send $a$ to the class of $\varphi^*a$ and to the class of $a^p$ are
homomorphisms of $\Zp$-algebras, and both send $x$ to the class of $x^p$; so they are equal by the
uniqueness in Lemma~\ref{li:complete}\ref{li:c-hom}. By Proposition~\ref{prop:lift}\ref{it:lift-ii},
$\Tay(\varphi)\in x^p\,\Zp[[x]]$, so the substitution $x\mapsto\Tay(\varphi)$ is a homomorphism
$\Zp[[x]]\to\Zp[[x]]$ of $\Zp$-algebras. The two maps $a\mapsto\Tay(\varphi^*a)$ and
$a\mapsto\Tay(a)(\Tay(\varphi))$ from $\OOo$ to $\Zp[[x]]$ are homomorphisms of $\Zp$-algebras with
$x\mapsto\Tay(\varphi)$, and again they are equal.

\ref{it:Om-ev} The existence and uniqueness of $\ev_\tau$ are Lemma~\ref{li:complete}\ref{li:c-hom} for
$P=\Delta$ (in the variable $t$), $C=\OOo$ and $z=\tau$. If $\Tay(\tau)\in x\,\Zp[[x]]$, then
$b\mapsto\Tay(\ev_\tau b)$ and $b\mapsto\Tay_T(b)(\Tay(\tau))$ are homomorphisms of $\Zp$-algebras
$\OTo\to\Zp[[x]]$ with $t\mapsto\Tay(\tau)$. They are equal by the uniqueness in the same lemma.

It remains to check the hypotheses for the three elements $\tau$. By \ref{it:Om-units},
$\Delta(\pi(x))$ is a unit. Since $\Delta$ has integer coefficients,
\[
  \Delta(\pi(x)^p)\equiv\Delta(\pi(x))^p\pmod{p\,\OOo},
\]
so $\Delta(\pi(x)^p)$ is a unit by Lemma~\ref{li:complete}\ref{li:c-unit}. Let $\tau=\pi(\varphi)$. For
$m=2$ we have $\tau=\varphi\equiv x^p=\pi(x)^p$ modulo $p\,\OOo$. For $m=3$,
\begin{equation}\label{li:eq-Delphi}
  \Delta_u(\varphi)\equiv\Delta_u(x^p)\equiv\Delta_u(x)^p\pmod{p\,\OOo},
\end{equation}
so $\Delta_u(\varphi)$ is a unit, $\pi(\varphi)\in\OOo$ is defined, and
$\pi(\varphi)\equiv-x^p/\Delta_u(x)^p=\pi(x)^p$ modulo $p\,\OOo$, because $p$ is odd. In both cases
$\Delta(\pi(\varphi))\equiv\Delta(\pi(x)^p)$ modulo $p\,\OOo$ is a unit, again by
Lemma~\ref{li:complete}\ref{li:c-unit}. The expansions of $\pi(x)$, $\pi(x)^p$ and $\pi(\varphi)$ lie in
$x\,\Zp[[x]]$, because those of $x$ and $\varphi$ do and $\Delta_u(0)=1$.
\end{proof}

\subsection{The two substitutions}\label{li:ss-rho}
Put
\[
  t^{(0)}=\pi(x)^p,\qquad t^{(c)}=\pi(\varphi),
\]
two elements of $\OOo$. By Proposition~\ref{prop:Omega}\ref{it:Om-ev} we have the homomorphisms
\[
  \ev_\pi=\ev_{\pi(x)},\qquad \ev_0=\ev_{t^{(0)}},\qquad \ev_c=\ev_{t^{(c)}}
\]
from $\OTo$ to $\OOo$, and from $\OT$ to $\OO$. Let $\sigma_0$ be the continuous endomorphism of $\OTo$, and
of $\OT$, with $t\mapsto t^p$ (Section~\ref{sec:element}). Then
\begin{equation}\label{li:eq-ev0}
  \ev_0=\ev_\pi\circ\sigma_0 ,
\end{equation}
because both sides are homomorphisms $\OTo\to\OOo$ with $t\mapsto\pi(x)^p$.

\begin{lemma}\label{li:rho}
There is an element $\vrho\in1+p\,\OOo$ with
\[
  t^{(c)}=\vrho\,t^{(0)}\qquad\text{and}\qquad \Tay(\vrho)\in1+x\,\Zp[[x]].
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:Omega}\ref{it:Om-phi} there is $\zeta_0\in\OOo$ with $\varphi-x^p=p\,\zeta_0$. By
Proposition~\ref{prop:lift}\ref{it:lift-ii}, $\Tay(\varphi)\in x^p(1+x\,\Zp[[x]])$, so
$\Tay(\zeta_0)=p^{-1}(\Tay(\varphi)-x^p)\in x^{p+1}K[[x]]$. By
Proposition~\ref{prop:Omega}\ref{it:Om-div} with $k=p$ there is $\zeta_1\in\OOo$ with $\zeta_0=x^p\zeta_1$.
Moreover $\Tay(\zeta_1)\in x\,K[[x]]\cap\Zp[[x]]=x\,\Zp[[x]]$. Thus
\begin{equation}\label{li:eq-rho1}
  \varphi=x^p\,\vrho_1,\qquad \vrho_1:=1+p\,\zeta_1\in1+p\,\OOo,\qquad \Tay(\vrho_1)\in1+x\,\Zp[[x]].
\end{equation}
For $m=2$ put $\vrho_2=1$. For $m=3$ put
\[
  \vrho_2=\frac{\Delta_u(x)^p}{\Delta_u(\varphi)} .
\]
By \eqref{li:eq-Delphi}, $\Delta_u(\varphi)$ is a unit of $\OOo$ and
$\vrho_2-1=\bigl(\Delta_u(x)^p-\Delta_u(\varphi)\bigr)/\Delta_u(\varphi)\in p\,\OOo$. The expansions of
$\Delta_u(x)^p$ and of $\Delta_u(\varphi)$ lie in $1+x\,\Zp[[x]]$, so $\Tay(\vrho_2)\in1+x\,\Zp[[x]]$. Let
$\vrho=\vrho_1\vrho_2$. Then $\vrho\in1+p\,\OOo$ and $\Tay(\vrho)\in1+x\,\Zp[[x]]$. For $m=2$,
$t^{(c)}=\varphi=x^p\vrho_1=\vrho\,t^{(0)}$. For $m=3$,
\[
  t^{(c)}=\frac{-\varphi}{\Delta_u(\varphi)}=\frac{-x^p\,\vrho_1}{\Delta_u(\varphi)}
  =\frac{-x^p}{\Delta_u(x)^p}\,\vrho_1\vrho_2=\Bigl(\frac{-x}{\Delta_u(x)}\Bigr)^{p}\vrho=\vrho\,t^{(0)},
\]
where we used that $p$ is odd.
\end{proof}

\begin{lemma}\label{li:log}
The series
\[
  \log\vrho=\sum_{k\ge1}\frac{(-1)^{k-1}}k\,(\vrho-1)^k,\qquad
  \delta_k:=\frac{(-\log\vrho)^k}{k!}\quad(k\ge0),\qquad \sum_{k\ge0}\delta_k
\]
have the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{li:log-conv} The first series converges in $\OO$, and $\log\vrho\in p\,\OOo$. Its expansion
  $\Tay(\log\vrho)$ is the formal logarithm of $\Tay(\vrho)\in1+x\,\Zp[[x]]$, and it lies in
  $p\,x\,\Zp[[x]]$.
\item\label{li:log-exp} $\norm{\delta_k}\le|p^k/k!|\le p^{-k(p-2)/(p-1)}$. So $\delta_k\in\OOo$,
  $\norm{\delta_k}\to0$, and $\sum_k\delta_k$ converges in $\OOo$. Its sum is $\vrho^{-1}$.
\item\label{li:log-bin} $\delta_i\,\delta_j=\binom{i+j}{i}\,\delta_{i+j}$ for $i,j\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{li:log-conv} Since $\vrho-1\in p\,\OOo$, the $k$-th term lies in $p^{\,k-\vp(k)}\,\OOo$. We have
$k-\vp(k)\ge1$ for $k\ge1$ and $k-\vp(k)\to\infty$; so the series converges and its sum lies in
$p\,\OOo$. By Proposition~\ref{prop:Omega}\ref{it:Om-tay}, $\Tay$ preserves norms. So
$\Tay(\log\vrho)$ is the limit, for the Gauss norm, of the partial sums of
$\sum_k\frac{(-1)^{k-1}}k(\Tay(\vrho)-1)^k$, and in particular each of its coefficients is the limit of the
corresponding coefficients. Since $\Tay(\vrho)-1\in x\,\Zp[[x]]$, only the terms with $k\le n$ contribute
to the coefficient of $x^n$. So $\Tay(\log\vrho)$ is the formal logarithm of $\Tay(\vrho)$. It lies in
$x\,K[[x]]$ and in $p\,\Zp[[x]]$.

\ref{li:log-exp} By \ref{li:log-conv}, $\norm{(\log\vrho)^k}\le|p|^k$, and $\vp(k!)\le k/(p-1)$. This gives
the estimates, and the convergence follows because $p>2$. As before, the expansion of
$\sum_k\delta_k$ can be computed coefficient by coefficient; because $\Tay(\log\vrho)\in x\,K[[x]]$, it is
the formal exponential $\exp\bigl(-\Tay(\log\vrho)\bigr)=\Tay(\vrho)^{-1}$. Here $\vrho$ is a unit of $\OOo$
by Lemma~\ref{li:complete}\ref{li:c-unit}, and $\Tay(\vrho)^{-1}=\Tay(\vrho^{-1})$. By the injectivity of
$\Tay$, $\sum_k\delta_k=\vrho^{-1}$.

\ref{li:log-bin} is immediate from the definition of $\delta_k$.
\end{proof}

\subsection{Extension to solutions with logarithms}\label{li:ss-R}
Let $\RR=\RR_K=K[[t]][\logt]$. By Corollary~\ref{cor:integral}\ref{it:int-Z} we have
$K[[t]]=K[[x]]=K[[q]]$ through $t=\pi(x)$ and $q=q_S(t)$. So $\RR=K[[x]][\logt]$, a polynomial ring over
$K[[x]]$; it is an integral domain. The symbol $\logt$ stays a formal symbol, and we use no relation
between it and a logarithm of $x$. By Definition~\ref{def:canonical},
$\logq=\logt+g_1/y_0$ with $g_1/y_0\in t\,\Q[[t]]$, and $g_1/y_0=\log(q/t)$ is the formal logarithm of
$q/t\in1+t\,\Q[[t]]$. Hence also $\RR=K[[q]][\logq]$, a polynomial ring in $\logq$ over $K[[q]]$.

From now on we regard $\OO$ as a subring of $K[[x]]\subset\RR$ by the injection $\Tay$, and $\OT$ as a
subring of $K[[t]]\subset\RR$ by $\Tay_T$, as in Section~\ref{sec:element}, and we omit $\Tay$ and $\Tay_T$ from the
notation. By Proposition~\ref{prop:Omega}\ref{it:Om-ev} for $\tau=\pi(x)$, the homomorphism
$\ev_\pi\colon\OT\to\OO$ is then the inclusion of subrings of $K[[t]]=K[[x]]$. In particular
$t^{(0)}=\pi(x)^p=t^p$ in $\RR$, and by Lemmas~\ref{li:rho} and~\ref{li:log}
\begin{equation}\label{li:eq-inR}
  t^{(c)}=\vrho\,t^p\in x^pK[[x]],\qquad \log\vrho\in x\,K[[x]].
\end{equation}

We consider two $K$-algebra endomorphisms of $\RR$. The first one is the endomorphism $\sigma_0$ of
Section~\ref{sec:element}, with $b(t)\mapsto b(t^p)$ for $b\in K[[t]]$ and $\logt\mapsto p\logt$. The
second one, $\sigma_c$, is defined by
\[
  \sigma_c\bigl(b(t)\bigr)=b\bigl(t^{(c)}\bigr)\quad(b\in K[[t]]),\qquad
  \sigma_c(\logt)=p\logt+\log\vrho .
\]
The substitution $b(t)\mapsto b(t^{(c)})$ makes sense and is $x$-adically continuous because
$t^{(c)}\in x^pK[[x]]$.

\begin{lemma}\label{li:sigmac}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{li:sc-T} On $\OT$ the endomorphisms $\sigma_0$ and $\sigma_c$ are equal to
  $\ev_0,\ev_c\colon\OT\to\OO$.
\item\label{li:sc-q} $\sigma_c(b(q))=b(q^p)$ for all $b\in K[[q]]$.
\item\label{li:sc-log} $\sigma_c(\logq)=p\logq$. Hence
  $\sigma_c\bigl(\sum_ib_i(q)(\logq)^i\bigr)=\sum_ip^i\,b_i(q^p)(\logq)^i$ for $b_i\in K[[q]]$, and
  $\sigma_c$ is injective on $\RR$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{li:sc-T} This is Proposition~\ref{prop:Omega}\ref{it:Om-ev} for $\tau=t^{(0)}$ and for
$\tau=t^{(c)}$.

\ref{li:sc-q} On $K[[x]]$ the map $\sigma_c$ is the substitution $x\mapsto\varphi$. Indeed, this
substitution and $\sigma_c$ are continuous endomorphisms of the $K$-algebra $K[[x]]=K[[t]]$, and both send
$t=\pi(x)$ to $\pi(\varphi)=t^{(c)}$. By Proposition~\ref{prop:lift}\ref{it:lift-ii} we have
$q_u(\varphi)=q_u(x)^p$. If $m=2$, then $q=q_u(x)$ and $\sigma_c(q)=q_u(\varphi)=q_u(x)^p=q^p$. If $m=3$,
then $q=q_v(\pi(x))=-q_u(x)$ by \eqref{eq:F5}, and
\[
  \sigma_c(q)=-q_u(\varphi)=-q_u(x)^p=-(-q)^p=q^p,
\]
because $p$ is odd. By continuity, $\sigma_c(b(q))=b(q^p)$ for all $b\in K[[q]]$.

\ref{li:sc-log} The formal logarithm on $1+x\,K[[x]]$ turns products into sums and commutes with the
continuous endomorphism $\sigma_c$. By \ref{li:sc-q} and \eqref{li:eq-inR},
\[
  \sigma_c\Bigl(\log\frac qt\Bigr)=\log\frac{\sigma_c(q)}{\sigma_c(t)}=\log\frac{q^p}{\vrho\,t^p}
  =p\,\log\frac qt-\log\vrho ,
\]
where $\log\vrho$ is the formal logarithm of $\vrho$ by Lemma~\ref{li:log}\ref{li:log-conv}. Therefore
\[
  \sigma_c(\logq)=\sigma_c(\logt)+\sigma_c\Bigl(\log\frac qt\Bigr)
  =p\logt+\log\vrho+p\,\log\frac qt-\log\vrho=p\logq .
\]
The formula for $\sigma_c$ on $\RR=K[[q]][\logq]$ follows, and it shows that $\sigma_c$ is injective.
\end{proof}

\medskip\noindent\textbf{The pulled-back modules.} Let $\mathcal E$ be one of the modules $\Esh$, $\Efl$ of
Definition~\ref{def:modules}. Put
\[
  \ev_0^*\mathcal E=\OO\otimes_{\ev_0,\OT}\mathcal E,\qquad
  \ev_c^*\mathcal E=\OO\otimes_{\ev_c,\OT}\mathcal E .
\]
They are free over $\OO$ on the elements $1\otimes\xi_j$ $(0\le j<m)$ and $1\otimes\gam$. For a solution
$\langle\cdot,y\rangle\colon\mathcal E\to\RR$ (Lemma~\ref{lem:solutions}) we define $\OO$-linear maps to
$\RR$ by
\[
  \langle a\otimes w,\ev_0^*y\rangle=a\,\sigma_0\bigl(\langle w,y\rangle\bigr),\qquad
  \langle a\otimes w,\ev_c^*y\rangle=a\,\sigma_c\bigl(\langle w,y\rangle\bigr).
\]
They are well defined: for $b\in\OT$, the $\OT$-linearity of $\langle\cdot,y\rangle$ and
Lemma~\ref{li:sigmac}\ref{li:sc-T} give
$a\,\sigma_c(\langle bw,y\rangle)=a\,\sigma_c(b)\,\sigma_c(\langle w,y\rangle)
=a\,\ev_c(b)\,\sigma_c(\langle w,y\rangle)$, and likewise for $\sigma_0$ and $\ev_0$.

\subsection{The change of lift}\label{li:ss-change}
Recall from Section~\ref{sec:element} that the derivation $\theta=t\,d/dt$ acts on $\OT$, compatibly with
the expansion at $t=0$, and that $\norm{\theta b}\le\norm b$ for $b\in\OT$.

\begin{lemma}[logarithmic Taylor formula]\label{li:taylor}
For $b\in\OT$ the series
\[
  \cT(b)=\sum_{k\ge0}\delta_k\,\ev_c(\theta^kb),\qquad \delta_k=\frac{(-\log\vrho)^k}{k!},
\]
converges in $\OO$, and $\cT(b)=\ev_0(b)$.
\end{lemma}

\begin{proof}
We have $\norm{\ev_c(\theta^kb)}\le\norm{\theta^kb}\le\norm b$. So the $k$-th term has norm at most
$\norm{\delta_k}\,\norm b$, which tends to $0$ by Lemma~\ref{li:log}\ref{li:log-exp}. Hence the series
converges and $\norm{\cT(b)}\le\norm b$. The map $\cT$ is $K$-linear with $\cT(1)=1$. It is
multiplicative: by the Leibniz rule and Lemma~\ref{li:log}\ref{li:log-bin},
\[
  \cT(bb')=\sum_{k\ge0}\ \sum_{i+j=k}\binom ki\,\delta_k\,\ev_c(\theta^ib)\,\ev_c(\theta^jb')
  =\sum_{k\ge0}\ \sum_{i+j=k}\delta_i\,\ev_c(\theta^ib)\;\delta_j\,\ev_c(\theta^jb')=\cT(b)\,\cT(b').
\]
The rearrangement is allowed because $\norm{\delta_i}\,\norm{\delta_j}\,\norm b\,\norm{b'}$, which bounds
the norm of the term with indices $(i,j)$, tends to $0$ for $i+j\to\infty$. So $\cT$ restricts to a homomorphism $\OTo\to\OOo$ of $\Zp$-algebras. Since $\theta^kt=t$ for all $k$,
Lemma~\ref{li:log}\ref{li:log-exp} and Lemma~\ref{li:rho} give
\[
  \cT(t)=\Bigl(\sum_{k\ge0}\delta_k\Bigr)t^{(c)}=\vrho^{-1}\,t^{(c)}=t^{(0)}=\ev_0(t).
\]
By the uniqueness in Proposition~\ref{prop:Omega}\ref{it:Om-ev}, $\cT=\ev_0$ on $\OTo$, hence on $\OT$.
\end{proof}

Written out, the lemma says that
\[
  \ev_{\pi(x)^p}(b)=\sum_{k\ge0}\frac{(-\log\vrho)^k}{k!}\,\ev_{\pi(\varphi)}(\theta^kb)\qquad(b\in\OT).
\]

\medskip\noindent\textbf{The map $\Xi$.} Let $\mathcal E$ be $\Esh$ or $\Efl$. We let $e$ run through the
basis $\xi_0,\dots,\xi_{m-1},\gam$ and write $w=\sum_e[w]_e\,e$ with $[w]_e\in\OT$. On $\mathcal E$ we use
the norm $\norm w=\max_e\norm{[w]_e}$, and on $\ev_c^*\mathcal E$ the maximum of the norms of the
coordinates with respect to the basis $1\otimes e$. Both modules are complete. The operator $\theta$ maps
the lattice $\bigoplus_e\OTo\,e$ into itself: this follows from the formulas for $\theta\xi_j$ and
$\theta\gam$ in Definition~\ref{def:modules}, because $\theta$ preserves $\OTo$, $A_i\in\Z[t]$ and
$\Delta^{-1}\in\OTo$. Hence $\norm{\theta^kw}\le\norm w$ for all $k\ge0$. Moreover
$\norm{1\otimes w}\le\norm w$ in $\ev_c^*\mathcal E$, because $1\otimes w=\sum_e\ev_c([w]_e)\otimes e$. So
the series
\[
  \tilde\Xi(w)=\sum_{k\ge0}\delta_k\otimes\theta^kw
\]
converges in $\ev_c^*\mathcal E$ for every $w\in\mathcal E$. For $b\in\OT$ the Leibniz rule
$\theta^k(bw)=\sum_{i+j=k}\binom ki\,\theta^i(b)\,\theta^jw$ gives, as in the proof of
Lemma~\ref{li:taylor},
\[
  \tilde\Xi(bw)=\sum_{i,j\ge0}\delta_i\,\ev_c(\theta^ib)\cdot\delta_j\otimes\theta^jw
  =\cT(b)\,\tilde\Xi(w)=\ev_0(b)\,\tilde\Xi(w).
\]
So the biadditive map $(a,w)\mapsto a\,\tilde\Xi(w)$ on $\OO\times\mathcal E$ takes the same value at
$(a,bw)$ and at $(a\,\ev_0(b),w)$, and it induces an $\OO$-linear map
\[
  \Xi\colon\ev_0^*\mathcal E\longrightarrow\ev_c^*\mathcal E,\qquad \Xi(1\otimes w)=\tilde\Xi(w).
\]
In coordinates,
\begin{equation}\label{li:eq-coord}
  \Xi(1\otimes w)=\sum_ec_e\otimes e,\qquad c_e=\lim_{M\to\infty}c_e^{(M)},\qquad
  c_e^{(M)}=\sum_{k\le M}\delta_k\,\ev_c\bigl([\theta^kw]_e\bigr),
\end{equation}
where the limit is taken for the norm of $\OO$.

\medskip\noindent\textbf{The Taylor formula on $\RR$.} We also need the formula of
Lemma~\ref{li:taylor} for elements of $\RR$. Their coefficients are in general unbounded, so the $p$-adic
norm cannot be used. We use the $x$-adic topology instead. For $n\ge0$ the ideal $x^n\RR$ consists of the
polynomials in $\logt$ with coefficients in $x^nK[[x]]$. A series $\sum_kg_k$ in $\RR$ with $g_k\in x^k\RR$
and with degrees in $\logt$ bounded independently of $k$ converges in $\RR$, and $\bigcap_nx^n\RR=0$.

\begin{lemma}\label{li:taylorR}
For $g\in\RR$ the series $\cT_{\RR}(g)=\sum_{k\ge0}\delta_k\,\sigma_c(\theta^kg)$ converges $x$-adically in
$\RR$, and $\cT_{\RR}(g)=\sigma_0(g)$.
\end{lemma}

\begin{proof}
By \eqref{li:eq-inR}, $\delta_k\in x^kK[[x]]$. Neither $\theta$ nor $\sigma_c$ raises the degree in $\logt$.
So the $k$-th term lies in $x^k\RR$ and has degree at most $\deg_{\logt}g$, and the series converges.
Modulo $x^n\RR$ only the terms with $k<n$ matter. The map $\cT_{\RR}$ is $K$-linear with
$\cT_{\RR}(1)=1$, and it is multiplicative: modulo $x^n\RR$ all sums are finite, and the Leibniz rule and
Lemma~\ref{li:log}\ref{li:log-bin} give
\[
  \cT_{\RR}(gg')\equiv\sum_{i+j<n}\delta_i\,\sigma_c(\theta^ig)\,\delta_j\,\sigma_c(\theta^jg')
  \equiv\cT_{\RR}(g)\,\cT_{\RR}(g')\pmod{x^n\RR}
\]
for every $n$. The map $\cT_{\RR}$ sends $K[[t]]$ to $K[[x]]$ and $t^NK[[t]]$ into $x^{pN}K[[x]]$, because
$\theta$ preserves $t^NK[[t]]$ and $\sigma_c(t)\in x^pK[[x]]$. So it is continuous on $K[[t]]$. Since
$\sum_k\delta_k=\vrho^{-1}$ (as series in $x$; see the proof of Lemma~\ref{li:log}\ref{li:log-exp}),
\[
  \cT_{\RR}(t)=\Bigl(\sum_{k\ge0}\delta_k\Bigr)\,t^{(c)}=\vrho^{-1}\,t^{(c)}=t^{(0)}=t^p=\sigma_0(t).
\]
Hence $\cT_{\RR}$ and $\sigma_0$ agree on $K[t]$ and, by continuity, on $K[[t]]$. Since $\theta(\logt)=1$
and $\theta^k(\logt)=0$ for $k\ge2$,
\[
  \cT_{\RR}(\logt)=\sigma_c(\logt)+\delta_1=(p\logt+\log\vrho)-\log\vrho=p\logt=\sigma_0(\logt).
\]
Two ring homomorphisms on $\RR=K[[t]][\logt]$ that agree on $K[[t]]$ and on $\logt$ are equal.
\end{proof}

\begin{lemma}\label{li:pairing}
Let $\mathcal E$ be $\Esh$ or $\Efl$. For every $z\in\ev_0^*\mathcal E$ and every solution
$\langle\cdot,y\rangle\colon\mathcal E\to\RR$,
\[
  \langle\Xi(z),\ev_c^*y\rangle=\langle z,\ev_0^*y\rangle\qquad\text{in }\RR .
\]
\end{lemma}

\begin{proof}
Both sides are $\OO$-linear in $z$. So we may assume that $z=1\otimes w$ with $w\in\mathcal E$. A solution
commutes with $\theta$ and is $\OT$-linear, hence
\[
  \theta^k\langle w,y\rangle=\langle\theta^kw,y\rangle=\sum_e[\theta^kw]_e\,\langle e,y\rangle .
\]
We apply $\sigma_c$, which is $\ev_c$ on $\OT$ (Lemma~\ref{li:sigmac}\ref{li:sc-T}), multiply by $\delta_k$
and sum over $k\le M$. With the notation of \eqref{li:eq-coord},
\begin{equation}\label{li:eq-partial}
  \sum_ec_e^{(M)}\,\sigma_c\bigl(\langle e,y\rangle\bigr)
  =\sum_{k\le M}\delta_k\,\sigma_c\bigl(\theta^k\langle w,y\rangle\bigr).
\end{equation}
We let $M\to\infty$ and use coefficientwise convergence on $\RR$: a sequence in $\RR$ whose degrees in
$\logt$ are bounded converges to $g\in\RR$ if for all $n,i\ge0$ the coefficients of $x^n(\logt)^i$ converge
in $K$ to that of $g$. The degrees of both sides of \eqref{li:eq-partial} in $\logt$ are bounded
independently of $M$. Limits for this notion
of convergence are unique. Multiplication by a fixed element of $\RR$ preserves it, because a coefficient of
a product is a finite sum of products of coefficients.

On the left side of \eqref{li:eq-partial}, $c_e^{(M)}$ tends to $c_e$ in the norm of $\OO$. This is the
Gauss norm of the expansions in $x$ (Proposition~\ref{prop:Omega}\ref{it:Om-tay}), so the convergence is
also coefficientwise. The left side tends to
$\sum_ec_e\,\sigma_c(\langle e,y\rangle)=\langle\Xi(1\otimes w),\ev_c^*y\rangle$. The right side tends to
$\cT_{\RR}(\langle w,y\rangle)$ for the $x$-adic topology, so each of its coefficients is eventually
constant, and it converges to the same limit coefficientwise. By Lemma~\ref{li:taylorR} this limit is
$\sigma_0(\langle w,y\rangle)=\langle1\otimes w,\ev_0^*y\rangle$.
\end{proof}

This is the only place where a limit is exchanged with a pairing.

\subsection{Two power series in \texorpdfstring{$\mathcal O(\Omega)$}{O(Omega)}}\label{li:ss-A}
Let $\mu=\kappa p^m$ and $\lambda$ be the constants of \ref{it:R5}, and let $\pj m$ be the coefficient of
$n^m$ in $P_0(n)$.

\begin{proposition}\label{prop:A}
The power series
\[
  \Ash:=f\cdot\bigl(\mu\,\Ush-\Ush(q^p)+\lambda\bigr)\qquad\text{and}\qquad
  \Afl:=f\cdot\bigl(p^m\,\Ufl-\Ufl(q^p)+\pj m\bigr)
\]
in $K[[q]]$ lie in $\OO$. Moreover $f/f(q^p)$ lies in $\OO$.
\end{proposition}

The proof gives more precisely the images of $\wsh$ and $\wfl$ under $\Xi$, see \eqref{li:eq-XiW}. The
proposition asserts that the two series lie in $\OO=\OOo[1/p]$. It does not assert that they lie in $\OOo$,
and no bound for $\wsh$, $\wfl$, $\lambda$ or $\pj m$ is used.

\begin{proof}
\emph{Base change.} Let $\mathcal E$ be $\Esh$ or $\Efl$, and let
$\sigma_0^*\mathcal E=\OT\otimes_{\sigma_0,\OT}\mathcal E$ be as in Definition~\ref{def:elements}. By
\eqref{li:eq-ev0} the map
\[
  \sigma_0^*\mathcal E\to\ev_0^*\mathcal E,\qquad b\otimes w\mapsto\ev_\pi(b)\otimes w ,
\]
is well defined: for $b'\in\OT$ the elements $b\,\sigma_0(b')\otimes w$ and $b\otimes b'w$ are sent to
$\ev_\pi(b)\,\ev_0(b')\otimes w$ and to $\ev_\pi(b)\otimes b'w$, which are equal. In $\RR$ the elements $b$
and $\ev_\pi(b)$ are the same. So if $z\in\sigma_0^*\mathcal E$ has the image $z'$, then
\begin{equation}\label{li:eq-base}
  \langle z',\ev_0^*y\rangle=\langle z,\sigma_0^*y\rangle
\end{equation}
for every solution $\langle\cdot,y\rangle$ of $\mathcal E$. By
Proposition~\ref{prop:W}\ref{it:W-a}, $\wsh$ and $\wfl$ are elements of $\sigma_0^*\Esh$ and
$\sigma_0^*\Efl$; so no limit is exchanged with a pairing here. In the case $\mathcal E=\Esh$ let $w$ be the
image of $\wsh$ in $\ev_0^*\mathcal E$, in the case $\mathcal E=\Efl$ the image of $\wfl$. Write
\[
  \Xi(w)=\sum_{j<m}a_j\otimes\xi_j+a_{\gam}\otimes\gam,\qquad a_0,\dots,a_{m-1},a_{\gam}\in\OO .
\]

\smallskip
\emph{The coefficients $a_j$.} Let $0\le i<m$. By Lemma~\ref{lem:solutions}, $y_i$ defines a solution of
$\mathcal E$ with $\langle\xi_j,y_i\rangle=\theta^jy_i$, and $\langle\gam,y_i\rangle=0$ because $L\,y_i=0$.
By Lemma~\ref{li:pairing}, \eqref{li:eq-base} and Proposition~\ref{prop:W}\ref{it:W-b},
\[
  \sum_{j<m}a_j\,\sigma_c(\theta^jy_i)=\langle\Xi(w),\ev_c^*y_i\rangle=\langle w,\ev_0^*y_i\rangle=p^i\,y_i .
\]
In $\RR$ we have $y_0=f(q)$. By \eqref{eq:F1} and Lemma~\ref{li:sigmac},
$\sigma_c(y_i)=f(q^p)\,p^i\,(\logq)^i/i!$. The series $f(q^p)$ has constant term $1$ and is a unit of
$K[[q]]$, so
\[
  p^i\,y_i=p^i\,f\,\frac{(\logq)^i}{i!}=\frac f{f(q^p)}\,\sigma_c(y_i).
\]
Put $b_0=a_0-f/f(q^p)$ and $b_j=a_j$ for $1\le j<m$. These are elements of $K[[x]]\subset\RR$ with
\begin{equation}\label{li:eq-system}
  \sum_{j<m}b_j\,\sigma_c(\theta^jy_i)=0\qquad(0\le i<m).
\end{equation}
We compute the determinant of this system. Let $\nu=\theta(\logq)=1+\theta(g_1/y_0)$, a unit of $K[[t]]$.
The derivation $D=\nu^{-1}\theta$ of $\RR$ satisfies $D(\logq)=1$, and $Dq=q$ because
$q=t\exp(g_1/y_0)$ gives $\theta q=\nu q$; so $D$ is $q\,d/dq$ on $K[[q]]$. By induction on $j$,
$\theta^j=(\nu D)^j$ is $\nu^jD^j$ plus a combination of $D^l$ with $l<j$ and with coefficients in
$K[[q]]$. By \eqref{eq:F1} and the Leibniz rule, $D^jy_i$ is $y_0\,D^j\bigl((\logq)^i/i!\bigr)$ plus a
combination of $D^l\bigl((\logq)^i/i!\bigr)$ with $l<j$ and with coefficients in $K[[q]]$ that do not
depend on $i$. So, by column operations,
\[
  \Wr:=\det\bigl(\theta^jy_i\bigr)_{0\le i,j<m}
  =\nu^{m(m-1)/2}\,y_0^{\,m}\,\det\Bigl(D^j\frac{(\logq)^i}{i!}\Bigr)_{0\le i,j<m}
  =\nu^{m(m-1)/2}\,f^m .
\]
The last determinant is $1$, because $D^j\bigl((\logq)^i/i!\bigr)$ is $1$ for $j=i$ and $0$ for $j>i$. Hence
$\Wr\in K[[q]]$ has constant term $1$. The matrix $\bigl(\sigma_c(\theta^jy_i)\bigr)_{i,j}$ of the system
\eqref{li:eq-system} has the determinant $\sigma_c(\Wr)=\Wr(q^p)\ne0$ (Lemma~\ref{li:sigmac}). Multiplying
the system by the adjugate matrix gives $\sigma_c(\Wr)\,b_j=0$, and $b_j=0$ for all $j$, because $\RR$ is an
integral domain. So
\begin{equation}\label{li:eq-aj}
  a_0=\frac f{f(q^p)},\qquad a_j=0\quad(1\le j<m).
\end{equation}
In particular $f/f(q^p)$ lies in $\OO$.

\smallskip
\emph{The coefficient $a_{\gam}$ for $\Esh$.} By \eqref{eq:Lysh} and Lemma~\ref{lem:solutions}, $\ysh$
defines a solution of $\Esh$ with $\langle\gam,\ysh\rangle=t^{-1}L\,\ysh=1$. By Lemma~\ref{li:pairing},
\eqref{li:eq-base}, \eqref{li:eq-aj} and Proposition~\ref{prop:W}\ref{it:W-d},
\[
  \frac f{f(q^p)}\,\sigma_c(\ysh)+a_{\gam}=\langle\Xi(w),\ev_c^*\ysh\rangle
  =\langle\wsh,\sigma_0^*\ysh\rangle=\mu\,\ysh+\lambda\,y_0 .
\]
By \eqref{eq:F3}, $\ysh=f\,\Ush$, so $\sigma_c(\ysh)=f(q^p)\,\Ush(q^p)$ by Lemma~\ref{li:sigmac}. Hence
\[
  a_{\gam}=\mu\,f\,\Ush+\lambda\,f-f\,\Ush(q^p)=\Ash .
\]

\smallskip
\emph{The coefficient $a_{\gam}$ for $\Efl$.} Since $L\,y_m=1$, $y_m$ defines a solution of $\Efl$ with
$\langle\gam,y_m\rangle=L\,y_m=1$ (Lemma~\ref{lem:solutions}). By Lemma~\ref{li:pairing},
\eqref{li:eq-base}, \eqref{li:eq-aj} and Proposition~\ref{prop:W}\ref{it:W-c},
\[
  \frac f{f(q^p)}\,\sigma_c(y_m)+a_{\gam}=\langle\Xi(w),\ev_c^*y_m\rangle
  =\langle\wfl,\sigma_0^*y_m\rangle=p^m\,y_m+\pj m\,y_0 .
\]
By \eqref{eq:F2} and Lemma~\ref{li:sigmac},
\[
  y_m=f\Bigl(\frac{(\logq)^m}{m!}+\Ufl\Bigr),\qquad
  \sigma_c(y_m)=f(q^p)\Bigl(p^m\,\frac{(\logq)^m}{m!}+\Ufl(q^p)\Bigr).
\]
The terms with $(\logq)^m$ cancel, and
\[
  a_{\gam}=f\cdot\bigl(p^m\,\Ufl-\Ufl(q^p)+\pj m\bigr)=\Afl .
\]

These are identities in $\RR$ between the expansion of an element $a_{\gam}\in\OO$ and the series $\Ash$,
respectively $\Afl$, of $K[[q]]=K[[x]]$. So $\Ash$ and $\Afl$ lie in $\OO$. We have shown that
\begin{equation}\label{li:eq-XiW}
  \Xi(w)=\frac f{f(q^p)}\otimes\xi_0+\mathcal A\otimes\gam ,
\end{equation}
where $\mathcal A=\Ash$ if $w$ is the image of $\wsh$, and $\mathcal A=\Afl$ if $w$ is the image of $\wfl$.
\end{proof}

%% file: sec7-eisenstein.tex
\section{Approximation by classical Eisenstein series}\label{sec:eisenstein}

In this section $S$ is one of the twelve rows, $u$ is its Zagier row, $p$ is a prime as in
\eqref{eq:standing} and $K=\Qp$. The level $N$, the group $\Gamma$, the form $f_u$ and the function
$x=x(\qm)$ are those attached to $u$ in Section~\ref{sec:modular}, and $\psi$, $r$, $r_0$ are the data
of Definition~\ref{def:psi}. Recall that $p\nmid N$, so that $\psi(p)=\pm1$, and that
$\kappa=\psi(p)$ by \ref{it:R2}; hence $\mu=\kappa p^m=\psi(p)\,p^m$. As in Quoted
result~\ref{qr:KL}, $\psi\om^{1-m}$ denotes the primitive character attached to the product.

\begin{proposition}\label{prop:B}
Put
\begin{align*}
  \Gsh&=\Ush-\mu^{-1}\,\Ush(q^p)-r\,\Lp(m,\psi\om^{1-m}),\\
  \Gfl&=\Ufl-p^{-m}\,\Ufl(q^p)+r_0\,\Lp(m,\om^{1-m})
\end{align*}
in $K[[q]]$. The series $f\,\Gsh$ and $f\,\Gfl$ lie in $\OO$.
\end{proposition}

The plan is as follows. By Section~\ref{sec:modular}, $\Ush$ and $\Ufl$ are Eichler integrals of
Eisenstein series of weight $m+1$. The combinations in Proposition~\ref{prop:B} remove from them the
terms whose summation index $b$ is divisible by $p$, and what remains is the $p$-adic limit of classical
Eisenstein series $\cG_i$ whose weights $k_i$ tend to $1-m$ in $\Zp$; the constants of the proposition are
the limits of the constant terms. A classical form of weight $k_i$, divided by $f_u^{\,k_i}$, is a
polynomial in $x$. We then use a power of a series that is congruent to $1$ modulo $p$ in order to pass from
$f_u^{-k_i}$ to $f$ without changing the limit.

\subsection{Passage to the modular parameter}\label{ei:ss-modular}
We treat the two series of the proposition together. Let $\ast$ stand for $\sharp$ or $\flat$, and put
\begin{equation}\label{ei:eq-star}
  \psi_\sharp=\psi,\quad\psi_\flat=1,\qquad
  \mu_\sharp=\mu,\quad\mu_\flat=p^m,\qquad
  C_\sharp=-r,\quad C_\flat=r_0 .
\end{equation}
Then $\mu_\ast^{-1}=\psi_\ast(p)\,p^{-m}$ in both cases, because $\psi(p)=\pm1$, and the two definitions of
Proposition~\ref{prop:B} read
\[
  \cG^{\ast}=U^{\ast}-\mu_\ast^{-1}\,U^{\ast}(q^p)+C_\ast\,\Lp(m,\psi_\ast\om^{1-m}).
\]

Recall from Section~\ref{sec:modular} the map $a\mapsto\tilde a$, $\tilde a(\qm)=a(\vs_S\,\qm)$. It is a
ring isomorphism $K[[q]]\to K[[\qm]]$ that preserves constant terms and Gauss norms and commutes with $D$. It
also commutes with the substitutions $q\mapsto q^p$ and $\qm\mapsto\qm^p$, because $(\vs_S\,\qm)^p=\vs_S\,\qm^p$
for odd $p$. We write $\tilde U^{\ast}$ and $\tilde{\cG}^{\ast}$ for the images of $U^{\ast}$ and
$\cG^{\ast}$, so that
\begin{equation}\label{ei:eq-Gtilde}
  \tilde{\cG}^{\ast}(\qm)=\tilde U^{\ast}(\qm)-\mu_\ast^{-1}\,\tilde U^{\ast}(\qm^p)
     +C_\ast\,\Lp(m,\psi_\ast\om^{1-m}).
\end{equation}

A series $a\in K[[q]]$ is read in $K[[x]]$ through $q=q_S(\pi(x))$. If we then substitute $x=x(\qm)$, we
obtain $a\bigl(q_S(\pi(x(\qm)))\bigr)=a(\vs_S\,\qm)=\tilde a(\qm)$, by
Corollary~\ref{cor:integral}\ref{it:int-q}. The substitution $x\mapsto x(\qm)$ is an isomorphism
$K[[x]]\to K[[\qm]]$, because $x(\qm)\in\vs_u\,\qm+\qm^2\Z[[\qm]]$. Therefore
Proposition~\ref{prop:B} is equivalent to the following statement: for $\ast=\sharp$ and for $\ast=\flat$
there is an element $b^{\ast}\in\OO$ such that
\begin{equation}\label{ei:eq-goal}
  \Tay(b^{\ast})\bigl(x(\qm)\bigr)=\tilde f(\qm)\,\tilde{\cG}^{\ast}(\qm)\qquad\text{in }K[[\qm]].
\end{equation}
This is what we prove.

\subsection{The shape of the Eichler integrals}\label{ei:ss-shape}
Let $J_\sharp$ be the set of triples $(c,\chi_2,d)$ such that $c\,[\psi,\chi_2;d]$ is a term of $\tilde h$
in Table~\ref{tab:eis}, and let $J_\flat$ be the set of triples $(c,\chi_2,d)$ such that $c\,[1,\chi_2;d]$
is a term of $\tilde h_0$. By Proposition~\ref{prop:eis}\ref{it:eis-id},\ref{it:eis-psi},
\begin{equation}\label{ei:eq-h}
  \tilde h=\sum_{(c,\chi_2,d)\in J_\sharp}c\,E_{m+1}^{\psi_\sharp,\chi_2}(\qm^d),\qquad
  \tilde h_0=\sum_{(c,\chi_2,d)\in J_\flat}c\,E_{m+1}^{\psi_\flat,\chi_2}(\qm^d) .
\end{equation}
The definition \eqref{eq:rdef} of $r$ and $r_0$ says that
\begin{equation}\label{ei:eq-C}
  C_\ast=\frac12\sum_{\substack{(c,\chi_2,d)\in J_\ast\\ \chi_2=1}}c\,d^{-m}.
\end{equation}

\medskip\noindent\textbf{Coefficients.} In all rows except $\rD$ the $c$ are rational numbers whose
denominators are prime to $p$, and the characters $\psi_\ast$, $\chi_2$ take values in $\{0,1,-1\}$. As
$d\mid N$ and $p\nmid N$, the numbers $c\,d^{-m}\chi_2(a)$ are rational and $p$-integral. In the row $\rD$
we have $\psi_\ast=1$ and $d=1$, and $J_\ast$ consists of two conjugate terms with $\chi_2=\chi$ and
$\chi_2=\bar\chi$. There we always combine the two terms: only the sums
\begin{equation}\label{ei:eq-e}
  \mathsf e_\ast(a)=\sum_{(c,\chi_2,d)\in J_\ast}c\,\chi_2(a)
\end{equation}
will occur. They are integers by Proposition~\ref{prop:eis}\ref{it:eis-psi}: for $a\equiv0,1,2,3,4$ modulo $5$,
\[
  \mathsf e_\sharp(a)=0,1,-2,2,-1,\qquad \mathsf e_\flat(a)=0,-2,-1,1,2 .
\]
So in every row the sums over $J_\ast$ below have rational, $p$-integral coefficients, and no extension of $K$
is needed.

\begin{lemma}\label{ei:shape}
For $\ast\in\{\sharp,\flat\}$ one has in $\Q[[\qm]]$
\begin{align}
  \tilde U^{\ast}(\qm)&=\sum_{(c,\chi_2,d)\in J_\ast}c\,d^{-m}
     \sum_{a,b\ge1}\chi_2(a)\,\psi_\ast(b)\,b^{-m}\,\qm^{dab},\label{ei:eq-U}\\
  \tilde U^{\ast}(\qm)-\mu_\ast^{-1}\,\tilde U^{\ast}(\qm^p)&=\sum_{(c,\chi_2,d)\in J_\ast}c\,d^{-m}
     \sum_{\substack{a,b\ge1\\ p\nmid b}}\chi_2(a)\,\psi_\ast(b)\,b^{-m}\,\qm^{dab}.\label{ei:eq-depl}
\end{align}
For the row $\rD$ these formulas read
$\tilde U^{\ast}(\qm)=\sum_{a,b\ge1}\mathsf e_\ast(a)\,b^{-2}\,\qm^{ab}$, and the same with $p\nmid b$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:formal}, $h$ has constant term $0$ and $h_0-1$ has constant term $0$. As
$a\mapsto\tilde a$ preserves constant terms and commutes with $D$, the series $\tilde U^{\sharp}$ and
$\tilde U^{\flat}$ lie in $\qm\,\Q[[\qm]]$ and satisfy $D^m\tilde U^{\sharp}=\tilde h$ and
$D^m\tilde U^{\flat}=\tilde h_0-1$. The operator $D^m$ multiplies the coefficient of $\qm^n$ by $n^m$, so it is
bijective on the series without constant term, over every field of characteristic $0$. The non-constant part of
the term $c\,E_{m+1}^{\psi_\ast,\chi_2}(\qm^d)$ of \eqref{ei:eq-h} is, by definition,
\[
  c\sum_{a,b\ge1}\psi_\ast(a)\,\chi_2(b)\,b^{m}\,\qm^{dab}.
\]
We divide the summand with exponent $dab$ by $(dab)^m$ and obtain
$c\,d^{-m}\sum_{a,b}\psi_\ast(a)a^{-m}\chi_2(b)\,\qm^{dab}$. After interchanging the names $a$ and $b$ this is the
summand of \eqref{ei:eq-U}, which is thereby proved.

In \eqref{ei:eq-U} we replace $\qm$ by $\qm^p$ and multiply by $\mu_\ast^{-1}=\psi_\ast(p)p^{-m}$. The term
$\chi_2(a)\psi_\ast(b)b^{-m}\qm^{dab}$ becomes $\chi_2(a)\,\psi_\ast(pb)\,(pb)^{-m}\,\qm^{da\cdot pb}$. Since
$b\mapsto pb$ is a bijection from the positive integers onto the positive multiples of $p$, the series
$\mu_\ast^{-1}\tilde U^{\ast}(\qm^p)$ is the partial sum of \eqref{ei:eq-U} over the pairs $(a,b)$ with
$p\mid b$. This proves \eqref{ei:eq-depl}. For the row $\rD$, $\psi_\ast=1$ and $d=1$, and \eqref{ei:eq-e} gives
the last statement.
\end{proof}

The sign $\vs_S=-1$ of the rows $\rB$, $\rE$, $\rF$, $\rdelta$, $\ralpha$, $\reta$ needs no further attention:
Table~\ref{tab:eis} lists $h(\vs_S\,\qm)$ and $h_0(\vs_S\,\qm)$, and $a\mapsto\tilde a$ commutes with
$D$ and with the substitution of the $p$-th power.

\subsection{The approximants}\label{ei:ss-approx}
For $i\ge1$ put
\begin{equation}\label{ei:eq-ki}
  k_i=(m-1)\bigl((p-1)p^i-1\bigr).
\end{equation}
Then
\begin{equation}\label{ei:eq-ki2}
  k_i-1=(m-1)(p-1)p^i-m,\qquad 1-k_i=m-(m-1)(p-1)p^i .
\end{equation}
Since $(p-1)p^i-1$ is odd, $k_i\equiv m-1\equiv m+1$ modulo $2$; and $k_i\ge(p-1)p-1\ge19$. By
Proposition~\ref{prop:eis}\ref{it:eis-char}, $\chi_2\psi_\ast(-1)=(-1)^{m+1}=(-1)^{k_i}$ for every
$(c,\chi_2,d)\in J_\ast$. So the Eisenstein series $E_{k_i}^{\chi_2,\psi_\ast}$ is defined; note that the
two characters have changed places. We put
\begin{equation}\label{ei:eq-Gi}
  \cG_i^{\ast}(\qm)=\sum_{(c,\chi_2,d)\in J_\ast}c\,d^{-m}\,E_{k_i}^{\chi_2,\psi_\ast}(\qm^d)
  \qquad(i\ge1).
\end{equation}
The series $E_{k_i}^{\chi_2,\psi_\ast}$ has constant term $\tfrac12L(1-k_i,\psi_\ast)$ if $\chi_2=1$, and $0$
otherwise. Together with \eqref{ei:eq-C} this gives
\begin{equation}\label{ei:eq-Giexp}
  \cG_i^{\ast}(\qm)=C_\ast\,L(1-k_i,\psi_\ast)+\sum_{(c,\chi_2,d)\in J_\ast}c\,d^{-m}
     \sum_{a,b\ge1}\chi_2(a)\,\psi_\ast(b)\,b^{\,k_i-1}\,\qm^{dab}.
\end{equation}
Thus the constant term of $\cG_i^{\sharp}$ is $-r\,L(1-k_i,\psi)$, and that of $\cG_i^{\flat}$ is
$r_0\,L(1-k_i,1)=r_0\,\zeta(1-k_i)$. For the row $\rD$,
$\cG_i^{\ast}=\sum_{a,b\ge1}\mathsf e_\ast(a)\,b^{\,k_i-1}\,\qm^{ab}$. In every row
\begin{equation}\label{ei:eq-Girat}
  \cG_i^{\ast}\in\Q[[\qm]].
\end{equation}
Indeed, the non-constant coefficients are rational by the remarks before Lemma~\ref{ei:shape}, and
$L(1-k_i,\psi_\ast)=-B_{k_i,\psi_\ast}/k_i$ (see \ref{it:KL2}) is rational because $\psi_\ast$ takes values in
$\{0,1,-1\}$. Table~\ref{ei:tab-types} lists the types of terms that occur.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llllll}
\toprule
$\psi_\ast$ & $\chi_2$ & rows, $\ast=\sharp$ & rows, $\ast=\flat$ & term of $\tilde U^{\ast}$ &
  constant for $\cG_i^{\ast}$\\
\midrule
$\ne1$ & $1$ & $\rB,\rC,\rE,\rF,\reta$ & none &
  $\sum\psi_\ast(b)\,b^{-m}\,\qm^{dab}$ & $\tfrac12L(1-k_i,\psi_\ast)$\\
$1$ & $\ne1$ & $\rA,\rD$ & $\rA$ to $\rF$, $\reta$ &
  $\sum\chi_2(a)\,b^{-m}\,\qm^{dab}$ & $0$\\
$1$ & $1$ & $\rgamma,\rdelta,\ralpha,\repsilon$ & $\rgamma,\rdelta,\ralpha,\repsilon,\rzeta$ &
  $\sum b^{-3}\,\qm^{dab}$ & $\tfrac12\zeta(1-k_i)$\\
$\chi_{-3}$ & $\chi_{-3}$ & $\rzeta$ & none &
  $\sum\chi_{-3}(ab)\,b^{-3}\,\qm^{ab}$ & $0$\\
\bottomrule
\end{tabular}
\caption{The types of terms of $\tilde U^{\ast}$ and $\cG_i^{\ast}$, each up to the common factor
$c\,d^{-m}$; the sums are over $a,b\ge1$.}\label{ei:tab-types}
\end{table}

\begin{lemma}\label{ei:conv}
Let $\ast\in\{\sharp,\flat\}$. For every $i\ge1$ the non-constant coefficients of $\cG_i^{\ast}$ and of
$\tilde{\cG}^{\ast}$ lie in $\Zp$ and are congruent modulo $p^{i+1}$. The constant terms of the
$\cG_i^{\ast}$ converge in $K$ to the constant term $C_\ast\,\Lp(m,\psi_\ast\om^{1-m})$ of
$\tilde{\cG}^{\ast}$. Consequently
\[
  \lim_{i\to\infty}\norm{\cG_i^{\ast}-\tilde{\cG}^{\ast}}=0,\qquad \sup_{i\ge1}\,\norm{\cG_i^{\ast}}<\infty .
\]
\end{lemma}

\begin{proof}
\emph{Non-constant coefficients.} Let $n\ge1$. By \eqref{ei:eq-Gtilde}, \eqref{ei:eq-depl} and
\eqref{ei:eq-Giexp}, the coefficient of $\qm^n$ in $\cG_i^{\ast}-\tilde{\cG}^{\ast}$ is
\[
  \sum_{(c,\chi_2,d)\in J_\ast}c\,d^{-m}\Bigl[\ \sum_{\substack{dab=n\\ p\nmid b}}
     \chi_2(a)\psi_\ast(b)\bigl(b^{\,k_i-1}-b^{-m}\bigr)
   +\sum_{\substack{dab=n\\ p\mid b}}\chi_2(a)\psi_\ast(b)\,b^{\,k_i-1}\Bigr].
\]
If $p\nmid b$, then $b^{(p-1)p^i}\equiv1$ modulo $p^{i+1}$, and \eqref{ei:eq-ki2} gives
\[
  b^{\,k_i-1}=b^{-m}\,\bigl(b^{(p-1)p^i}\bigr)^{m-1}\equiv b^{-m}\pmod{p^{i+1}} .
\]
If $p\mid b$, then $b^{\,k_i-1}$ is divisible by $p^{\,k_i-1}$, and $k_i-1\ge(p-1)p^i-2\ge i+1$. The
numbers $c\,d^{-m}\chi_2(a)\psi_\ast(b)$ are $p$-integral; in the row $\rD$ the two terms are combined and these
numbers are replaced by the integers $\mathsf e_\ast(a)$. So the displayed coefficient lies in
$p^{i+1}\Zp$, for every $n\ge1$. The same integrality shows that the non-constant coefficients of
$\tilde{\cG}^{\ast}$, in which only $b^{-m}$ with $p\nmid b$ occur, and those of $\cG_i^{\ast}$ lie in $\Zp$.

\emph{Constant terms.} By \eqref{ei:eq-Giexp} the constant term of $\cG_i^{\ast}$ is
$C_\ast\,L(1-k_i,\psi_\ast)$, and that of $\tilde{\cG}^{\ast}$ is $C_\ast\,\Lp(m,\psi_\ast\om^{1-m})$ by
\eqref{ei:eq-Gtilde}. The conductor of $\psi_\ast$ divides $N$ and is prime to $p$. The character $\om$ has order
$p-1\ge4$ and $m-1\in\{1,2\}$, so $\om^{1-m}\neq1$, and $\om^{1-m}$ has conductor $p$. Hence
$\psi_\ast\om^{1-m}$ is a primitive character of conductor $\operatorname{cond}(\psi_\ast)\,p$; in particular it is
not trivial, and by \ref{it:KL1} the function $\Lp(s,\psi_\ast\om^{1-m})$ is continuous on all of $\Zp$. We apply
\ref{it:KL1} with $\chi=\psi_\ast\om^{1-m}$ and $n=k_i$. By \eqref{ei:eq-ki2},
$1-m-k_i=-(m-1)(p-1)p^i$ is divisible by $p-1$, so the primitive character attached to
$\psi_\ast\om^{1-m}\cdot\om^{-k_i}$ is $\psi_\ast$. With \ref{it:KL2},
\begin{equation}\label{ei:eq-KL}
  \Lp(1-k_i,\psi_\ast\om^{1-m})=-\bigl(1-\psi_\ast(p)p^{\,k_i-1}\bigr)\frac{B_{k_i,\psi_\ast}}{k_i}
   =\bigl(1-\psi_\ast(p)p^{\,k_i-1}\bigr)\,L(1-k_i,\psi_\ast).
\end{equation}
For $i\to\infty$ we have $1-k_i=m-(m-1)(p-1)p^i\to m$ in $\Zp$, and the factors
$1-\psi_\ast(p)p^{\,k_i-1}$ are units of $\Zp$ that tend to $1$. Dividing \eqref{ei:eq-KL} by them and
using the continuity of $\Lp$ at $s=m$, we get
\[
  \lim_{i\to\infty}L(1-k_i,\psi_\ast)=\Lp(m,\psi_\ast\om^{1-m})\qquad\text{in }K .
\]
This proves the statement on the constant terms.

By the two parts, $\norm{\cG_i^{\ast}-\tilde{\cG}^{\ast}}$ is at most the maximum of $p^{-(i+1)}$ and of the
absolute value of the difference of the constant terms, so it tends to $0$. The supremum is finite because the
constant terms of the $\cG_i^{\ast}$ form a convergent sequence and the other coefficients lie in $\Zp$.
\end{proof}

\begin{remark}\label{ei:parity}
The following is not used. As $\om(-1)=-1$, the character $\psi_\ast\om^{1-m}$ is odd if and only if
$\psi_\ast(-1)=(-1)^m$. This happens for $\ast=\sharp$ in the rows $\rA$, $\rD$, $\rzeta$, and for $\ast=\flat$ in the
six rows with $m=2$. In these cases $\Lp(s,\psi_\ast\om^{1-m})$ is identically $0$ by \ref{it:KL3}. On the
other hand, a term of $J_\ast$ with $\chi_2=1$ requires $\psi_\ast(-1)=(-1)^{m+1}$ by
Proposition~\ref{prop:eis}\ref{it:eis-char}. So there is no such term in these cases, and $C_\ast=0$ by
\eqref{ei:eq-C}, as the values in Definition~\ref{def:psi} show.
\end{remark}

\subsection{The approximants as polynomials in \texorpdfstring{$x$}{x}}\label{ei:ss-poly}

\begin{lemma}\label{ei:poly}
For $\ast\in\{\sharp,\flat\}$ and $i\ge1$ there is a polynomial $R_i^{\ast}\in\Q[x]$ of degree at most $k_i$
with
\[
  \cG_i^{\ast}(\qm)=f_u(\qm)^{k_i}\,R_i^{\ast}\bigl(x(\qm)\bigr).
\]
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:modular}\ref{it:mod-e} to $g=\cG_i^{\ast}$ and $k=k_i$, and check its hypotheses.

\emph{Holomorphy and growth.} For $(c,\chi_2,d)\in J_\ast$ consider $E_{k_i}^{\chi_2,\psi_\ast}(\qm^d)$. Its weight
is $k_i\ge19$, its characters are trivial or primitive with $\chi_2\psi_\ast(-1)=(-1)^{k_i}$, and
$\operatorname{cond}(\chi_2)\operatorname{cond}(\psi_\ast)\,d$ divides $N$ by
Proposition~\ref{prop:eis}\ref{it:eis-char}, a condition that is symmetric in the two characters. So Quoted
result~\ref{qr:eis} applies to it with $(\chi_1,\chi_2)$ replaced by $(\chi_2,\psi_\ast)$. Therefore the finite linear
combination $\cG_i^{\ast}$ is holomorphic on $\HH$, and $\cG_i^{\ast}|_{k_i}\sigma$ is bounded on
$\operatorname{Im}\tau\ge1$ for every $\sigma\in\SL_2(\Z)$.

\emph{Invariance.} Let $\gamma\in\Gamma$ have lower row $(\gamma_{21},\gamma_{22})$. Suppose first that
$N\in\{6,8,9\}$, so $\Gamma=\Gamma_0(N)$. By Proposition~\ref{prop:eis}\ref{it:eis-char} all terms have
$\chi_2\psi_\ast=\chi_u^{\,m+1}$, so Quoted result~\ref{qr:eis} gives
\[
  \cG_i^{\ast}(\gamma\tau)=\chi_u(\gamma_{22})^{m+1}\,(\gamma_{21}\tau+\gamma_{22})^{k_i}\,\cG_i^{\ast}(\tau),
\]
while $f_u(\gamma\tau)^{k_i}=\chi_u(\gamma_{22})^{k_i}\,(\gamma_{21}\tau+\gamma_{22})^{k_i}\,f_u(\tau)^{k_i}$ by
Lemma~\ref{lem:modular}\ref{it:mod-a}. The character $\chi_u$ is quadratic, so $\chi_u(\gamma_{22})=\pm1$. If
$m=2$, then $k_i$ is odd and both factors are $\chi_u(\gamma_{22})$; if $m=3$, then $k_i$ is even and both
factors are $1$. So $\cG_i^{\ast}/f_u^{\,k_i}$ is invariant under $\Gamma$. Suppose now that $N=5$, so
$\Gamma=\Gamma_1(5)$, and the row is $\rD$ or $\reta$. Then $\gamma_{22}\equiv1$ modulo $5$. The conductors of
$\chi_2$ and $\psi_\ast$ divide $5$, so $\chi_2\psi_\ast(\gamma_{22})=1$ for every term, and $f_u$ is a form on
$\Gamma_1(5)$ without character. So $\cG_i^{\ast}$ and $f_u^{\,k_i}$ are multiplied by the same factor
$(\gamma_{21}\tau+\gamma_{22})^{k_i}$ under $\gamma$, and $\cG_i^{\ast}/f_u^{\,k_i}$ is again invariant under
$\Gamma$.

Hence $\cG_i^{\ast}=f_u^{\,k_i}\,R_i^{\ast}(x)$ with $R_i^{\ast}\in\C[x]$ of degree at most $k_i$. The
$\qm$-expansion of $\cG_i^{\ast}$ is rational by \eqref{ei:eq-Girat}, so $R_i^{\ast}\in\Q[x]$.
\end{proof}

For example, $\cG_i^{\sharp}=E_{k_i}^{\chi_{-3},\chi_{-3}}(\qm)$ for $\rzeta$, a form on $\Gamma_0(9)$ whose
character $\chi_{-3}^2$ is trivial; and $\cG_i^{\sharp}=-E_{k_i}^{1,\chi_5}(\qm)$ for $\reta$, a form on
$\Gamma_0(5)$ with character $\chi_5$, hence a form on $\Gamma_1(5)$ without character.

\subsection{The functions \texorpdfstring{$b_i$}{b\_i}}\label{ei:ss-bi}
By Corollary~\ref{cor:integral}\ref{it:int-f} and Definition~\ref{def:Omega}, for $m=2$ and for $m=3$,
\begin{equation}\label{ei:eq-fH}
  \tilde f=\Delta_u(x)^{m-2}\,f_u^{\,m-1},\qquad H(x)=\Delta_u(x)^{(m-2)(p-1)}\,F(\pi(x)),
\end{equation}
where $x=x(\qm)$ in the first formula. We have $\tilde f\in1+\qm\,\Z[[\qm]]$ and $H\in\Z[x]$, $H(0)=1$. Put
\[
  \cH=\tilde f^{\,p-1}\,F\bigl(\pi(x(\qm))\bigr)\in\Z[[\qm]].
\]

\begin{lemma}\label{ei:cH}
$\cH\in1+p\,\Zp[[\qm]]$, and $\cH^{-p^i}\in1+p^{i+1}\,\Zp[[\qm]]$ for every $i\ge0$.
\end{lemma}

\begin{proof}
By \eqref{eq:hasseunit}, a consequence of the Lucas congruence (Quoted result~\ref{qr:lucas}),
$y_0(t)^{p-1}F(t)\in1+p\,\Zp[[t]]$. We substitute $t=\pi(x(\qm))\in\qm\,\Z[[\qm]]$. As
$f=y_0(t(q))$, Corollary~\ref{cor:integral}\ref{it:int-q} gives $\tilde f=y_0\bigl(\pi(x(\qm))\bigr)$, and the first
statement follows. If $w\in1+p^{j}\,\Zp[[\qm]]$ with $j\ge1$, then the binomial formula gives
$w^p\in1+p^{j+1}\,\Zp[[\qm]]$. By induction $\cH^{p^i}\in1+p^{i+1}\,\Zp[[\qm]]$, and the inverse of such a series
has the same form.
\end{proof}

By Proposition~\ref{prop:Omega}\ref{it:Om-units}, $H(x)$ and $\Delta_u(x)$ are units of $\OOo$. So
\begin{equation}\label{ei:eq-bi}
  b_i^{\ast}:=\frac{R_i^{\ast}(x)\,\Delta_u(x)^{m-2}}{H(x)^{p^i}}
\end{equation}
is an element of $\OO$.

\begin{lemma}\label{ei:bi}
For $\ast\in\{\sharp,\flat\}$ and $i\ge1$,
$\ \Tay(b_i^{\ast})\bigl(x(\qm)\bigr)=\tilde f\cdot\cG_i^{\ast}\cdot\cH^{-p^i}$ in $K[[\qm]]$.
\end{lemma}

\begin{proof}
The map $\Tay$ is a ring homomorphism with $\Tay(x)=x$. So $\Tay(b_i^{\ast})$ is the right-hand side of
\eqref{ei:eq-bi}, computed in $K[[x]]$, where $H$ is invertible because $H(0)=1$. We substitute $x=x(\qm)$
and use Lemma~\ref{ei:poly}.

For $m=2$ we have $\tilde f=f_u$, $H(x)=F(x)=\cH\,f_u^{-(p-1)}$ and $k_i=(p-1)p^i-1$, so
\[
  \frac{R_i^{\ast}(x)}{H(x)^{p^i}}=\cG_i^{\ast}\,f_u^{-k_i}\cdot\cH^{-p^i}\,f_u^{(p-1)p^i}
   =f_u\,\cG_i^{\ast}\,\cH^{-p^i}=\tilde f\,\cG_i^{\ast}\,\cH^{-p^i}.
\]

For $m=3$ we have $\tilde f=\Delta_u(x)f_u^2$, hence
$\cH=\Delta_u(x)^{p-1}f_u^{2(p-1)}F(\pi(x))=f_u^{2(p-1)}\,H(x)$, and $k_i=2(p-1)p^i-2$. So
\[
  \frac{R_i^{\ast}(x)\,\Delta_u(x)}{H(x)^{p^i}}
   =\cG_i^{\ast}\,f_u^{-k_i}\cdot\Delta_u(x)\cdot\cH^{-p^i}\,f_u^{2(p-1)p^i}
   =\Delta_u(x)\,f_u^2\,\cG_i^{\ast}\,\cH^{-p^i}=\tilde f\,\cG_i^{\ast}\,\cH^{-p^i}. \qedhere
\]
\end{proof}

\subsection{The limit}\label{ei:ss-limit}

\begin{proof}[Proof of Proposition~\ref{prop:B}]
Let $\ast\in\{\sharp,\flat\}$. All series below are elements of $K[[\qm]]$ with bounded coefficients, and
$\norm{\tilde f}=1$. By Lemma~\ref{ei:bi},
\[
  \Tay(b_i^{\ast})\bigl(x(\qm)\bigr)-\tilde f\,\tilde{\cG}^{\ast}
   =\tilde f\,\cG_i^{\ast}\,\bigl(\cH^{-p^i}-1\bigr)+\tilde f\,\bigl(\cG_i^{\ast}-\tilde{\cG}^{\ast}\bigr).
\]
With Lemma~\ref{ei:cH} and Lemma~\ref{ei:conv} we obtain
\begin{equation}\label{ei:eq-limit}
  \bigl\lVert\Tay(b_i^{\ast})(x(\qm))-\tilde f\,\tilde{\cG}^{\ast}\bigr\rVert
   \le\max\Bigl(p^{-(i+1)}\,\sup_{j\ge1}\norm{\cG_j^{\ast}},\ \norm{\cG_i^{\ast}-\tilde{\cG}^{\ast}}\Bigr)
   \longrightarrow0\qquad(i\to\infty).
\end{equation}

By Proposition~\ref{prop:Omega}\ref{it:Om-tay} the norm of an element $b$ of $\OO$ is the Gauss norm of
$\Tay(b)$, and also the Gauss norm of the series $\Tay(b)(x(\qm))$. Therefore
\[
  \norm{b_i^{\ast}-b_j^{\ast}}=\bigl\lVert\Tay(b_i^{\ast})(x(\qm))-\Tay(b_j^{\ast})(x(\qm))\bigr\rVert ,
\]
and by \eqref{ei:eq-limit} the sequence $(b_i^{\ast})_{i\ge1}$ is a Cauchy sequence in $\OO$. It has a
limit in $\OO$. To see this, note that for $b\in\OO$ and $k\in\Z$ the inequality
$\norm b\le p^{-k}$ means that $b\in p^k\,\OOo$, because $\OOo$ is $p$-adically separated
(Proposition~\ref{prop:Omega}\ref{it:Om-ring}). Choose $i_0$ such that $\norm{b_i^{\ast}-b_{i_0}^{\ast}}\le1$ for
all $i\ge i_0$. The elements $b_i^{\ast}-b_{i_0}^{\ast}$ with $i\ge i_0$ lie in $\OOo$ and form a Cauchy sequence
for the $p$-adic topology, which converges because $\OOo$ is $p$-adically complete
(Proposition~\ref{prop:Omega}\ref{it:Om-ring}).

Let $b^{\ast}\in\OO$ be the limit of the $b_i^{\ast}$. The Gauss norm of
$\Tay(b^{\ast})(x(\qm))-\Tay(b_i^{\ast})(x(\qm))$ is $\norm{b^{\ast}-b_i^{\ast}}$ and tends to $0$. With
\eqref{ei:eq-limit} we conclude that $\Tay(b^{\ast})(x(\qm))=\tilde f\,\tilde{\cG}^{\ast}$. This is
\eqref{ei:eq-goal}, for $\ast=\sharp$ and for $\ast=\flat$, and Proposition~\ref{prop:B} is proved.
\end{proof}

\begin{remark}\label{ei:inputs}
The proof uses neither Proposition~\ref{prop:W} nor Proposition~\ref{prop:A}. The lift of Frobenius of
Proposition~\ref{prop:lift} enters only through the factor $g_\varphi$ in the definition of $\OO$; the element
$\varphi$ is not used. Of Proposition~\ref{prop:Omega} the proof uses \ref{it:Om-ring}, \ref{it:Om-tay} and the
statement of \ref{it:Om-units} on $H(x)$ and $\Delta_u(x)$. Of the numbers $r$, $r_0$ it uses only the
definition \eqref{eq:rdef}, not the values.
\end{remark}

%% file: sec8-weight.tex
\section{The weight argument and the proof of Theorem~\ref{thm:A}}\label{sec:weight}

Propositions~\ref{prop:A} and~\ref{prop:B} say that certain combinations of $f$ with $\Ush$, $\Ufl$
and constants lie in the ring $\OO$ of Definition~\ref{def:Omega}. In this section we show that $f$
itself does not lie in $\OO$ (Proposition~\ref{prop:C}). Theorem~\ref{thm:A} follows by comparing the
constants. The proof that $f\notin\OO$ is an argument on weights modulo $p$: if $f$ were in $\OO$, its
reduction would be a rational function whose $(p-1)$-st power is the inverse of the reduced Hasse
polynomial, and the zeros of that polynomial have the wrong multiplicities.

As in \eqref{eq:standing}, $S$ is one of the twelve rows, $p\ge5$ is a prime with $\cond p$, and
$u$ is the Zagier row attached to $S$. By the remark after Definition~\ref{def:Gp}, $\cond p$ also holds
for $u$.

\subsection{The reduced Hasse polynomial of a Zagier row}\label{we:ss-hasse}
In this subsection we work on the line of the Zagier row $u$ and write $t$ for its coordinate, as in
Section~\ref{ss:operator}. Let $F_u=\sum_{n=0}^{p-1}u(n)t^n$ be the Hasse polynomial of $u$
(Definition~\ref{def:hasse}) and $L_u$ the operator \eqref{eq:L} of $u$; the letters $\ell$, $c_0$ and
$\beta$ belong to the row $u$. The operator $L_u$ has coefficients in $\Z[t]$, so it has a reduction
$\red L_u$, which acts on $\Fpbar[t]$. Let $\red t_1,\red t_2$ be the
zeros of $\red\Delta_u$ in $\Fpbar$.

\begin{lemma}\label{lem:hasse}
Let $u$ be a Zagier row and $p$ a prime as in \eqref{eq:standing}. The elements $\red t_1,\red t_2$ are
non-zero and distinct, and
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{we:h-L} $\red L_u\,\red F_u=0$;
\item\label{we:h-deg} $\deg\red F_u=p-1$ and $\red F_u(0)=1$;
\item\label{we:h-sing} $\red F_u(\red t_1)\ne0$ and $\red F_u(\red t_2)\neq0$;
\item\label{we:h-simple} every zero of $\red F_u$ in $\Fpbar$ is simple.
\end{enumerate}
In particular $\red F_u$ has $p-1$ distinct zeros in $\Fpbar$.
\end{lemma}

\begin{proof}
\emph{The points $\red t_1,\red t_2$.} We have $\red\Delta_u=1-\red\ell\,t-\red c_0\,t^2$. Its degree is
$2$ because $p\nmid c_0$, its zeros are non-zero because $\red\Delta_u(0)=1$, and they are distinct
because $p$ is odd and does not divide the discriminant $\ell^2+4c_0$. Hence both zeros are simple, and
$\red\Delta_u'(\red t_i)\ne0$, where $'$ denotes $\dt$.

\emph{Proof of \ref{we:h-L}.} The coefficient of $t^n$ in $L_u\sum_nw_nt^n$ is
$n^2w_n-\beta(n-1)w_{n-1}-c_0(n-1)^2w_{n-2}$. We apply this with $w_n=u(n)$ for $0\le n\le p-1$ and
$w_n=0$ for all other $n$. For $0\le n\le p-1$ the coefficient of $t^n$ in $L_uF_u$ is $0$: for
$n=0$ all three terms vanish, and for $1\le n\le p-1$ this is the recurrence \eqref{eq:rec} at $n-1$. For
$n=p$ the coefficient is $-\beta(p-1)u(p-1)-c_0(p-1)^2u(p-2)$, which is $-p^2u(p)$ by \eqref{eq:rec} at
$p-1$. For $n=p+1$ it is $-c_0\,p^2\,u(p-1)$, and for $n>p+1$ it is $0$. So
\[
  L_uF_u=-p^2\bigl(u(p)\,t^p+c_0\,u(p-1)\,t^{p+1}\bigr),
\]
and the reduction of the right side is $0$.

\emph{Proof of \ref{we:h-deg}.} Since $u(0)=1$, we have $\red F_u(0)=1$; in particular
$\red F_u\neq0$. Let $\delta\le p-1$ be the degree of $\red F_u$ and $\gamma\ne0$ its leading coefficient. The
coefficient of $t^{\delta+2}$ in $\red L_u\red F_u$ is $-\red c_0(\delta+1)^2\gamma$. It is $0$ by
\ref{we:h-L}, and $p\nmid c_0$; so $p$ divides $\delta+1$. Since $1\le\delta+1\le p$, we get
$\delta=p-1$.

\emph{The operator in terms of $\dt$.} By Lemma~\ref{lem:operator}(1) with $m=2$, together with
\eqref{eq:Aops}, $L_u=\Delta_u\theta^2+\theta(\Delta_u)\,\theta+A_0$ with $A_0\in\Z[t]$. Here
$\theta=t\,\dt$, $\theta^2=t^2\dt^2+t\,\dt$ and $\theta(\Delta_u)=t\,\Delta_u'$. Hence
\begin{equation}\label{eq:weight-L}
  \red L_u=t^2\,\red\Delta_u\,\dt^2+\bigl(t\,\red\Delta_u+t^2\,\red\Delta_u'\bigr)\,\dt+\red A_0 .
\end{equation}
Let $\tau\in\Fpbar$ be a zero of $\red F_u$ and $k$ its multiplicity. Then $\tau\ne0$ and
$1\le k\le p-1$, by \ref{we:h-deg}. Put $z=t-\tau$ and write $\red F_u=z^k\,\Phi$ with
$\Phi\in\Fpbar[t]$ and $\Phi(\tau)\ne0$. The Leibniz rule gives
\begin{equation}\label{eq:weight-leibniz}
  \dt(z^k\Phi)=k\,z^{k-1}\Phi+z^k\Phi',\qquad
  \dt^2(z^k\Phi)=k(k-1)\,z^{k-2}\Phi+2k\,z^{k-1}\Phi'+z^k\Phi'' ,
\end{equation}
where the first term of the second formula is read as $0$ if $k=1$. We expand
$\red L_u\red F_u=0$ in powers of $z$.

\emph{Proof of \ref{we:h-sing}.} Suppose that $\tau=\red t_i$. Write $\red\Delta_u=z\,\Delta_1$ with
$\Delta_1\in\Fpbar[t]$; then $\Delta_1(\tau)=\red\Delta_u'(\tau)\ne0$. We determine the coefficient of
$z^{k-1}$ in $\red L_u(z^k\Phi)$ from \eqref{eq:weight-L} and \eqref{eq:weight-leibniz}.
\begin{itemize}
\item The term $t^2\red\Delta_u\,\dt^2=t^2z\,\Delta_1\,\dt^2$ contributes
  $\tau^2\,\red\Delta_u'(\tau)\,\Phi(\tau)\,k(k-1)$.
\item The term $t^2\red\Delta_u'\,\dt$ contributes $\tau^2\,\red\Delta_u'(\tau)\,\Phi(\tau)\,k$.
\item The terms $t\,\red\Delta_u\,\dt=t\,z\,\Delta_1\,\dt$ and $\red A_0$ map $z^k\Phi$ to multiples of
  $z^k$ and contribute $0$.
\end{itemize}
The sum is $\tau^2\,\red\Delta_u'(\tau)\,\Phi(\tau)\,k^2$. It must vanish, and the first three factors are
non-zero; so $p$ divides $k^2$. This is impossible for $1\le k\le p-1$. Hence $\red F_u(\red t_i)\ne0$ for
$i=1,2$.

\emph{Proof of \ref{we:h-simple}.} By \ref{we:h-sing} and \ref{we:h-deg} the zero $\tau$ satisfies
$\tau\,\red\Delta_u(\tau)\ne0$. Suppose that $k\ge2$. In $\red L_u(z^k\Phi)$ the terms with $\dt$ and
with $\red A_0$ are multiples of $z^{k-1}$. So the coefficient of $z^{k-2}$ comes from
$t^2\red\Delta_u\,\dt^2$ alone and is $\tau^2\,\red\Delta_u(\tau)\,\Phi(\tau)\,k(k-1)$. It must vanish,
so $p$ divides $k(k-1)$. This is impossible for $2\le k\le p-1$. Hence $k=1$.

The last assertion follows from \ref{we:h-deg} and \ref{we:h-simple}.
\end{proof}

\subsection{The series \texorpdfstring{$f$}{f} is not in \texorpdfstring{$\OO$}{O(Omega)}}\label{we:ss-C}
We return to an arbitrary row $S$ and to the coordinates $x$ on the line of $u$ and $t=\pi(x)$ on the
line of $S$. The series $f$ of Definition~\ref{def:canonical}, read in $K[[x]]$, is $f=y_0(\pi(x))$. Since
the $S(n)$ are integers and $\pi(x)\in x\,\Z[[x]]$, it lies in $\Zp[[x]]$ and has constant term $1$.

\begin{proposition}\label{prop:C}
Let $S$ be one of the twelve rows and $p$ a prime as in \eqref{eq:standing}. The series
$f=y_0(\pi(x))\in\Zp[[x]]$ does not lie in $\OO$; that is, there is no $a\in\OO$ with $\Tay(a)=f$.
\end{proposition}

\begin{proof}
Suppose that $a\in\OO$ and $\Tay(a)=f$.

\emph{Step 1: reduction of $a$.} The Gauss norm of $f$ is $1$, because $f\in\Zp[[x]]$ has constant term
$1$. By Proposition~\ref{prop:Omega}\ref{it:Om-tay}, $\norm a=1$; so $a\in\OOo$ and $a\notin p\,\OOo$. Let
$\red a$ be the class of $a$ in $\OOo/p\,\OOo$. By Proposition~\ref{prop:Omega}\ref{it:Om-ring},
$\OOo/p\,\OOo=\Fp[x,1/\red G]$, where $G$ is the polynomial of Definition~\ref{def:Omega}. So
$\red a$ is an element of the field $\Fp(x)$. Since $G(0)\in\Zp^\times$, all elements of
$\Fp[x,1/\red G]$ are regular at $x=0$.

The expansion of $\red a$ at $x=0$ is the reduction $\red f\in\Fp[[x]]$ of $f$. Indeed, for
$b\in\Zp[x,1/G]$ the reduction of $\Tay(b)$ is the expansion at $0$ of the reduction of $b$. By the
definition of $\OOo$ as a $p$-adic completion we can write $a=b+p\,a'$ with $b\in\Zp[x,1/G]$ and
$a'\in\OOo$. Here $\Tay(p\,a')\in p\,\Zp[[x]]$ by Proposition~\ref{prop:Omega}\ref{it:Om-tay}. So $a$ and
$b$ have the same reduction, and so have $\Tay(a)$ and $\Tay(b)$.

\emph{Step 2: the Lucas congruence.} Let $F$ be the Hasse polynomial of $S$, and let
$\red\pi(x)\in\Fp(x)$ be the reduction of $\pi(x)$; so $\red\pi(x)=x$ if $m=2$ and
$\red\pi(x)=-x/\red\Delta_u(x)$ if $m=3$. By \eqref{eq:hasseunit}, which is a consequence of the Lucas
congruence (Quoted result~\ref{qr:lucas}), $y_0(t)^{p-1}F(t)\in1+p\,\Zp[[t]]$. We substitute
$t=\pi(x)\in x\,\Z[[x]]$ and reduce modulo $p$:
\begin{equation}\label{eq:weight-lucas}
  \red f^{\,p-1}\;\red F\bigl(\red\pi(x)\bigr)=1\qquad\text{in }\Fp[[x]] .
\end{equation}
The rational function $\red F(\red\pi(x))$ is regular at $x=0$, because $\red\Delta_u(0)=1$. The expansion
at $x=0$ is an injective ring homomorphism from the ring of rational functions in $\Fp(x)$ that are
regular at $0$ to $\Fp[[x]]$. By Step~1, \eqref{eq:weight-lucas} therefore gives
\begin{equation}\label{eq:weight-power}
  \red a^{\,p-1}\;\red F\bigl(\red\pi(x)\bigr)=1\qquad\text{in }\Fp(x) .
\end{equation}
For $\tau\in\Fpbar$ let $\ord_\tau$ be the order of vanishing at $x=\tau$ on $\Fpbar(x)^\times$. By
Lemma~\ref{lem:hasse} (with $x$ for the coordinate on the line of $u$) the polynomial $\red F_u(x)$ has
degree $p-1\ge1$ and only simple zeros. We choose a zero $\tau\in\Fpbar$ of $\red F_u$; so
$\ord_\tau(\red F_u)=1$.

\emph{Step 3: the case $m=2$.} Here $S=u$, $F=F_u$ and $\red\pi(x)=x$. Taking $\ord_\tau$ in
\eqref{eq:weight-power} we get $(p-1)\ord_\tau(\red a)+1=0$. So $p-1$ divides $1$, which contradicts
$p-1\ge4$.

\emph{Step 4: the case $m=3$.} Here $S=v$ is the partner of $u$ and $F=F_v$. Write $y_{0,u}$ for the
series $y_0$ of the row $u$. Quoted result~\ref{qr:clausen} says that $f=\Delta_u(x)\,y_{0,u}(x)^2$. We
reduce this modulo $p$ and take the $(p-1)$-st power:
\[
  \red f^{\,p-1}=\red\Delta_u(x)^{p-1}\,\bigl(\red y_{0,u}(x)^{p-1}\bigr)^2
  \qquad\text{in }\Fp[[x]] .
\]
The Lucas congruence also holds for the row $u$, and \eqref{eq:hasseunit} for $u$ gives
$\red y_{0,u}(x)^{p-1}\,\red F_u(x)=1$. The Lucas congruence for $v$ is \eqref{eq:weight-lucas}. So
\begin{equation}\label{eq:weight-FvFu}
  \red F_v\bigl(\red\pi(x)\bigr)=\red f^{\,-(p-1)}=\frac{\red F_u(x)^2}{\red\Delta_u(x)^{p-1}} ,
\end{equation}
first in $\Fp[[x]]$ and then, both sides being rational functions regular at $0$, in $\Fp(x)$. We insert
\eqref{eq:weight-FvFu} in \eqref{eq:weight-power} and obtain
\[
  \Bigl(\frac{\red a}{\red\Delta_u(x)}\Bigr)^{p-1}\,\red F_u(x)^2=1\qquad\text{in }\Fp(x) .
\]
Taking $\ord_\tau$ we get $(p-1)\ord_\tau(\red a/\red\Delta_u)+2=0$. So $p-1$ divides $2$, which
contradicts $p-1\ge4$.
\end{proof}

\begin{remark}\label{we:rem-hyp}
The hypotheses on $p$ enter the proof of Proposition~\ref{prop:C}, apart from the results of the
earlier sections which it uses, as follows. That $p\nmid c_0$ gives $\deg\red\Delta_u=2$ and
$\deg\red F_u=p-1$, so that $\red F_u$ is not constant. That $p$ is odd and $p\nmid\ell^2+4c_0$ gives
$\red t_1\ne\red t_2$, hence $\red\Delta_u'(\red t_i)\ne0$; this was used to show that
$\red F_u(\red t_i)\ne0$, and thereby that all zeros of $\red F_u$ are simple.
The inequality $p\ge5$ is used through $p-1>2$ in the case $m=3$; in the case $m=2$ the inequality
$p-1\ge2$ would do. For the two pairs excluded by \eqref{eq:standing} the argument fails. For
$\rD$ and $p=5$ one has $\red F=(t-2)^4=\red\Delta^2$, so \eqref{eq:hasseunit} gives
$\red y_0=1/(1-3t)$. For $\reta$ and $p=5$ the integers $S(1),\dots,S(4)$, which are $5,35,275,2275$, are
divisible by $5$, so $\red F=1$ and $\red y_0=1$. In both cases $\red y_0$ is a rational function, and
there is no contradiction.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:A}}\label{we:ss-thmA}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $S$ be one of the twelve rows and $p\ge5$ a prime with $\cond p$. Let $\psi$, $r$ and $r_0$ be as in
Definition~\ref{def:psi}. We have to show that
\begin{align}
  \lambda&=-\psi(p)\,p^m\,r\,\Lp(m,\psi\om^{1-m})\quad\text{and}\quad\qj m=c_0\lambda,
    \label{eq:weight-I}\\
  \pj m&=p^m\,r_0\,\Lp(m,\om^{1-m}),\label{eq:weight-II}
\end{align}
that both sides of \eqref{eq:weight-II} are $0$ if $m=2$, and that \eqref{eq:weight-II} reads
$\pj3=r_0\,p^3\zetap(3)$ if $m=3$.

We recall the series of Propositions~\ref{prop:A} and~\ref{prop:B}. They are elements of $K[[q]]$, and
$\mu=\kappa p^m$ is the constant of \eqref{eq:second}:
\begin{align*}
  \Ash&=f\cdot\bigl(\mu\,\Ush-\Ush(q^p)+\lambda\bigr),&
  \Gsh&=\Ush-\mu^{-1}\,\Ush(q^p)-r\,\Lp(m,\psi\om^{1-m}),\\
  \Afl&=f\cdot\bigl(p^m\,\Ufl-\Ufl(q^p)+\pj m\bigr),&
  \Gfl&=\Ufl-p^{-m}\,\Ufl(q^p)+r_0\,\Lp(m,\om^{1-m}).
\end{align*}
All constants in these formulas lie in $K=\Qp$: we have $\lambda,\pj m\in\Qp$ and $r,r_0\in\Q$, and the
two values of $\Lp$ are in $\Qp$ by Quoted result~\ref{qr:KL}\ref{it:KL1} and continuity, because $\psi$
and $\om$ take their values in $\Zp$. By Proposition~\ref{prop:A} the series $\Ash$ and $\Afl$
lie in $\OO$, and by Proposition~\ref{prop:B} the series $f\,\Gsh$ and $f\,\Gfl$ lie in $\OO$. The ring
$\OO$ is a $K$-vector space and $\Tay$ is $K$-linear, so $K$-linear combinations of series which lie in
$\OO$ lie in $\OO$.

\emph{The constant $\lambda$.} Since
$\mu\,\Gsh=\mu\,\Ush-\Ush(q^p)-\mu\,r\,\Lp(m,\psi\om^{1-m})$, we have
\begin{equation}\label{eq:weight-sharp}
  \Ash-\mu\,f\,\Gsh=\bigl(\lambda+\mu\,r\,\Lp(m,\psi\om^{1-m})\bigr)\,f .
\end{equation}
The left side lies in $\OO$. If the constant in front of $f$ on the right were non-zero, we could divide
by it, and $f$ would lie in $\OO$, against Proposition~\ref{prop:C}. So
$\lambda=-\mu\,r\,\Lp(m,\psi\om^{1-m})$. Here $\mu=\kappa\,p^m=\psi(p)\,p^m$, because $\kappa=\psi(p)$ in every
row by \ref{it:R2} and the table in Definition~\ref{def:psi}. This is the first equation in
\eqref{eq:weight-I}. The second, $\qj m=c_0\lambda$, does not follow from the first. It is a separate
fact on the rule near $n=0$, proved in Proposition~\ref{prop:P0}\ref{it:P0-lam}.

\emph{The constant $\pj m$.} Since
$p^m\,\Gfl=p^m\,\Ufl-\Ufl(q^p)+p^m\,r_0\,\Lp(m,\om^{1-m})$, we have
\begin{equation}\label{eq:weight-flat}
  \Afl-p^m\,f\,\Gfl=\bigl(\pj m-p^m\,r_0\,\Lp(m,\om^{1-m})\bigr)\,f .
\end{equation}
Again the left side lies in $\OO$, and by Proposition~\ref{prop:C} the constant in front of $f$ vanishes.
This is \eqref{eq:weight-II}.

If $m=3$, then $\Lp(3,\om^{-2})=\zetap(3)$ by definition, and \eqref{eq:weight-II} reads
$\pj3=r_0\,p^3\,\zetap(3)$. If $m=2$, then $\pj2=0$ by Proposition~\ref{prop:P0}\ref{it:P0-one}. The
character $\om^{-1}$ is odd, because $\om(-1)=-1$; so $\Lp(2,\om^{-1})=0$ by
Quoted result~\ref{qr:KL}\ref{it:KL3}. Hence both sides of \eqref{eq:weight-II} are $0$ for $m=2$,
whatever the value of $r_0$ is.
\end{proof}

%% file: sec9-super.tex
\section{Supercongruences}\label{sec:super}

In this section we prove Theorem~\ref{thm:B} and Corollaries~\ref{cor:C} and~\ref{cor:D}. This is the
only section of the paper that uses the size law \ref{it:R6}. Besides the size law, the rule
\eqref{eq:rule} at the digit $0$ and the integrality of the numbers $S(n)$, everything we use is
contained in Theorem~\ref{thm:A}, Proposition~\ref{prop:P0} and Quoted result~\ref{qr:KL}. The one
exception is the integrality of the numbers $U_n$ in Corollary~\ref{cor:D}, for which we use the Lucas
congruences (Quoted result~\ref{qr:lucas}) at the primes $2$ and $3$. Remark~\ref{rem:minus}, at the
end of the section, uses in addition the rule at the digit $-1$, the reflection formula \ref{it:R3}
and the value of $\kappa$ \ref{it:R2}.

As in \eqref{eq:standing}, $p\ge5$ is a prime with $\cond p$. For $a,b\in\Qp$ and an integer $k\ge0$ the
congruence $a\equiv b\pmod{p^k}$ means that $a-b\in p^k\Zp$.

\subsection{The proof of Theorem \texorpdfstring{\ref{thm:B}}{B}}\label{ss:superB}

Recall that $\wt(j)=\min_{M\ge j}\bigl(M-\vp(M!)\bigr)$.

\begin{lemma}\label{su:wt}
Let $p\ge5$. Then $\wt(j)=j$ for $0\le j\le4$, and $\wt(j)\ge4$ for all $j\ge4$. In particular
$\wt(j)\ge3$ for all $j\ge3$.
\end{lemma}

\begin{proof}
Put $g(M)=M-\vp(M!)$ for integers $M\ge0$. If $M<p$, then $\vp(M!)=0$ and $g(M)=M$. Let $M\ge p$. By
Legendre's formula $\vp(M!)=(M-\sigma)/(p-1)$, where $\sigma\ge1$ is the sum of the digits of $M$ in
base $p$. So $\vp(M!)\le(M-1)/(p-1)$ and
\[
  g(M)\ \ge\ M-\frac{M-1}{p-1}\ =\ \frac{(p-2)M+1}{p-1}.
\]
The right side is increasing in $M$, and at $M=p$ it equals $(p-1)^2/(p-1)=p-1$. Hence
$g(M)\ge p-1\ge4$ for all $M\ge p$.

Let $0\le j\le4$. Then $j<p$ and $g(j)=j$. For $M\ge j$ we have $g(M)=M\ge j$ if $M<p$, and
$g(M)\ge4\ge j$ if $M\ge p$. So $\wt(j)=j$. The function $\wt$ is non-decreasing by its definition;
therefore $\wt(j)\ge\wt(4)=4$ for $j\ge4$ and $\wt(j)\ge\wt(3)=3$ for $j\ge3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $S$ be one of the twelve rows and $p$ a prime as in \eqref{eq:standing}. We have to prove that for
all integers $n\ge0$
\begin{equation}\label{eq:super-S1}
  S(pn)\equiv S(n)-c_0\,\psi(p)\,r\,p^2\,\Lp(2,\psi\om^{-1})\,n^2\,S(n-1)\pmod{p^3}
\end{equation}
if $m=2$, and
\begin{equation}\label{eq:super-S2}
  S(pn)\equiv S(n)+p^3n^3\Bigl[r_0\,\Lp(3,\om^{-2})\,S(n)
     -c_0\,\psi(p)\,r\,\Lp(3,\psi\om^{-2})\,S(n-1)\Bigr]\pmod{p^4}
\end{equation}
if $m=3$.

Let $n\ge0$ be an integer. The rule \eqref{eq:rule} at the digit $d=0$ is
\begin{equation}\label{eq:super-rule}
  S(pn)=P_0(n)\,S(n)+Q_0(n)\,S(n-1),\qquad
  P_0(n)=\sum_{j\ge0}\pj j\,n^j,\quad Q_0(n)=\sum_{j\ge0}\qj j\,n^j .
\end{equation}
By the size law \ref{it:R6}, $P_0$ and $Q_0$ lie in $\Lambda_p$, so
\begin{equation}\label{eq:super-size}
  \vp(\pj j)\ge\wt(j)\quad\text{and}\quad\vp(\qj j)\ge\wt(j)\qquad\text{for all }j\ge0 .
\end{equation}
The two series in \eqref{eq:super-rule} converge at the integer $n$, and the sum of a convergent series
whose terms lie in $p^k\Zp$ lies in $p^k\Zp$. The numbers $S(n)$ and $S(n-1)$ are integers. So all
terms with coefficients in $p^k\Zp$ may be omitted from \eqref{eq:super-rule} modulo $p^k$.

\smallskip
\emph{The case $m=2$.} By Proposition~\ref{prop:P0}\ref{it:P0-one}, $\pj0=1$ and $\pj1=\pj2=0$. By
Proposition~\ref{prop:P0}\ref{it:P0-div}, $\qj0=\qj1=0$. By \eqref{eq:super-size} and
Lemma~\ref{su:wt}, all $\pj j$ and $\qj j$ with $j\ge3$ lie in $p^3\Zp$. Hence
\[
  S(pn)\equiv S(n)+\qj2\,n^2\,S(n-1)\pmod{p^3}.
\]
By Theorem~\ref{thm:A}(I), $\qj2=c_0\lambda=-c_0\,\psi(p)\,p^2\,r\,\Lp(2,\psi\om^{-1})$. This is
\eqref{eq:super-S1}.

\smallskip
\emph{The case $m=3$.} By Proposition~\ref{prop:P0}\ref{it:P0-one}, $\pj0=1$, $\pj1=\pj2=0$ and
$\pj4=0$. By Proposition~\ref{prop:P0}\ref{it:P0-div}, $\qj0=\qj1=\qj2=0$. By \eqref{eq:super-size} and
Lemma~\ref{su:wt}, all $\pj j$ with $j\ge5$ and all $\qj j$ with $j\ge4$ lie in $p^4\Zp$. Hence
\[
  S(pn)\equiv S(n)+n^3\bigl(\pj3\,S(n)+\qj3\,S(n-1)\bigr)\pmod{p^4}.
\]
By Theorem~\ref{thm:A}, parts (II) and (I),
\[
  \pj3=r_0\,p^3\,\Lp(3,\om^{-2}),\qquad
  \qj3=c_0\lambda=-c_0\,\psi(p)\,p^3\,r\,\Lp(3,\psi\om^{-2}).
\]
This is \eqref{eq:super-S2}.

\smallskip
For $n=0$ both statements read $S(0)\equiv S(0)$, since $S(-1)=0$.
\end{proof}

\subsection{The values \texorpdfstring{$\Lp(m,\psi\om^{1-m})$}{Lp(m, psi omega\^{}(1-m))} modulo
\texorpdfstring{$p$}{p}}\label{ss:superbern}

\begin{lemma}\label{lem:bern}
Let $p\ge5$ be a prime and $m\in\{2,3\}$. Let $\psi$ be the trivial character or a primitive Dirichlet
character of conductor prime to $p$, with values in $\{0,\pm1\}$, and put $\chi=\psi\om^{1-m}$. If $\chi$
is even, then $\Lp(m,\chi)\in\Zp$, $B_{p-m,\psi}\in\Zp$ and
\[
  \Lp(m,\chi)\equiv\frac{B_{p-m,\psi}}{m}\pmod p .
\]
If $\chi$ is odd, then $\Lp(m,\chi)=0$.
\end{lemma}

\begin{proof}
Let $f_\psi$ be the conductor of $\psi$. The character $\om$ has order $p-1$ and conductor $p$, and
$1\le m-1\le2<p-1$; so $\om^{1-m}$ is a non-trivial character of conductor $p$. Since $p\nmid f_\psi$, the
product $\chi=\psi\om^{1-m}$ is primitive of conductor $f_\psi\,p$. In particular $\chi\ne1$, and the
conductor of $\chi$ is not divisible by $p^2$. Hence \ref{it:KL4} applies to $\chi$.

If $\chi$ is odd, then $\Lp(\cdot,\chi)$ is identically $0$ by \ref{it:KL3}.

Let $\chi$ be even. By \ref{it:KL4} the values of $\Lp(\cdot,\chi)$ at integers lie in $\Zp$ and are
congruent to each other modulo $p$. Put $k=p-m$; then $k\ge2$ because $p\ge5$ and $m\le3$. We compare the
values at the integers $m$ and $1-k$. The primitive character attached to
$\chi\om^{-k}=\psi\om^{1-m-p+m}=\psi\om^{1-p}$ is $\psi$, so \ref{it:KL1} at $n=k$ reads
\begin{equation}\label{eq:super-interp}
  \Lp(1-k,\chi)=-\bigl(1-\psi(p)\,p^{k-1}\bigr)\,\frac{B_{k,\psi}}{k}.
\end{equation}
Here $k-1\ge1$ and $k\equiv-m\not\equiv0\pmod p$. Therefore the factor
$\epsilon=-\bigl(1-\psi(p)p^{k-1}\bigr)/k$ is a unit of $\Zp$ with $\epsilon\equiv-1/k\equiv1/m$ modulo
$p$. Since $\Lp(1-k,\chi)\in\Zp$, it follows from \eqref{eq:super-interp} that
$B_{p-m,\psi}=B_{k,\psi}=\epsilon^{-1}\Lp(1-k,\chi)$ lies in $\Zp$, and
\[
  \Lp(m,\chi)\equiv\Lp(1-k,\chi)=\epsilon\,B_{p-m,\psi}\equiv\frac{B_{p-m,\psi}}m\pmod p .\qedhere
\]
\end{proof}

The lemma applies to every row: the character $\psi$ of Definition~\ref{def:psi} is $1$, $\chi_{-3}$,
$\chi_{-4}$ or $\chi_5$, of conductor $1$, $3$, $4$ or $5$, and this conductor is prime to $p$, because
$p\ge5$ and because $p=5$ is excluded for the row $\reta$, the only one with $\psi=\chi_5$, by
\eqref{eq:standing}. (For $p=5$ the character $\chi_5\,\om^{-2}$ would be trivial.) Since $\om(-1)=-1$,
we have $\chi(-1)=(-1)^{m-1}\psi(-1)$. So for $m=2$ the character $\psi\om^{-1}$ is even for the rows
$\rB,\rC,\rE,\rF$, where $\psi$ is odd, and it is odd for $\rA$ and $\rD$, where $\psi=1$. For $m=3$ the
character $\psi\om^{-2}$ is even for $\rgamma,\rdelta,\ralpha,\repsilon,\reta$, where $\psi$ is even, and
it is odd for $\rzeta$, where $\psi=\chi_{-3}$. The character $\om^{-2}$ is even. For $\psi=1$ and $m=3$ the
lemma says that
\begin{equation}\label{eq:super-zeta}
  \zetap(3)=\Lp(3,\om^{-2})\equiv\frac{B_{p-3}}3\pmod p,\qquad B_{p-3}\in\Zp ;
\end{equation}
here $B_{p-3,1}=B_{p-3}$ is the ordinary Bernoulli number, because $p-3\ge2$, so that the two conventions
for the first Bernoulli number play no role.

\subsection{The proof of Corollary \texorpdfstring{\ref{cor:C}}{C}}\label{ss:superC}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
Let $B_k(x)$ be the Bernoulli polynomials and $B_k=B_k(0)$. The Euler numbers $E_n$ are defined by
$\operatorname{sech}t=\sum_{n\ge0}E_n\,t^n/n!$; so $E_0=1$, $E_2=-1$, $E_4=5$ and $E_n=0$ for odd $n$. The
Euler numbers are integers: comparing coefficients in $\cosh t\cdot\operatorname{sech}t=1$ gives
$E_{2n}=-\sum_{i<n}\binom{2n}{2i}E_{2i}$ for $n\ge1$. We have to prove the following twelve congruences,
for every prime $p$ as in \eqref{eq:standing} and all integers $n\ge0$. For the Zagier rows, modulo $p^3$:
\begin{equation}\label{eq:super-C2}
\begin{aligned}
 \rA,\ \rD:&\quad S(pn)\equiv S(n),\\
 \rB:&\quad S(pn)\equiv S(n)+\tfrac32\,\leg p3\,p^2\,B_{p-2}\bigl(\tfrac13\bigr)\,n^2\,S(n-1),\\
 \rC:&\quad S(pn)\equiv S(n)+\tfrac12\,\leg p3\,p^2\,B_{p-2}\bigl(\tfrac13\bigr)\,n^2\,S(n-1),\\
 \rF:&\quad S(pn)\equiv S(n)+5\,\leg p3\,p^2\,B_{p-2}\bigl(\tfrac13\bigr)\,n^2\,S(n-1),\\
 \rE:&\quad S(pn)\equiv S(n)+8\,\leg{-1}p\,p^2\,E_{p-3}\,n^2\,S(n-1).
\end{aligned}
\end{equation}
For the rows with $m=3$, modulo $p^4$:
\begin{equation}\label{eq:super-C3}
\begin{aligned}
 \rgamma:&\quad S(pn)\equiv S(n)-\tfrac1{18}\,p^3\,B_{p-3}\,n^3\bigl(17\,S(n)-S(n-1)\bigr),\\
 \rdelta:&\quad S(pn)\equiv S(n)+\tfrac16\,p^3\,B_{p-3}\,n^3\bigl(39\,S(n-1)-S(n)\bigr),\\
 \ralpha:&\quad S(pn)\equiv S(n)+\tfrac29\,p^3\,B_{p-3}\,n^3\bigl(28\,S(n-1)-S(n)\bigr),\\
 \repsilon:&\quad S(pn)\equiv S(n)+\tfrac1{24}\,p^3\,B_{p-3}\,n^3\bigl(28\,S(n-1)-13\,S(n)\bigr),\\
 \rzeta:&\quad S(pn)\equiv S(n)-\tfrac49\,p^3\,B_{p-3}\,n^3\,S(n),\\
 \reta:&\quad S(pn)\equiv S(n)+\tfrac{125}6\,\leg p5\,p^3\,B_{p-3,\chi_5}\,n^3\,S(n-1).
\end{aligned}
\end{equation}

\smallskip
\emph{Step 1: Bernoulli identities.} We use the following four facts.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{su:bern-a} $B_{k,\chi}=f^{\,k-1}\sum_{a=1}^{f}\chi(a)\,B_k(a/f)$ for a primitive character
  $\chi$ of conductor $f$. This is \ref{it:KL5}. It follows from the definitions, because
  \[
    \frac{t\,e^{at}}{e^{ft}-1}=\frac1f\cdot\frac{(ft)\,e^{(a/f)\,ft}}{e^{ft}-1}
      =\frac1f\sum_{k\ge0}B_k\Bigl(\frac af\Bigr)\frac{(ft)^k}{k!} .
  \]
\item\label{su:bern-b} $B_k(1-x)=(-1)^k\,B_k(x)$. Indeed
  \[
    \frac{t\,e^{(1-x)t}}{e^t-1}=\frac{t\,e^{-xt}}{1-e^{-t}}=\frac{(-t)\,e^{x(-t)}}{e^{-t}-1}.
  \]
\item\label{su:bern-c} Let $k$ be odd. By \ref{su:bern-a} and \ref{su:bern-b},
  \[
    B_{k,\chi_{-3}}=3^{k-1}\Bigl(B_k\bigl(\tfrac13\bigr)-B_k\bigl(\tfrac23\bigr)\Bigr)
      =2\cdot3^{k-1}\,B_k\bigl(\tfrac13\bigr).
  \]
  For $k=p-2$ the left side lies in $\Zp$ by Lemma~\ref{lem:bern}, applied to $m=2$ and
  $\psi=\chi_{-3}$. So $B_{p-2}(\tfrac13)=B_{p-2,\chi_{-3}}/(2\cdot3^{p-3})$ lies in $\Zp$. Since
  $3^{p-3}\equiv\tfrac19$ modulo $p$,
  \[
    B_{p-2,\chi_{-3}}\equiv\tfrac29\,B_{p-2}\bigl(\tfrac13\bigr)\pmod p .
  \]
\item\label{su:bern-d} $B_{k,\chi_{-4}}=-\tfrac12\,k\,E_{k-1}$ for all $k\ge1$. Indeed, by the definition of
  the generalized Bernoulli numbers,
  \[
    \sum_{k\ge0}B_{k,\chi_{-4}}\frac{t^k}{k!}=\frac{t\,(e^t-e^{3t})}{e^{4t}-1}
      =\frac{-t\,e^t\,(e^{2t}-1)}{(e^{2t}-1)(e^{2t}+1)}=\frac{-t}{e^t+e^{-t}}
      =-\frac t2\,\operatorname{sech}t ,
  \]
  and the coefficient of $t^k/k!$ on the right is $-\tfrac12\,k\,E_{k-1}$. For instance
  $B_{1,\chi_{-4}}=\tfrac14(1-3)=-\tfrac12=-\tfrac12E_0$; and $B_3(x)=x^3-\tfrac32x^2+\tfrac12x$ gives
  $B_3(\tfrac14)=\tfrac3{64}=-B_3(\tfrac34)$, so by \ref{su:bern-a}
  $B_{3,\chi_{-4}}=16\cdot\tfrac6{64}=\tfrac32=-\tfrac32E_2$. For $k=p-2$ we get
  \[
    B_{p-2,\chi_{-4}}=-\tfrac12\,(p-2)\,E_{p-3}\equiv E_{p-3}\pmod p .
  \]
\end{enumerate}

\smallskip
\emph{Step 2: from Theorem~\ref{thm:B} to Bernoulli numbers.} We collect the constants from
Table~\ref{tab:rows} and Definition~\ref{def:psi}. The product $c_0\,r$ is
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{l|cccccc|cccccc}
 & $\rA$ & $\rB$ & $\rC$ & $\rD$ & $\rE$ & $\rF$ & $\rgamma$ & $\rdelta$ & $\ralpha$ & $\repsilon$ & $\rzeta$ & $\reta$\\
\hline
$c_0$ & $8$ & $-27$ & $-9$ & $1$ & $-32$ & $-72$ & $-1$ & $-81$ & $-64$ & $-16$ & $27$ & $-125$\\
$r$ & $0$ & $\tfrac12$ & $\tfrac12$ & $0$ & $\tfrac12$ & $\tfrac58$ & $\tfrac16$ & $\tfrac{13}{54}$ & $\tfrac7{24}$ & $\tfrac7{32}$ & $0$ & $\tfrac12$\\
$c_0r$ & $0$ & $-\tfrac{27}2$ & $-\tfrac92$ & $0$ & $-16$ & $-45$ & $-\tfrac16$ & $-\tfrac{39}2$ & $-\tfrac{56}3$ & $-\tfrac72$ & $0$ & $-\tfrac{125}2$
\end{tabular}
\end{center}
and $r_0$ is one of $0,-\tfrac{17}6,-\tfrac12,-\tfrac23,-\tfrac{13}8,-\tfrac43$. The denominators of these
numbers are divisible only by the primes $2$ and $3$; so $c_0\,r$ and $r_0$ lie in $\Zp$. Also
$\psi(p)=\pm1$, and $n^mS(n)$ and $n^mS(n-1)$ are integers. The values of $\Lp$ in \eqref{eq:super-S1} and
\eqref{eq:super-S2} lie in $\Zp$ by Lemma~\ref{lem:bern}. If such a value is changed by an element of
$p\,\Zp$, then the right side of \eqref{eq:super-S1} changes by an element of $p^3\Zp$, and that of
\eqref{eq:super-S2} by an element of $p^4\Zp$. So we may replace each value of $\Lp$ by its residue from
Lemma~\ref{lem:bern}. For $m=2$ this gives
\begin{equation}\label{eq:super-red2}
  S(pn)\equiv S(n)-\frac{c_0\,r}2\,\psi(p)\,p^2\,B_{p-2,\psi}\,n^2\,S(n-1)\pmod{p^3}
\end{equation}
for the rows $\rB,\rC,\rE,\rF$, where $\psi\om^{-1}$ is even. For $m=3$ it gives, with
\eqref{eq:super-zeta},
\begin{equation}\label{eq:super-red3}
  S(pn)\equiv S(n)+p^3n^3\Bigl[\frac{r_0}3\,B_{p-3}\,S(n)
    -\frac{c_0\,r}3\,\psi(p)\,B_{p-3,\psi}\,S(n-1)\Bigr]\pmod{p^4}
\end{equation}
for the rows $\rgamma,\rdelta,\ralpha,\repsilon,\reta$, where $\psi\om^{-2}$ is even. For $\rzeta$ we have
$r=0$, and \eqref{eq:super-S2} becomes $S(pn)\equiv S(n)+\tfrac{r_0}3\,p^3\,B_{p-3}\,n^3S(n)$ modulo
$p^4$. For $\rA$ and $\rD$ we have $r=0$ (and $\Lp(2,\om^{-1})=0$ as well), and \eqref{eq:super-S1} is the
first line of \eqref{eq:super-C2}.

\smallskip
\emph{Step 3: the constants for $m=2$.} We have $\chi_{-3}(p)=\leg p3$ and $\chi_{-4}(p)=\leg{-1}p$. The
residues of $B_{p-2,\psi}$ come from \ref{su:bern-c} and \ref{su:bern-d}. They lie in $\Zp$, so the
congruences modulo $p$ may be inserted in \eqref{eq:super-red2}.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lcccl}
\toprule
row & $-\tfrac12\,c_0r$ & $\psi(p)$ & $B_{p-2,\psi}$ modulo $p$ &
   coefficient of $p^2n^2S(n-1)$ in \eqref{eq:super-red2}\\
\midrule
$\rB$ & $\tfrac{27}4$ & $\leg p3$ & $\tfrac29\,B_{p-2}(\tfrac13)$ &
   $\tfrac{27}4\cdot\tfrac29=\tfrac32$ times $\leg p3\,B_{p-2}(\tfrac13)$\\
$\rC$ & $\tfrac94$ & $\leg p3$ & $\tfrac29\,B_{p-2}(\tfrac13)$ &
   $\tfrac94\cdot\tfrac29=\tfrac12$ times $\leg p3\,B_{p-2}(\tfrac13)$\\
$\rF$ & $\tfrac{45}2$ & $\leg p3$ & $\tfrac29\,B_{p-2}(\tfrac13)$ &
   $\tfrac{45}2\cdot\tfrac29=5$ times $\leg p3\,B_{p-2}(\tfrac13)$\\
$\rE$ & $8$ & $\leg{-1}p$ & $E_{p-3}$ & $8$ times $\leg{-1}p\,E_{p-3}$\\
\bottomrule
\end{tabular}
\end{center}
These are the last four lines of \eqref{eq:super-C2}.

\smallskip
\emph{Step 4: the constants for $m=3$.} For $\rgamma,\rdelta,\ralpha,\repsilon$ we have $\psi=1$, so
$\psi(p)=1$ and $B_{p-3,\psi}=B_{p-3}$. For $\reta$, $\psi(p)=\chi_5(p)=\leg p5$ and
$B_{p-3,\psi}=B_{p-3,\chi_5}$. The bracket in \eqref{eq:super-red3} is as follows; for $\rzeta$ the second
term is absent because $r=0$.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{lccl}
\toprule
row & $\tfrac13\,r_0$ & $-\tfrac13\,c_0r$ & bracket in \eqref{eq:super-red3}\\
\midrule
$\rgamma$ & $-\tfrac{17}{18}$ & $\tfrac1{18}$ &
   $-\tfrac1{18}\,B_{p-3}\,\bigl(17\,S(n)-S(n-1)\bigr)$\\
$\rdelta$ & $-\tfrac16$ & $\tfrac{39}6$ & $\tfrac16\,B_{p-3}\,\bigl(39\,S(n-1)-S(n)\bigr)$\\
$\ralpha$ & $-\tfrac29$ & $\tfrac{56}9$ & $\tfrac29\,B_{p-3}\,\bigl(28\,S(n-1)-S(n)\bigr)$\\
$\repsilon$ & $-\tfrac{13}{24}$ & $\tfrac{28}{24}$ &
   $\tfrac1{24}\,B_{p-3}\,\bigl(28\,S(n-1)-13\,S(n)\bigr)$\\
$\rzeta$ & $-\tfrac49$ & $0$ & $-\tfrac49\,B_{p-3}\,S(n)$\\
$\reta$ & $0$ & $\tfrac{125}6$ & $\tfrac{125}6\,\leg p5\,B_{p-3,\chi_5}\,S(n-1)$\\
\bottomrule
\end{tabular}
\end{center}
These are the six lines of \eqref{eq:super-C3}. All twelve congruences hold for all $n\ge0$; for $n=0$ they
are trivial.
\end{proof}

\begin{example}
Take the row $\rgamma$, $p=5$ and $n=1$. The recurrence \eqref{eq:rec} gives the Ap\'ery numbers
$S(0),\dots,S(5)=1,5,73,1445,33001,819005$. As $B_2=\tfrac16$, the right side of the first line of
\eqref{eq:super-C3} is
\[
  5-\tfrac1{18}\cdot125\cdot\tfrac16\,(17\cdot5-1)=5-125\cdot\tfrac79\equiv5-125\cdot3=-370\equiv255
  \pmod{625},
\]
since $\tfrac79\equiv3$ modulo $5$. And $S(5)=819005=1310\cdot625+255$.
\end{example}

\subsection{The proof of Corollary \texorpdfstring{\ref{cor:D}}{D}}\label{ss:superD}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
The rows in question are $\rB$, $\rF$, $\rdelta$ and $\rzeta$. By \eqref{eq:standing} every prime $p\ge5$
satisfies $\cond p$ for them. Put
\begin{equation}\label{eq:super-U}
\begin{aligned}
 \rB:&\quad U_n=3\,n^2\,S(n-1), &\qquad \rF:&\quad U_n=10\,n^2\,S(n-1),\\
 \rdelta:&\quad U_n=\tfrac12\,n^3\bigl(39\,S(n-1)-S(n)\bigr), &\qquad
 \rzeta:&\quad U_n=-\tfrac43\,n^3\,S(n),
\end{aligned}
\end{equation}
where $S$ is the sequence of the row and $n\ge1$. We have to prove that the numbers $U_n$ are integers
and that for all primes $p\ge5$ and all integers $n\ge1$
\begin{equation}\label{eq:super-D2}
  S(pn)\equiv S(n)+\tfrac12\,p^2\,\leg p3\,B_{p-2}\bigl(\tfrac13\bigr)\,U_n\pmod{p^3}
  \qquad\text{for }\rB\text{ and }\rF,
\end{equation}
\begin{equation}\label{eq:super-D3}
  S(pn)\equiv S(n)+\tfrac13\,p^3\,B_{p-3}\,U_n\pmod{p^4}
  \qquad\text{for }\rdelta\text{ and }\rzeta .
\end{equation}
This is a rewriting of four of the congruences \eqref{eq:super-C2} and \eqref{eq:super-C3}. For $\rB$,
$\tfrac32\,n^2S(n-1)=\tfrac12\cdot3\,n^2S(n-1)$. For $\rF$, $5\,n^2S(n-1)=\tfrac12\cdot10\,n^2S(n-1)$. For
$\rdelta$,
\[
  \tfrac16\,n^3\bigl(39\,S(n-1)-S(n)\bigr)=\tfrac13\cdot\tfrac12\,n^3\bigl(39\,S(n-1)-S(n)\bigr),
\]
and for $\rzeta$, $-\tfrac49\,n^3S(n)=\tfrac13\cdot\bigl(-\tfrac43\bigr)n^3S(n)$. The numbers $U_n$ lie in
$\Zp$ for every $p\ge5$, because $2$ and $3$ are units of $\Zp$; so the right sides are defined modulo
$p^3$ and $p^4$.

The $U_n$ are integers. This is clear for $\rB$ and $\rF$. For $\rdelta$, the numbers $S(0)=1$ and
$S(1)=3$ are odd, so all $S(n)$ are odd by Quoted result~\ref{qr:lucas} for the prime $2$, and
$39\,S(n-1)-S(n)$ is even. For $\rzeta$, the numbers $S(1)=3$ and $S(2)=27$ are divisible by $3$, so by
Quoted result~\ref{qr:lucas} for the prime $3$ the number $S(n)$ is divisible by $3$ whenever
$3\nmid n$; hence $3$ divides $n^3S(n)$ for all $n$.

This completes the proof.
\end{proof}

\medskip\noindent\textbf{The first values of $U_n$.} The recurrence \eqref{eq:rec} gives
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{ll}
\toprule
row & $S(0),S(1),\dots,S(8)$\\
\midrule
$\rB$ & $1,\ 3,\ 9,\ 21,\ 9,\ -297,\ -2421,\ -12933,\ -52407$\\
$\rF$ & $1,\ 6,\ 42,\ 312,\ 2394,\ 18756,\ 149136,\ 1199232,\ 9729882$\\
$\rdelta$ & $1,\ 3,\ 9,\ 3,\ -279,\ -2997,\ -19431,\ -65853,\ 292329$\\
$\rzeta$ & $1,\ 3,\ 27,\ 309,\ 4059,\ 57753,\ 866349,\ 13492251,\ 216077787$\\
\bottomrule
\end{tabular}
\end{center}
and with \eqref{eq:super-U} the first eight values of $U_n$ are as follows.
\input{tab-liu-U}
\noindent For instance, for $\rdelta$ the first four values are $\tfrac12(39-3)$, $\tfrac82(117-9)$,
$\tfrac{27}2(351-3)$ and $\tfrac{64}2(117+279)$. The thirty-two numbers in the second table are exactly
the values of $U_n$ that Liu lists after his Conjectures~6.1 and~6.2. The two tables were computed by machine in exact arithmetic from \eqref{eq:rec} and
\eqref{eq:super-U} (Section~\ref{ss:status-checks}).

\begin{remark}[Comparison with Liu's conjectures]\label{rem:liuforms}
Conjectures~6.1 and~6.2 of Liu \cite{Liu1} are quoted in Section~\ref{ss:intro-super}. Corollary~\ref{cor:D}
compares with them as follows.

\emph{Earlier proofs.} With the moduli read as explained below, all four cases of the two conjectures
were proved before this paper: $\rF$ in \cite{Mao}; $\rdelta$ and $\rzeta$ in \cite{PMM}; and $\rB$
follows from \cite{MaoZhang} and \cite{PinedaMontoya}. The details are in
Section~\ref{ss:intro-earlier}. Corollary~\ref{cor:D} is a new proof of these four results, not a
new result.

\emph{The modulus.} Liu's displays (6.1) and (6.2) have the shape of \eqref{eq:super-D2} and
\eqref{eq:super-D3}, but they print no modulus. Reading (6.1) modulo $p^3$ and (6.2) modulo $p^4$ is our
reading. It has two reasons. Liu introduces the conjectures as supercongruences ``of the same type'' as
Theorems~2.2 and~2.1 of \cite{Liu1}, whose correction terms have the same factors $p^2$ and $p^3$ and
which are stated modulo $p^3$ and $p^4$. And the conjectures of Sun \cite{SunZH2} for the indices
$p$, $2p$, $3p$, to which Liu attributes the cases $n=1,2,3$, carry these moduli where they have been
proved: modulo $p^3$ in Mao's theorem for $\rF$ \cite[Theorem~1.4]{Mao}, and modulo $p^4$ in the
theorems of Mao and Wang for the Ap\'ery numbers \cite{MaoWang}, whose correction terms are multiples
of $p^3B_{p-3}$ as in (6.2). The authors of \cite{PMM} also read (6.2) modulo $p^4$.

\emph{The sequences $U_n$.} Liu specifies them by their first eight values, and the conjectures assert
that they are integer sequences independent of $p$. The closed forms \eqref{eq:super-U} are integer
sequences independent of $p$, and they agree with all the values that Liu lists (the second table
above). The conjectures do not say more about $U_n$, so this is the whole comparison.

\emph{The range.} Both conjectures are stated for all primes $p\ge5$ and all positive integers $n$, as
is Corollary~\ref{cor:D}.
\end{remark}

\subsection{The index \texorpdfstring{$pn-1$}{pn-1}}\label{ss:superminus}

\begin{remark}\label{rem:minus}
The digit $d=-1$ of the rule gives a companion of Theorem~\ref{thm:B} for $S(pn-1)$. Let $n\ge1$ be an
integer. By the rule \eqref{eq:rule} at the digit $-1$ and the reflection formula
\eqref{eq:reflection},
\[
  S(pn-1)=P_{-1}(n)\,S(n)+Q_{-1}(n)\,S(n-1)
    =\kappa\,c_0^{(p-1)n}\Bigl(P_0(-n)\,S(n-1)-c_0^{-1}\,Q_0(-n)\,S(n)\Bigr),
\]
where $c_0^{(p-1)n}$ is the $n$-th power of $c_0^{\,p-1}$, a unit of $\Zp$. The estimates in the proof
of Theorem~\ref{thm:B} hold at every integer, in particular at $-n$: modulo $p^{m+1}$ we have
$P_0(-n)\equiv1$ and $Q_0(-n)\equiv\qj2\,n^2$ if $m=2$, and $P_0(-n)\equiv1-\pj3\,n^3$ and
$Q_0(-n)\equiv-\qj3\,n^3$ if $m=3$. With $\kappa=\psi(p)$ (by \ref{it:R2} and Table~\ref{tab:main}),
$\qj m=c_0\lambda$ and Theorem~\ref{thm:A} this gives, for all integers $n\ge1$: if $m=2$, then
\[
  S(pn-1)\equiv\psi(p)\,c_0^{(p-1)n}\Bigl[S(n-1)+\psi(p)\,r\,p^2\,\Lp(2,\psi\om^{-1})\,n^2\,S(n)\Bigr]
     \pmod{p^3},
\]
and if $m=3$, then
\begin{multline*}
  S(pn-1)\equiv\psi(p)\,c_0^{(p-1)n}\Bigl[S(n-1)\\
   -p^3n^3\Bigl(r_0\,\Lp(3,\om^{-2})\,S(n-1)
     +\psi(p)\,r\,\Lp(3,\psi\om^{-2})\,S(n)\Bigr)\Bigr]\pmod{p^4}.
\end{multline*}
In terms of Corollary~\ref{cor:C}: if the congruence of that corollary for the row is written as
$S(pn)\equiv S(n)+p^mn^m\bigl(a\,S(n)+b\,S(n-1)\bigr)$, with $a=0$ for $m=2$, then
\begin{equation}\label{eq:super-minus}
  S(pn-1)\equiv\psi(p)\,c_0^{(p-1)n}\Bigl[S(n-1)+(-1)^m\,p^mn^m\Bigl(a\,S(n-1)-\frac b{c_0}\,S(n)\Bigr)\Bigr]
  \pmod{p^{m+1}} ,
\end{equation}
by Lemma~\ref{lem:bern} as in the proof of Corollary~\ref{cor:C}. For the Ap\'ery numbers $\rgamma$ this
reads
\[
  S(pn-1)\equiv S(n-1)+\tfrac1{18}\,p^3B_{p-3}\,n^3\bigl(17\,S(n-1)-S(n)\bigr)\pmod{p^4};
\]
for $n=2$ it is $S(2p-1)\equiv S(1)+\tfrac{16}3\,p^3B_{p-3}$, a congruence conjectured by Sun and proved
by Mao and Wang \cite{MaoWang}. Sun conjectured congruences for the index $2p-1$ \cite[Conjectures~5.2 and~5.4]{SunZH2}. For
$n=2$ the congruence \eqref{eq:super-minus} gives them, as far as their moduli are $p^{m+1}$. In
Sun's notation, with $T_n=S(n)$ for the row $\repsilon$, $D_n=S(n)$ for $\ralpha$,
$b_n=(-1)^nS(n)$ for $\rdelta$, $a_n=S(n)$ for $\rC$, $W_n=(-1)^nS(n)$ for $\rB$ and
$Q_n=(-1)^nS(n)$ for $\rF$, it reads
\begin{align*}
 T_{2p-1}&\equiv16^{2(p-1)}\,T_1-6\,p^3B_{p-3}, &
 a_{2p-1}&\equiv\leg p3\,9^{2(p-1)}\,a_1+20\,p^2\,U_{p-3},\\
 D_{2p-1}&\equiv64^{2(p-1)}\,D_1-\tfrac{44}3\,p^3B_{p-3}, &
 W_{2p-1}&\equiv\leg p3\,27^{2(p-1)}\,W_1-12\,p^2\,U_{p-3},\\
 b_{2p-1}&\equiv81^{2(p-1)}\,b_1+\tfrac{16}9\,p^3B_{p-3}, &
 Q_{2p-1}&\equiv\leg p3\,72^{2(p-1)}\,Q_1-70\,p^2\,U_{p-3},
\end{align*}
modulo $p^4$ in the left column and modulo $p^3$ in the right column, where the numbers $U_n$ are
those of \eqref{eq:intro-U6}. These are the congruences of Sun's two conjectures for the six
sequences (Sun writes $(-1)^{[p/3]}$ for $\leg p3$). His conjectures for the rows $\rA$ and $\rD$ are
stated modulo $p^4$, one power of $p$ more than \eqref{eq:super-minus} gives. We have not determined
which of the six congruences were proved before; the catalogue cited in
Section~\ref{ss:intro-earlier} lists both conjectures as partially proved. We make no claim that
they are new. This remark was written after
the first referee runs described in Section~\ref{ss:status-how}, and it was read by the last one,
except for the comparison with Sun's conjectures, which was added later (item~(7) there). The
congruence \eqref{eq:super-minus} was tested numerically for all twelve rows, and so were the six
congruences displayed above (Section~\ref{ss:status-checks}, checks~(7) and~(8)).
\end{remark}

%% file: tab-liu-U.tex
\begin{center}
\begin{tabular}{ll}
\toprule
row & $U_1,\dots,U_8$\\
\midrule
$\rB$ & $3,\ 36,\ 243,\ 1008,\ 675,\ -32076,\ -355887,\ -2483136$\\
$\rF$ & $10,\ 240,\ 3780,\ 49920,\ 598500,\ 6752160,\ 73076640,\ 767508480$\\
$\rdelta$ & $18,\ 432,\ 4698,\ 12672,\ -492750,\ -10524816,\ -118670454,\ -732312576$\\
$\rzeta$ & $-4,\ -288,\ -11124,\ -346368,$\\
 & $-9625500,\ -249508512,\ -6170456124,\ -147509102592$\\
\bottomrule
\end{tabular}
\end{center}

%% file: sec10-status.tex
\section{Status of the proofs}\label{sec:status}

\subsection{How the proofs were produced and checked}\label{ss:status-how}
The proofs in this paper were produced by an AI system (Claude, a large language model of Anthropic),
working under the direction of the author. The AI system proposed the problem; the author decided to
pursue it and supervised the work. The author did not write the proofs, and no human has verified them
line by line. The reader should weigh the
paper accordingly. The work went as follows.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item The identities of Theorem~\ref{thm:A} were first found by computation: for all twelve rows and
  the primes $5\le p\le23$ with $\cond p$ (that is, without $p=5$ for $\rD$ and $\reta$) the two sides
  were compared to a $p$-adic precision between $p^{24}$ (for $p=23$) and $p^{59}$ (for $p=5$).
\item The proof was then divided into six statements with fixed wording: the formal identities
  (Proposition~\ref{prop:formal}), the Frobenius element (Proposition~\ref{prop:W}), the change of lift
  (Proposition~\ref{prop:A}), the Eisenstein approximation (Proposition~\ref{prop:B}), the weight
  argument (Proposition~\ref{prop:C} and the deduction of Theorem~\ref{thm:A}), and the
  supercongruences (Section~\ref{sec:super}). Each statement was proved by one run of the AI system.
  Each proof was then read by a separate run acting as a referee, which was given only the statement,
  the common setting and the proof. The six reports found no wrong step. They asked for repairs:
  missing justifications, precise citations, and changes of notation. All of them are carried out in
  the text. In one place a statement itself was corrected when the text was assembled:
  Lemma~\ref{lem:bern} had been formulated for every character $\psi$ that is trivial or primitive of
  conductor prime to $p$. For a character with values outside $\Qp$ the assertion that the two numbers
  lie in $\Zp$ is false as stated. The hypothesis that $\psi$ has values in $\{0,\pm1\}$, which covers
  all uses of the lemma, was added.
\item Section~\ref{sec:origin} was written later, to make Theorem~\ref{thm:A} independent of the size
  law of the companion paper; its proof was refereed in the same way, and the report found no wrong
  step. Section~\ref{sec:modular} was also written later: it replaces three hypotheses of the
  original proof (the properties of the modular parametrization, the Eisenstein table, and the
  existence of the Frobenius lift $\varphi$) by proofs from the quoted results listed below.
\item The sections were assembled from the refereed proofs into the notation of this paper. In this
  step the rings of analytic functions used in the original proofs were replaced by $p$-adic
  completions of rings of rational functions (Definitions~\ref{def:T} and~\ref{def:Omega}), which
  removes all arguments with points of rigid analytic spaces. So the arguments of
  Sections~\ref{sec:lift} and~\ref{sec:eisenstein} about these rings, and all of
  Section~\ref{sec:modular}, were new at this stage.
\item The assembled paper was then read by four further runs acting as referees, each of which was
  given the complete text of the paper and nothing else: one for Sections~\ref{sec:origin}
  and~\ref{sec:modular}; one for Sections~\ref{sec:element} to~\ref{sec:weight}; one for
  Sections~\ref{sec:setting} and~\ref{sec:formal} and for the chain of the proof of
  Theorem~\ref{thm:A} through Sections~\ref{sec:origin} to~\ref{sec:weight}; and one for
  Section~\ref{sec:super} and for the agreement of the abstract, the introduction and the present
  section with the body of the paper. A fifth run, which was asked to referee the whole paper at
  once, reached its limit of length after it had confirmed the chain of the main proof, and gave no
  detailed report. None of the four reports found a wrong step. The report on
  Sections~\ref{sec:element} to~\ref{sec:weight} found the text correct. The other three asked for
  repairs of precision: justifications in Section~\ref{sec:modular} (the transformation of the eta
  quotient of weight~$2$, the behaviour at the cusps, the invariance of the canonical subgroup under
  isomorphisms), exact citations of the companion paper, a proof instead of a citation for
  Lemma~\ref{lem:operator}, the verbatim quotation of Liu's conjectures with an exact account of the
  earlier results, and a complete list of the inputs. All of them are carried out in the present text.
\item The following passages were written or changed in response to these reports: the proof of
  Lemma~\ref{lem:operator}; Remark~\ref{rem:R5}; the additions to the proofs of
  Lemma~\ref{lem:modular} and Proposition~\ref{prop:lift}, and the statement \ref{it:K2} of Quoted
  result~\ref{qr:katz}; the description of the computation and Table~\ref{tab:xf} in the proof of
  Proposition~\ref{prop:eis}; the abstract and Sections~\ref{ss:intro-super},
  \ref{ss:intro-earlier} and~\ref{ss:intro-scope}; the tables of values in
  Section~\ref{ss:superD}; Remarks~\ref{rem:liuforms} and~\ref{rem:minus}, of which the second was
  new; smaller additions in Sections~\ref{sec:setting}, \ref{sec:formal}, \ref{sec:element}
  and~\ref{sec:eisenstein}; and the present section. These passages were then read by one more run
  acting as a referee. It was given the complete text and was asked to check exactly these passages
  and to recompute their formulas and tables. Its report found no wrong mathematical step. It found
  one false sentence in Section~\ref{ss:status-checks}: in check~(6) the exception $p=5$ for the row
  $\rD$ was missing. It also found that the last sentence of Remark~\ref{rem:R5} claimed too much,
  that the list of inputs in Section~\ref{ss:intro-scope} was incomplete, and that a phrase of the
  abstract was inaccurate, and it asked for small clarifications in Sections~\ref{sec:setting},
  \ref{sec:modular} and~\ref{sec:super}. All of this is corrected in the present text. The
  corrections made after this last report are not refereed.
\item On 28 December 2026, after this last report, the preprints \cite{PMM} and \cite{MaoZhang} came
  to our attention. Until then the text had described the congruences of Corollary~\ref{cor:C} for
  the rows $\rB$, $\rdelta$ and $\rzeta$, and with them three of the four cases of Liu's
  conjectures, as new. That was wrong. The title, the abstract, Sections~\ref{ss:intro-super}
  and~\ref{ss:intro-earlier}, Remarks~\ref{rem:liuforms} and~\ref{rem:minus} and
  Section~\ref{ss:status-cite} were rewritten to give the earlier results their credit. No statement
  and no proof of a theorem, proposition or lemma was changed. The new passages contain two small
  arguments: the proof of the congruence \eqref{eq:intro-U6} in a footnote of
  Section~\ref{ss:intro-earlier}, and the comparison of \eqref{eq:super-minus} with six congruences
  of Sun in Remark~\ref{rem:minus}. Both were confirmed by computer (check~(8) of
  Section~\ref{ss:status-checks}). The new passages are not refereed.
\end{enumerate}

\subsection{What is quoted}\label{ss:status-quoted}
From the companion paper \cite{OneVariable} we quote the two-state rule, the value of $\kappa$, the
reflection formula, the functional equation, the second solution and the size law (Quoted
result~\ref{qr:rule}), the integrality of the numbers $S(n)$ (Section~\ref{ss:rows}), and the identity
of Almkvist, van Straten and Zudilin (Quoted result~\ref{qr:clausen}). Of these, the second solution
\ref{it:R5} is derived again in Remark~\ref{rem:R5}, and the size law \ref{it:R6} is used only in
Section~\ref{sec:super}. We also refer to the companion paper for the definition of the set
$\Lambda_p$, for the uniqueness of the functions $P_d$, $Q_d$, which is not used in a proof, and for
its Lemma~7.10, which Proposition~\ref{prop:P0} replaces. The companion paper was produced and
checked in the same way as this one. It was submitted to the repository Hexagon before this
paper, on 29~December 2026, and the bibliography gives its identifier and link; the numbers of its
results cited here are those of the version submitted on that day.

From the literature we quote: the Lucas congruences of Malik and Straub and the supercongruence of
Straub (Quoted results~\ref{qr:lucas} and~\ref{qr:straub}); Zagier's modular parametrization of the
rows $\rA,\dots,\rF$ (Quoted result~\ref{qr:zagier}); the genus and the number of cusps of four
modular curves (Quoted result~\ref{qr:groups}); the modularity of eta quotients and of Eisenstein
series (in the proof of Lemma~\ref{lem:modular} and Quoted result~\ref{qr:eis}); the facts on
Kubota--Leopoldt $L$-functions (Quoted result~\ref{qr:KL}); Katz's theory of the canonical
subgroup (Quoted result~\ref{qr:katz}); and, in Section~\ref{ss:lift}, standard facts on Weierstrass
equations and on quotients of elliptic curves by finite flat subgroup schemes, for which we refer to
\cite{Silverman} and \cite{KatzMazur}, and the equation of the Tate curve \cite[A1.2]{Katz}. The
criterion of Fuchs and the method of Frobenius for linear differential equations, and the
Riemann--Hurwitz formula, are used without a reference.

A second proof of the size law \ref{it:R6} for the ten rows other than $\rzeta$ and $\reta$, by
residues in two variables, exists in a draft that is not published. Nothing in this paper depends on
it, and the reader should not rely on it.

\subsection{Citations that still have to be compared with the printed sources}\label{ss:status-cite}
\emph{Written from memory.} The following numbers of theorems were written from memory and have not
been compared with the printed sources: Theorems~5.11 and~5.12, Corollary~5.13, Theorem~4.2 and
Proposition~4.1 of Washington~\cite{Washington}; Theorems~4.5.1 and~4.8.1 and Sections~3.1 and~3.8 of
Diamond and Shurman~\cite{DiamondShurman}; Theorem~4.7.1 of Miyake~\cite{Miyake}; Chapter~III, \S1 of
Silverman~\cite{Silverman}; \S7.2.3 of \cite{BGR}, which is used only in two remarks; and Theorem~1 of
\cite{AvSZ}, whose number is taken from the companion paper. The criterion for eta quotients is
cited to \cite{Newman}, \cite{GordonHughes} and \cite{Ligozat}, and the facts on quotients of
elliptic curves to \cite{KatzMazur}, without theorem numbers; the bibliographic data of
\cite{GordonHughes} are from memory. The statements themselves are standard. The papers of
Serre~\cite{Serre} and Calegari~\cite{Calegari} are cited for the mechanism only, from memory.

\emph{Compared with the texts.} The statements quoted from Zagier~\cite{Zagier}, from
Katz~\cite{Katz} (Sections~1.1, 2.0, 2.1 and~3.4, Theorem~3.1 and Appendices~A1.2 and~A2.2 of the
printed volume), from Liu (\cite{Liu1} in its second arXiv version, including the wording of
Conjectures~6.1 and~6.2 and the lists of values of $U_n$, and \cite{Liu2} in its first arXiv
version), from Mao~\cite{Mao}, from Pineda Montoya~\cite{PinedaMontoya} and from Blanco
G\'omez~\cite{BG7} were compared with the texts of these papers; Theorem~1.1 of
Straub~\cite{Straub} with the arXiv version of his paper, and Theorem~3.1 of Malik and
Straub~\cite{MalikStraub} with the published version. Section~1.1 of \cite{BGint} and Remark~2.4 of
\cite{BG7} were also compared with the texts.

\emph{Read through an automated reader.} The following was read with a tool that fetches a document
and returns formulas and summaries of it, not its full text: the preprint \cite{PMM}, in the PDF
posted on Hexagon and in its \LaTeX\ source (Theorems~1.1, 15.1, 15.6 and~15.12, the reference
list, and the statement which of its results depend on preprints that are not refereed);
Conjectures~5.1 to~5.4 of Sun \cite{SunZH2}, in the arXiv PDF; the three congruences of Mao and
Zhang \cite{MaoZhang}, on the web page of the preprint; and the entries of the catalogue cited in
Section~\ref{ss:intro-earlier} on the conjectures of Liu and of Sun. All congruences that we quote
from Sun and from Mao and Zhang were then confirmed numerically (check~(8) of
Section~\ref{ss:status-checks}). The title of \cite{MaoZhang} could not be read a second time when
the bibliography was written, so the entry describes the preprint instead of giving its title.

\emph{Seen only in part, or not seen.} Of the preprint of Sun~\cite{SunZH2} only Section~5 was
read, in the way just described; the statement that its Conjectures~5.1 and~5.3 contain the cases
$n=1,2,3$ of Liu's conjectures is taken from Liu~\cite{Liu1}. The article of Liu and Mao
\cite{LiuMao} and the preprint \cite{BGzeta} of Blanco G\'omez were not seen: their bibliographic
data are taken from the reference list of \cite{PMM}, and what we say about them from the text of
\cite{PMM}. Of \cite{MaoWang} we have seen only the abstract, which
states the three congruences for the Ap\'ery numbers quoted in Section~\ref{ss:intro-earlier} and
in Remark~\ref{rem:minus}. The journal article of Liu mentioned in the bibliography under
\cite{Liu1} was not seen; the numbering of its conjectures may differ from that of the arXiv
version used here.

\emph{Novelty.} The statements in Section~\ref{ss:intro-earlier} about what was known and what is new
rest on searches made in December~2026: searches of the web and of the arXiv, of the repository
Hexagon, and of the catalogue cited in Section~\ref{ss:intro-earlier}, in which we read the entries
on the conjectures of Liu and of Sun. Such searches cannot be complete. The first searches missed
\cite{PMM} and \cite{MaoZhang}; see item~(7) of Section~\ref{ss:status-how}.

\subsection{Computer checks}\label{ss:status-checks}
The following was verified by exact computation in rational arithmetic. None of it is used as a step
of a proof, with two exceptions: the comparison of the first five coefficients in the proof of
Proposition~\ref{prop:eis} (Table~\ref{tab:eischeck}), and check~(5), on which the statement rests
that the sequences $U_n$ of Corollary~\ref{cor:D} begin with the values listed by Liu.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Quoted result~\ref{qr:zagier} for the six Zagier rows, in the forms of Table~\ref{tab:modular} and
  in Zagier's original forms, to $300$ terms; the relation between the two forms for $\rB$, $\rE$,
  $\rF$.
\item Lemma~\ref{lem:modular}\ref{it:mod-b} and the identity \eqref{eq:F5}, to $300$ terms.
\item Every line of Table~\ref{tab:eis}, the formulas of Corollary~\ref{cor:integral}\ref{it:int-f}, and
  the values of $\psi$, $r$, $r_0$, to $300$ terms; Table~\ref{tab:xf}, and Table~\ref{tab:eischeck}
  recomputed from it.
\item The twelve congruences of Corollary~\ref{cor:C} for $p=5,7,11,13$ (without $p=5$ for $\rD$ and
  $\reta$) and $1\le n\le10$; none of them holds modulo a higher power of $p$ for all these $n$.
\item The two tables of Section~\ref{ss:superD}: the first eight values of the sequences $U_n$ of
  Corollary~\ref{cor:D} agree with the eight values that Liu lists for each of the four sequences;
  the numbers $U_n$ are integers for $n\le40$; and the four congruences of Corollary~\ref{cor:D} hold
  for $p=5,7,11,13$ and $1\le n\le8$.
\item For the Zagier rows and $p=5,7,11,13$ (without $p=5$ for $\rD$): the Hasse polynomial has
  degree $p-1$, is prime to
  $\Delta$ and is squarefree modulo $p$ (Lemma~\ref{lem:hasse}).
\item The congruence \eqref{eq:super-minus} of Remark~\ref{rem:minus} for all twelve rows, the primes
  $p=5,7,11,13,17,19$ (without $p=5$ for $\rD$ and $\reta$) and $1\le n\le6$; it fails in every one
  of these cases when $\kappa$ is replaced by $-\kappa$, and in all cases with a non-zero correction
  term when that term is omitted or its sign is changed.
\item The congruence \eqref{eq:intro-U6} for the primes $5\le p\le199$, and the identity for
  $U_{k-1}$ in its proof for the odd $k\le61$. For the primes $5\le p\le31$, with the sequences
  computed from the binomial sums by which Sun defines them: all congruences of Sun's
  Conjectures~5.1 to~5.4 \cite{SunZH2} with the constants and moduli that he states, among them the
  three congruences of Mao and Zhang quoted in Section~\ref{ss:intro-earlier} and the six
  congruences displayed in Remark~\ref{rem:minus}; and the cases $n=1,2,3$ of
  Corollary~\ref{cor:C} for the row $\rE$.
\end{enumerate}

\subsection{Parts checked in the proof assistant Lean}\label{ss:status-lean}
Parts of the algebra of this paper have been written in the proof assistant Lean~4 (version 4.37.1,
with the library Mathlib) by the same AI system. The library has $189$ theorems, auxiliary lemmas
included. It has been compiled on the author's computer, with no \texttt{sorry} and no axiom beyond the
three standard ones (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). Every theorem of
the library is an implication: Lean checks that the conclusion follows from the stated hypotheses, and
not that the hypotheses hold for the twelve rows. That the Lean statements correspond to the statements
of this paper is not checked by Lean, and no human has checked it. The Lean files are posted with
the source of this paper, in the folder \texttt{anc}; the copies there differ from the compiled files only in
comments. This subsection was written after the referee reports
of Section~\ref{ss:status-how}.

\emph{Theorem~\ref{thm:A} is not verified in Lean.} What is verified is the last step of its proof, the
argument of Section~\ref{we:ss-thmA}, as an implication with the following hypotheses.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Propositions~\ref{prop:A} and~\ref{prop:B}. In Lean the ring $\OO$ is an arbitrary $\Qp$-subspace
  of $\Qp[[q]]$, the change of coordinate from $x$ to $q$ is an arbitrary $\Qp$-linear map, $\Ush$ and
  $\Ufl$ are arbitrary power series, the values of $\Lp$ are arbitrary elements of $\Qp$, and $\kappa$ is
  an arbitrary non-zero element of $\Qp$. The two propositions are the assumption that the four series
  $\Ash$, $\Afl$, $f\,\Gsh$, $f\,\Gfl$ lie in this subspace.
\item The reduction modulo~$p$ in Step~1 of the proof of Proposition~\ref{prop:C}: a power series in $x$
  with coefficients in $\Zp$ that lies in the subspace is modulo $p$ the expansion of a rational
  function.
\item The Lucas congruence (Quoted result~\ref{qr:lucas}) for the Zagier row attached to $S$; the
  recurrences and the initial values of the rows; and the conditions on $p$, which follow from
  \eqref{eq:standing}.
\end{enumerate}
From (b) and (c) Lean proves that $f$ does not lie in the subspace, which is
Proposition~\ref{prop:C}, and from this and (a) the identities
$\lambda=-\kappa\,p^m\,r\,\Lp(m,\psi\om^{1-m})$ and $\pj m=p^m\,r_0\,\Lp(m,\om^{1-m})$. That
$\kappa=\psi(p)$ and that $\qj m=c_0\lambda$ is not proved there.

The following statements are proved in Lean without any of the hypotheses (a) and (b).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every Zagier row, that is, from its recurrence and $u(0)=1$: the reduced Hasse polynomial
  satisfies the differential equation of Lemma~\ref{lem:hasse}\ref{we:h-L}, and all its zeros are simple
  if $p\nmid a^2-4c$ (Lemma~\ref{lem:hasse}\ref{we:h-simple}). If the row satisfies the Lucas congruence
  and $p$ is as in \eqref{eq:standing}, then its generating series is not a rational function modulo
  $p$, and neither is the product of its square with a non-zero polynomial.
\item The identity of Quoted result~\ref{qr:clausen}, which this paper quotes, as an identity in
  $K'[[x]]$ for a field $K'$ of characteristic $0$, from the recurrences of $u$ and $v$ and
  $u(0)=v(0)=1$.
\item For every row, from its recurrence and the initial values: $L\,y_0=0$; $L\,\ysh=t$
  \eqref{eq:Lysh}; the uniqueness statement of Lemma~\ref{lem:solR}(2) for power series without
  $\logt$; the existence of the series $g_1/y_0$; and the formulas \eqref{eq:F3} and \eqref{eq:F4}. In
  Lean there is neither a logarithm nor the coordinate $q$: that $y_0\logt+g_1$ is a solution is
  expressed by an equation for $g_1/y_0$, and $D$ is defined as $\nu^{-1}\theta$.
\item The formulas \eqref{eq:F1} and \eqref{eq:F2} and the factorization of $L\circ y_0$ in
  Proposition~\ref{fo:key}\ref{fo:key-op}, as identities in an arbitrary commutative ring with a
  derivation, under the hypotheses that $L\,y_0=0$ and that certain constants have the values which they
  have at $t=0$. Of \eqref{eq:F5}, only the two formulas \eqref{fo:eq-chain} and other parts of the
  proof are checked, not the statement.
\item The first step of the proof of Theorem~\ref{thm:B}, for $p\ge5$: from the rule \eqref{eq:rule} at
  the digit $0$, the size law \ref{it:R6} and the values of the first coefficients in
  Proposition~\ref{prop:P0}, all three taken as hypotheses, the congruences
  $S(pn)\equiv S(n)+\qj2\,n^2\,S(n-1)$ modulo $p^3$ for $m=2$ and
  $S(pn)\equiv S(n)+n^3\bigl(\pj3\,S(n)+\qj3\,S(n-1)\bigr)$ modulo $p^4$ for $m=3$. If the conclusions of
  Theorem~\ref{thm:A} are added as hypotheses, the congruences of Theorem~\ref{thm:B} follow, with
  $\kappa$ in place of $\psi(p)$.
\end{enumerate}

Nothing else is formalized. In particular Lean contains nothing on modular forms, $p$-adic
$L$-functions, the canonical subgroup or rigid analytic functions, and nothing of
Sections~\ref{sec:origin}, \ref{sec:modular}, \ref{sec:element}, \ref{sec:lift} and~\ref{sec:eisenstein};
nor does it contain Lemma~\ref{lem:bern}, Corollaries~\ref{cor:C} and~\ref{cor:D}, or a proof of any
result quoted from the companion paper other than Quoted result~\ref{qr:clausen}.